\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\aff}{\operatorname{aff}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\spnorm}[2]{\lVert #1\rVert_{S_{#2}}}
\newcommand{\kfnorm}[2]{\lVert #1\rVert_{(#2)}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\ind}{\mathbf1}
\DeclareMathOperator{\conv}{conv}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spanlin}{\operatorname{span}}
\newcommand{\one}{\mathbf 1}
\newcommand{\LL}{\mathcal L}
\title[Matrix balancing in every norm]{Matrix balancing in every norm:\\ positive multipliers and sharp Schatten discrepancy}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{15 December 2026}
\hypersetup{pdftitle={Matrix balancing in every norm: positive multipliers and sharp Schatten discrepancy},pdfauthor={Eren Ercan}}
\hypersetup{pdfsubject={Prescribed-mean spectral rounding, complete cross-Schatten discrepancy, positive multipliers and constrained matrix laws},pdfkeywords={Schatten discrepancy; singular-value majorization; prescribed means; matrix partial coloring; matroid rounding; positive multipliers}}

\begin{document}
\begin{abstract}
We determine rectangular Schatten discrepancy up to universal constants
for every pair of exponents $1\le p,q\le\infty$ over $\mathbb R$ and~$\mathbb C$.
We prove the Dadush--Jiang--Reis conjecture and improve its upper bound
by an unbounded factor. For $2\le p\le q\le\infty$ and $n$ matrices
of $S_p$ norm at most one with shorter side $k\ge n$, the worst-case
$S_q$ discrepancy is comparable to
\[
 \sqrt n\max\{1,n^{1/q-1/p}\sqrt{\min\{p,1+\log(k/n),n\}}\}.
\]
For square matrices with $p=\sqrt{\log n}$, $q=\infty$ and $k\ge ne^p$,
we improve the bound from $\sqrt{np}$ to $\sqrt n$, a factor of
$(\log n)^{1/4}$. At fixed $p\ge2$, one family attains the lower bounds
for all $q\ge p$.

For every prescribed mean, one law on at most $n+1$ signings controls
every norm and every linear image of the matrix span through one
multiplier body. For each fixed $1\le p\le\infty$, one law attains the
upper bounds for all $1\le q\le\infty$ simultaneously, with the real
dimension $r$ of the span in place of $n$. We determine the sharp cost
of choosing both exponents $2\le p\le q\le\infty$ after fixing the law.
It stays bounded when $\log k\le r^2$.

On every matroid, one law attains the sharp bounds at the exchange
scale for all $q$ at fixed $p$, preserves prescribed marginals,
rounds one subset count to an adjacent integer and gives Gaussian
comparison on the coefficients. For $p\ge2$ it also satisfies a
complete relative-entropy inequality. These bounds extend to integral
submodular base cells. For fixed $p>2$ and $q\ge p$, the sharp supremum
of the information weight is $1/4$ with the count constraint and
$1/2$ without~it.

At zero mean we construct a law with near-optimal Gaussian domination
supported on exponentially many balanced signings. For Gaussian quadratic measurements,
one coupling compares all polynomial observables with optimal exponential
rate $e$. We also prove joint comparisons through degree three for
products involving balls, spheres and simplices.
\end{abstract}
\maketitle
\begin{center}
\begin{tikzpicture}[x=1.92cm,y=.96cm,font=\small,>=Stealth]
  \node[anchor=west,font=\bfseries,text=Ink] at (-.32,4.83)
   {How the sharp order changes with the target exponent};
  \draw[gray!40] (0,4)--(4,4);
  \draw[gray!40] (0,2)--(4,2);
  \draw[gray!65,->] (0,0)--(4.25,0) node[right] {$q$};
  \draw[gray!65,->] (0,0)--(0,4.38);
  \draw[Teal!50,densely dashed,thick] (0,1)--(2,1);
  \draw[Teal,very thick] (2,1)--(4,1);
  \draw[Amber,very thick,domain=0:2,samples=61] plot (\x,{4*pow(2,-\x)});
  \draw[Amber,dashed,thick,domain=2:4,samples=61] plot (\x,{4*pow(2,-\x)});
  \draw[Ink!60,dotted,thick] (2,1)--(2,0);
  \foreach \u/\v in {0/16,1/{64/3},2/32,3/64,4/\infty}
    {\draw[Ink] (\u,.08)--(\u,-.08) node[below,text=Ink] {$\v$};}
  \foreach \u in {1,2,4}{\node[anchor=east,text=Ink] at (-.025,\u) {$\u$};}
  \fill[Amber] (0,4) circle(2pt);
  \fill[Ink] (2,1) circle(2.6pt);
  \node[anchor=west,text=Amber] at (.75,3.33) {$4\,n^{1/q-1/16}$};
  \node[anchor=south,text=Teal] at (3.15,1.05) {one row};
  \node[anchor=north west,align=left,text=Ink] at (4.48,4.14)
   {$n=2^{64},\quad p=16$\\$k\ge n e^{15}$\\[9pt]
    At $q=32$ the two\\contributions agree.\\[7pt]
    The solid curve gives\\$R_{p,q}(n)/\sqrt n$.};
\end{tikzpicture}

\begin{minipage}{.91\linewidth}\small
The diagonal construction forces $n$ large singular values. Its contribution
falls as $q$ increases. The row construction has one nonzero singular value,
so its contribution stays fixed. The horizontal scale is linear in $1/p-1/q$.
See Theorems~\ref{RSH-thm:intro} and~\ref{NEW-thm:sharp}.
\end{minipage}
\end{center}
\clearpage
\tableofcontents
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.25\textwidth}>{\raggedright\arraybackslash}p{.49\textwidth}>{\raggedright\arraybackslash}p{.20\textwidth}@{}}
\caption{Main results and proofs.}\label{SYN-tab:front-results}\label{RSH-tab:results}\\
\toprule \textbf{Hypotheses}&\textbf{Conclusion}&\textbf{Proof}\\\midrule\endfirsthead
\toprule \textbf{Hypotheses}&\textbf{Conclusion}&\textbf{Proof}\\\midrule\endhead
Real or complex rectangular matrices, $1\le p,q\le\infty$&
Matching upper and lower bounds for every pair of Schatten exponents and every rectangular shape&
\hyperref[NEW-thm:sharp]{Theorem~\ref*{NEW-thm:sharp}} and
\hyperref[NEW-thm:remaining]{Theorem~\ref*{NEW-thm:remaining}}\\\addlinespace[2.8pt]
$2\le p\le q\le\infty$&
Dadush--Jiang--Reis Conjecture~1.9. The gain over the conjectured bound can grow without limit. One family attains all lower bounds at fixed $p$&
\hyperref[RSH-thm:intro]{Theorem~\ref*{RSH-thm:intro}} and
\hyperref[NEW-thm:sharp]{Theorem~\ref*{NEW-thm:sharp}}\\\addlinespace[2.8pt]
Fixed $1\le p\le\infty$, prescribed means&
One law attains the sharp orders for all $1\le q\le\infty$ and gives Gaussian comparison on the coefficients&
\hyperref[NEW-thm:allq]{Theorem~\ref*{NEW-thm:allq}}\\\addlinespace[2.8pt]
$N$ matrices, arbitrary prescribed means&
One law on at most $N+1$ signings controls every norm and linear image through one multiplier body&
\hyperref[MP-thm:intro]{Theorem~\ref*{MP-thm:intro}} and
\hyperref[MP-thm:all-means]{Theorem~\ref*{MP-thm:all-means}}\\\addlinespace[2.8pt]
$2\le p\le q\le\infty$ chosen after fixing the law&
Sharp loss in terms of coefficient rank $r$, shorter side $k$ and minimum gap $1/p-1/q$. The loss stays bounded for $\log k\le r^2$&
\hyperref[NEW-thm:both]{Theorems~\ref*{NEW-thm:both}}--\hyperref[NEW-thm:both-sharp]{\ref*{NEW-thm:both-sharp}}\\\addlinespace[2.8pt]
Every matroid, $p\ge2$, prescribed marginals and one subset count&
Sharp bounds for all $q$ in terms of the largest $S_p$ exchange difference, with Gaussian comparison, complete relative entropy and adjacent-integer counts&
\hyperref[NEW-thm:matroid]{Theorem~\ref*{NEW-thm:matroid}},
\hyperref[NEW-cor:complete-matroid]{Corollary~\ref*{NEW-cor:complete-matroid}} and
\hyperref[NEW-thm:allq]{Theorem~\ref*{NEW-thm:allq}}\\\addlinespace[2.8pt]
Matroid bases, fixed $p>2$, $q\ge p$&
The complete relative-entropy weight has sharp supremum $1/4$ with the count constraint and $1/2$ without it&
\hyperref[NEW-cor:edge]{Corollary~\ref*{NEW-cor:edge}}\\\addlinespace[2.8pt]
Binary polytope with bounded edge supports&
Gaussian partial rounding with complete information inequalities and sharp matrix bounds on binary faces&
\hyperref[NEW-thm:discrete]{Theorems~\ref*{NEW-thm:discrete}}--\hyperref[NEW-thm:binary]{\ref*{NEW-thm:binary}}\\\addlinespace[2.8pt]
Full rectangular multiplier family&
All primal faces, singular fibres, positive normal representations
and the Sylvester variational formula&
\hyperref[MP-thm:factor]{Theorem~\ref*{MP-thm:factor}};
\hyperref[MP-thm:Sylvester]{Theorem~\ref*{MP-thm:Sylvester}}\\\addlinespace[2.8pt]
Fixed $p\ge2$, $\|A_i\|_{S_p}\le1$&
One law on at most $N+1$ signings for $N$ inputs, with the intrinsic rank bound for all $q\ge p$&
\hyperref[RSH-thm:full]{Theorem~\ref*{RSH-thm:full}}\\\addlinespace[2.8pt]
Mean zero, $2\le p\le q$, $0<\varepsilon\le1$&
Sharp bounds up to $C/\sqrt\varepsilon$, Gaussian domination with factor $(1+\varepsilon)\sqrt{\pi/2}$, independent physical references and exponentially many balanced signings&
\hyperref[MP-thm:full-law]{Theorem~\ref*{MP-thm:full-law}} and
\hyperref[NEW-thm:sharp]{Theorem~\ref*{NEW-thm:sharp}}\\\addlinespace[2.8pt]
Normalized variance spectrum&
Spectral Gaussian probability costs and stronger physical
rounding; finite-band extension to bounded operators&
\hyperref[VS-thm:allocation]{Theorem~\ref*{VS-thm:allocation}};
\hyperref[VS-thm:physical]{Theorem~\ref*{VS-thm:physical}}\\\addlinespace[2.8pt]
Real or proper complex Gaussian quadratic measurements&
One all-degree Laplace comparison with original averaged derivatives
and optimal exponential degree rate $e$&
\hyperref[GE-thm:common-polynomial]{Theorem~\ref*{GE-thm:common-polynomial}}\\\addlinespace[2.8pt]
Affine products of uniform balls and Gaussian laws&
One native comparison of all linear and quadratic features;
$C=4/3$, and $C\le9/8$ for one ball&
\hyperref[NT-thm:native-quadratic]{Theorem~\ref*{NT-thm:native-quadratic}}\\\addlinespace[2.8pt]
Affine products of balls, Gaussians and spheres in ambient dimension
at least three; degree at most three&
One native law for all linear, quadratic and cubic observables;
$C=2$ for one ball or sphere and $C=3$ for products&
\hyperref[NC-thm:native-cubic]{Theorem~\ref*{NC-thm:native-cubic}}\\\addlinespace[2.8pt]
Uniform simplices; affine products with simplex, ball, sphere or Gaussian factors&
Native joint quadratic comparison with constants
$(1+\sqrt5)/2$ and $3$; cubic constants $5/2$ and $5$&
\hyperref[SX-thm:simplex]{Theorem~\ref*{SX-thm:simplex}};
\hyperref[SX-thm:cubic]{Theorem~\ref*{SX-thm:cubic}}\\\addlinespace[2.8pt]
Uniform categorical source on $m$ labels&
Exact quadratic tensor cost and common optimum for $m\ge9$;
all-degree marginal lower bound&
\hyperref[CAT:quadratic]{Theorem~\ref*{CAT:quadratic}};
\hyperref[CAT:all-degrees]{Theorem~\ref*{CAT:all-degrees}}\\\addlinespace[2.8pt]
Uniform simplex with a fully unitary-equivariant pure-state lift&
The extra matrix identities require common constant
$C\gtrsim m^{1/4}$&
\hyperref[UL-thm:obstruction]{Theorem~\ref*{UL-thm:obstruction}}\\\addlinespace[2.8pt]
Every matroid; Frobenius edge bounds&
Sharp all-$q$ profile, marginal count localization and joint
physical/coefficient Gaussian comparison&
\hyperref[FM-thm:main]{Theorem~\ref*{FM-thm:main}}\\\addlinespace[2.8pt]
Every matroid or integral base cell&
All Schatten bounds, tight constraints, diameter and stable-rank
refinements, one positive spectral reference&
\hyperref[SBRO-thm:main]{Theorem~\ref*{SBRO-thm:main}};
\hyperref[GB-thm:stable-rounding]{Theorem~\ref*{GB-thm:stable-rounding}}\\\addlinespace[2.8pt]
Positive matrices summing to $I_d$&
Hard partition discrepancy, Gaussian order and entropy loss
depending on $d$&
\hyperref[SYN-thm:PSD-information]{Theorem~\ref*{SYN-thm:PSD-information}}\\\addlinespace[2.8pt]
Arbitrary start; bounded matrix variance&
Partial coloring with the intrinsic unsaturated-coordinate budget&
\hyperref[SYN-thm:trace-partial]{Theorem~\ref*{SYN-thm:trace-partial}}\\\addlinespace[2.8pt]
Symmetric coefficients; integer group counts&
Reis--Rothvoss signing and Gaussian square-function bounds. One law respects the quotas for all Schatten exponents. One Gaussian event controls all unitarily invariant norms&
\hyperref[RRS-thm:square-law]{Theorem~\ref*{RRS-thm:square-law}};
\hyperref[RRS-thm:gaussian]{Theorem~\ref*{RRS-thm:gaussian}}\\
\bottomrule
\end{longtable}\endgroup
\clearpage

\section{Introduction}
How large must a signed sum of $n$ matrices be in $S_q$ if each
input has $S_p$ norm at most one? We determine the worst-case
order for every rectangular shape and every $1\le p,q\le\infty$
(Theorems~\ref{NEW-thm:sharp} and~\ref{NEW-thm:remaining}).
Consider first $2\le p\le q\le\infty$.
A new transition occurs when the shorter side is large. A row of
orthogonal matrix units forces discrepancy $\sqrt n$ for every
target exponent. Diagonal examples can force a larger error, but
their contribution decreases by $n^{1/p-1/q}$ as the target
exponent increases. The larger of these two lower bounds is sharp.

A signing law can preserve a prescribed vector of coordinate means
while placing every centered matrix sum in one convex spectral body.
Constructing that law before choosing a norm makes its entire
singular-value profile available to later estimates. We prove such a
comparison with the dimension of the coefficient span in place of the
number of coefficients. The same construction yields the full
cross-Schatten profile conjectured by Dadush, Jiang and Reis
\cite[Conjecture~1.9]{DJR}, with one law for every target exponent and
with separate shorter-side and longer-side parameters for rectangular
matrices.

Reis and Rothvoss also formulated the signing and Gaussian
square-function conjectures in~\cite[Section~6, Conjectures~2--3]{R19-RR}.
The September manuscript~\cite[Section~8]{Ercan} proved both,
with one prescribed-mean signing law for every Schatten exponent
and one Gaussian event for every unitarily invariant norm.
We retain those results and their full constrained development,
while the new common spectral body and rectangular estimates
strengthen the matrix conclusions.  The same Gaussian input
also sharpens the prescribed-marginal laws on every matroid and every
integral submodular base cell.

For a real or complex matrix $A$, write $s_1(A)\ge s_2(A)\ge\cdots\ge0$ for its singular values and
\[
 \|A\|_{S_p}=\left(\sum_j s_j(A)^p\right)^{1/p}
 \quad(1\le p<\infty),\qquad \|A\|_{S_\infty}=\|A\|_{\op}.
\]
Set $a(p)=\max\{1/2,1/p\}$, with $1/\infty=0$, and
\begin{equation}\label{eq:logscale}
 \mathcal L_m(d)=1+\log\frac{2\max\{m,d\}}m\qquad(m,d\ge1).
\end{equation}
The constant $C$ below is universal and may increase from one occurrence to the next.

For $A_1,\ldots,A_N\in\mathbb R^{a\times b}$, write
$k=\min(a,b)$ and $r=\dim_{\mathbb R}\operatorname{span}\{A_i\}$,
and define
\[
 \mathcal K_A=\left\{B:\exists\lambda\in\Delta_N,\quad
        s(B)^2\prec_w\sum_i\lambda_i s(A_i)^2\right\}.
\]
The vector $s(B)$ contains all $k$ singular values; squares are
coordinatewise.  For decreasing nonnegative vectors, $u\prec_wv$
means that every initial partial sum of $u$ is at most the
corresponding partial sum of $v$.

For each $\lambda\in\Delta_N$, consider every factorization
\[
 \sqrt{\lambda_i}A_i=H_LU_i+U_iH_R,\quad H_L,H_R\succeq0,
 \quad \sum_iU_iU_i^*\preceq I_a,\quad\sum_iU_i^*U_i\preceq I_b,
\]
with $(I-\sum_iU_iU_i^*)H_L=(I-\sum_iU_i^*U_i)H_R=0$.
Theorem~\ref{MP-thm:factor} proves existence and describes every
solution. For $V=\operatorname{span}_{\R}\{A_i\}$, define
\[
 \mathcal J_A=\conv\bigcup_{\lambda,H_L,H_R}
 \bigl(\{H_LZ+ZH_R:\|Z\|_{\op}\le1\}\cap V\bigr).
\]
This body is defined before a target norm or a quotient is chosen.

\begin{maintheorem}[One matrix law for every norm]
\label{MP-thm:intro}
For every prescribed mean $y\in[-1,1]^N$, one law with
$\E\sigma=y$ satisfies
\[
 A(\sigma-y)\in C\sqrt{r[1+\log_+(k/r)]}\,\mathcal J_A
 \quad\hbox{at every outcome}.
\]
Consequently the same law controls every norm on $V$ and every
linear image $Q:V\to W$ through
\[
 \|QA(\sigma-y)\|_W\le
 C\sqrt{r[1+\log_+(k/r)]}\max_{X\in\mathcal J_A}\|QX\|_W.
\]
Its support can have at most $N+1$ signings. The body has the
trace-class polar \eqref{MP-eq:polar}, and its Gaussian scale has
the stronger full-spectrum form in Theorem~\ref{VS-thm:physical}.
\end{maintheorem}

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\begin{scope}[xshift=-3.5cm,scale=2.05]
 \fill[Blue!7] (0,0) circle(1);
 \draw[Blue,thick] (0,0) circle(1);
 \fill[Teal!35] (0,0) ellipse(1 and .25);
 \draw[Teal,very thick] (0,0) ellipse(1 and .25);
 \draw[->,Ink] (-1.15,0)--(1.25,0) node[right] {$x_1$};
 \draw[->,Ink] (0,-1.15)--(0,1.2) node[above] {$x_2$};
 \draw[Amber,very thick,<->] (1.1,.25)--(1.1,1);
 \node[right,Amber] at (1.1,.68) {$1/\delta$};
 \node[below,align=center] at (0,-1.27)
 {$A_1=E_{11},\quad A_2=\delta E_{22}$};
\end{scope}
\node[draw=Teal,fill=Teal!5,rounded corners,text width=5.3cm,
 align=center] at (3.05,1.6)
 {$\mathcal J_A:\ x_1^2+x_2^2/\delta^2\le1$\\[3pt]
 $\displaystyle\max_{\mathcal J_A}
       \max\{|x_1|,|x_2|/\delta\}=1$};
\node[draw=Blue,fill=Blue!5,rounded corners,text width=5.3cm,
 align=center] at (3.05,-.05)
 {$\mathcal K_A:\ x_1^2+x_2^2\le1$\\[3pt]
 $\displaystyle\max_{\mathcal K_A}
       \max\{|x_1|,|x_2|/\delta\}=1/\delta$};
\node[align=center,text width=5.5cm] at (3.05,-1.75)
 {The positive multipliers keep the direction of each input.\\
 A norm can be chosen after the law.};
\end{tikzpicture}
\caption{The physical body preserves directional information.
The ellipse and circle are the two bodies for the same diagonal
coefficients, with $\delta=1/4$ drawn. In the displayed norm their
radii differ by $1/\delta$, which can be arbitrarily large.
Proposition~\ref{MP-prop:refinement} proves the formulas for the
entire multiplier family, including zero weights and tied spectra.}
\label{MP-fig:physical-body}
\end{figure}

The body satisfies $\mathcal J_A\subseteq2\mathcal K_A$ and,
for selfadjoint coefficients, $\mathcal J_A\subseteq2\mathcal G_A$.
The following spectral theorem is therefore retained within the
stronger physical statement.

\begin{maintheorem}[One law controls the complete spectral profile]
\label{RSH-thm:intro-spectral}
If $r>0$, then for every $y\in[-1,1]^N$ there is a sign law with
$\E\sigma=y$ such that
\begin{equation}\label{RSH-eq:intro-spectral}
 \sum_i(\sigma_i-y_i)A_i
 \in C\sqrt{r[1+\log_+(k/r)]}\,\mathcal K_A
 \quad\text{at every outcome}.
\end{equation}
It controls every increasing convex cost of the squared singular
values and every two-convex unitarily invariant norm simultaneously.
For symmetric coefficients, one law retains the stronger
orientation-dependent square-function body
\eqref{RSC-eq:all-ui-body}, so every unitarily invariant norm is
controlled by the same weighted square functions.
For each fixed $p\ge2$, the law in Theorem~\ref{RSH-thm:intro}
can retain \eqref{RSH-eq:intro-spectral} as well.
\end{maintheorem}

The comparison weights may depend on the output signing.  The
body is compact and convex because its defining functions are
squared Ky Fan Euclidean norms.  A minimax argument puts every
directional Fisher estimate on this same body before rounding;
the chosen signing consequently retains all its spectral costs.
Theorem~\ref{RSC-thm:spectral} and
\eqref{RSH-eq:common-body} give the construction.

\begin{figure}[H]
\centering
\begin{tikzpicture}[>=Latex,font=\small]
\node[align=center,text=Ink] at (0,4.65)
{$A_0=\operatorname{diag}(2,0),\quad A_1=\sqrt3\,I_2$\\[3pt]
 $s(A_0)^2=(4,0),\quad s(A_1)^2=(3,3)$};
\begin{scope}[xshift=-5.5cm,x=.95cm,y=.80cm]
 \draw[->,gray!70] (0,0)--(4.8,0)
       node[right,text=Ink] {$x=s_1(B)^2$};
 \draw[->,gray!70] (0,0)--(0,4.1)
       node[above,text=Ink] {$y=s_2(B)^2$};
 \fill[Teal!10] (0,0)--(4,0)--(3,3)--cycle;
 \draw[Teal,thick] (0,0)--(4,0)--(3,3)--cycle;
 \draw[gray,dashed] (3,3)--(3.55,3.55)
       node[above right] {$y=x$};
 \draw[Amber,very thick] (4,0)--(3,3);
 \fill[Amber] (4,0) circle (2pt) node[below left] {$(4,0)$};
 \fill[Amber] (3,3) circle (2pt) node[above left] {$(3,3)$};
 \fill[Blue] (3.5,1) circle (2.4pt)
       node[left] {$s(B)^2=(7/2,1)$};
 \draw[Blue,densely dotted] (3.5,1)--(3.5,1.5);
 \fill[Amber] (3.5,1.5) circle (2pt);
 \node[rotate=-68,anchor=south,text=Amber] at (3.65,1.8)
       {$u_\lambda=(4-\lambda,3\lambda)$};
 \node[align=center] at (2.05,-.95)
       {$0\le y\le x,\quad 3x+y\le12$\\
        all feasible squared singular values};
\end{scope}
\begin{scope}[xshift=2.2cm,x=1.65cm,y=.50cm]
 \draw[->,gray!70] (0,0)--(2.6,0) node[right,text=Ink] {$h$};
 \draw[->,gray!70] (0,0)--(0,6.4)
       node[above,align=center,text=Ink] {sum of the first\\$h$ coordinates};
 \draw[Amber,very thick,dashed] (0,0)--(1,3.5)--(2,5);
 \draw[Blue,thick] (0,0)--(1,3.5)--(2,4.5);
 \foreach \j in {1,2}
   {\draw (\j,.09)--(\j,-.09) node[below] {$\j$};}
 \fill[Blue] (1,3.5) circle (2pt);
 \fill[Blue] (2,4.5) circle (2pt)
       node[below right] {$s(B)^2$};
 \fill[Amber] (2,5) circle (2pt)
       node[above right] {$u_{1/2}$};
 \draw[<->,thin] (2.32,4.5)--(2.32,5);
 \node[align=center] at (1.25,-1.55)
       {$7/2\le7/2,\qquad 9/2\le5$\\
        both Ky Fan cutoffs use one witness};
\end{scope}
\end{tikzpicture}
\caption{A concrete spectral body and its common comparison witness.
For these two coefficients, eliminating $\lambda\in[0,1]$ from
$x\le4-\lambda$ and $x+y\le4+2\lambda$ gives the triangle at left.
The orange segment consists of the input-profile mixtures.
For $B=\operatorname{diag}(\sqrt{7/2},1)$, every
$\lambda\in[1/4,1/2]$ is admissible; the right panel uses
$\lambda=1/2$. The same witness controls every singular-value cutoff,
which is the information retained when the rounding law is chosen
before a norm.}
\label{SYN-fig:spectral-body}
\end{figure}

The cross-Schatten profile follows from retaining the spectral body
alongside separate references for the singular-value head and tail.

\begin{maintheorem}[Sharp cross-Schatten discrepancy]
\label{RSH-thm:intro}
Let $A_1,\ldots,A_N$ be real or complex $a\times b$ matrices with
$\|A_i\|_{S_p}\le1$ for a fixed $2\le p\le\infty$.
Write $k=\min(a,b)$, $M=\max(a,b)$ and
$r=\dim_{\mathbb R}\operatorname{span}_{\mathbb R}\{A_i\}$.
If $r>0$, then for every $y\in[-1,1]^N$ there is one sign law,
with $\E\sigma=y$, such that every outcome satisfies
\begin{equation}\label{RSH-eq:intro}
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{S_q}
 \le C\sqrt r\begin{cases}
 \max\{1,r^{-\alpha}\sqrt{\min\{p,1+\log_+(k/r),r\}}\},& r\le M,\\
 (M/r)^\alpha,& r\ge M ,
 \end{cases}
\end{equation}
where $\alpha=1/p-1/q$. The same law works for every $q\ge p$
and can have support at most $N+1$. For $N\le ab$ and $y=0$,
replacing $r$ by $N$ gives the optimal worst-case order. One
family attains it for all $q\ge p$. The zero family has zero error.
\end{maintheorem}

Here $\log_+t=\max\{0,\log t\}$.  For $n$ real $m\times m$
coefficients, $\sqrt n\le m$ and $r\le n$, the theorem gives
\[
 C\sqrt{n\min\{p,\max(1,\log(m/n))\}}
       \min\{1,m/n\}^{1/p-1/q},
\]
up to one universal constant.  This is the complete bound in
Dadush--Jiang--Reis Conjecture~1.9~\cite{DJR}.
Theorem~\ref{RSH-thm:full} gives the conjectured upper estimate.
Theorem~\ref{NEW-thm:sharp} proves \eqref{RSH-eq:intro} and its
matching lower bounds. The gain at $q>p$ can be unbounded.
For example, let $p=\sqrt{\log n}$, $q=\infty$ and
$k=M\ge n e^p$. The conjectured bound is of order $\sqrt{np}$,
whereas the optimal order is $\sqrt n$.

The cost of choosing $p$ after the law has a separate threshold.
For rank $r\le M$ and a required gap $1/p-1/q\ge\beta$,
the worst ratio to the fixed-input bound, normalized by the
largest input $S_p$ norm, has order
\[
 \sqrt{\min\left\{r,\ 1+\log_+\frac{\min\{1+\log k,1/\beta\}}{r^2}\right\}} ,
 \qquad 1/0=\infty .
\]
Theorems~\ref{NEW-thm:both} and~\ref{NEW-thm:both-sharp}
prove this assertion. The extra cost can grow even on the compact
input interval $2\le p\le4$. It stays bounded for every shape when
$\beta\ge r^{-2}$, and the dense range $r\ge M$ always has bounded
cost.

The proof combines two analytic inputs with the same affine
rounding mechanism.  A fixed-domain Fisher construction based on
Akbas--Sra~\cite[Lemma~3.3]{AkbasSraBSB} controls the singular-value
head, the operator tail and the full matrix in one product reference.
It removes the summation loss that diverges at $p=2,q=\infty$.
For the high-dimensional regime, Sra's exponential Gaussian bound
\cite[Theorem~B.6]{SraDet2026} gives the square-root logarithm.
Lemma~\ref{RSH-lem:trace-small-ball} retains the variance trace in
that argument, which gives the shorter-side bound uniformly in
rectangular aspect ratios.

The full profile also has a distributional form for every coefficient
count $N$. With a factor $C\varepsilon^{-1/2}$ in its hard radius,
one symmetric law satisfies
\[
 \sigma\preceq_{\mathrm{cx}}(1+\varepsilon)\sqrt{\pi/2}\,G_N,
 \qquad D(\operatorname{law}(\sigma)\Vert U_N)
 \le N\sqrt{\pi/3}\sqrt{\varepsilon/(1+\varepsilon)}.
\]
Its independent physical references have conditional mean $A\sigma$.
Theorem~\ref{MP-thm:full-law} proves this joint statement with the
intrinsic rank, the rectangular gain and the multiplier body.
The earlier dense theorem, Theorem~\ref{RSC-thm:Gaussian-entropy},
also retains its separate singular-value head and tail observations.

The earlier matrix reference has a further consequence independent of
the number of coefficients. If $A_i\succeq0$, $\sum_iA_i=I_d$ and
$\tr A_i\le\theta\le1$, one law on subsets satisfies
\[
 \mathbb E N_i=\tfrac12,\qquad
 \left\|\sum_iN_iA_i-\tfrac12I_d\right\|_{\mathrm{op}}
       \le C\sqrt{\theta/\varepsilon},\qquad
 N-\tfrac12\mathbf1\preceq_{\mathrm{cx}}
       (1+\varepsilon)\sqrt{\pi/8}\,G_n,
\]
and has entropy at least $n\log2-Cd\sqrt\varepsilon$.
Theorem~\ref{SYN-thm:PSD-information} states this positive matrix
partition law and its counting consequence with their September
provenance. Theorem~\ref{SYN-thm:trace-partial} retains the
arbitrary-start matrix partial-coloring law and sharpens its
unsaturated-coordinate budget to $\tr W/\|W\|_{\mathrm{op}}$ for
$W=\sum_iA_i^2$. Its fixed-parameter specialization proves
Sachdeva--Thudi--Zhao's matrix partial-coloring conjecture.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\begin{scope}[xshift=-3.8cm,yshift=.1cm,x=.36cm,y=.7cm]
\draw[->,Ink] (0,0)--(8.5,0) node[right] {$j$};
\draw[->,Ink] (0,0)--(0,3.5) node[above] {$s_j(A_i)$};
\foreach \j/\v in {1/3.05,2/2.45,3/1.9}
 \fill[Blue!70] (\j-.65,0) rectangle (\j-.15,\v);
\foreach \j/\v in {4/1.35,5/1.05,6/.8,7/.55,8/.3}
 \fill[Teal!65] (\j-.65,0) rectangle (\j-.15,\v);
\draw[Amber,dashed,thick] (3.05,0)--(3.05,3.25);
\node[below,align=center] at (1.3,-.15) {head $B_i$};
\node[below,align=center] at (5.8,-.15) {tail $C_i$};
\node[above,Amber] at (3.05,3.25) {$\lfloor n/m\rfloor$};
\end{scope}
\begin{scope}[xshift=2.4cm,yshift=.2cm]
\node[draw=Blue,fill=Blue!5,rounded corners=2pt,
 text width=4.8cm,align=center,minimum height=.65cm] (h) at (0,2.2)
 {$B_i$: Frobenius reference, hard operator bound};
\node[draw=Teal,fill=Teal!5,rounded corners=2pt,
 text width=4.8cm,align=center,minimum height=.65cm] (t) at (0,1.15)
 {$C_i$: coefficient reference, hard operator bound};
\node[draw=Purple,fill=Purple!5,rounded corners=2pt,
 text width=4.8cm,align=center,minimum height=.65cm] (s) at (0,.1)
 {$A_i$: fixed spectral body, hard $S_p$ bound};
\node[draw=Ink,fill=Pale,rounded corners=2pt,
 text width=4.8cm,align=center,minimum height=.75cm] (j) at (0,-1.1)
 {$f_B\otimes f_C\otimes f_A$\\one affine rounding law $\sigma$};
\draw[->,Blue] (h.east)--++(.28,0)|-(j.east);
\draw[->,Teal] (t.west)--++(-.28,0)|-(j.west);
\draw[->,Purple] (s.south)--(j.north);
\end{scope}
\end{tikzpicture}
\caption{In the square regime $m\le n$, split each coefficient at
rank $\lfloor n/m\rfloor$.  The three reference densities impose
their constraints through one product and one shared sign.
The combined operator bound and the full $S_p$ bound interpolate
to every $S_q$, with a constant uniform at $p=2,q=\infty$.}
\label{RSH-fig:joint-reference}
\end{figure}

\FloatBarrier

The remaining introductory statements describe the constrained
laws and their common spectral references.  The vector companion
\cite{ErcanVector} proves the full Reis--Rothvoss vector conjecture;
the geometric companion~\cite{ErcanVolume} develops the resulting
volume-ratio theorems for rectangular Schatten subquotients.

\begin{maintheorem}[The Schatten conjecture with integer group counts]\label{RRS-thm:square-law}
Let $A_1,\ldots,A_n\in\Sym_n(\R)$. Let $G_1,\ldots,G_q$ be disjoint subsets of $[n]$, with integer counts $0\le k_j\le|G_j|$. If $y\in[-1,1]^n$ satisfies
\[
 \sum_{i\in G_j}\frac{1+y_i}{2}=k_j\qquad(1\le j\le q),
\]
there is a law on $\sigma\in\{-1,1\}^n$ with $\E\sigma=y$ such that every outcome has $k_j$ positive signs in each $G_j$ and
\begin{equation}\label{RRS-eq:square-law}
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{S_p}
 \le Cn^{a(p)}\max_i\|A_i\|_{S_p}
 \qquad(1\le p\le\infty).
\end{equation}
The support has at most $\dim P+1$ points, where $P$ is the feasible cube slice. Both powers of $n$ are sharp. With no constraints and $y=0$, a symmetric two-point law suffices. Integer quotas and laminar integer equalities have the same bounds.
\end{maintheorem}

The unconstrained assertion is~\cite[Theorem~8.1]{Ercan}. The group theorem retains a positive fraction of the active dimension at every partial-coloring step: an integral prescribed count cannot leave one fractional coordinate in its group. Thus the number of groups costs no extra factor. Section~\ref{sec:constraints} gives the proof, the general affine-constraint bound, and its sharp obstruction.

For the matroid extension, let $B(M)$ be the convex hull of its
base indicators. Every matroid is permitted. More generally, the new
Gaussian-body theorem treats any $0$--$1$ polytope whose edge endpoints
differ in a bounded number of coordinates. This condition is equivalent
to a uniform lower bound on the dimension of a face in terms of its
fractional coordinates (Proposition~\ref{GB-prop:edges}). Matroid and
delta-matroid polytopes have bound two.

Let $M$ have ground set $[n]$ and let $A_1,\ldots,A_n\in\Sym_d(\R)$. Fix $x\in B(M)$, let $F$ be its minimal face, and set
\[
 \mathcal H=\operatorname{span}(F-F),\qquad T(v)=\sum_i v_iA_i,
 \qquad m=|\{i:0<x_i<1\}|.
\]
Let $\kappa$ be the maximum of $|B\setminus D|$ over bases whose indicators lie in $F$. If $(u_j)$ is an orthonormal basis of $\mathcal H$, define
\[
 V_{\mathcal H}^2=\sum_j T(u_j)^2,\qquad
 d_{\mathcal H}=\rank V_{\mathcal H},\qquad
 \Delta_p=\max_{e_i-e_j\in\mathcal H}\|A_i-A_j\|_{S_p},
\]
where the maximum ranges over fractional coordinates and an empty maximum is zero. These quantities depend only on the matrix map restricted to feasible directions.

Theorem~\ref{NEW-thm:allq} gives one law for all target exponents
$1\le q\le\infty$ at any fixed input exponent $1\le p\le\infty$.
In the range $2\le p\le q$, Theorem~\ref{NEW-thm:matroid} extends \eqref{RSH-eq:intro} to
every matroid. Replace $r$ by the smaller of the matrix rank on
the feasible tangent space and the base exchange diameter, and
multiply by the largest exchange difference in $S_p$.
One count window can further reduce this rank parameter.
Corollary~\ref{NEW-cor:complete-matroid} gives complete
relative entropy on the same law. A direct construction at $p=2$
has a further independent Gaussian block for the matrix itself.

At the Frobenius input exponent, the full cross-Schatten profile
holds on every matroid. For real or complex rectangular coefficients,
let $r=\rank(T|_{\mathcal H})$ and $M$ be the longer side. One law
has, simultaneously for $q\ge2$,
\[
 \|T(X-x)\|_{S_q}\le C\Delta_2\sqrt t
                       \min\{1,M/t\}^{1/2-1/q},\qquad
 t=\min\{r,\kappa\},
\]
and a joint comparison by independent physical and coefficient
Gaussians. A chosen subset $S$ can also have its count rounded to
$\lfloor x(S)\rfloor$ or $\lceil x(S)\rceil$, while $t$ improves to
$\min\{r,\kappa,\operatorname{rank}(M_0)+|S|-2\lfloor x(S)\rfloor\}$.
Theorem~\ref{FM-thm:main} proves this profile and its matching
partition-matroid examples. The simultaneous all-input-exponent
theorem below retains the remaining Schatten range and its common
positive reference.

\begin{maintheorem}[Prescribed marginals on matroid bases]\label{thm:matroid-intro}
For every matroid $M$, there is a random base indicator $X\in F$, with $\E X=x$ and support at most $\dim F+1$, such that every outcome satisfies
\begin{align}
 \|T(X-x)\|_{S_p}
 &\le C m^{a(p)}\sqrt{\mathcal L_m(d_{\mathcal H})}\Delta_p,
                    &&1\le p\le\infty,\label{eq:intro-matroid-allp}\\
 \|T(X-x)\|_{S_p}
 &\le C\sqrt{\kappa\mathcal L_\kappa(d_{\mathcal H})}\Delta_p,
                    &&2\le p\le\infty,\label{eq:intro-matroid-rank}\\
 \|T(X-x)\|_{\op}
 &\le C\sqrt{\kappa\mathcal L_\kappa(d_{\mathcal H})}\Delta_\infty,
                    \label{eq:intro-matroid-op}\\
 \|T(X-x)\|_{S_1}&\le\kappa\Delta_1.
                    \label{eq:intro-matroid-trace}
\end{align}
The matrix error is zero when $m=0$ or $d_{\mathcal H}=0$. The dyadic series in Corollary~\ref{RSH-cor:matroid-log} strengthens these estimates, including $1<p<2$; Theorem~\ref{SBRO-thm:main} retains the preceding form and its full proof. Every initially tight base inequality is retained at every outcome.
\end{maintheorem}

For $d=n$, the first bound has the optimal order $n^{a(p)}\max_i\|A_i\|_{S_p}$ on every matroid base polytope. Indeed, $\Delta_p\le2\max_i\|A_i\|_{S_p}$ and $m^{a(p)}\sqrt{\mathcal L_m(n)}\le Cn^{a(p)}$, uniformly in $p$. The parameter $\kappa$ is at most the rank and corank of the face matroid. It can be much smaller than both. The proof uses the identity
\[
 \max_{z\in F}\sum_i\min\{z_i,1-z_i\}=\kappa,
\]
which follows from matroid union. It controls how many odd coordinates can remain at each binary rounding scale. Every scaled adjacent-cell residual is a matroid base polytope. A Gaussian posterior remains supported in the matrix discrepancy body while its mean moves in the current feasible face. Its covariance trace forces enough coordinate boundaries to be reached. A separating-functional argument then produces the prescribed-mean residual law.

The factorization used for the Gaussian theorem also descends to $\mathcal H$. The same law consequently satisfies
\begin{equation}\label{eq:intro-matroid-majorization}
 s\bigl(T(X-x)\bigr)\prec_w
 C\sqrt{\kappa\mathcal L_\kappa(d_{\mathcal H})}\,s(V_{\mathcal H}).
\end{equation}
Here $\prec_w$ denotes weak majorization, defined below. Thus the law controls every unitarily invariant norm through one fixed matrix reference. Theorem~\ref{RRS-thm:matroid-majorization} gives the stronger form with a positive multiplier bounded by $V_{\mathcal H}$. Section~\ref{SBRO-sec:capacities} treats every integral submodular base polyhedron by nearest-cell rounding, without expanding the discrepancy parameter by integer capacities.

For the operator estimates, let
\[
 \rho_R=\sup_{0\ne B\in T(\mathcal H)}
                    \frac{\|B\|_F^2}{\|B\|_{\op}^2}.
\]
Set $\rho_R=0$ when $T(\mathcal H)=\{0\}$.
The same law has the stronger bound
\[
 \|T(X-x)\|_{\op}
 \le C\sqrt{\kappa[1+\log(1+\rho_R/\kappa)]}\,\Delta_\infty.
\]
The fixed-reference factorization has an analogous bound using the
largest stable rank of its normalized pencil
(Theorem~\ref{GB-thm:stable-rounding}). Thus $\rho_R=O(\kappa)$
gives an $O(\sqrt\kappa)$ operator bound in arbitrary ambient matrix
dimension. Corollary~\ref{GB-cor:general-reference} gives one
prescribed-mean law and one spectral reference on every delta-matroid
polytope.

For decreasing nonnegative vectors $b,v$, write $b\prec_w v$ when $\sum_{j\le k}b_j\le\sum_{j\le k}v_j$ for every $k$. For $A_i\in\Sym_d(\R)$, put
\begin{equation}\label{RRS-eq:variance-body}
 V=\left(\sum_iA_i^2\right)^{1/2},\qquad
 K_A=\left\{z\in\R^n:s\left(\sum_i z_iA_i\right)\prec_w s(V)\right\}.
\end{equation}
This is a closed symmetric convex set, since each defining inequality is a Ky Fan norm bound. We use $\|B\|_{(k)}=\sum_{j\le k}s_j(B)$.

\begin{maintheorem}[The Gaussian square-function conjecture]\label{RRS-thm:gaussian}
There are universal $c_{\rm AS},c>0$ such that
\begin{align}
 \gamma_n(K_A)&\ge8^{-n}e^{-c_{\rm AS}d},\label{RRS-eq:gaussian-fixed}\\
 \gamma_n(K_A)&\ge\left(\frac c{\sqrt{\mathcal L_n(d)}}\right)^n.\label{eq:gaussian-log}
\end{align}
On this single event,
\begin{equation}\label{RRS-eq:all-ui}
 \left\|\sum_i z_iA_i\right\|_{\mathcal N}\le\|V\|_{\mathcal N}
 \quad\text{for every unitarily invariant norm }\mathcal N.
\end{equation}
The matrix size $d$ may be replaced by $\rank V$ after compression to its range. The zero family has $K_A=\R^n$.
\end{maintheorem}

The fixed-scale assertion is~\cite[Theorem~8.2]{Ercan}.
The improved logarithmic estimate uses Sra's exponential Gaussian
bound~\cite[Theorem~B.6]{SraDet2026} and
Lemma~\ref{RSH-lem:trace-small-ball}.  The earlier
aggregate-variance estimate from Song--Zhang~\cite{SongZhang}
is retained below with its proof ownership.  Kathuria's operator
theorem~\cite{Kathuria} gives additional operator objectives
in the constrained constructions.  Their common Gaussian bodies
retain all the conclusions on one law.

The volume-ratio companion~\cite{ErcanVolume} develops the sharp Schatten subquotient profiles and their consequences for centrally symmetric semidefinite lifts. It retains the earlier effective-variance-rank interpolation proof. The sharper variance-trace estimate proved here in Lemma~\ref{RSH-lem:trace-small-ball} gives the shorter-side logarithm for the full cross-Schatten law and the companion geometric theorem.

\section{A positive multiplier controls the square function}
The normalization chooses its positive matrix variationally. Common polar factorizations in noncommutative Khintchine theory provide a related construction; see Cadilhac--Ricard~\cite[Proposition~4.16, word length one]{R27-CadilhacRicard}. The direct finite-dimensional argument below retains the order bound $H\preceq V$. It remains valid when the multiplier is singular, so it avoids any inversion or regularization of the square function.

\begin{lemma}[Positive anticommutator factorization]\label{RRS-lem:factor}
For $A_1,\ldots,A_n\in\Sym_d(\R)$ there exist $H\succeq0$ and $U_1,\ldots,U_n\in\Sym_d(\R)$ such that
\begin{align}
 A_i&=HU_i+U_iH,\qquad 1\le i\le n,\label{RRS-eq:factor}\\
 S:=\sum_iU_i^2&\preceq I_d,\qquad SH=HS=H,\label{RRS-eq:complementarity}\\
 0\preceq H&\preceq\left(\sum_iA_i^2\right)^{1/2}=V.\label{RRS-eq:order}
\end{align}
\end{lemma}
\begin{proof}
Maximize
\begin{equation}\label{RRS-eq:SDP}
 \sum_i\tr(A_iU_i)
 \quad\text{over }U_i\in\Sym_d(\R)\text{ with }\sum_iU_i^2\preceq I_d.
\end{equation}
The feasible set is compact. Its matrix inequality is convex, and $U_i=0$ is strictly feasible. Equivalently, the constraint is the affine linear matrix inequality
\begin{equation}\label{RRS-eq:LMI}
 \begin{pmatrix}
 I_d&U_1&\cdots&U_n\\
 U_1&I_d&&0\\
 \vdots&&\ddots&\\
 U_n&0&&I_d
 \end{pmatrix}\succeq0.
\end{equation}
The finite-dimensional Slater condition therefore gives a positive semidefinite multiplier $H$ for the constraint $\sum_iU_i^2\preceq I_d$. Stationarity with respect to the symmetric variable $U_i$ is
\[
 A_i=HU_i+U_iH.
\]
Complementarity gives $\tr H(I_d-S)=0$. Both factors are positive semidefinite, hence $(I_d-S)H=H(I_d-S)=0$. This proves \eqref{RRS-eq:factor}--\eqref{RRS-eq:complementarity}.

The crucial order bound follows from the same multiplier. Set
\begin{equation}\label{RRS-eq:T}
 T=\sum_iU_iA_i=H+\sum_iU_iHU_i\succeq H\succeq0.
\end{equation}
The row operator $\mathsf U=(U_1\ \cdots\ U_n)$ is a contraction, because $\mathsf U\mathsf U^{\mathsf T}=S\preceq I_d$. With $\mathsf A=(A_1\ \cdots\ A_n)^{\mathsf T}$, we have $T=\mathsf U\mathsf A$, so
\[
 T^2=T^{\mathsf T}T
 =\mathsf A^{\mathsf T}\mathsf U^{\mathsf T}\mathsf U\mathsf A
 \preceq\mathsf A^{\mathsf T}\mathsf A
 =\sum_iA_i^2=V^2.
\]
Operator monotonicity of the positive square root gives $T\preceq V$. Combining this with \eqref{RRS-eq:T} proves $H\preceq V$.
\end{proof}

The positive identity \eqref{RRS-eq:T} is the step that preserves all singular-value information. A bound on $\tr H$ or $\lVert H\rVert_{\op}$ would control only particular norms. The Loewner bound $H\preceq V$ bounds every eigenvalue of $H$ by the corresponding eigenvalue of $V$.

\subsection{All optimizers and all positive multipliers}

The factorization identifies an exposed face of the entire row-contraction
ball. The support of its multiplier determines which matrix entries every
optimizer must share. The remaining entries form an explicit spectrahedron,
so singular multipliers retain their full family of optimal normalizations.

\begin{theorem}[Exposed faces of the selfadjoint row-contraction ball]
\label{SYN-thm:multiplier-face}
Let
\[
 \mathcal R_{n,d}=\{(V_1,\ldots,V_n)\in\Sym_d(\R)^n:
                         \textstyle\sum_iV_i^2\preceq I\}.
\]
Suppose $U\in\mathcal R_{n,d}$, $H\succeq0$,
$S=\sum_iU_i^2$, $(I-S)H=0$, and $A_i=HU_i+U_iH$.
Then every $V\in\mathcal R_{n,d}$ satisfies
\begin{equation}\label{SYN-eq:multiplier-gap}
 2\tr H-\sum_i\tr(A_iV_i)
 =\tr\!\left[H\left(I-\sum_iV_i^2\right)\right]
   +\sum_i\|(V_i-U_i)H^{1/2}\|_F^2.
\end{equation}
Consequently the exposed face in direction $A$ is \begin{equation}\label{SYN-eq:multiplier-face}
 \{V\in\mathcal R_{n,d}:(V_i-U_i)H=0\text{ for every }i\}.
\end{equation}
In particular, $H\succ0$ makes $U$ the unique maximizer and gives
\[
 2\tr H-\sum_i\tr(A_iV_i)
       \ge\lambda_{\min}(H)\sum_i\|V_i-U_i\|_F^2.
\]
For every $U\in\mathcal R_{n,d}$ its normal cone is
\begin{equation}\label{SYN-eq:row-normal-cone}
 N_{\mathcal R_{n,d}}(U)
 =\{(HU_i+U_iH)_i:H\succeq0,\ (I-S)H=0\}.
\end{equation}
The same statements hold for complex Hermitian matrices, using the real
trace pairing.
\end{theorem}
\begin{proof}
Expand the squared norms in \eqref{SYN-eq:multiplier-gap}, use cyclicity
of trace, and substitute $\tr HS=\tr H$. Both terms on the right are
nonnegative. Equality implies $(V_i-U_i)H^{1/2}=0$ for every $i$,
which is equivalent to $(V_i-U_i)H=0$. Conversely these equations
make $\sum_i\tr[A_i(V_i-U_i)]=0$, so every such feasible $V$ attains
the same objective. The eigenvalue estimate follows from
$H\succeq\lambda_{\min}(H)I$. The right side of
\eqref{SYN-eq:row-normal-cone} consists of supporting directions by the
gap identity. The reverse inclusion is the Slater multiplier argument
in Lemma~\ref{RRS-lem:factor}, applied with this particular optimizer.
The Hermitian calculation is identical.
\end{proof}

\begin{proposition}[The residual spectrahedron and the multiplier fibre]
\label{SYN-prop:residual-face}
Under Theorem~\ref{SYN-thm:multiplier-face}, let $P$ project onto
$\operatorname{ran}H$ and write $Q=I-P$. Relative to $P\oplus Q$, put
\[
 U_i=\begin{pmatrix}B_i&C_i^*\\ C_i&D_i^0\end{pmatrix}.
\]
Every point in the exposed face, and only such a point, has the form
\begin{equation}\label{SYN-eq:residual-face}
 V_i=\begin{pmatrix}B_i&C_i^*\\ C_i&D_i\end{pmatrix},\quad D_i=D_i^*,
 \qquad
 \sum_i(C_iB_i+D_iC_i)=0,\quad
 \sum_i(C_iC_i^*+D_i^2)\preceq I_Q.
\end{equation}
For fixed $U$ and $A$, all positive multipliers are \begin{equation}\label{SYN-eq:multiplier-fibre}
 H+D,\qquad D=D^*,\quad DU_i+U_iD=0\ (1\le i\le n),\quad
 (I-S)D=0,\quad H+D\succeq0.
\end{equation}
Every such $D$ has trace zero, so the multiplier trace is fixed on the
entire fibre.
\end{proposition}
\begin{proof}
Equation \eqref{SYN-eq:multiplier-face} fixes the columns and, by
selfadjointness, the rows meeting $P$. Complementarity gives $SP=P$,
so the upper-left block of $I-\sum_iV_i^2$ vanishes. A positive block
matrix with a zero diagonal block has zero adjacent off-diagonal
block. Its other diagonal block must be positive. These two conditions
are precisely \eqref{SYN-eq:residual-face}. Conversely those conditions
make $V$ feasible and place it in the face.
Writing $M=I_Q-\sum_iC_iC_i^*$, the remaining quadratic inequality is
equivalently the affine linear matrix inequality
\[
 \begin{pmatrix}
 M&D_1&\cdots&D_n\\
 D_1&I_Q&&0\\
 \vdots&&\ddots&\\
 D_n&0&&I_Q
 \end{pmatrix}\succeq0,
\]
which proves the asserted spectrahedral description.

Subtract the stationarity and complementarity equations for two
multipliers to obtain \eqref{SYN-eq:multiplier-fibre}; adding them back
proves sufficiency. Since $D$ is selfadjoint, $SD=DS=D$. Moreover
$\sum_iU_iDU_i=-DS=-D$. Cyclicity of trace also gives
$\tr\sum_iU_iDU_i=\tr DS=\tr D$, hence $\tr D=0$.
\end{proof}

\begin{lemma}[Simultaneous singular-value domination]\label{RRS-lem:transfer}
Use the factorization in Lemma~\ref{RRS-lem:factor}, and put $U(x)=\sum_i x_iU_i$. For every $x\in\R^n$,
\begin{equation}\label{RRS-eq:ky-fan}
 s\left(\sum_i x_iA_i\right)
 \prec_w 2\lVert U(x)\rVert_{\op}\,s(V).
\end{equation}
\end{lemma}
\begin{proof}
For every $1\le k\le d$, the triangle and ideal properties of the Ky Fan norm give
\begin{align*}
 \kfnorm{\sum_i x_iA_i}{k}
 &=\kfnorm{HU(x)+U(x)H}{k}\\
 &\le2\lVert U(x)\rVert_{\op}\,\kfnorm Hk
 \le2\lVert U(x)\rVert_{\op}\,\kfnorm Vk.
\end{align*}
These are the inequalities in \eqref{RRS-eq:ky-fan}.
\end{proof}

\begin{remark}[A singular extremal multiplier]\label{RRS-rem:star}
Let $A_i=e_0e_i^{\mathsf T}+e_ie_0^{\mathsf T}$ for $1\le i\le m$ on $\R^{m+1}$. Then
\[
 V=\operatorname{diag}(\sqrt m,1,\ldots,1),\quad
 H=\sqrt m\,e_0e_0^{\mathsf T},\quad U_i=A_i/\sqrt m
\]
satisfy all the identities of Lemma~\ref{RRS-lem:factor}. Their primal and dual objective values are both $2\sqrt m$. In particular, the optimal multiplier can be singular and can attain the bound $H\preceq V$ in a direction. In the commuting case, the choice $H=V/2$ and $U_i=A_iV^{\dagger}$ satisfies the identities, where $V^{\dagger}$ is the inverse on its support. The variational construction accommodates both cases.
\end{remark}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[xshift=-4cm]
\coordinate (o) at (0,0);
\foreach \name/\x/\y in {1/-1.35/1.05,2/-1.35/-1.05,3/1.35/0}{\coordinate (p\name) at (\x,\y);\draw[Blue,very thick] (o)--(p\name);\fill[Teal] (p\name) circle (2.4pt);\node[above] at (p\name) {$e_{\name}$};}
\fill[Blue] (o) circle (3pt);\node[above right] at (o) {$e_0$};
\end{scope}
\node[align=left,text width=8cm] at (2.5,0) {$A_i=e_0e_i^{\mathsf T}+e_ie_0^{\mathsf T}$,\quad $1\le i\le3$\\[5pt]$V=\operatorname{diag}(\sqrt3,1,1,1)$\\[5pt]$H=\sqrt3\,e_0e_0^{\mathsf T}$,\quad $U_i=A_i/\sqrt3$\\[5pt]$\sum_iU_i^2=\operatorname{diag}(1,1/3,1/3,1/3)$};
\end{tikzpicture}
\caption{The star family exhibits a singular optimal multiplier. Its central direction attains $H\preceq V$, while the three leaf directions lie in $\ker H$. The factorization and the simultaneous Ky Fan estimate remain valid on both subspaces.}\label{fig:star}
\end{figure}

\section{The complete rectangular multiplier family}
\label{MP-sec:multipliers}

Throughout this section, matrix spaces carry the real pairing
$\langle B,X\rangle=\operatorname{Re}\tr(B^*X)$. Put
\[
 S_L(U)=\sum_iU_iU_i^*,\qquad S_R(U)=\sum_iU_i^*U_i,
 \qquad \mathcal R=\{U:S_L(U)\preceq I_a,\ S_R(U)\preceq I_b\},
\]
and let $h(A)=\max_{U\in\mathcal R}\sum_i\langle A_i,U_i\rangle$.
The two-sided factorization below is the finite-dimensional form of
the row--column factorization of Cadilhac~\cite[Theorems~2.8 and~4.2]{CadilhacFactor}.
We record its entire optimizer set because the rounding body uses
every permissible multiplier, including singular ones.

\begin{theorem}[Rectangular multipliers and their faces]
\label{MP-thm:factor}
Every tuple $A$ admits $U\in\mathcal R$ and $H_L,H_R\succeq0$ with
\begin{equation}\label{MP-eq:factor}
 A_i=H_LU_i+U_iH_R,\qquad
 (I-S_L(U))H_L=0,\qquad (I-S_R(U))H_R=0.
\end{equation}
Every solution is optimal, and
\begin{align}
 h(A)&=\tr H_L+\tr H_R\label{MP-eq:dual-value}\\
 &=\min_{A=B+C}\left\{
 \tr\Big(\sum_iB_iB_i^*\Big)^{1/2}
 +\tr\Big(\sum_iC_i^*C_i\Big)^{1/2}\right\}.
 \label{MP-eq:row-column}
\end{align}
For $V_L=(\sum_iA_iA_i^*)^{1/2}$ and
$V_R=(\sum_iA_i^*A_i)^{1/2}$, every solution satisfies
\begin{equation}\label{MP-eq:order}
 0\preceq H_L\preceq H_L+\sum_iU_iH_RU_i^*\preceq V_L,
 \quad
 0\preceq H_R\preceq H_R+\sum_iU_i^*H_LU_i\preceq V_R.
\end{equation}
Both multipliers have rank at most $\min(a,b)$.
For a fixed optimal multiplier pair, every primal optimizer is
\begin{equation}\label{MP-eq:optimizer-face}
 V\in\mathcal R,\qquad
 H_L(V_i-U_i)=0,\qquad (V_i-U_i)H_R=0\quad\hbox{for every }i.
\end{equation}
For fixed $A,U$, every other multiplier pair is
$(H_L+D_L,H_R+D_R)$, where $D_L,D_R$ are selfadjoint and
\begin{gather}\label{MP-eq:multiplier-fibre}
 D_LU_i+U_iD_R=0,\quad (I-S_L(U))D_L=0,\quad
 (I-S_R(U))D_R=0,\notag\\
 H_L+D_L\succeq0,\qquad H_R+D_R\succeq0.
\end{gather}
\end{theorem}

\begin{proof}
The row and column constraints are affine positive block-matrix
constraints. Slater duality applies at $U=0$; stationarity and
complementary slackness give \eqref{MP-eq:factor}. For any feasible $V$,
\begin{align}
 h(A)-\sum_i\langle A_i,V_i\rangle
 ={}&\tfrac12\tr H_L(I-S_L(V))
       +\tfrac12\tr H_R(I-S_R(V))\notag\\
 &+\tfrac12\sum_i\|H_L^{1/2}(V_i-U_i)\|_F^2
       +\tfrac12\sum_i\|(V_i-U_i)H_R^{1/2}\|_F^2.
 \label{MP-eq:gap}
\end{align}
The value at $U$ is \eqref{MP-eq:dual-value}. Row--column trace
duality gives the lower bound in \eqref{MP-eq:row-column}; the
decomposition $B_i=H_LU_i$, $C_i=U_iH_R$ attains it because its
two square functions are $H_L,H_R$.

Set $T_L=\sum_iA_iU_i^*=H_L+\sum_iU_iH_RU_i^*$. The column
with entries $U_i^*$ is a contraction, so $T_L^2\preceq V_L^2$.
The positive square root is operator monotone, giving the left
chain in \eqref{MP-eq:order}; the right chain follows by adjoints.
Moreover $\tr S_L=\tr S_R\le\min(a,b)$, while complementarity
places each multiplier on the corresponding eigenvalue-one subspace.
This proves the rank assertion.

Vanishing of \eqref{MP-eq:gap} gives \eqref{MP-eq:optimizer-face}.
Conversely those conditions fix the objective at its maximum.
Subtracting two multiplier equations gives
\eqref{MP-eq:multiplier-fibre}; adding any pair satisfying those
conditions gives another solution. Its trace increment is zero by
\eqref{MP-eq:dual-value}. Finally, every primal optimizer is compatible
with every optimal multiplier pair: their duality gap is zero, so
all four nonnegative terms in \eqref{MP-eq:gap} vanish.
\end{proof}

\subsection{Trace duality, normal cones and positive Sylvester forms}

Let $P_L,P_R$ project onto the eigenvalue-one subspaces of $S_L,S_R$.
The maps
\[
 Q_L=2^{-1/2}
 \begin{pmatrix}I_a&-U_1&\cdots&-U_N\end{pmatrix}^{*}P_L,
 \qquad
 Q_R=2^{-1/2}
 \begin{pmatrix}I_b&-U_1^*&\cdots&-U_N^*\end{pmatrix}^{*}P_R
\]
are isometries on those subspaces. Thus $X\mapsto Q_LXQ_L^*$
and $Y\mapsto Q_RYQ_R^*$ preserve trace and every nonzero singular
value at every matrix amplification. Adjoint compression is a left
inverse. The normal cone at $U$ is the image of the two positive
cones under $(H_L,H_R)\mapsto(H_LU_i+U_iH_R)_i$; its only ambiguity
is \eqref{MP-eq:multiplier-fibre}. This gives a positive representation
of the normal data at every support rank.

For $\rho_L,\rho_R\succeq0$ with $\tr\rho_L+\tr\rho_R=1$, write
$\mathscr L_\rho X=\rho_LX+X\rho_R$ and
\[
 Q_\rho(A)=\sum_i\langle A_i,\mathscr L_\rho^+A_i\rangle.
\]
Here $+$ denotes the Moore--Penrose inverse; set $Q_\rho(A)=\infty$
unless every $A_i$ is in the range of $\mathscr L_\rho$. The range
condition is $P_{\ker\rho_L}A_iP_{\ker\rho_R}=0$.

\begin{theorem}[The full Sylvester minimization]
\label{MP-thm:Sylvester}
For $A\ne0$,
\begin{equation}\label{MP-eq:Sylvester}
 h(A)^2=\min_{\rho_L,\rho_R\succeq0,\ \tr\rho_L+\tr\rho_R=1}
 Q_\rho(A).
\end{equation}
Its minimizers are precisely $(H_L,H_R)/h(A)$ for the complete
multiplier family in Theorem~\ref{MP-thm:factor}.
For selfadjoint coefficients,
\[
 h(A)^2=2\min_{\rho\succeq0,\ \tr\rho=1}
 \sum_i\tr\{A_i(L_\rho+R_\rho)^+A_i\}.
\]
\end{theorem}
\begin{proof}
For $U\in\mathcal R$, Cauchy--Schwarz in the positive form
$\mathscr L_\rho$ gives
\[
 \left(\sum_i\langle A_i,U_i\rangle\right)^2
 \le Q_\rho(A)\{\tr\rho_LS_L(U)+\tr\rho_RS_R(U)\}
 \le Q_\rho(A).
\]
At $\rho=(H_L,H_R)/h(A)$, stationarity gives equality in the first
inequality and complementarity gives equality in the second.
Conversely, equality for a minimizing $\rho$ and any primal optimizer
forces both stationarity and complementarity, hence that same
multiplier pair. For selfadjoint coefficients, averaging a feasible
tuple with its adjoint preserves the objective and feasibility;
averaging the two multipliers gives the displayed symmetric formula.
\end{proof}

The selfadjoint quadratic form is the symmetric-logarithmic-derivative
form, with its usual factor two~\cite{Petz}. Its behavior under a
trace-preserving completely positive map $\Phi$ follows directly
from Kadison's inequality. For a single selfadjoint $A$, let
$U=(L_\rho+R_\rho)^+A$ and
$V=(L_{\Phi\rho}+R_{\Phi\rho})^+\Phi A$. Then
\begin{align*}
 Q_\rho(A)-Q_{\Phi\rho}(\Phi A)
 ={}&2\tr\{\rho(U-\Phi^*V)^2\}\\
 &+2\tr\{\rho[\Phi^*(V^2)-(\Phi^*V)^2]\}.
\end{align*}
Both terms are nonnegative. The range convention extends the
identity to singular states. Minimizing proves contraction of
$h(A)$ under the same map; the formula also describes equality.

\subsection{A body in the original matrix span}

For a probability vector $\lambda$, let $\mathcal H_\lambda$ be
the multiplier pairs for $(\sqrt{\lambda_i}A_i)_i$.
Write $V=\operatorname{span}_{\R}\{A_i\}$ and
\begin{equation}\label{MP-eq:body}
 K_H=\{H_LZ+ZH_R:\|Z\|_{\op}\le1\},\qquad
 \mathcal J_A=\conv\bigcup_{\lambda\in\Delta_N,\,H\in\mathcal H_\lambda}
                    (K_H\cap V).
\end{equation}
The intersection is taken before the convex hull. The body is compact,
symmetric and spans $V$, since it contains every $\pm A_i$.
Weights and zero coefficients extend every subfamily construction
into the same body. Thus
$\mathcal J_{A|S}\subseteq\mathcal J_A$ for every subfamily $S$.

\begin{proposition}[Polar and coefficient invariance]
\label{MP-prop:polar}
For $\ell\in V^*$,
\begin{equation}\label{MP-eq:polar}
 h_{\mathcal J_A}(\ell)=
 \sup_{\lambda,H\in\mathcal H_\lambda}
 \inf_{\langle B,\cdot\rangle|_V=\ell}\|H_LB+BH_R\|_{S_1}.
\end{equation}
The inner infimum is attained. For a linear map $Q:V\to W$,
$h_{Q\mathcal J_A}(\ell)=h_{\mathcal J_A}(Q^*\ell)$.
Coefficient isometries preserve the complete multiplier family.
In particular, it depends on a weighted tuple through its real
covariance operator $M_\lambda=\sum_i\lambda_i A_i\otimes A_i$.
\end{proposition}
\begin{proof}
Operator--nuclear duality gives $h_{K_H}(B)=\|H_LB+BH_R\|_{S_1}$.
Restriction to $V$ is the quotient of this dual seminorm by $V^\perp$.
Finite-dimensional Hahn--Banach gives the attained infimum, including
singular $H$: first extend inside $\operatorname{span}K_H$, then fix
the remaining values on $V$. Convexification gives the supremum.

If $B_i=\sum_jO_{ij}C_j$ with $O^TO=I$, the same coefficient map
sends a normalized tuple $W_j$ to $U_i=\sum_jO_{ij}W_j$.
Both variance sums and the objective are unchanged. Conversely,
rotate a factorization of $B$ to $(C_j,0)$. Stationarity in each
zero coordinate says $H_LZ+ZH_R=0$. Positivity implies
$H_LZ=ZH_R=0$, so deleting those coordinates preserves
complementarity and decreases both variance sums. Every deleted
coordinate is a map from $\ker H_R$ to $\ker H_L$ satisfying the
remaining row and column inequalities. This proves equality of
the full multiplier families. A covariance square root gives the
last assertion.
\end{proof}

\begin{proposition}[Spectral comparison and strict directional refinement]
\label{MP-prop:refinement}
The body satisfies $\mathcal J_A\subseteq2\mathcal K_A$.
For selfadjoint coefficients it also satisfies
$\mathcal J_A\subseteq2\mathcal G_A$, where $\mathcal G_A$ is
defined in \eqref{RSC-eq:all-ui-body}.
For $A_i=a_iE_{ii}$ with $a_i>0$,
\begin{equation}\label{MP-eq:diagonal}
 \mathcal J_A=\{\operatorname{diag}(x_i):\sum_i x_i^2/a_i^2\le1\}.
\end{equation}
\end{proposition}
\begin{proof}
For $X=H_LZ+ZH_R$, $\|Z\|_{\op}\le1$, Hermitian dilation gives
$s(D(X))\prec_w2s(\operatorname{diag}(H_L,H_R))$.
Square this weak majorization, use \eqref{MP-eq:order}, and apply
the Ky Fan inequalities to the weighted positive variance sums.
Every singular value of $X$ and $A_i$ occurs twice under dilation;
the even cutoffs give $X/2\in\mathcal K_A$.
For selfadjoint coefficients, $V_L=V_R=V_\lambda$ and
$s(X)\prec_w s(H_L)+s(H_R)\prec_w2s(V_\lambda)$.
Convexity gives both inclusions.

In the diagonal example, $U_i=E_{ii}$ is optimal for every weighted
tuple $b_iE_{ii}$, $b_i=a_i\sqrt{\lambda_i}$.
Every multiplier is compatible with this optimizer. Stationarity
forces diagonal $H_L,H_R$, with entries $l_i,r_i\ge0$ satisfying
$l_i+r_i=b_i$. Consequently $K_H\cap V$ is the box $|x_i|\le b_i$.
The union of these boxes is \eqref{MP-eq:diagonal}, including zero
weights and ties, because $\lambda_i\ge x_i^2/a_i^2$ and
$\sum_i\lambda_i=1$ are precisely its feasibility conditions.
\end{proof}

For $A_1=E_{11}$ and $A_2=\delta E_{22}$, the norm
$\nu(\operatorname{diag}(x_1,x_2))=\max\{|x_1|,|x_2|/\delta\}$
has maximum one on $\mathcal J_A$. Both earlier spectral bodies
contain $E_{22}$, so their maxima are at least $1/\delta$.
The directional information in the multiplier body can therefore
improve a target-norm consequence by an arbitrarily large factor.
For the full diagonal family, every mean-zero signing has
$\|\sum_i\sigma_iA_i\|_{\mathcal J_A}=\sqrt{\dim V}$.

\section{The Gaussian square-function bound}\label{sec:gaussian}
We state the analytic input with the dimensions kept separate.
\begin{lemma}[Akbas--Sra matrix small ball]\label{RRS-lem:AS-fixed}
There is $c_{\rm AS}>0$ such that, for symmetric $d\times d$ matrices $B_1,\ldots,B_n$ with $\sum_iB_i^2\preceq I_d$,
\[
 \gamma_n\left\{x:\left\lVert\sum_i x_iB_i\right\rVert_{\op}<4\right\}
 \ge e^{-c_{\rm AS}d}.
\]
\end{lemma}
This is~\cite[Theorem 1.4]{AkbasSraMatrix}; the number of coefficients and the matrix dimension are independent in its statement.

\begin{proof}[Proof of \eqref{RRS-eq:gaussian-fixed} in Theorem~\ref{RRS-thm:gaussian}]
Take $H,U_i$ from Lemma~\ref{RRS-lem:factor}. Lemma~\ref{RRS-lem:AS-fixed} applies to the $U_i$, so the event
\[
 E=\{x:\lVert U(x)\rVert_{\op}<4\}
\]
has measure at least $e^{-c_{\rm AS}d}$. Lemma~\ref{RRS-lem:transfer} gives $\frac18E\subset K_A$. For any measurable $E\subset\R^n$ and $0<t\le1$, change of variables in the Gaussian density gives
\begin{equation}\label{RRS-eq:scaling}
 \gamma_n(tE)=t^n\int_E(2\pi)^{-n/2}e^{-t^2|x|^2/2}\,dx
 \ge t^n\gamma_n(E).
\end{equation}
Thus $\gamma_n(K_A)\ge8^{-n}e^{-c_{\rm AS}d}$. Ky Fan dominance gives \eqref{RRS-eq:all-ui} for every unitarily invariant norm on the same event.
\end{proof}

At the square dimension $d=n$, this proves the radius-one assertion of Reis--Rothvoss Conjecture~3 for every $1\le p\le\infty$. The fixed dilation is paid for in Gaussian measure by a constant to the power $n$. The factorization is independent of $p$, which is why the entire family of inequalities has the same exceptional set.

\subsection{The logarithmic Gaussian input}
\begin{lemma}[Aggregate-variance small ball]\label{RRS-thm:hereditary}
There is a universal $\kappa_0>0$ such that, for symmetric $D\times D$ matrices $B_1,\ldots,B_m$ with $\sum_iB_i^2\preceq I_D$,
\[
 \gamma_m\left\{z:\left\|\sum_i z_iB_i\right\|_{\op}
       <\kappa_0\mathcal L_m(D)\right\}\ge e^{-m}.
\]
\end{lemma}
This is the aggregate-variance form of Song--Zhang's proof of Proposition~5.1~\cite{SongZhang}. After rescaling, that proof uses $\sum_iB_i^2\preceq\eta I$ in its Gaussian moment and independent-direction estimates; its individual-contraction hypothesis serves to establish precisely this variance inequality. The proof gives a lower probability $e^{-m/1000}$, which is stronger than the displayed bound. If $m>D$, append a zero matrix block to increase the matrix size to $m$. No coefficient is added, and the logarithmic factor is then bounded. A complete effective-rank refinement, retaining $\operatorname{tr}\sum_iB_i^2$ through the diagonal endpoint, appears in~\cite[Theorem~11.1]{ErcanVolume}.

\begin{proof}[Proof of \eqref{eq:gaussian-log} and the rank assertion in Theorem~\ref{RRS-thm:gaussian}]
The normalized coefficients of Lemma~\ref{RRS-lem:factor} satisfy
$\sum_iU_i^2\preceq I_d$.  Lemma~\ref{RSH-lem:trace-small-ball},
which retains the variance trace in Sra's estimate~\cite{SraDet2026},
gives Gaussian mass at least $e^{-n}$ at operator radius
$C\sqrt{\mathcal L_n(d)}$.  The transfer lemma and the Gaussian
scaling inequality~\eqref{RRS-eq:scaling}, with scale
$(2C\sqrt{\mathcal L_n(d)})^{-1}$, prove
\eqref{eq:gaussian-log}.  Finally, if $z\in\ker V$, then
\[
 \sum_i\|A_iz\|^2=\langle V^2z,z\rangle=0.
\]
Each $A_i$ therefore vanishes on $\ker V$ and, by symmetry, preserves its orthogonal complement. Compression to $\operatorname{ran}V$ preserves every nonzero singular value.
\end{proof}

\section{Simultaneous rounding on integral cube slices}\label{sec:constraints}
The dimension available on each active face determines whether constraints change the discrepancy order. We first give a criterion on those faces and then apply it to any number of disjoint groups. Throughout this section, put $D=\max\{d,n\}$ and $L_{n,d}=\mathcal L_n(d)$.

\begin{lemma}[Square-function estimates across the Schatten scale]\label{RRS-lem:Sp-square}
For symmetric matrices $A_i$ and $V_S=(\sum_{i\in S}A_i^2)^{1/2}$,
\begin{equation}\label{RRS-eq:Sp-square}
 \spnorm{V_S}{p}\le
 \begin{cases}
 (\sum_{i\in S}\spnorm{A_i}{p}^{p})^{1/p},&1\le p\le2,\\
 (\sum_{i\in S}\spnorm{A_i}{p}^{2})^{1/2},&2\le p\le\infty.
 \end{cases}
\end{equation}
In particular, $\spnorm{V_S}{p}\le |S|^{a(p)}\max_i\spnorm{A_i}{p}$.
\end{lemma}
\begin{proof}
For $p\ge2$, use the triangle inequality in $S_{p/2}$, including the operator norm at $p=\infty$. For $1\le p<2$, put $t=p/2\in(0,1)$. Positive matrices satisfy $\tr(X+Y)^t\le\tr X^t+\tr Y^t$. To see this directly, use
\[
 z^t=\frac{\sin(\pi t)}{\pi}\int_0^\infty s^{t-1}\frac{z}{z+s}\,ds
\]
and the inverse-order inequalities $(X+Y+sI)^{-1}\preceq(X+sI)^{-1}$ and $(X+Y+sI)^{-1}\preceq(Y+sI)^{-1}$ after taking traces against $X$ and $Y$. Iterating gives
\[
 \tr\left(\sum_{i\in S}A_i^2\right)^{p/2}
 \le\sum_{i\in S}\tr|A_i|^p.
\]
The endpoint $p=2$ is equality.
\end{proof}

\begin{lemma}[Shifted partial coloring, Reis--Rothvoss]\label{RRS-lem:partial}
For every $\alpha,\beta,\gamma>0$ with $\gamma<\beta$, there is $C_{\rm pc}=C_{\rm pc}(\alpha,\beta,\gamma)$ such that the following holds. If a symmetric convex set $K\subset\R^m$ satisfies $\gamma_m(K)\ge e^{-\alpha m}$, $z\in[-1,1]^m$, and a linear subspace $F$ has dimension at least $\beta m$, there is $x\in C_{\rm pc}K\cap F$ such that $z+x\in[-1,1]^m$ and at least $(\beta-\gamma)m$ coordinates of $z+x$ belong to $\{-1,1\}$.
\end{lemma}
This is \cite[Theorem~6]{R19-RR}. For an unbounded $K$, intersect with a sufficiently large Euclidean ball and increase $\alpha$ by an absolute constant. The base construction uses $(\alpha,\beta,\gamma)=(1,1/4,1/8)$ or $(1,3/4,1/4)$; Theorem~\ref{thm:operator-endpoint} uses another fixed universal $\alpha$. This enlargement changes only the universal constants.

\begin{theorem}[Rounding when active faces retain half the dimension]\label{thm:tangent}
Let $P=\{z\in[-1,1]^n:Bz=b\}$ be a nonempty polytope whose vertices are sign vectors. Assume that, for every $z\in P$ with active set $S=\{i:|z_i|<1\}$ of size $m\ge4$,
\begin{equation}\label{eq:active-rank}
 \rank B_S\le m/2.
\end{equation}
For $A_1,\ldots,A_n\in\Sym_d(\R)$ and $y\in P$, there is a law on $\sigma\in P\cap\{-1,1\}^n$ with $\E\sigma=y$, supported on at most $\dim P+1$ points, such that every outcome satisfies
\begin{equation}\label{RRS-eq:general-law}
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{S_p}
 \le C L_{n,d}n^{a(p)}\max_i\|A_i\|_{S_p}
 \qquad(1\le p\le\infty).
\end{equation}
The same constant works for every $P,n,d$ satisfying these hypotheses.
\end{theorem}
\begin{proof}
Fix $w\in\R^n$. We construct one admissible signing satisfying \eqref{RRS-eq:general-law} and
\begin{equation}\label{RRS-eq:support-functional}
 \langle w,\sigma-y\rangle\ge0.
\end{equation}
Begin at $z=y$. For its active set $S$ of size $m\ge4$, apply Lemma~\ref{RRS-lem:factor} to $(A_i)_{i\in S}$, obtaining $H_S\preceq V_S=(\sum_{i\in S}A_i^2)^{1/2}$ and coefficients $U_i^S$ with $\sum_{i\in S}(U_i^S)^2\preceq I_d$. Define
\[
 K_S=\left\{x\in\R^S:\left\|\sum_{i\in S}x_iU_i^S\right\|_{\op}
 \le\kappa_1\mathcal L_m(d)\right\}.
\]
Theorem~\ref{RRS-thm:hereditary} gives $\gamma_m(K_S)\ge e^{-m}$. The subspace
\[
 F_S=\ker B_S\cap\{x:\langle w_S,x\rangle=0\}
\]
has dimension at least $m/2-1\ge m/4$. Lemma~\ref{RRS-lem:partial} with $(\beta,\gamma)=(1/4,1/8)$ gives an increment $x\in C_{\rm pc}K_S\cap F_S$ that freezes at least $m/8$ active coordinates. The increment preserves the equations of $P$ and $\langle w,z\rangle$. Lemmas~\ref{RRS-lem:transfer} and~\ref{RRS-lem:Sp-square} give, simultaneously for every $p$,
\begin{equation}\label{RRS-eq:increment}
 \left\|\sum_{i\in S}x_iA_i\right\|_{S_p}
 \le 2C_{\rm pc}\kappa_1\mathcal L_m(d)m^{a(p)}M_p,
 \qquad M_p=\max_i\|A_i\|_{S_p}.
\end{equation}
Continue until $m<4$. The set of points of $P$ agreeing with $z$ on all frozen coordinates is a nonempty face. A vertex $\sigma$ maximizing $\langle w,\cdot\rangle$ on that face is a signing, increases this functional, and adds at most $2mM_p\le6M_p$ to every norm.

It remains to sum the increments with one constant for all $p$. The active sizes decrease by a factor at most $7/8$. In each interval $(2^{-j-1}n,2^{-j}n]$, there are at most
$J=1+\lceil\log2/\log(8/7)\rceil$ stages. For a size in that interval,
\[
 m^{a(p)}\le n^{a(p)}2^{-j/2},\qquad
 \mathcal L_m(d)\le L_{n,d}+(j+1)\log2
 \le L_{n,d}(j+2).
\]
Consequently the total error is at most a universal multiple of
$L_{n,d}n^{a(p)}M_p\sum_{j\ge0}2^{-j/2}(j+2)$, and the series is finite. This proves \eqref{RRS-eq:general-law} uniformly in $w$ and $p$.

Let $G_y$ be the finite set of admissible signings satisfying every inequality in \eqref{RRS-eq:general-law}. For every $w$ the construction yields $\sigma\in G_y$ satisfying \eqref{RRS-eq:support-functional}. The separating-hyperplane theorem gives $y\in\conv G_y$. A convex representation defines the law, and Carath\'eodory's theorem in the affine hull of $P$ gives the support bound.
\end{proof}

\begin{corollary}[Arbitrary matrix dimension]\label{RRS-thm:general-law}
For $A_i\in\Sym_d(\R)$ and arbitrary $y\in[-1,1]^n$, a law with $\E\sigma=y$ satisfies \eqref{RRS-eq:general-law} at every outcome and has support at most $n+1$. When $y=0$, a symmetric two-point law suffices.
In this corollary and Theorem~\ref{thm:tangent}, the dimension $d$ can be replaced by $\rank(\sum_iA_i^2)$ whenever the family is nonzero.
\end{corollary}
\begin{proof}
Take $P=[-1,1]^n$. For $y=0$, the nonempty set of good signings is symmetric, so the uniform law on $\{\sigma,-\sigma\}$ for one good signing has all the required properties. For the rank refinement, compress all matrices to the range of $\sum_iA_i^2$. Each coefficient annihilates its kernel, so compression preserves all nonzero singular values and all signing sums.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{RRS-thm:square-law}]
For a disjoint family of groups, use the feasible polytope
\[
 P=\left\{z\in[-1,1]^n:\sum_{i\in G_j}(1+z_i)/2=k_j\ (1\le j\le q)\right\}.
\]
It is a product of hypersimplices and unconstrained intervals, so it is integral. Directly, two fractional coordinates in one group permit a perturbation along their difference; one fractional coordinate is impossible at a vertex because the residual required count is an integer. At any point of $P$, each group meeting the active set contains at least two active coordinates: after subtracting the already selected elements, its fractional coordinates have an integral sum. Nonempty restricted rows of the constraint matrix have disjoint supports and are independent. Therefore their number, and hence their rank, is at most $m/2$. Theorem~\ref{thm:tangent} applies. For $d=n$, $L_{n,n}=1+\log2$ is universal. Proposition~\ref{RRS-prop:sharp} below proves optimality of both powers.
\end{proof}

\begin{corollary}[Integer quotas and laminar equalities]\label{cor:quotas}
The law in Theorem~\ref{RRS-thm:square-law} can impose integer lower and upper quotas in every member of a disjoint family, for any feasible individual means. It can also impose arbitrary feasible integer equalities on a laminar family. The universal constant and optimal orders remain unchanged. In either formulation its support can be reduced to at most the affine dimension of the original feasible polytope plus one.
\end{corollary}
\begin{proof}
Write $p_i=(1+y_i)/2$. Replace each lower quota by $\max\{0,l_j\}$ and each upper quota by $\min\{|G_j|,u_j\}$, which does not change feasibility. Thus $0\le l_j\le u_j\le|G_j|$. For quotas $l_j\le\sum_{i\in G_j}p_i\le u_j$, add $u_j-l_j$ auxiliary zero matrices to group $j$ and choose auxiliary probabilities in $[0,1]$ with sum $u_j-\sum_{i\in G_j}p_i$. Impose $u_j$ selected elements in this enlarged group. This equality implies the original lower and upper quotas at every outcome. There are at most $\sum_j|G_j|\le n$ auxiliary coordinates, so the enlarged number $N$ is at most $2n$. Apply Theorem~\ref{thm:tangent} in dimension $d=n$ to these enlarged disjoint groups. The bound $N^{a(p)}\le2n^{a(p)}$ and bounded $L_{N,n}$ preserve the stated orders, with the same law on the original signs. Separation or Carath\'eodory compression in their original feasible affine hull gives the stated support bound.

For a laminar family, subtract from each prescribed set the maximal properly contained prescribed subsets. These remainders are pairwise disjoint. Their required counts are the count of the parent minus the sum of the children's counts, so they are integers; feasibility places each count between zero and the size of its remainder. The remainder equalities are equivalent to the original equalities, by induction upward through the inclusion forest. Apply the disjoint-group theorem to these remainders. Coordinates outside all prescribed sets are unconstrained.
\end{proof}

\begin{proposition}[Two overlapping partitions can force linear discrepancy]\label{prop:two-partitions}
For every even $n\ge4$, there are two partitions of $[n]$ into pairs, with one positive sign required in every pair, and diagonal $A_1,\ldots,A_n\in\Sym_n(\R)$ satisfying $\|A_i\|_{S_p}=1$ for all $p$, such that every feasible signing has
\[
 \left\|\sum_i\sigma_iA_i\right\|_{S_p}=n
 \qquad(1\le p\le\infty).
\]
The constraint polytope is integral and $y=0$ is feasible. Each coordinate belongs to two constraints.
\end{proposition}
\begin{proof}
Index coordinates by the $n$ edges of an even cycle. The two vertex classes provide the two partitions: a group consists of the two edges incident to one vertex. Requiring one selected edge at every vertex restricts the selected set to the two alternating perfect matchings. In fractional coordinates $x_i=(1+z_i)/2$, the equations $x_i+x_{i+1}=1$ around the cycle imply that all solutions form the segment between these two matchings. Its vertices are integral. Let $\epsilon_i=(-1)^i$ and take $A_i=\epsilon_i e_1e_1^{\mathsf T}$. The only signing solutions are $\sigma=\epsilon$ and $\sigma=-\epsilon$, so their matrix sums are $\pm n e_1e_1^{\mathsf T}$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,scale=.9]
\foreach \i in {0,...,7}{\coordinate (v\i) at ({90-45*\i}:1.7);}
\foreach \i in {0,2,4,6}{\pgfmathtruncatemacro{\j}{mod(\i+1,8)}\draw[Blue,line width=2pt] (v\i)--(v\j);}
\foreach \i in {1,3,5,7}{\pgfmathtruncatemacro{\j}{mod(\i+1,8)}\draw[Coral,line width=2pt,dashed] (v\i)--(v\j);}
\foreach \i in {0,2,4,6}{\fill[Blue] (v\i) circle (3pt);}
\foreach \i in {1,3,5,7}{\filldraw[fill=white,draw=Coral,line width=1pt] (v\i) circle (3pt);}
\node[align=left,text width=8cm,anchor=west] at (2.4,0) {Each vertex requires one of its incident edges.\\[5pt]The filled vertices give one partition of the edges; the open vertices give the other.\\[5pt]The two feasible signings are the alternating matchings. For $A_i=(-1)^iP$, both give discrepancy $nP$ in absolute value.};
\end{tikzpicture}
\caption{The obstruction in Proposition~\ref{prop:two-partitions}. Integrality and two constraints per coordinate permit complete dependence among the signs. Disjoint prescribed groups retain enough independent directions on every fractional face for Theorem~\ref{thm:tangent}.}\label{fig:cycle}
\end{figure}

\begin{theorem}[General integral affine constraints]\label{thm:slice}
Let $B\in\R^{q\times n}$ have rank $q$ and let $P=\{z\in[-1,1]^n:Bz=b\}$ be nonempty and integral. For $A_i\in\Sym_d(\R)$ and $y\in P$, there is a law on $P\cap\{-1,1\}^n$ with $\E\sigma=y$, support at most $\dim P+1$, and the simultaneous bound
\begin{equation}\label{eq:slice}
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{S_p}
 \le[CL_{n,d}n^{a(p)}+8(q+1)]\max_i\|A_i\|_{S_p}.
\end{equation}
For arbitrary such slices the additive order $q$ is optimal for every fixed $p>1$.
\end{theorem}
\begin{proof}
Use the construction of Theorem~\ref{thm:tangent} while $m\ge4(q+1)$. The subspace preserving the constraints and the separating functional has dimension at least $m-q-1\ge3m/4$. Apply Lemma~\ref{RRS-lem:partial} with $(\beta,\gamma)=(3/4,1/4)$, so the active size at least halves. Equation~\eqref{RRS-eq:increment} and the same geometric sum bound the accumulated error. When $m<4(q+1)$, maximizing the functional at a vertex of the remaining face adds less than $8(q+1)M_p$. Separation and Carath\'eodory give the law and support bound.

For optimality let $n=q+1$, impose $z_i=z_1$ for $2\le i\le n$, take $y=0$, and let every $A_i=e_1e_1^{\mathsf T}\in\Sym_n(\R)$. The feasible polytope is the integral segment with endpoints $\pm(1,\ldots,1)$, and each signing has discrepancy $n$. For fixed $p>1$, the unconstrained term $n^{a(p)}$ is $o(n)$, so an additive $o(q)$ term is impossible.
\end{proof}

\begin{corollary}[One law for every faithful trace]\label{cor:all-traces}
Let $\mathcal A=\bigoplus_{j=1}^sM_{d_j}(\mathbb C)$, let $d=\sum_jd_j$, and let $A_1,\ldots,A_n$ be self-adjoint elements of $\mathcal A$. Under the constraints of Theorem~\ref{thm:tangent}, one law with the prescribed means satisfies, at every outcome,
\[
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{L^p(\mathcal A,\tau)}
 \le C\mathcal L_n(2d)n^{a(p)}\max_i\|A_i\|_{L^p(\mathcal A,\tau)}
\]
simultaneously for all $1\le p\le\infty$ and all faithful traces $\tau(X)=\sum_jw_j\tr X_j$, $w_j>0$. Here $\|X\|_{L^p(\tau)}=\tau(|X|^p)^{1/p}$ for finite $p$, and the endpoint is the operator norm. The same conclusion with the additive $8(q+1)$ term holds for Theorem~\ref{thm:slice}.
\end{corollary}
\begin{proof}
The proof of the anticommutator factorization applies verbatim to Hermitian matrices, using the real trace pairing. Apply it separately in every block, and take the direct sum of the normalized coefficients. Realification gives a symmetric matrix pencil of size $2d$ with variance at most the identity. At each partial-coloring stage the same operator-norm event controls every block. In each block $j$, the transfer lemma gives
\[
 \left\|\sum_{i\in S}x_iA_{ij}\right\|_{S_p}
 \le 2\|U_S(x)\|_{\op}\|V_{S,j}\|_{S_p}.
\]
Multiply the $p$th powers by arbitrary positive $w_j$ and sum. The square-function bounds of Lemma~\ref{RRS-lem:Sp-square} also hold for this trace: for $p\ge2$ use the triangle inequality in $L^{p/2}(\mathcal A,\tau)$, and for $p\le2$ sum the positive trace inequalities in each block. Thus every chosen increment satisfies the required estimate for every $p$ and every weight vector, without changing any partial-coloring choice. The final bounded-coordinate rounding has the same property. Separation then gives a single law satisfying all these inequalities. The realification multiplicity cancels on both sides.
\end{proof}

The construction is an existence proof for the prescribed-mean law. Its statements do not require a procedure for sampling from the stated law or a prescribed bit-complexity model.

\subsection{Retaining the optimal rectangular operator bound}
Kathuria's rectangular Matrix Spencer theorem gives the optimal square-root logarithmic dependence for the operator norm \cite[Theorem~1.1]{Kathuria}. Its Gaussian consequence can be imposed alongside the simultaneous spectral body throughout the preceding construction.

\begin{lemma}[The hereditary Gaussian consequence of Kathuria's theorem]\label{lem:Kathuria-Gaussian}
There are universal $C_0,c_0>0$ such that, for $A_1,\ldots,A_m\in\Sym_d(\R)$ and $M_\infty=\max_i\|A_i\|_{\op}$,
\[
 \gamma_m\left\{x:\left\|\sum_i x_iA_i\right\|_{\op}
 \le C_0\sqrt{m\mathcal L_m(d)}M_\infty\right\}\ge e^{-c_0m}.
\]
\end{lemma}
\begin{proof}
Normalize $M_\infty=1$, with the zero case immediate. Kathuria's theorem gives discrepancy at most $C_0\sqrt{k\mathcal L_k(d)}$ for every subfamily of size $k\le m$. The function $k\mapsto k\mathcal L_k(d)$ is increasing: below $d$ its derivative is $\log(2d/k)>0$, and above $d$ it is linear. Thus every subfamily has discrepancy at most $C_0\sqrt{m\mathcal L_m(d)}$. Reis--Rothvoss's hereditary discrepancy to Gaussian-measure implication \cite[Remark~3]{R19-RR} yields the displayed bound. If the pencil has a kernel, intersect its symmetric convex set with $[-2,2]^m$ before applying that implication. The intersection is a convex body and retains every hereditary signing witness, whose coordinates belong to $\{-1,0,1\}$. Its Gaussian lower bound also holds for the original set by inclusion. This deduction is also stated in \cite[Section~1, p.~2]{Kathuria}.
\end{proof}

\begin{theorem}[The operator endpoint on the same constrained law]\label{thm:operator-endpoint}
The laws in Theorem~\ref{thm:tangent}, Corollary~\ref{RRS-thm:general-law} and the integer-count and quota conclusions above can be chosen to satisfy additionally
\begin{equation}\label{eq:optimal-operator}
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{\op}
 \le C\sqrt{n\mathcal L_n(d)}\max_i\|A_i\|_{\op}
\end{equation}
at every outcome. This holds on the same law as every Schatten inequality; it also holds with the all-faithful-trace conclusion of Corollary~\ref{cor:all-traces}, with its stated dimension $2d$. For a general integral affine slice of codimension $q$, the additional term $8(q+1)\max_i\|A_i\|_{\op}$ suffices.
\end{theorem}
\begin{proof}
At an active set $S$ of size $m$, intersect the normalized spectral body $K_S$ in the proof of Theorem~\ref{thm:tangent} with
\[
 J_S=\left\{x:\left\|\sum_{i\in S}x_iA_i\right\|_{\op}
 \le C_0\sqrt{m\mathcal L_m(d)}M_\infty\right\}.
\]
Both are symmetric convex sets. The Gaussian correlation inequality \cite{Royen} and Lemma~\ref{lem:Kathuria-Gaussian} give
\[
 \gamma_m(K_S\cap J_S)\ge\gamma_m(K_S)\gamma_m(J_S)
 \ge e^{-(1+c_0)m}.
\]
Use Lemma~\ref{RRS-lem:partial} with $\alpha=1+c_0$ and the same fixed dimension fractions. Every increment still satisfies all the spectral estimates and now has operator error at most $C\sqrt{m\mathcal L_m(d)}M_\infty$. There are a bounded number of stages per dyadic size interval, and
\[
 \sum_j\sqrt{m_j\mathcal L_{m_j}(d)}
 \le C\sqrt{n\mathcal L_n(d)}
 \sum_{b\ge0}2^{-b/2}\sqrt{b+2}
 \le C'\sqrt{n\mathcal L_n(d)}.
\]
The final face rounding and the separating-functional argument are unchanged. Zero-matrix slack coordinates treat quotas with at most $2n$ coordinates. For faithful traces, the blockwise spectral body from Corollary~\ref{cor:all-traces} is intersected with the single operator body in the same way. The general codimension case retains its final-face error.
\end{proof}

\section{A common spectral body and sharp cross-Schatten balancing}
\label{RSC-sec:structural}

The squared singular values identify a convex body that is common to
every quadratic weighting of the coefficient matrices.  This body
gives simultaneous control of all two-convex unitarily invariant
norms.  Independent reference densities can then impose an additional
operator constraint on the same signing.  Splitting each coefficient
at one singular-value threshold gives the sharp cross-Schatten scale
throughout the range in which the number of coefficients is at least
the matrix size.

Write $s(A)=(s_1(A),\ldots,s_m(A))$ in decreasing order, including
zero singular values.  For nonnegative decreasing vectors, $u\prec_w v$
means $\sum_{j\le k}u_j\le\sum_{j\le k}v_j$ for every $k$.
For $A_1,\ldots,A_n\in\R^{m\times m}$ define
\begin{equation}\label{RSC-eq:spectral-body}
 \mathcal K_A=\left\{X\in\R^{m\times m}:\text{ for some }
 \lambda\in\Delta_n,\quad
 s(X)^2\prec_w\sum_{i=1}^n\lambda_i s(A_i)^2\right\}.
\end{equation}
Squares are taken coordinatewise.  The weights in this definition
can depend on $X$.

\begin{theorem}[Simultaneous quadratic spectral control]
\label{RSC-thm:spectral}
Suppose $n\ge m$.  For every $A_1,\ldots,A_n\in\R^{m\times m}$
and every $y\in[-1,1]^n$, there is a law on
$\sigma\in\{-1,1\}^n$ with $\E\sigma=y$ such that
\begin{equation}\label{RSC-eq:spectral-law}
 \sum_i(\sigma_i-y_i)A_i\in C\sqrt n\,\mathcal K_A
\end{equation}
at every outcome.  The law has support at most $n+1$ if desired.
Equivalently, at each outcome there is a probability vector
$\lambda=\lambda(\sigma)$ for which
\[
 s\left(\sum_i(\sigma_i-y_i)A_i\right)^2
 \prec_w C^2n\sum_i\lambda_i s(A_i)^2.
\]
The constant is universal.  In particular, one law satisfies
\[
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{S_p}
 \le C\sqrt n\max_i\|A_i\|_{S_p}
 \qquad(2\le p\le\infty)
\]
and all the Ky Fan Euclidean bounds
\[
 \left(\sum_{j\le k}s_j\left(\sum_i(\sigma_i-y_i)A_i\right)^2\right)^{1/2}
 \le C\sqrt n\max_i\left(\sum_{j\le k}s_j(A_i)^2\right)^{1/2}.
\]
\end{theorem}

The statement retains the convex hull of the complete input spectral
profiles.  It does not select a single input matrix that dominates
every output, and it does not assert that one fixed vector of weights
works for all outcomes.

In increasing convex order, the conclusion has a direct formulation.
At every outcome, the empirical law of
$s_j(\sum_i(\sigma_i-y_i)A_i)^2/(C^2n)$ is dominated by a mixture
of the empirical laws of the squared input singular values.
Consequently, for every increasing convex function
$\varphi:[0,\infty)\to\R$,
\begin{equation}\label{RSC-eq:convex-spectral-costs}
 \sum_{j=1}^m\varphi\left(
 \frac{s_j(\sum_i(\sigma_i-y_i)A_i)^2}{C^2n}\right)
 \le\max_i\sum_{j=1}^m\varphi(s_j(A_i)^2).
\end{equation}
This follows from the characterization of weak majorization by
increasing convex sums and from the same outcome-dependent weights.
All costs in \eqref{RSC-eq:convex-spectral-costs} use one law.

For the interpretation in terms of norms, a symmetric gauge $\nu$ is
\emph{two-convex with constant one} here when
$u\mapsto\nu(\sqrt u)^2$ is a symmetric norm on nonnegative vectors.
If $\|X\|_{\nu}=\nu(s(X))$, then
\eqref{RSC-eq:spectral-law} implies, on the same law,
\begin{equation}\label{RSC-eq:all-two-convex}
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{\nu}
 \le C\sqrt n\max_i\|A_i\|_{\nu}.
\end{equation}
Indeed, symmetric norms preserve weak majorization, and convexity of
the square gauge applies to the mixture in
\eqref{RSC-eq:spectral-body}.  A two-convexity constant is retained
multiplicatively if it is not one.

The same law can retain the original lower Schatten range,
$\|\sum_i(\sigma_i-y_i)A_i\|_{S_p}
\le Cn^{1/p}\max_i\|A_i\|_{S_p}$ for every $1\le p<2$.
These additional convex constraints can be inserted into the
fixed reference class, as verified below.  This assertion uses
the reference construction; weak majorization of squared singular
values by itself does not control concave powers of those squares.

For symmetric input matrices, the same proof gives the stronger
orientation-dependent body
\begin{equation}\label{RSC-eq:all-ui-body}
 \mathcal G_A=\operatorname{conv}\bigcup_{\lambda\in\Delta_n}
 \left\{X\in\Sym_m(\R):
 s(X)\prec_w s\left(\Bigl(\sum_i\lambda_iA_i^2\Bigr)^{1/2}\right)
 \right\}.
\end{equation}
The conclusion \eqref{RSC-eq:spectral-law} then holds with
$\mathcal G_A$ in place of $\mathcal K_A$.  In particular, one law
satisfies, for every unitarily invariant norm $\mathcal N$,
\begin{equation}\label{RSC-eq:all-ui-law}
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{\mathcal N}
 \le C\sqrt n\sup_{\lambda\in\Delta_n}
 \left\|\Bigl(\sum_i\lambda_iA_i^2\Bigr)^{1/2}\right\|_{\mathcal N}.
\end{equation}
Each set inside the union is convex by the Ky Fan inequalities.
The union is compact, its convex hull is compact, and the common
reference proof below places its weighted candidate inside the
corresponding member of that union.  Moreover,
$\mathcal G_A\subseteq\mathcal K_A$: apply the squared Ky Fan
inequalities to each member and then use convexity of those squared
norms for convex combinations.  Thus this version also retains the
increasing convex comparisons in \eqref{RSC-eq:convex-spectral-costs}.

\begin{theorem}[Sharp cross-Schatten balancing for $n\ge m$]
\label{RSC-thm:cross}
Let $m\le n\le m^2$, let $2\le p\le\infty$, and suppose
$\|A_i\|_{S_p}\le1$ for $A_i\in\R^{m\times m}$.
For every $y\in[-1,1]^n$, one law with $\E\sigma=y$ satisfies,
at every outcome and simultaneously for every $q\in[p,\infty]$,
\begin{equation}\label{RSC-eq:cross}
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{S_q}
 \le C\sqrt n\left(\frac mn\right)^{1/p-1/q}.
\end{equation}
Its support can be chosen to have at most $n+1$ points.  The constant
is independent of $p$, including at $p=2,q=\infty$.
The same law can satisfy \eqref{RSC-eq:spectral-law} as well.

Conversely, for every $m\le n\le m^2$ and every $p\in[2,\infty]$,
there are real symmetric $m\times m$ matrices with $S_p$ norms at
most one such that every signing satisfies
\begin{equation}\label{RSC-eq:cross-lower}
 \left\|\sum_i\sigma_iA_i\right\|_{S_q}
 \ge c\sqrt n\left(\frac mn\right)^{1/p-1/q}
 \qquad(q\ge p).
\end{equation}
One family gives all the lower bounds simultaneously.
\end{theorem}

This proves the whole range $\sqrt n\le m\le n$ of
Dadush--Jiang--Reis Conjecture~1.9, with prescribed means and all target
exponents retained together.  The earlier partial-coloring estimate
has a full-coloring loss involving
$(1/2-1/p+1/q)^{-1}$; the construction below has no such loss.
Section~\ref{RSH-sec:full} gives the remaining logarithmic range
from Sra's Gaussian estimate and gives the complete conjecture,
including a rectangular and intrinsic-rank extension.

\begin{corollary}[Intrinsic coefficient rank]
\label{RSC-cor:intrinsic}
Let $A_1,\ldots,A_N\in\R^{m\times m}$, where $N$ is arbitrary,
and suppose
$\dim\operatorname{span}\{A_i\}\le r\le m^2$ with $r\ge m$.
If $\|A_i\|_{S_p}\le1$ for a fixed $p\ge2$, then for every
$y\in[-1,1]^N$ there is a law with $\E\sigma=y$ such that
\[
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{S_q}
 \le C\sqrt r\left(\frac mr\right)^{1/p-1/q}
 \qquad(q\ge p)
\]
at every outcome.  The same law has
$\sum_i(\sigma_i-y_i)A_i\in C\sqrt r\mathcal K_A$.
It can have support at most $N+1$.
\end{corollary}
\begin{proof}
While more than $r$ coordinates are fractional, choose a nonzero
kernel direction of the matrix map on those coordinates.  Move
to the two endpoints of its interval in the cube, with probabilities
that preserve the current mean.  The matrix image remains fixed and at least one coordinate becomes integral.  In finitely
many steps this gives a random point $z$ with at most $r$ fractional
coordinates, $\E z=y$, and $\sum_i z_iA_i=\sum_i y_iA_i$ at every
outcome.  Condition on $z$ and apply the hereditary construction
of Theorem~\ref{RSC-thm:cross}, with the original matrix size $m$
and budget $n=r$, to its fractional coordinates.  Zero columns
fill any unused budget.  The spectral body of that subfamily is
contained in $\mathcal K_A$.  The resulting conditional law has
mean $z$, so averaging gives the prescribed original mean and
the stated hard bounds.  Carath\'eodory reduces the support.
\end{proof}

\subsection{The analytic reference and products of objectives}

We use the established Akbas--Sra Fisher estimate in the form in
which it is used in Section~7 of the September manuscript.
There are universal $\eta,L>0$ such that, for
$D_j\in\Sym_d(\R)$ and $t>0$, the density
\begin{equation}\label{RSC-eq:barrier-density}
 p_t(x)\propto
 \exp\left[-\frac{|x|^2}{2t^2}
 -32\Phi\left(\sum_jx_jD_j\right)
 +28\tr\left(\sum_jx_jD_j\right)^2\right],
 \quad \Phi(Z)=-\log\det(I-Z^2),
\end{equation}
on $\|\sum_jx_jD_j\|_{\op}<1$ satisfies
\begin{equation}\label{RSC-eq:Fisher-input}
 J(p_t)\preceq t^{-2}I+L(\tr D_iD_j)_{ij}
 \quad\text{if}\quad
 \left\|\sum_jD_j^2\right\|_{\op}\le\eta t^{-2}.
\end{equation}
The density is even.  Its extension by zero has the regularity
needed for integration by parts and its square root has finite
Dirichlet energy.  These assertions are
\cite[Lemma~3.3, with Lemmas~2.4--2.5]{AkbasSraBSB}.
The external estimate concerns arbitrary coefficient count and
arbitrary matrix size.

For a density $f$ on a finite-dimensional Euclidean space and a
direction $v$, put
$\mathcal E_v(f)=\int|\partial_v\sqrt f|^2$.
Thus $4\mathcal E_v(f)=v^{\mathsf T}J(f)v$.

\begin{lemma}[Independent references impose simultaneous objectives]
\label{RSC-lem:product}
For $1\le a\le s$, let $f_a$ be an even probability density on a
finite-dimensional Euclidean space $V_a$, supported in an open
symmetric convex set $K_a$.  Let $v_{ai}\in V_a$ for $1\le i\le n$.
Suppose
\[
 \max_i\sum_{a=1}^s\mathcal E_{v_{ai}}(f_a)\le E_0<\infty.
\]
There is a universal $C$ and one symmetric signing law for which
\[
 \sum_i\sigma_i v_{ai}\in C\sqrt{E_0}\,\overline K_a
 \quad(1\le a\le s).
\]
One may replace $\sqrt{E_0}$ by $\sqrt{1+E_0}$ to cover the zero
case without a convention.  Before passing to any smaller support,
the law retains the joint convex-order coupling to the dilated
independent references and to the independent uniform auxiliary
variables of September Corollary~2.3.
\end{lemma}
\begin{proof}
The product density $f=\prod_a f_a$ on $\bigoplus_aV_a$ has
\[
 \mathcal E_{(v_{1i},\ldots,v_{si})}(f)
 =\sum_a\mathcal E_{v_{ai}}(f_a).
\]
The mixed terms vanish because the scores have mean zero, as
follows by integrating their weak derivatives.  Dilate the whole
product by a sufficiently large universal multiple of
$\sqrt{E_0}$.  Cauchy--Schwarz then gives a uniformly small
$L^1$ derivative in every combined direction.
The height calculation in September Corollary~2.3 therefore applies in the product space.  Its conditional mean
identities give the asserted simultaneous support bounds.
All references remain independent in their common marginal;
the conditional means use the same signing.  Symmetrization
preserves these conclusions because the density and support are
centrally symmetric.
\end{proof}

When a reference is supported in a closed symmetric convex body
$K$ with nonempty relative interior, apply the lemma to
$\operatorname{int}(2K)$ in its linear span.  The extra fixed
dilation is absorbed into $C$.  This convention applies to the
common spectral bodies below.

No intersection of separately chosen signing laws is used in this
lemma.  It is the reference densities that are multiplied before
the single affine rounding step.

\subsection{A fixed spectral body for Fisher minimax}

\begin{lemma}[Convexity and the common reference]
\label{RSC-lem:spectral-reference}
The set $\mathcal K_A$ in \eqref{RSC-eq:spectral-body} is compact,
convex and centrally symmetric.  On
$V=\operatorname{span}_{\R}\{A_i\}$, it has nonempty relative
interior unless $V=\{0\}$.
There is an even density $f$ on $V$, with square root in the
Sobolev space of its zero extension, such that
\[
 \operatorname{supp}f\subset C\sqrt{n+m}\,\mathcal K_A,
 \qquad \max_i\mathcal E_{A_i}(f)\le C.
\]
The same assertion holds on the span of any subfamily, using the
same full body $\mathcal K_A$ and the same values of $n,m$.
The support can simultaneously satisfy
$\|X\|_{S_p}\le C\sqrt{n+m}\,n^{1/p-1/2}\max_i\|A_i\|_{S_p}$
for every $1\le p<2$.
\end{lemma}
\begin{proof}
For every $k$, the function
$X\mapsto\sum_{j\le k}s_j(X)^2$ is convex: it is the square of
the Ky Fan Euclidean norm, or follows by taking the supremum of
$\|XP\|_F^2$ over rank-$k$ orthogonal projections $P$.
Consequently, the set of pairs $(X,\lambda)$ satisfying all the
inequalities in \eqref{RSC-eq:spectral-body} is convex.
Projection onto $X$ proves convexity.  The $k=m$ inequality bounds
$\|X\|_F$, and compactness of $\Delta_n$ proves closedness.
The set contains every $\pm A_i$, so its intersection with $V$
has nonempty relative interior.

We first treat symmetric matrices of size $d$, where eventually
$d\le2m$.  Take strictly positive probability weights $\lambda_i$
and set
\[
 M_\lambda=\sum_i\lambda_i(A_i\otimes A_i)
\]
as a positive definite operator on $V$.  If $e_1,\ldots,e_r$ is an
orthonormal basis of $V$, put $B_j=M_\lambda^{1/2}e_j$.
Equality of covariance operators implies
\begin{equation}\label{RSC-eq:covariance-square}
 \sum_{j=1}^rB_j^2=\sum_i\lambda_iA_i^2.
\end{equation}
Apply the positive anticommutator factorization to the $B_j$:
\[
 B_j=HU_j+U_jH,\qquad \sum_jU_j^2\preceq I_d,
 \qquad 0\preceq H\preceq
 V_\lambda:=\left(\sum_i\lambda_iA_i^2\right)^{1/2}.
\]
This is Lemma~\ref{RRS-lem:factor}; its proof also allows singular
$H$.

Choose a fixed universal $K_0$ with $K_0^{-2}\le\eta$.
Use \eqref{RSC-eq:barrier-density} with $t=1$ and
$D_j=U_j/K_0$.  Its coefficient density $p$ has
\begin{equation}\label{RSC-eq:trace-energy}
 \tr J(p)\le r+(L/K_0^2)\sum_j\tr U_j^2
 \le r+(L/K_0^2)d.
\end{equation}
Its support gives
$\|\sum_jx_jU_j\|_{\op}<K_0$.  The anticommutator ideal
inequality implies
\[
 s\left(\sum_jx_jB_j\right)\prec_w2K_0s(H).
\]
Weak majorization is preserved by increasing convex functions;
in particular,
\[
 s\left(\sum_jx_jB_j\right)^2
 \prec_w4K_0^2s(H)^2
 \prec_w4K_0^2s(V_\lambda)^2
 \prec_w4K_0^2\sum_i\lambda_i s(A_i)^2.
\]
The middle step uses eigenvalue monotonicity for $0\preceq H\preceq
V_\lambda$, and the last step is the Ky Fan inequality for a sum
of positive matrices.  Thus the pushforward of $p$ under
$x\mapsto\sum_jx_jB_j$ is supported in $2K_0\mathcal K_A$.
For $1\le p<2$, the positive trace power inequality gives
\[
 \|V_\lambda\|_{S_p}^p
 =\tr\left(\sum_i\lambda_iA_i^2\right)^{p/2}
 \le\sum_i\lambda_i^{p/2}\|A_i\|_{S_p}^p
 \le n^{1-p/2}\max_i\|A_i\|_{S_p}^p.
\]
The anticommutator ideal inequality and $H\preceq V_\lambda$
therefore put the same pushforward inside
$\|X\|_{S_p}\le2K_0n^{1/p-1/2}\max_i\|A_i\|_{S_p}$
for every such $p$.  Intersecting these convex balls with the
fixed spectral body retains every candidate density below.
The pushforward is a density on the fixed space $V$, since
$M_\lambda^{1/2}$ is invertible there.  The change of
variables gives
\[
 \sum_i\lambda_i\mathcal E_{A_i}(f_\lambda)
 =\frac14\tr J(p)\le C(n+d).
\]
For symmetric inputs the preceding unsquared singular-value
comparison puts the same candidate in $2K_0\mathcal G_A$, so this
smaller fixed body may replace $2K_0\mathcal K_A$ in the minimax.

Minimize over the fixed convex class of even densities supported
in $2K_0\mathcal K_A\cap V$ with finite weak Dirichlet energies.
The directional energies are convex and lower semicontinuous in
$L^1$, by their Fisher variational representation.  Sion minimax,
with the compact probability simplex as the other variable, gives
a single density whose energy in every input direction is at most
$C(n+d)$, with a factor two if an approximate minimizer is used.
Boundary weights are treated by
$\lambda^\varepsilon=(1-\varepsilon)\lambda+\varepsilon\mathbf1/n$;
nonnegativity of the energies bounds the boundary weighted infimum
by $(1-\varepsilon)^{-1}C(n+d)$.  This keeps the physical space
fixed.  Dilating the common density by $\sqrt{n+d}$ proves the
assertion in the symmetric case.

For arbitrary real square matrices, use
$\mathcal D(A)=\left(\begin{smallmatrix}0&A\\A^{\mathsf T}&0
\end{smallmatrix}\right)$.  Its singular values are those of $A$
repeated twice, and its matrix size is $2m$.
The covariance calculation and minimax take place in the linear
space of these dilations.  The even Ky Fan inequalities for the
dilations are those for the original matrices; the odd
ones follow by interpolation.  Pulling back the density proves
the stated $C\sqrt{n+m}$ bound.  Restricting the coefficient family
only decreases $r$ and leaves the full fixed body admissible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{RSC-thm:spectral}]
Since $m\le n$, Lemma~\ref{RSC-lem:spectral-reference} has radius
$C\sqrt n$.  Apply Lemma~\ref{RSC-lem:product} with one block to
obtain a symmetric signing in $C\sqrt n\mathcal K_A$ for every
subfamily.  The body is the same for all these restrictions.
For a dyadic $u=(y+\mathbf1)/2$, successively round its odd
numerators by adding $2^{-k}$ times such a symmetric subfamily
signing.  The conditional increment has mean zero.  The final
indicator $Z$ has mean $u$, and
$\sum_i(2Z_i-1-y_i)A_i$ is a sum of vectors in
$2^{1-k}C\sqrt n\mathcal K_A$.  Their weights sum to less than
two.  Convexity and symmetry give \eqref{RSC-eq:spectral-law}.
Approximation by dyadic means and compactness of laws on the finite
cube give every $y$.  Finally, Carath\'eodory's theorem applied to
the finite set of signings satisfying the hard bound gives support
at most $n+1$.  This last support reduction is used only for the
hard bounds and the mean; a previously retained joint reference
need not survive it.
\end{proof}

\subsection{An operator reference for a Frobenius head}

\begin{lemma}[A full matrix reference]
\label{RSC-lem:head}
For every $F>0$, there is an even density $g_F$ on
$\R^{m\times m}$ such that
\[
 \operatorname{supp}g_F\subset
 \{X:\|X\|_{\op}<C\sqrt m F\},\qquad
 \mathcal E_B(g_F)\le C\|B\|_F^2/F^2
\]
for every real matrix $B$.
\end{lemma}
\begin{proof}
Let $E_{ab}$ be the matrix units and use their symmetric dilations
$\mathcal D(E_{ab})$.  For $R=K_1\sqrt m F$,
\[
 \sum_{a,b}\bigl(\mathcal D(E_{ab})/R\bigr)^2
 =\frac m{R^2}I_{2m},\qquad
 \tr\mathcal D(E_{ab})\mathcal D(E_{cd})=2\delta_{ac}\delta_{bd}.
\]
Choose $K_1^{-2}\le\eta$ and apply
\eqref{RSC-eq:Fisher-input} with $t=F$.
The coefficient coordinates are precisely the entries of $X$,
the support is $\|X\|_{\op}<R$, and
\[
 J(g_F)\preceq\left(F^{-2}+2L/R^2\right)I_{m^2}
 \preceq C F^{-2}I_{m^2}.
\]
This gives every directional inequality at once.
\end{proof}

\subsection{Splitting singular values and retaining one law}

\begin{proof}[Upper bound in Theorem~\ref{RSC-thm:cross}]
Put $r=n/m\in[1,m]$ and $k=\lfloor r\rfloor$.
Write $A_i=B_i+C_i$, where $B_i$ consists of the first $k$
singular terms in a singular-value decomposition of $A_i$.
For $p<\infty$,
\begin{equation}\label{RSC-eq:head-tail}
 \|B_i\|_F\le k^{1/2-1/p}\le r^{1/2-1/p}=:F,
 \qquad \|C_i\|_{\op}\le(k+1)^{-1/p}\le r^{-1/p}.
\end{equation}
The same inequalities hold with $1/p=0$ when $p=\infty$.
Set
\[
 R=K_2\sqrt n\,r^{-1/p}.
\]
Apply \eqref{RSC-eq:Fisher-input} in coefficient space to
$\mathcal D(C_i)/R$, with $t=1$.  Indeed,
\[
 \left\|\sum_i\bigl(\mathcal D(C_i)/R\bigr)^2\right\|_{\op}
 \le\frac{n r^{-2/p}}{R^2}=K_2^{-2}\le\eta,
\]
and
\[
 \tr\bigl(\mathcal D(C_i)/R\bigr)^2
 =\frac{2\|C_i\|_F^2}{R^2}
 \le\frac{2m r^{-2/p}}{R^2}
 \le2K_2^{-2}.
\]
The resulting even density $h$ on $\R^n$ therefore has
$\mathcal E_{e_i}(h)\le C$ and is supported where
$\|\sum_i x_iC_i\|_{\op}<R$.

Independently take the reference $g_F$ of
Lemma~\ref{RSC-lem:head}, and the reference $f$ of
Lemma~\ref{RSC-lem:spectral-reference}.  Use their product with
directions
\[
 (B_i,e_i,A_i)\in
 \R^{m\times m}\oplus\R^n\oplus\operatorname{span}\{A_i\}.
\]
The sum of their directional energies is universally bounded.
Lemma~\ref{RSC-lem:product} yields one symmetric signing with
\[
 \left\|\sum_i\sigma_iB_i\right\|_{\op}
 \le C\sqrt m F
 =C\sqrt n r^{-1/p},\qquad
 \left\|\sum_i\sigma_iC_i\right\|_{\op}
 \le CR,
\]
and
\[
 \sum_i\sigma_iA_i\in C\sqrt n\mathcal K_A.
\]
Thus its whole sum has operator norm at most
$C\sqrt n r^{-1/p}$, and its $S_p$ norm is at most $C\sqrt n$.
For every $q\ge p$, interpolation of the singular values gives
\[
 \left\|\sum_i\sigma_iA_i\right\|_{S_q}
 \le
 \left\|\sum_i\sigma_iA_i\right\|_{\op}^{1-p/q}
 \left\|\sum_i\sigma_iA_i\right\|_{S_p}^{p/q}
 \le C\sqrt n r^{-1/p+1/q}.
\]
At $p=\infty$ only the operator assertion is needed.

Every subfamily has the same estimates with the original $n,m,r$
as budgets: the head norm bound remains the same, the tail variance
only decreases, and the spectral reference uses the same full
$\mathcal K_A$.  The dyadic prescribed-mean construction in the proof of
Theorem~\ref{RSC-thm:spectral} therefore retains all these bounds
simultaneously.  The intersection of the operator ball and
$C\sqrt n\mathcal K_A$ is convex, so the same summation proves both.
The limiting and support-reduction arguments are unchanged.
\end{proof}

\subsection{Gaussian coefficient control and entropy}

The product reference gives more than one good signing.  Its
coefficient law can approach the least universal Gaussian scale
while every output retains the full cross-Schatten bound.

\begin{theorem}[Hard cross-Schatten bounds with a near-endpoint Gaussian law]
\label{RSC-thm:Gaussian-entropy}
Let $A_1,\ldots,A_n$ be real or complex $a\times b$ matrices,
$M=\max(a,b)$ and $n\ge M$.  Fix $2\le p\le\infty$,
assume $\|A_i\|_{S_p}\le1$, and let $0<\varepsilon\le1$.
There is one symmetric sign law satisfying, at every outcome,
\begin{equation}\label{RSC-eq:Gaussian-hard}
 \left\|\sum_i\sigma_iA_i\right\|_{S_q}
 \le C\varepsilon^{-1/2}\sqrt n\,(M/n)^{1/p-1/q}
 \qquad(q\ge p),
\end{equation}
and also
\begin{equation}\label{RSC-eq:Gaussian-coefficient}
 \sigma\preceq_{\mathrm{cx}}
       (1+\varepsilon)\sqrt{\pi/2}\,G_n.
\end{equation}
The full common spectral-body bound is retained with the same
factor $C\varepsilon^{-1/2}\sqrt n$.

More precisely, for the decomposition $A_i=B_i+C_i$ obtained
by the head--tail construction in the proof,
there are mutually independent reference blocks
$X_B,X_C,X_A,T$, with
$T\sim N(0,(1+\varepsilon)^2\pi I_n/2)$, and a coupling for which
\[
 \mathbb E[X_B\mid\sigma]=\sum_i\sigma_iB_i,\qquad
 \mathbb E[X_C\mid\sigma]=\sum_i\sigma_iC_i,\qquad
 \mathbb E[X_A\mid\sigma]=\sum_i\sigma_iA_i,\qquad
 \mathbb E[T\mid\sigma]=\sigma.
\]
Thus every joint convex cost of these quantities is controlled by
one product reference.  The physical reference blocks have bounded
images in their respective matrix spaces.

If $\mu$ is the sign law and $U_n$ is uniform on the discrete cube,
then
\begin{equation}\label{RSC-eq:entropy}
 D(\mu\Vert U_n)
 \le n\sqrt{\frac\pi3}\sqrt{\frac{\varepsilon}{1+\varepsilon}}.
\end{equation}
Consequently the number of signings obeying every hard bound is
at least
\begin{equation}\label{RSC-eq:count}
 \exp\left[n\left(\log2-
       \sqrt{\frac\pi3}\sqrt{\frac{\varepsilon}{1+\varepsilon}}
          \right)\right].
\end{equation}
\end{theorem}

\begin{proof}
Use the three reference densities in the proof of
Theorem~\ref{RSC-thm:cross}, with the rectangular modification
of Section~\ref{RSH-sec:full}.  Their product has a universal
upper bound $E_0$ on directional Dirichlet energies in the
combined directions $(B_i,C_i,A_i)$.
If the tail reference is written in coefficient space, push it
to the image of its matrix pencil.  The score of a pushforward
is the conditional expectation of the original directional score,
so Jensen's inequality decreases its directional Fisher energy.
Its image is bounded by the tail operator constraint.
When $n>ab$, keep all singular values in the head once
$\lfloor n/M\rfloor$ exceeds $\min(a,b)$; the same upper bounds
and the zero tail remain valid.  No coefficient kernel rounding
is performed in this construction.

Put $\delta=\varepsilon/4$.  On $(-3,3)$ choose
\[
 q_\delta(t)=Z_\delta^{-1}e^{-t^2/(2v_\delta)}
                         \mathbf1_{(-3,3)}(t),
 \qquad\mathbb E_{q_\delta}|T_1|=1+\delta.
\]
The mean increases strictly from zero to $3/2$ with $v$, so
$v_\delta$ exists uniquely and stays bounded for
$0<\delta\le1/4$.  Set $K_\delta=v_\delta(1+\delta)/2$.
The general height theorem of the September paper
\cite[Theorem~3.12]{Ercan} gives
\[
 H_f(w;q_\delta)\ge1+\delta-K_\delta\mathcal J_w(f),
 \qquad q_\delta\preceq_{\mathrm{cx}}
       (1+\delta)\sqrt{\pi/2}\,G_1.
\]
Dilate the physical product reference by
$\sqrt{8K_\delta E_0/\delta}\le C\varepsilon^{-1/2}$.
Since $\mathcal J_w=4\mathcal E_w$, every required height is
then at least $1+\delta/2$.  The September affine rounding
theorem gives the same sign in all blocks and the four
conditional means, initially with bounded coefficient reference
$q_\delta^{\otimes n}$.  Tensorize its scalar convex-order
comparison and glue the corresponding martingale kernels.
Enlarging the coefficient Gaussian from $1+\delta$ to
$1+\varepsilon$ preserves the means.  This kernel acts only
on the coefficient reference, so all reference blocks remain
independent.  Symmetrization preserves every assertion.
The support bounds and Schatten interpolation prove
\eqref{RSC-eq:Gaussian-hard}.

For complex inputs, write
$\mathcal R(A)=\left(\begin{smallmatrix}\Re A&-\Im A\\
\Im A&\Re A\end{smallmatrix}\right)$.
Apply the real construction to $2^{-1/p}\mathcal R(A_i)$ and
$n$ additional zero coefficients. Its coefficient budget is $2n$
and its longer matrix side is $2M$, so the dense hypothesis holds.
The real head reference need not lie in the realification image.
Before applying $\mathcal R^{-1}$, project every physical block by
\[
 P(Z)=\tfrac12(Z+J_aZJ_b^T),\qquad
 J_a=\begin{pmatrix}0&-I_a\\I_a&0\end{pmatrix},
\]
with $J_b$ defined similarly, and undo the factor $2^{-1/p}$.
This projection fixes the realification image and, being an average
of two orthogonal left--right actions, contracts every Schatten
and Ky Fan Euclidean norm. Since realification duplicates singular
values, the hard bound changes by a factor at most two. The even
Ky Fan indices give the original common spectral-body bound.
Project the coefficient law and its Gaussian reference onto their
first $n$ coordinates. Deterministic maps preserve independence of
the reference blocks, and the tower property preserves their
conditional means; the added zero coefficients contribute nothing.
The resulting projected head and tail define $B_i$ and $C_i$ in
the complex case. The following entropy argument uses only the
$n$ retained Gaussian coordinates.

For the entropy assertion, set
$b=(1+\varepsilon)\sqrt{\pi/2}$ and couple $G_n=T/b$ to
$\sigma$.  Each sign is fair, and
$\mathbb E\sigma_iG_i=1/b$.  Independence of the $G_i$, the
chain rule and data processing imply
$H(\sigma)\ge\sum_i I(\sigma_i;G_i)$.
The binary entropy variational inequality gives, for every $t>0$,
\[
 H(\sigma)\ge n\{t/b-\mathbb E\log\cosh(tG_1)\}.
\]
With $a_0=\sqrt{2/\pi}$, the half-normal density is at most
$a_0$, and
\[
 \mathbb E\log(1+e^{-2t|G_1|})
 \le\frac{a_0\pi^2}{24t}.
\]
Thus
\[
 \frac{D(\mu\Vert U_n)}n
 \le\inf_{t>0}\left\{
       a_0\frac{\varepsilon}{1+\varepsilon}t
                   +\frac{a_0\pi^2}{24t}\right\}
 =\sqrt{\frac\pi3}\sqrt{\frac{\varepsilon}{1+\varepsilon}},
\]
which proves \eqref{RSC-eq:entropy}.  Finally,
$\log|\operatorname{supp}\mu|\ge H(\mu)$ gives
\eqref{RSC-eq:count}.  These conclusions concern the whole law;
a subsequent support reduction is not used.
\end{proof}

\subsection{Positive matrix partitions and intrinsic partial coloring}
\label{SYN-sec:matrix-information}

The coefficient reference also gives a dimension-sensitive information
bound for partitions of a positive matrix decomposition. This conclusion
was proved in the September manuscript \cite[Theorem~7.1 and
Corollary~7.2]{Ercan}. It holds for general positive summands and retains
all original summands with their prescribed selection probabilities.

For probability measures on a finite set, write
$D(\mu\Vert\nu)=\sum_x\mu(x)\log(\mu(x)/\nu(x))$ and
$\mathsf H(\mu)=-\sum_x\mu(x)\log\mu(x)$.
Convex order $X\preceq_{\mathrm{cx}}Y$ means that
$\mathbb E\Phi(X)\le\mathbb E\Phi(Y)$ for every finite convex
function $\Phi$, with infinite expectations on the right allowed.

\begin{theorem}[Positive matrix partitions with Gaussian and entropy bounds]
\label{SYN-thm:PSD-information}
There is an absolute constant $C$ with the following property.
Let $A_1,\ldots,A_n$ be real symmetric or complex Hermitian positive
semidefinite matrices,
\[
 \sum_iA_i=I_d,\qquad \tr A_i\le\theta\le1.
\]
For every $0<\varepsilon\le1$ there is a law on $N\in\{0,1\}^n$
which satisfies all of the following assertions:
\begin{align}
 \mathbb E N_i&=\tfrac12\quad(1\le i\le n),
 &\left\|\sum_iN_iA_i-\tfrac12I_d\right\|_{\mathrm{op}}
      &\le C\sqrt{\theta/\varepsilon}\quad\text{at every outcome},
 \label{SYN-eq:PSD-hard}\\
 N-\tfrac12\mathbf1&\preceq_{\mathrm{cx}}
        (1+\varepsilon)\sqrt{\pi/8}\,G_n,
 &D(\operatorname{law}(N)\Vert\operatorname{Bern}(1/2)^{\otimes n})
      &\le C d\sqrt\varepsilon.
 \label{SYN-eq:PSD-information}
\end{align}
Consequently at least
\begin{equation}\label{SYN-eq:PSD-count}
       2^n\exp(-C d\sqrt\varepsilon)
\end{equation}
distinct subsets satisfy the hard bound in \eqref{SYN-eq:PSD-hard}.
The law can be invariant under $N\mapsto\mathbf1-N$.
\end{theorem}
\begin{proof}
First take real symmetric matrices. We spell out how the dimension enters the reference theorem
\cite[Theorem~7.1]{Ercan}. Put $w_i=\tr A_i^2$ and, in any fixed
orthonormal basis, split $A_i=D_i+R_i$ into its diagonal and
zero-diagonal parts. Since $A_i^2\preceq\theta A_i$,
\[
 \sum_i A_i^2\preceq\theta I_d,\qquad
 \sum_iw_i\le\theta d,\qquad \max_iw_i\le\theta^2\le\theta.
\]
The diagonal conditional expectation gives
$\sum_iD_i^2\preceq\theta I_d$, and
$R_i^2\preceq2(A_i^2+D_i^2)$ gives
$\|\sum_iR_i^2\|\le4\theta$.

The reference theorem has positive parameters
$v_\varepsilon,q_\varepsilon'\asymp\varepsilon$ and an auxiliary
entropy charge $\delta_\varepsilon=O(\sqrt\varepsilon)$, uniformly
for $0<\varepsilon\le1/4$. With
$K_\varepsilon^2=\max\{16/v_\varepsilon,4/q_\varepsilon'\}$ and
$r=K_\varepsilon\sqrt\theta$, its variance and individual-energy
conditions hold. It yields a symmetric sign law with hard error
$r/2$, Gaussian coefficient scale $(1+\varepsilon)\sqrt{\pi/2}$,
and entropy charge bounded by
\[
 \delta_\varepsilon F_B(w)
 \le \frac{2\delta_\varepsilon}{B}\sum_iw_i,
 \qquad B=q_\varepsilon' r^2/4.
\]
Here $F_B$ is the squared-energy replica cost in the reference theorem;
only its displayed upper bound is needed. Since
$q_\varepsilon'K_\varepsilon^2\ge4$, this charge is at most
$2\delta_\varepsilon d$. Passing to $N=(\sigma+\mathbf1)/2$ proves
\eqref{SYN-eq:PSD-hard}--\eqref{SYN-eq:PSD-information}.
For $1/4<\varepsilon\le1$, use the construction at $\varepsilon=1/4$
and enlarge $C$ once. Gaussian convex order is monotone in its
covariance, and the entropy bound only increases.
Finally $\mathsf H(N)=n\log2-D(\operatorname{law}(N)\Vert
\operatorname{Bern}(1/2)^{\otimes n})\le\log|\operatorname{supp}N|$,
which proves \eqref{SYN-eq:PSD-count}.
For complex Hermitian matrices, realification preserves the operator
norm and doubles every squared Frobenius energy and the matrix order.
Apply the same general matrix reference theorem to the realification,
with its energy threshold doubled. Increasing the universal constant
absorbs these factors; the original signs, their Gaussian scale and
all means stay the same.
\end{proof}

For rank-one summands, \eqref{SYN-eq:PSD-hard} is a partition in the
Kadison--Singer/Weaver setting \cite{MSS}. The reference construction
adds the Gaussian comparison and a count whose entropy loss is
proportional to $d$, even when $n/d$ is arbitrarily large. All conclusions
in Theorem~\ref{SYN-thm:PSD-information} concern the same law.

The same reference yields a partial coloring with a trace budget for
the coordinates that remain unsaturated. This states the full consequence
of the trace calculation in \cite[Theorem~7.4]{Ercan}.

\begin{theorem}[Matrix partial coloring with an intrinsic trace budget]
\label{SYN-thm:trace-partial}
Let $A_1,\ldots,A_m$ be real symmetric or complex Hermitian $d\times d$ matrices and suppose
\[
 W=\sum_iA_i^2\preceq s^2I_d,\qquad s>0,\qquad
 \rho=\frac{\tr W}{s^2},\qquad
 I=\{i:\tr A_i^2\le s^2\}.
\]
For every $y\in[-1,1]^m$ and $0<\varepsilon\le1$, there is a law
on $X\in[-1,1]^m$ such that
\begin{align}
 \mathbb E X&=y,
 &X_i&=y_i\quad(i\notin I),
 &|X_i|&=1\quad(i\in I),\label{SYN-eq:trace-partial-support}\\
 \left\|\sum_i(X_i-y_i)A_i\right\|_{\mathrm{op}}
   &\le C\varepsilon^{-1/2}s,
 &X-y&\preceq_{\mathrm{cx}}
 N\!\left(0,\tfrac{2\pi}{3}(1+\varepsilon)^2P_I\right).
 \label{SYN-eq:trace-partial-law}
\end{align}
If $W\ne0$, then $|I|>m-\rho$. If $W=0$, every coordinate can be
saturated. Choosing $s^2=\|W\|_{\mathrm{op}}$ makes
$\rho=\tr W/\|W\|_{\mathrm{op}}$ the effective rank of the variance.
\end{theorem}
\begin{proof}
When $W\ne0$, positivity and the definition of $I$ give
$(m-|I|)s^2<\sum_i\tr A_i^2$ whenever $I$ is not all of $[m]$;
when $I=[m]$, the asserted strict inequality follows from $\rho>0$.
For any $J\subset I$, one has
$\sum_{i\in J}A_i^2\preceq s^2I$ and
$\max_{i\in J}\tr A_i^2\le s^2$. The diagonal and off-diagonal
calculation in the preceding proof gives
$\|\sum_{i\in J}R_i^2\|\le4s^2$.
The matrix reference theorem \cite[Theorem~7.1]{Ercan} therefore gives,
for every $J$, a symmetric sign law $\epsilon^J$ satisfying
\[
 \left\|\sum_{i\in J}\epsilon_i^JA_i\right\|_{\mathrm{op}}
      \le C\varepsilon^{-1/2}s/2,
 \qquad \epsilon^J\preceq_{\mathrm{cx}}
       (1+\varepsilon)\sqrt{\pi/2}\,G_J.
\]
Use $\min\{\varepsilon,1/4\}$ in that reference when needed, as in
Theorem~\ref{SYN-thm:PSD-information}.

For a dyadic starting point $z=(y+\mathbf1)/2$, successively correct
the coordinates in $I$ with odd numerator at denominator $2^k$ by
$2^{-k}\epsilon^J$, for decreasing $k$. Coordinates stay in $[0,1]$,
each increment has conditional mean zero, and the terminal coordinates
in $I$ belong to $\{0,1\}$. In sign coordinates the hard errors sum to
at most $C\varepsilon^{-1/2}s$, while the Gaussian covariance sums to
\[
 \frac\pi2(1+\varepsilon)^2\sum_{k\ge1}4^{1-k}P_I
       =\frac{2\pi}{3}(1+\varepsilon)^2P_I.
\]
At each step complete the Gaussian on missing coordinates of $I$ by
an independent Gaussian. Iterated conditional convex comparison then
gives \eqref{SYN-eq:trace-partial-law}. Approximate an arbitrary $y$
by dyadic points on $I$ and pass to a subsequence of laws on their
finite set of terminal sign vectors. The prescribed means, hard support
and all convex comparisons pass to the limit. If $W=0$, all matrices
vanish and independent mean-preserving rounding suffices. In the complex case apply the
reference theorem to the realification on each $J$. Its variance bound
is still $s^2$, and its individual squared Frobenius bound is $2s^2$;
a universal enlargement of the hard constant accommodates this change.
The set $I$ and its original trace budget are unchanged.
\end{proof}

Since $\rho\le d$, a fixed $\varepsilon$ and $m\ge2d$ give
more than $m/2$ saturated coordinates and error $Cs$. This is the
matrix partial-coloring conjecture of Sachdeva--Thudi--Zhao
\cite[Conjecture~21]{STZ}. Their Corollary~22 gives Eulerian spectral
sparsifiers with $O(n\delta^{-2}\log^2n(\log\log n)^2)$ edges as an
existence consequence. Its algorithmic formulation additionally
requires an implementation of the partial-coloring choice. The
September arbitrary-start theorem already has the Gaussian and
mean conclusions; the trace budget above records the stronger
parameter permitted by that proof.

\subsection{Matching matrix families throughout the parameter range}
\label{SYN-sec:sharpness}

\begin{lemma}[Orthogonal signed permutations]
\label{RSC-lem:Weyl}
For every power of two $b$, there are $b^2$ real orthogonal
$b\times b$ matrices $U_1,\ldots,U_{b^2}$ with
$\tr(U_j^{\mathsf T}U_l)=b\delta_{jl}$.
\end{lemma}
\begin{proof}
Index the standard basis by the group $G=(\mathbb Z/2\mathbb Z)^a$,
where $b=2^a$.  For $u,v\in G$, let
$U_{u,v}e_x=(-1)^{v\cdot x}e_{x+u}$.
Each is a signed permutation.  If the translations differ, the
product has zero diagonal; if the translations agree and the
characters differ, its trace is the sum of a nontrivial character,
which is zero.  The coincident pair has trace $b$.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{RSC-thm:cross}]
First suppose $m\ge2$.  If $n<4m$, take $b=1$ and $a=m-1$.
If $n\ge4m$, choose the largest power of two
$b\le n/(4m)$ and put $a=\lfloor m/b\rfloor-1$.
Then in both cases
\begin{equation}\label{RSC-eq:lower-budgets}
 (a+1)b\le m,\qquad n_0:=ab^2\le n,
 \qquad n_0\ge n/16,
 \qquad \frac{n}{8m}\le b\le\frac nm.
\end{equation}
For the first case, $m-1\ge m/2>n/8$ and $1\le n/m<4$.
For the second, $b>n/(8m)$ and $b\le m/4$, because $n\le m^2$.
Hence $a b\ge m-2b\ge m/2$, which proves the displayed estimates.

Use the matrices of Lemma~\ref{RSC-lem:Weyl}.  On $a+1$ blocks of
dimension $b$, define $A_{ij}$ to have $U_j$ in block $(0,i)$,
$U_j^{\mathsf T}$ in block $(i,0)$, and zero elsewhere, all divided
by $(2b)^{1/p}$.  There are $n_0$ matrices, each with $2b$
nonzero singular values equal to $(2b)^{-1/p}$, so its $S_p$ norm
is one.  Pad with zero matrices to obtain $n$ coefficients and
with zero rows and columns to obtain matrix size $m$.

For any signing, the sum is a symmetric block-star matrix
$\left(\begin{smallmatrix}0&W\\W^{\mathsf T}&0\end{smallmatrix}\right)$,
where $W$ has $b$ rows.  Its rank is at most $2b$, while
Frobenius orthogonality gives \[
 \left\|\sum_{i,j}\sigma_{ij}A_{ij}\right\|_F^2
 =2^{1-2/p}a b^{3-2/p}.
\]
For every $q\ge2$, comparison of the Euclidean and $\ell_q$ norms
of at most $2b$ singular values gives
\[
 \left\|\sum_{i,j}\sigma_{ij}A_{ij}\right\|_{S_q}
 \ge(2b)^{1/q-1/2}2^{1/2-1/p}\sqrt a\,b^{3/2-1/p}
 =2^{1/q-1/p}\sqrt{n_0}\,b^{-1/p+1/q}.
\]
Since $q\ge p$, the power $-1/p+1/q$ is nonpositive.
The bounds \eqref{RSC-eq:lower-budgets} therefore imply
\eqref{RSC-eq:cross-lower} with one universal constant.
The case $m=1$ forces $n=1$ and follows from $A_1=[1]$.
The same rank and Frobenius identities prove every target norm at
once; no choice of a lower example depends on $q$.
\end{proof}

\subsection{The additional input for the high-dimensional range}

The September simultaneous Schatten bound for arbitrary matrix
size has factor $1+\log(2m/n)$ when $m>n$.  The full
cross-Schatten conjecture requires
\[
 \left\|\sum_i\sigma_iA_i\right\|_{S_p}
 \le C\sqrt{n\min\{p,1+\log(m/n)\}}
 \max_i\|A_i\|_{S_p}
 \quad(m>n,\ p\ge2).
\]
The spectral reference above has total Fisher cost $O(n+m)$,
so it does not provide the required logarithmic dependence.
Section~\ref{RSH-sec:full} proves the displayed estimate by a
different analytic input: Sra's exponential Gaussian bound,
with its variance trace retained, followed by the positive
anticommutator transfer and shifted partial coloring.  The
common spectral body is retained by that construction as well.

\section{The full Dadush--Jiang--Reis conjecture and intrinsic rank}
\label{RSH-sec:full}

The low-dimensional construction above and a Gaussian estimate of
Sra give the complete cross-Schatten assertion.  Retaining the trace
of the normalized variance also distinguishes the two dimensions of
a rectangular matrix: the shorter side enters the logarithm, whereas
the longer side enters the cross-exponent gain.

For $t>0$ write $\log_+t=\max\{0,\log t\}$.  If
$A_i\in\mathbb R^{a\times b}$, put
$k=\min(a,b)$ and $M=\max(a,b)$, and let
$r=\dim\operatorname{span}\{A_i\}$ be the real coefficient rank.
The zero family is assigned discrepancy zero.

\begin{theorem}[Full cross-Schatten balancing with intrinsic rank]
\label{RSH-thm:full}
Let $A_1,\ldots,A_N$ be real or complex $a\times b$ matrices,
let $2\le p\le\infty$, and suppose $\|A_i\|_{S_p}\le1$.
For every $y\in[-1,1]^N$ there is one law on signs with
$\mathbb E\sigma=y$ such that every outcome satisfies
\begin{equation}\label{RSH-eq:full}
 \left\|\sum_{i=1}^N(\sigma_i-y_i)A_i\right\|_{S_q}
 \le C\sqrt{r\min\{p,\,1+\log_+(k/r),\,r\}}
       \min\{1,M/r\}^{\,1/p-1/q}
 \qquad(p\le q\le\infty).
\end{equation}
The constant is universal, including at $p=2,q=\infty$.
The rank is taken over the real scalars in the complex case.
The support can be reduced to at most $N+1$ points.

For real square matrices, replacing $r$ by any coefficient budget
$r\le n\le m^2$ gives
\begin{equation}\label{RSH-eq:DJR}
 C\sqrt{n\min\{p,1+\log_+(m/n)\}}
       \min\{1,m/n\}^{1/p-1/q}.
\end{equation}
Consequently this proves Dadush--Jiang--Reis Conjecture~1.9
throughout its stated range $m\ge\sqrt n$, while retaining all
target exponents on one prescribed-mean law.
\end{theorem}

The low-dimensional argument is the new head--tail construction
of Theorem~\ref{RSC-thm:cross}.  The logarithmic branch below uses
Sra's exponential Gaussian estimate
\cite[Theorem B.6]{SraDet2026}.  Its trace refinement is proved
explicitly here.  The factorization and shifted partial-coloring
arguments are those already established in
Lemmas~\ref{RRS-lem:factor} and~\ref{RRS-lem:partial}.

\subsection{An exponential Gaussian bound with variance trace}

\begin{lemma}[Trace refinement of Sra's Gaussian estimate]
\label{RSH-lem:trace-small-ball}
Let $X=\sum_{i=1}^n g_iU_i$ for real symmetric matrices $U_i$, with
independent standard Gaussian coefficients.  Set
$W=\sum_iU_i^2\preceq I$ and $s=\operatorname{tr}W$.
For $R\ge83/10$,
\begin{equation}\label{RSH-eq:trace-small-ball}
 -\log\mathbb P(\|X\|_{\mathrm{op}}\le R)
 \le s\left\{\frac{160}{R^2}e^{-5329R^2/40000}
              +\frac{507}{R^2}e^{-5329R^2/20000}\right\}.
\end{equation}
There is no restriction on the coefficient rank.  In particular,
if $s>0$ and $n\ge1$, then
\begin{equation}\label{RSH-eq:radius}
 \mathbb P\left(\|X\|_{\mathrm{op}}
       \le10\sqrt{1+\log_+(s/n)}\right)\ge e^{-n}.
\end{equation}
\end{lemma}

\begin{proof}
We retain the variance trace in the proof of
\cite[Appendix B.1 and B.5--B.7]{SraDet2026}.
The curvature estimate, the matrix-weighted Poincar\'e inequality
and the resolvent continuation in that proof are dimension-free.
Only the moment and spectral-tail estimates introduce the matrix
order.  The following computation gives their trace versions.

For every integer $j\ge1$, Gaussian integration by parts gives
\begin{equation}\label{RSH-eq:trace-moments}
 \mathbb E\operatorname{tr}X^{2j}
 \le(2j-1)!!\,\|W\|_{\mathrm{op}}^{j-1}
                \operatorname{tr}W
 \le(2j-1)!!\,s.
\end{equation}
Indeed, the integration-by-parts expansion is a sum, over
$0\le\ell\le2j-2$, of
$\mathbb E\sum_i\operatorname{tr}
(U_iX^\ell U_iX^{2j-2-\ell})$.
In an eigenbasis of $X$, weighted arithmetic--geometric mean and
the symmetry of $|(U_i)_{uv}|^2$ bound each summand in absolute
value by
$\mathbb E\operatorname{tr}(W|X|^{2j-2})$.
This is at most
$\|W\|_{\mathrm{op}}\mathbb E\operatorname{tr}|X|^{2j-2}$.
Induction starts with $\mathbb E\operatorname{tr}X^2=s$.

If Gaussian coefficient measure is tilted by an even convex
potential, every nonnegative even convex observable has smaller
expectation.  To verify the assertion, apply the Gaussian
correlation inequality to a convex symmetric sublevel set of the
observable and to each convex symmetric superlevel set of the
tilting density, then integrate the latter sets and the resulting
tail comparison.  Apply this to $\operatorname{tr}X^{2j}$.
Consequently, for $Y_t=tX/R$ under every even convex tilt used below,
\begin{equation}\label{RSH-eq:tilt-trace}
 \mathbb E_\mu\operatorname{tr}Y_t^2\le st^2/R^2,
 \qquad
 \mathbb E_\mu\operatorname{tr}\mathbf1_{\{|Y_t|>b\}}
 \le\tfrac32s\exp[-b^2R^2/(2t^2)]
 \quad(bR/t\ge4).
\end{equation}
For the second estimate, use \eqref{RSH-eq:trace-moments} and
Markov's inequality with the integer $j$ nearest to
$b^2R^2/(2t^2)$.  The elementary bound
$(2j-1)!!\le\sqrt2(2j/e)^j$ gives the factor
$\sqrt2e^{1/60}<3/2$ when $bR/t\ge4$.

Here are the remaining quantities in the argument, so the location
of every trace factor is explicit.  For $0<b<a<1$, put
$L=(1-a)^{-1}$, $w=a-b$, and
\[
 h_a(x)=\begin{cases}
 0,&x\le a,\\
 -\log((1-x)/(1-a))-L(x-a),&a<x<1,
 \end{cases}
 \qquad v_a(x)=h_a(x)+h_a(-x).
\]
For $\beta>0$, tilt by
$\beta L^2\operatorname{tr}Y_t^2/2+
(1+\beta^{-1})\operatorname{tr}v_a(Y_t)$ on
$\|Y_t\|_{\mathrm{op}}<1$, and let $Z_t$ be its Gaussian
normalizing integral.  The clipped-resolvent calculation
\cite[Lemma B.4]{SraDet2026} gives matrix-weighted curvature
$1-L^2t^2/R^2$.  Set
\[
 z_t=\frac{t^2}{R^2-L^2t^2},\qquad
 \ell(z)=\frac{2}{1+\sqrt{1-4z}},\qquad
 \delta_t=\ell(z_t)-1.
\]
The inverse-weight test gives
$I\preceq\mathbb E_\mu(I-Y_t)^{-1}\preceq\ell(z_t)I$.
For $F_t=\min\{I,(|Y_t|-bI)_+/w\}$ and
$Q_t=(I-Y_t^2)^{-1}$, the spectral divided-difference calculation
in \cite[equation (B.11)]{SraDet2026} gives
\[
 \mathbb E_\mu\sum_i\operatorname{tr}
 ((\partial_iF_t)(I-Y_t)^{-1}(\partial_iF_t))
 \le\frac{2t^2}{R^2(1-b)^2}
       \mathbb E_\mu\operatorname{tr}(F_tQ_tF_t)
 +\frac{2t^2}{R^2(1-a^2)w^2}
       \mathbb E_\mu\operatorname{tr}\mathbf1_{\{|Y_t|>b\}}.
\]
The weighted mean term is at most
$3\mathbb E_\mu\operatorname{tr}\mathbf1_{\{|Y_t|>b\}}
+(3/2)\delta_t\mathbb E_\mu\operatorname{tr}(F_tQ_tF_t)$.
Thus, writing $z=(R^2-L^2)^{-1}$ and $\delta=\ell(z)-1$, one obtains
\[
 \mathbb E_\mu\operatorname{tr}(F_tQ_tF_t)
 \le C_{a,b}(R)
       \mathbb E_\mu\operatorname{tr}\mathbf1_{\{|Y_t|>b\}},
 \qquad
 C_{a,b}(R)=
 \frac{3+2z/((1-a^2)w^2)}
      {1-3\delta/2-2z/(1-b)^2},
\]
provided the denominator is positive.  These estimates contain no
matrix-order factor.  Since
$xv_a'(x)\le2(1-x^2)^{-1}\mathbf1_{\{|x|>a\}}$,
\eqref{RSH-eq:tilt-trace} yields
\[
 -\frac{d}{dt}\log Z_t
 \le s\left\{\frac{\beta L^2t}{R^2}
 +\frac{3(1+\beta^{-1})C_{a,b}(R)}{t}
       e^{-b^2R^2/(2t^2)}\right\}.
\]
Integration and
$\int_0^1e^{-c/t^2}\,dt/t\le e^{-c}/(2c)$ show
\[
 -\log Z_1\le s[\beta A_R+(1+\beta^{-1})B_R],
 \quad A_R=\frac{L^2}{2R^2},\quad
 B_R=\frac{3C_{a,b}(R)}{b^2R^2}e^{-b^2R^2/2}.
\]
Optimizing at $\beta=\sqrt{B_R/A_R}$ gives
$s(2\sqrt{A_RB_R}+B_R)$.  Since the tilt is nonnegative,
$Z_1\le\mathbb P(\|X\|_{\mathrm{op}}\le R)$.
With $a=4/5$, $b=73/100$ and $R\ge83/10$,
$C_{a,b}(R)\le90$ gives \eqref{RSH-eq:trace-small-ball}.  The smoothing and boundary limits
of \cite[Appendix B.7]{SraDet2026} apply unchanged: the barrier
power exceeds one, and the resolvents have first-order poles.

For $R\ge10$ the braces in \eqref{RSH-eq:trace-small-ball} are
at most $e^{-R^2/10}$.  Indeed, they are at most
$667R^{-2}e^{-5329R^2/40000}$, and
$667/100<e^3$ while
$(5329/40000-1/10)100>3$.
For $R=10\sqrt{1+\log_+(s/n)}$, therefore,
$s e^{-R^2/10}\le e^{-10}n\le n$.
This proves \eqref{RSH-eq:radius}.  The case $s=0$ is deterministic.
\end{proof}

\subsection{Rectangular normalization and Gaussian Schatten bodies}

\begin{lemma}[Rectangular variance trace]
\label{RSH-lem:rectangular-factor}
The positive anticommutator factorization of the symmetric
dilations
\[
 D(A_i)=\begin{pmatrix}0&A_i\\A_i^{\mathsf T}&0\end{pmatrix}
\]
can be chosen with $H$ block diagonal and all normalized matrices
$U_i$ block off-diagonal.  In particular,
\begin{equation}\label{RSH-eq:rectangular-trace}
 \sum_iU_i^2\preceq I,
 \qquad \operatorname{tr}\sum_iU_i^2\le2k.
\end{equation}
For a direct sum of rectangular blocks the upper bound is
$2\sum_j\min(a_j,b_j)$.
\end{lemma}
\begin{proof}
Let $J=\operatorname{diag}(I_a,-I_b)$.  In the variational
factorization, replacing a primal maximizer by
$(U_i-JU_iJ)/2$ preserves its objective and feasibility.
Feasibility follows either from convexity of the row-contraction
constraint or from the operator-convexity of the square.
The resulting maximizer is odd under $J$.
Take a positive KKT multiplier and average it with its conjugate
under $J$.  Stationarity and complementarity persist, since
$JD(A_i)J=-D(A_i)$ and $JU_iJ=-U_i$.
The factorization proof still gives $H\preceq V$.
Writing $U_i=\left(\begin{smallmatrix}0&R_i\\R_i^{\mathsf T}&0
\end{smallmatrix}\right)$, the two diagonal blocks of
$\sum_iU_i^2$ are contractions with the same trace.  That trace
is at most $k$, proving \eqref{RSH-eq:rectangular-trace}.
For several blocks first pinch to the prescribed block algebra;
the same convexity argument preserves the optimum, and the parity
argument applies in each block.
\end{proof}

\begin{lemma}[Gaussian Schatten small balls]
\label{RSH-lem:Schatten-small-ball}
For real $a\times b$ matrices $A_1,\ldots,A_h$, a fixed
$2\le p\le\infty$, and $M_p=\max_i\|A_i\|_{S_p}$,
\begin{equation}\label{RSH-eq:Schatten-small-ball}
 \mathbb P\left(
   \left\|\sum_i g_iA_i\right\|_{S_p}
   \le C\sqrt{h\min\{p,1+\log_+(k/h)\}}\,M_p
              \right)\ge e^{-C h}.
\end{equation}
The same estimate holds for finite direct sums of rectangular
matrix spaces, with every positive weighted Schatten norm and
$k=\sum_j\min(a_j,b_j)$.  The constants are independent of the
weights and aspect ratios.
\end{lemma}
\begin{proof}
Use Lemma~\ref{RSH-lem:rectangular-factor}.  On the event
\eqref{RSH-eq:radius}, the anticommutator ideal estimate and
$H\preceq V$ give
\[
 \left\|\sum_i g_iA_i\right\|_{S_p}
 \le C\sqrt{1+\log_+(k/h)}\,\sqrt h\,M_p.
\]
The square-function estimate used here is
$\|\sum_iA_i^*A_i\|_{S_{p/2}}\le\sum_i\|A_i\|_{S_p}^2$,
and similarly on the other side.  Factors introduced by symmetric
dilation cancel between the two sides.
For $2\le p<\infty$, Ball--Carlen--Lieb smoothness
\cite[Theorem~1]{BCL} gives
\[
 \frac{\|B+C\|_{S_p}^2+\|B-C\|_{S_p}^2}{2}
 \le\|B\|_{S_p}^2+(p-1)\|C\|_{S_p}^2.
\]
Condition on the independent magnitudes $|g_i|$, iterate this
inequality over their independent signs, and then integrate the
magnitudes.  It follows that
\[
 \mathbb E\left\|\sum_i g_iA_i\right\|_{S_p}^2
 \le(p-1)\sum_i\|A_i\|_{S_p}^2\le phM_p^2.
\]
Markov gives probability at least $1/2$ at radius
$\sqrt{2ph}\,M_p$.
Both events are symmetric and convex in the Gaussian coefficients,
so their intersection has probability at least $e^{-h}/2$
by the Gaussian correlation inequality.  On this intersection
both radius estimates hold, proving \eqref{RSH-eq:Schatten-small-ball}.
For a weighted direct sum, apply the same factorization blockwise;
the $p$th powers sum with their prescribed positive weights.
The trace bound and the smoothness inequality have the same
constants for this tracial norm: scaling each block by the
positive weight to the power $1/p$ identifies it with a
block-diagonal Schatten norm.
\end{proof}

\subsection{High-dimensional rounding on one law}

Fix $p\ge2$ and a coefficient budget $n$.  At an active set
$S$ of size $h\ge4$, let $U_i^S$ be the rectangular normalized
coefficients and put $L_h=1+\log_+(k/h)$.
Use the Gaussian body
\begin{align*}
 K_S={}&\left\{x:\left\|\sum_{i\in S}x_iU_i^S\right\|_{\mathrm{op}}
                     \le C\sqrt{L_h}\right\}\\
 &\cap\left\{x:\left\|\sum_{i\in S}x_iA_i\right\|_{S_p}
                     \le C\sqrt{ph}\,M_p\right\},
\end{align*}
omitting the second set when $p=\infty$.
Its Gaussian measure is at least $e^{-2h}$, by the proof of
Lemma~\ref{RSH-lem:Schatten-small-ball}.

Given an initial point $y$ and a separating functional $w$, apply
Lemma~\ref{RRS-lem:partial} to $K_S$ and
$F_S=\{x:\langle w_S,x\rangle=0\}$.
For $h\ge4$, this subspace has dimension at least $3h/4$.
Use the fixed dimension parameters $(\beta,\gamma)=(3/4,1/4)$;
at least half of the active coordinates freeze.
Every resulting increment satisfies both
\[
 \left\|\sum_{i\in S}x_iA_i\right\|_{S_p}
 \le C\sqrt{hL_h}\,M_p,
 \qquad
 \left\|\sum_{i\in S}x_iA_i\right\|_{S_p}
 \le C\sqrt{ph}\,M_p.
\]
When fewer than four coordinates remain, choose a cube vertex
that increases the separating functional.  Its contribution is
at most $6M_p$.

The active sizes halve.  For a size in
$(2^{-j-1}n,2^{-j}n]$,
\[
 \sqrt h\le\sqrt n\,2^{-j/2},\qquad
 L_h\le L_n+(j+1)\log2\le C L_n(j+2).
\]
Therefore the sum of the logarithmic increments is at most
$C\sqrt{nL_n}\,M_p$, and the sum of the other increments is
at most $C\sqrt{np}\,M_p$.  Both bounds hold for the same
constructed signing.  The geometric series
$\sum_{j\ge0}2^{-j/2}\sqrt{j+2}$ is universal.
Since the construction increases every prescribed separating
functional, separation puts $y$ in the convex hull of its good
signings.  This gives one prescribed-mean law with
\begin{equation}\label{RSH-eq:highdim-law}
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{S_q}
 \le C\sqrt{n\min\{p,1+\log_+(k/n)\}}\,M_p
 \qquad(q\ge p),
\end{equation}
using $\|\cdot\|_{S_q}\le\|\cdot\|_{S_p}$.

All operator-body increments also retain their square-function
weak-majorization bounds.  Thus the preceding construction has,
on the same law, the common spectral-body bound
\begin{equation}\label{RSH-eq:common-body}
 \sum_i(\sigma_i-y_i)A_i
 \in C\sqrt{n[1+\log_+(k/n)]}\,\mathcal K_A,
\end{equation}
where \eqref{RSC-eq:spectral-body} now has $k$ singular values.
For symmetric matrices its orientation-dependent refinement
$\mathcal G_A$ is retained as well.
Indeed, the active square function divided by $\sqrt h$ uses
the uniform probability weights on that subfamily; its associated
body is contained in the body of the full family.
The geometric sum and convexity finish the assertion.

\subsection{The rectangular low-dimensional range}

Suppose $n\ge M$ and $n\le ab$.  Write $u=n/M\ge1$ and split
each $A_i=B_i+C_i$ after its largest $\lfloor u\rfloor$ singular
values.  Then
\[
 \|B_i\|_F\le u^{1/2-1/p},\qquad
 \|C_i\|_{\mathrm{op}}\le u^{-1/p}.
\]
The head-density proof of Lemma~\ref{RSC-lem:head} works on
$\mathbb R^{a\times b}$ with $\sqrt M$ replacing $\sqrt m$:
the variance of the dilated matrix-unit family is
$\operatorname{diag}(bI_a,aI_b)\preceq MI$.
It gives a reference with directional energies bounded universally
and head operator radius
$C\sqrt M\,u^{1/2-1/p}=C\sqrt n\,u^{-1/p}$.

For the tail take dilated coefficients
$D(C_i)/(C\sqrt n\,u^{-1/p})$.
Their variance is bounded by a sufficiently small multiple of the
identity.  The directional Fisher estimate has the extra diagonal
term at most $Ck/n\le C$, since
$\|C_i\|_F^2\le k u^{-2/p}$.
The common full-matrix reference of
Lemma~\ref{RSC-lem:spectral-reference} has directional energies
$C(n+a+b)$ before scaling, hence a $C\sqrt n\,\mathcal K_A$
support bound after scaling because $a+b\le2M\le2n$.

The product of these three references, followed by
Lemma~\ref{RSC-lem:product}, gives one law with
\[
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{S_p}\le C\sqrt n,
 \qquad
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{\mathrm{op}}
       \le C\sqrt n\,(M/n)^{1/p}.
\]
The hereditary and dyadic-mean argument is the one in
Theorem~\ref{RSC-thm:cross}, with these unchanged budgets.
Interpolation gives every $q\ge p$ on that same law.
If $n$ is larger than $ab$, redundant coefficients are removed
by kernel floating before this construction is applied.

\begin{proof}[Proof of Theorem~\ref{RSH-thm:full}]
First take the real case.  Kernel floating as in
Corollary~\ref{RSC-cor:intrinsic} leaves at most $r$ fractional
coordinates while preserving the matrix image and the
coefficient mean in expectation.  Condition on the resulting
point and use budget $n=r$, padding by zeros if necessary.
For $r\ge M$, the rectangular low-dimensional construction applies,
and $1+\log_+(k/r)=1$.  For $r<M$, use
\eqref{RSH-eq:highdim-law}; the cross-exponent factor is one.
If $r$ is the smallest of $p,1+\log_+(k/r),r$, independently
round the remaining at most $r$ coordinates.  The triangle
inequality gives discrepancy at most $2r$ in every $S_q$, $q\ge p$.
This case has $r<M$, except for the trivial scalar endpoint.
The common body is also retained, since each $A_i\in\mathcal K_A$
and $r\le\sqrt{r[1+\log_+(k/r)]}$ in this case.
Averaging the conditional laws preserves the original mean.
Carath\'eodory gives support at most $N+1$.

For complex matrices, realification doubles both side dimensions
and duplicates every singular value.  Apply the real result to
the realification, whose real coefficient rank is the same $r$.
The factor $2^{1/p}$ in the input norms and $2^{1/q}$ in the
output norms, the replacement of $k,M$ by $2k,2M$, and the
comparability of their logarithms are absorbed in one universal
constant.  This proves \eqref{RSH-eq:full}.
Finally $1+\log_+(m/n)$ and $\max\{1,\log(m/n)\}$ are within
an absolute factor, proving the asserted form of the conjecture.
\end{proof}

\begin{corollary}[Square-root logarithms for the constrained laws]
\label{RSH-cor:matroid-log}
The simultaneous bound in Theorem~\ref{thm:tangent} can be
strengthened to
\[
 \left\|\sum_i(\sigma_i-y_i)A_i\right\|_{S_s}
 \le C n^{a(s)}\sqrt{\mathcal L_n(d)}
                  \max_i\|A_i\|_{S_s}
 \qquad(1\le s\le\infty).
\]
For a binary polytope with edge supports at most $L$, the
corresponding bound of Theorem~\ref{GB-thm:matrix-polytope} is
$C_Lm^{a(s)}\sqrt{\mathcal L_m(D)}\max_i\|A_i\|_{S_s}$.
These are simultaneous bounds for the whole Schatten scale.

In the notation of Theorem~\ref{SBRO-thm:main}, set
\[
 \widehat R_a(m,\kappa,D)
   =\sum_{j\ge1}2^{-j}h_j^a\sqrt{\mathcal L_{h_j}(D)}.
\]
Its prescribed-mean matroid law, with all the additional spectral
objectives there, can satisfy
\begin{equation}\label{RSH-eq:matroid-upgrade}
 \|T(X-x)\|_{S_s}
 \le\Delta_s\min\{\kappa,
       C\widehat R_{a(s)}(m,\kappa,d_{\mathcal H})\}
 \qquad(1\le s\le\infty).
\end{equation}
In particular, for $s\ge2$ the upper bound is
$C\sqrt{\kappa\mathcal L_\kappa(d_{\mathcal H})}\Delta_s$.
The nearest-cell conclusion for integral submodular base polyhedra
retains this improvement.
\end{corollary}
\begin{proof}
Replace the normalized Gaussian operator body in the proofs of
Theorem~\ref{thm:tangent} and Lemma~\ref{GB-lem:matrix-bodies}
by \eqref{RSH-eq:radius}.  The anticommutator transfer controls
every Schatten norm on the same event, with increment
$Ch^{a(s)}\sqrt{\mathcal L_h(D)}\max_i\|A_i\|_{S_s}$.
The Gaussian lower exponent remains universal.  All intersections
with the extra operator bodies, feasible tangent spaces and
separating functionals therefore remain available.  Summing
increments uses
\[
 \sum_{j\ge0}2^{-ja}\sqrt{\mathcal L_n(D)+(j+2)\log2}
 \le C\sqrt{\mathcal L_n(D)}\qquad(1/2\le a\le1).
\]
This proves the cube-slice and binary-polytope assertions.
The adjacent-cell matroid construction now has, at its $j$th
dyadic scale, the same bound with budget $h_j$; its sum is
precisely \eqref{RSH-eq:matroid-upgrade}.
For $a=1/2$, this is the operator series already estimated in
Corollary~\ref{SBRO-cor:orders}, so its value is at most
$C\sqrt{\kappa\mathcal L_\kappa(D)}$.
The deterministic diameter bound and every added spectral body
are unaffected.  Translation to an adjacent integral cell gives
the final assertion.
\end{proof}

\subsection{Sharpness and the two rectangular dimensions}

The dense rectangular regime has matching lower bounds for every
target exponent.  Let $M\le n\le Mk$.  Choose a power of two
$b_0\le k$ comparable to $n/M$, and an integer
$a_0\le M/b_0$ such that $n_0=a_0b_0^2\le n$ and
$n_0\ge c n$.  These choices can be made by taking the largest
power of two at most $n/(2M)$ when $n\ge2M$, and $b_0=1$
otherwise, then $a_0=\lfloor M/b_0\rfloor$; reducing $a_0$
if needed preserves the universal comparisons.

Place the $b_0^2$ real orthogonal Weyl matrices from
Lemma~\ref{RSC-lem:Weyl} into each of $a_0$ separate row blocks
with the same $b_0$ columns.  Multiply each coefficient by
$b_0^{-1/p}$ and pad by zero rows, columns and coefficients.
Every nonzero input has $S_p$ norm one. Every signing sum has rank at
most $b_0$ and Frobenius norm $\sqrt{a_0}\,b_0^{3/2-1/p}$, by the orthogonality of the Weyl
basis and the separation of row blocks.  Hence for all $q\ge p$,
\[
 \left\|\sum_i\sigma_iA_i\right\|_{S_q}
 \ge b_0^{1/q-1/2}\sqrt{a_0}\,b_0^{3/2-1/p}
 =\sqrt{n_0}\,b_0^{1/q-1/p}
 \ge c\sqrt n\,(M/n)^{1/p-1/q}.
\]
The same family proves every lower bound in this range.

For $n\le M$, $n$ orthogonal rank-one columns have every
Schatten norm equal to $\sqrt n$ at every signing.  This explains
why the longer side cannot be replaced by the shorter side in
the power factor.  The logarithmic and $p$ dependence in the
high-dimensional same-exponent problem is already forced by
diagonal embeddings of the corresponding sharp vector examples.
Theorem~\ref{NEW-thm:sharp} gives the corresponding lower
examples for every $q>p$ and proves the matching improvement
of the upper bound.

\section{One physical reference for every original coefficient}
\label{MP-sec:references}

The number of coefficients and the dimension of their span enter
different parts of the theorem. The hard matrix error should depend
on the span dimension. The Gaussian comparison should retain every
coefficient. We achieve both by constructing the density on the
matrix span before rounding, while keeping all original directions
in the Fisher minimax.

\subsection{A Gaussian estimate gives a supported Fisher reference}

\begin{lemma}[Gaussian small balls and Dirichlet energy]
\label{MP-lem:bridge}
Let $U_1,\ldots,U_d$ be linearly independent rectangular matrices
over the real coefficient field, with both variance sums at most
the identity. Put
\[
 \Omega_R=\{z\in\R^d:\|\sum_jz_jU_j\|_{\op}<R\}.
\]
If, for every $s\ge1$,
\begin{equation}\label{MP-eq:dilation-cost}
 -\log\gamma_d(s\Omega_R)\le h e^{-c(s^2-1)},\qquad c>\log2,
\end{equation}
then an even density $p$ exists with
\[
 \supp p\subset C\overline\Omega_R,\qquad
 \sqrt p\in H^1_0(C\Omega_R),\qquad \tr J(p)\le C_c(d+h).
\]
In particular, with $k$ the shorter matrix side and $R\ge R_0$,
\begin{equation}\label{MP-eq:bridge-trace}
 \tr J(p)\le C(d+k e^{-c_0R^2}).
\end{equation}
For finite block sums, $k$ is the sum of the shorter sides.
\end{lemma}
\begin{proof}
The Brownian bridge on $[0,1]$ with endpoints zero has Haar-integral
expansion
\[
 B_t=\sum_{j\ge0}2^{-(j+2)/2}
          \sum_{l<2^j}G_{jl}\psi_{jl}(t),
\]
where the $G_{jl}$ are independent standard $d$-dimensional Gaussians
and the tents $\psi_{jl}$ have height one and disjoint interiors at
each level. Require $G_{jl}\in\sqrt{j+1}\,\Omega_R$. The total
logarithmic probability cost is at most
$h\sum_{j\ge0}2^je^{-cj}=C_ch$.
At each time the gauge of the bridge is at most
$\sum_{j\ge0}2^{-(j+2)/2}\sqrt{j+1}<\infty$.
Thus the bridge stays in a fixed open dilation $D=C\Omega_R$
with probability at least $e^{-C_ch}$.

For the killed heat kernel, with generator $\Delta/2$,
\[
 (2\pi)^{-d/2}e^{-C_ch}
 \le p_D(1,0,0)
 \le e^{-\lambda_1(D)/4}p_D(1/2,0,0)
 \le e^{-\lambda_1(D)/4}\pi^{-d/2}.
\]
Hence $\lambda_1(D)\le C_c(d+h)$. The positive first Dirichlet
eigenfunction is even by simplicity and symmetry. Its normalized
square has Fisher trace $4\lambda_1(D)$, proving the assertion.
Linear independence makes $D$ bounded. The series and its infinite
probability product follow by uniform convergence of the bridge and
summability of their logarithmic costs.

For \eqref{MP-eq:bridge-trace}, apply
Lemma~\ref{RSH-lem:trace-small-ball} to Hermitian dilation and,
over $\mathbb C$, realification. It gives
\[
 -\log\PP\{\|\sum_jg_jU_j\|_{\op}\le sR\}
 \le4k e^{-s^2R^2/10}\qquad(s\ge1,\ R\ge10).
\]
The same bridge calculation has cost
$4k e^{-R^2/10}/(1-2e^{-R^2/10})$. Increasing the fixed threshold
$R_0$ proves \eqref{MP-eq:bridge-trace}.
\end{proof}

\begin{theorem}[Fisher reference in the multiplier body]
\label{MP-thm:reference}
Let $d=\dim_{\R}V>0$ and $L=1+\log_+(k/d)$. There is an even
probability density $f$ on $V$ such that
\begin{equation}\label{MP-eq:reference}
 \supp f\subset C\sqrt{dL}\,\mathcal J_A,\qquad
 \max_i\mathcal E_{A_i}(f)\le C.
\end{equation}
The same construction applies to every subfamily inside the
unchanged body $\mathcal J_A$.
\end{theorem}
\begin{proof}
Fix positive weights $\lambda_i$ and an orthonormal basis $e_j$ of
$V$. Put $B_j=M_\lambda^{1/2}e_j$, where
$M_\lambda=\sum_i\lambda_i A_i\otimes A_i$.
Proposition~\ref{MP-prop:polar} identifies the complete multiplier
family of $(B_j)$ with that of $(\sqrt{\lambda_i}A_i)$.
Choose a factorization $B_j=H_LU_j+U_jH_R$.
The $U_j$ are linearly independent, since a relation among them
would give the same relation among the $B_j$.

Apply Lemma~\ref{MP-lem:bridge} at $R=C\sqrt L$. It gives a
coefficient density $p_\lambda$ with Fisher trace at most $Cd$
and support $\|\sum_jz_jU_j\|_{\op}\le C\sqrt L$.
Push it through $z\mapsto\sum_jz_jB_j$. Every image belongs to
$C\sqrt L(K_H\cap V)\subset C\sqrt L\mathcal J_A$, and
\begin{equation}\label{MP-eq:weighted-energy}
 \sum_i\lambda_i\mathcal E_{A_i}(f_\lambda)
       =\tfrac14\tr J(p_\lambda)\le Cd.
\end{equation}
All candidates live in one bounded convex body in the same
physical space. Directional Fisher energy is convex and lower
semicontinuous in the density. Minimax over the probability simplex
therefore gives a common density with largest directional energy
at most $Cd$. Boundary weights follow by replacing $\lambda$ with
$(1-\eta)\lambda+\eta\mathbf1/N$ and sending $\eta$ to zero.

For attainment, the square roots of a minimizing sequence have
bounded derivatives in the spanning directions $A_i$ and support
in one bounded set. Rellich compactness gives strong $L^2$
convergence to a square root of mass one. Lower semicontinuity
preserves each energy bound and the support condition. Dilation
by $\sqrt d$ gives \eqref{MP-eq:reference}.
Subfamilies have smaller rank and their multiplier bodies lie in
$\mathcal J_A$; $t[1+\log_+(k/t)]$ increases with $t$.
\end{proof}

\subsection{The dense operator reference retains the original span rank}

\begin{lemma}[Convolution after a weighted head--tail split]
\label{MP-lem:dense-reference}
Suppose $\|A_i\|_{S_p}\le1$, $2\le p\le\infty$, and
$d\ge M=\max(a,b)$. On the full real Hilbert space of $a\times b$
matrices there is an even density with
\[
 \supp f_{\op}\subset C\sqrt d(M/d)^{1/p}B_{\op},\qquad
 \max_i\mathcal E_{A_i}(f_{\op})\le C.
\]
There is no restriction on the coefficient count.
\end{lemma}
\begin{proof}
Write $u=d/M$, $\alpha=u^{-1/p}$ and $F=\sqrt u\alpha$.
The head reference of Lemma~\ref{RSC-lem:head} has a rectangular
form $g_F$ with
\[
 \supp g_F\subset C\sqrt M F B_{\op},\qquad J(g_F)\preceq CF^{-2}I.
\]
For clarity, this also follows from Lemma~\ref{MP-lem:bridge}:
use the real matrix-unit basis divided by $\sqrt M$, or the complex
real orthonormal basis divided by $\sqrt{2M}$. Both variance sums
are at most one. The coefficient Fisher trace is at most a constant
times the full real matrix dimension. Row and column signs and
permutations make the ground-state Fisher matrix scalar; complex
phase rotations equate its real and imaginary entries. The
unscaled physical coordinates therefore have Fisher matrix at
most $CI$ and support in $C\sqrt M B_{\op}$. Dilation gives $g_F$.

Split each $A_i=B_i+C_i$ after its first
$\min\{\lfloor u\rfloor,k\}$ singular terms. Then
$\|B_i\|_F\le F$ and $\|C_i\|_{\op}\le\alpha$.
For positive $\lambda$, let $Q:\R^d\to\R^N$ be an isometry onto
the orthogonal complement of $\ker(A\operatorname{diag}\sqrt\lambda)$,
and put
\[
 T=A\operatorname{diag}(\sqrt\lambda)Q,\qquad
 \widehat B=B\operatorname{diag}(\sqrt\lambda)Q,\qquad
 \widehat C=C\operatorname{diag}(\sqrt\lambda)Q.
\]
The maps $B'=\widehat BT^{-1}$ and $C'=\widehat CT^{-1}$ on $V$
satisfy $B'+C'=I_V$ and
\[
 \sum_i\lambda_i(T^{-1}A_i)\otimes(T^{-1}A_i)=I_d.
\]
Moreover $QQ^*\preceq I$ gives
\[
 \sum_j\|\widehat B_j\|_F^2\le F^2,\qquad
 \sum_j\widehat C_j\widehat C_j^*\preceq\alpha^2I,
 \quad \sum_j\widehat C_j^*\widehat C_j\preceq\alpha^2I.
\]
The last two comparisons follow by sandwiching
$(I-QQ^*)\otimes I$ between the weighted coefficient row and its
adjoint. In particular,
$\sum_i\lambda_i\mathcal E_{B'A_i}(g_F)\le C$.

Rotate the nonzero tail columns to their real rank $t\le d$ and
apply Lemma~\ref{MP-lem:bridge} to $\widehat C/\alpha$ at a fixed
radius. Since $k\le M\le d$, its Fisher trace is at most $Cd$.
After dilation by $\sqrt d$ and pushforward, the resulting even
measure $h_\lambda$ on $\operatorname{range}\widehat C$ satisfies
\[
 \supp h_\lambda\subset C\sqrt d\alpha B_{\op},\qquad
 \sum_i\lambda_i\mathcal E_{C'A_i}(h_\lambda)\le C.
\]
For $t=0$, take the point mass at zero.

Let $f_\lambda=g_F*h_\lambda$. Its support lies in the fixed
ball $C\sqrt d\alpha B_{\op}$. The score of a sum in a direction
$b+c$ is the conditional expectation of the two independent scores
in directions $b,c$. Their means are zero, so Jensen gives
\[
 \mathcal E_{b+c}(f_\lambda)
 \le\mathcal E_b(g_F)+\mathcal E_c(h_\lambda).
\]
With $b=B'A_i$, $c=C'A_i$, the weighted energy is at most $C$ in
the original directions $A_i$. Using the head score alone also
gives $J(f_\lambda)\preceq J(g_F)$. Thus these densities lie in
one convex compact class with bounded full-space Fisher matrix.
The minimax and Rellich argument of
Theorem~\ref{MP-thm:reference} produces the claimed common density.
\end{proof}

\begin{lemma}[Finite exponents and the rank cap]
\label{MP-lem:other-references}
If $\|A_i\|_{S_p}\le1$ and $2\le p<\infty$, an even common
reference satisfies
\[
 \supp f_p\subset C\sqrt{pd}\,B_{S_p}\cap V,\qquad
 \max_i\mathcal E_{A_i}(f_p)\le C.
\]
For every finite family in a real normed space, with span dimension
$d$ and $K_0=\conv\{\pm A_i\}$, another reference satisfies
\[
 \supp f_0\subset(\pi d/2)K_0,\qquad
 \max_i\mathcal E_{A_i}(f_0)\le1.
\]
\end{lemma}
\begin{proof}
For a positive weight vector use $B=M_\lambda^{1/2}$ as above.
Ball--Carlen--Lieb smoothness~\cite{BCL}, conditioned on Gaussian
magnitudes and iterated over their signs, gives
\[
 \E\|BG_d\|_{S_p}^2\le(p-1)\sum_i\lambda_i\|A_i\|_{S_p}^2\le p-1.
\]
Writing $Bz=\sum_i\sqrt{\lambda_i}(O^*z)_iA_i$, $OO^*=I_d$,
shows $\|Bz\|_{S_p}\le|z|$ by Cauchy--Schwarz. Gaussian
concentration on $\Omega=\{z:\|Bz\|_{S_p}<4\sqrt{p-1}\}$ gives
$-\log\gamma_d(s\Omega)\le2e^{-9(p-1)s^2/2}$ for $s\ge1$.
The bridge proof has bounded probability cost and Dirichlet
energy at most $Cd$. Pushforward places every weighted candidate
inside the same $C\sqrt p B_{S_p}\cap V$; minimax and dilation
by $\sqrt d$ give $f_p$.

The same coefficient calculation gives $BB_2^d\subset K_0$.
On $[-1/\sqrt d,1/\sqrt d]^d$ take the normalized square of
$\prod_j\cos(\pi\sqrt d\,z_j/2)$. Its Dirichlet energy is
$\pi^2d^2/4$. Pushforward, minimax on $K_0$, and dilation by
$\pi d/2$ give the second assertion.
\end{proof}

\subsection{Full cross-Schatten control, Gaussian order and entropy}

\begin{theorem}[The full profile on all original signs]
\label{MP-thm:full-law}
Let $A_1,\ldots,A_N\in\mathbb F^{a\times b}$,
$\mathbb F\in\{\R,\mathbb C\}$, have real span rank $d>0$ and
$\|A_i\|_{S_p}\le1$, for fixed $2\le p\le\infty$.
Put $k=\min(a,b)$, $M=\max(a,b)$ and $L=1+\log_+(k/d)$.
For every $0<\varepsilon\le1$ there is one symmetric signing law
such that, at every outcome,
\begin{align}
 \|A\sigma\|_{S_q}
 &\le C\varepsilon^{-1/2}\sqrt{d\min\{p,L,d\}}
       \min\{1,M/d\}^{1/p-1/q}\quad(q\ge p),\label{MP-eq:full-profile}\\
 A\sigma&\in C\varepsilon^{-1/2}\sqrt{dL}\,\mathcal J_A.
 \label{MP-eq:full-body}
\end{align}
The same law satisfies
\begin{align}
 \sigma&\preceq_{\mathrm{cx}}(1+\varepsilon)\sqrt{\pi/2}\,G_N,
 \label{MP-eq:full-Gaussian}\\
 D(\mu\Vert U_N)&\le N\sqrt{\pi/3}\sqrt{\varepsilon/(1+\varepsilon)}.
 \label{MP-eq:full-entropy}
\end{align}
There is a joint coupling to independent physical references and
the coefficient Gaussian, in which every physical block has
conditional mean $A\sigma$ and the coefficient block has conditional
mean $\sigma$. Every norm and every linear quotient of $V$ may
therefore be chosen after the law.
For $d=0$, independent uniform signs satisfy the conclusions.
\end{theorem}
\begin{proof}
Take independent copies of the multiplier reference, the finite-$p$
reference when $p<\infty$, the absolute-convex-hull reference and,
when $d\ge M$, the dense operator reference. In each block the
observation is the same original $A_i$. Their stacked directional
energy is the sum of at most four universal bounds. The
weight-dependent split in Lemma~\ref{MP-lem:dense-reference} has
already been removed by minimax.

Apply the height argument in the proof of
Theorem~\ref{RSC-thm:Gaussian-entropy} to this product: with
$\delta=\varepsilon/4$, choose
$q_\delta\propto e^{-t^2/(2v_\delta)}\mathbf1_{(-3,3)}$
such that $\E|T|=1+\delta$. The parameter $v_\delta$ stays in a
bounded interval, and the September height theorem gives
$H_f(A_i;q_\delta)\ge1+\delta-K_\delta J_{A_i}(f)$,
$K_\delta=v_\delta(1+\delta)/2$.
A common dilation by $C\varepsilon^{-1/2}$ makes all heights
larger than one. The affine rounding theorem then gives the same
sign in every block. Tensorizing
$q_\delta\preceq_{\mathrm{cx}}(1+\delta)\sqrt{\pi/2}G_1$
and applying its martingale kernels only to the auxiliary block
preserves independence of all reference marginals. Enlargement
to $1+\varepsilon$ and symmetrization give
\eqref{MP-eq:full-Gaussian} and the stated conditional means.

When $d<M$, Proposition~\ref{MP-prop:refinement} gives
$\sup_{\mathcal J_A}\|X\|_{S_p}\le2$. The first three references
give the three bounds $C\varepsilon^{-1/2}\sqrt{dL}$,
$C\varepsilon^{-1/2}\sqrt{dp}$ and $C\varepsilon^{-1/2}d$
on the same output. Their minimum, followed by Schatten
monotonicity, proves \eqref{MP-eq:full-profile}.
When $d\ge M$, $L=1$. The multiplier reference gives
$\|A\sigma\|_{S_p}\le C\varepsilon^{-1/2}\sqrt d$, and the dense
reference gives
$\|A\sigma\|_{\op}\le C\varepsilon^{-1/2}\sqrt d(M/d)^{1/p}$.
Schatten interpolation proves every $q\ge p$ simultaneously.

The entropy calculation uses the $N$ original coordinates.
For $b=(1+\varepsilon)\sqrt{\pi/2}$ the coupling has
$\E\sigma_iG_i=1/b$, and independence of $G_i$ gives
$H(\sigma)\ge\sum_i I(\sigma_i;G_i)$.
The binary variational inequality and
$\E\log(1+e^{-2t|G_1|})\le\sqrt{2/\pi}\,\pi^2/(24t)$ give
\[
 \frac{D(\mu\Vert U_N)}N
 \le\inf_{t>0}\left\{
 \sqrt{2/\pi}\frac{\varepsilon t}{1+\varepsilon}
 +\frac{\sqrt{2/\pi}\pi^2}{24t}\right\}
 =\sqrt{\pi/3}\sqrt{\frac\varepsilon{1+\varepsilon}}.
\]
This proves \eqref{MP-eq:full-entropy}. In particular the number
of signings satisfying all hard bounds is at least
$\exp\{N\log2-N\sqrt{\pi/3}\sqrt{\varepsilon/(1+\varepsilon)}\}$.
\end{proof}

\begin{theorem}[Prescribed means, all norms and all quotients]
\label{MP-thm:all-means}
For every $y\in[-1,1]^N$ there is one law with $\E\sigma=y$,
supported on at most $N+1$ signings, such that
\begin{equation}\label{MP-eq:mean-body}
 A(\sigma-y)\in C\sqrt{dL}\,\mathcal J_A
\end{equation}
and the full profile \eqref{MP-eq:full-profile} holds for
$A(\sigma-y)$ with the factor $\varepsilon^{-1/2}$ omitted.
Consequently, for every linear map $Q:V\to W$ and every norm $\nu$
on $W$, the same law satisfies
\[
 \nu(QA(\sigma-y))\le C\sqrt{dL}\max_{X\in\mathcal J_A}\nu(QX).
\]
For a finite block sum, use the Schatten norm of the block-diagonal
operator and $k=\sum_j\min(a_j,b_j)$,
$M=\sum_j\max(a_j,b_j)$. The body conclusion also holds when
each block has one finite-dimensional Hilbert-space side.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{MP-thm:full-law} with $\varepsilon=1$ to every
subtuple. If its real rank is $h\le d$, its multiplier body lies
in $\mathcal J_A$ and $h[1+\log_+(k/h)]\le dL$.
The finite-exponent and rank bounds increase with $h$.
In the dense range $d\ge M$, subtuples with $h<M$ cost at most
$C\sqrt M$, which is at most
$C\sqrt d(M/d)^{1/p-1/q}$. For $h\ge M$, the dense expression
increases with $h$, since $1/2-1/p+1/q\ge0$.
Thus every subtuple has a symmetric law with all the global budgets.

For dyadic $z=(y+\mathbf1)/2$, round grid $2^{-l}$ to grid
$2^{-l+1}$ by adding $2^{-l}\sigma_i$ on coordinates with odd
numerator, using the corresponding symmetric subtuple law.
Each step has conditional mean zero and stays in the cube.
The weights sum to at most one. Convexity of the fixed body and
the triangle inequality in every target norm give all terminal
bounds. Return from indicators to signs, absorbing the factor two.
Approximation by dyadic means gives arbitrary $y$ by compactness
of the finite vertex simplex. Carath\'eodory reduces the support
while retaining these hard bounds and the mean.

For finite block sums, factor each block using one common weight
vector. The normalized dilation has variance trace at most $2k$.
In the dense construction, split the globally largest singular
values of each block-diagonal coefficient. The head density is
the product of the matrix-unit densities of the blocks, so its
Fisher matrix is at most $CF^{-2}I$ and its support radius is at
most $C\sqrt M F$. The tail proof uses the common trace budget
$2k$. Thus the same cross-Schatten estimates follow with the
stated totals. A block with
one finite-dimensional side admits a common finite compression
containing all coefficient ranges and adjoint ranges. Applying the
finite theorem there proves the Hilbert-space assertion.
\end{proof}

\section{The full variance spectrum determines the Gaussian cost}
\label{VS-sec:spectrum}

The trace bound charges every variance eigenvalue linearly. Small
eigenvalues can be treated at their own scale. This gives stronger
references while keeping the original matrix norm and multiplier map.

\begin{theorem}[Spectral allocation for a Gaussian series]
\label{VS-thm:allocation}
Let $X=\sum_i g_iD_i$ for finitely many compact selfadjoint operators,
with $W=\sum_iD_i^2\preceq I$. Put
\[
 R_0=I,\quad R_l=\mathbf1_{[0,2^{-l})}(W)\ (l\ge1),\quad
 P_l=R_l-R_{l+1},\quad r_l=\rank P_l.
\]
For every $u_l\ge10$,
\begin{equation}\label{VS-eq:allocation}
 \PP\left\{\|X\|_{\op}\le2\sum_{l\ge0}2^{-l/2}u_l\right\}
 \ge\exp\left\{-4\sum_{l\ge0}r_le^{-u_l^2/10}\right\}.
\end{equation}
In particular, for $p,s\ge1$,
\begin{equation}\label{VS-eq:moment}
 -\log\PP\{\|X\|_{\op}\le Cs\sqrt p\}
 \le e^{-ps^2}\tr W^p.
\end{equation}
The sums may be infinite; the estimate is informative when its
radius and cost are finite.
\end{theorem}
\begin{proof}
Set $X_l=R_lXR_l$ and $C_l=P_lXR_l$. Then
\[
 X_l-X_{l+1}=C_l+R_{l+1}XP_l,\qquad
 \|X_l-X_{l+1}\|\le2\|C_l\|.
\]
The coefficients $E_{il}=P_lD_iR_l$ of $C_l$ have variance sums
bounded by $2^{-l}P_l$ and $2^{-l}R_l$. Both traces are at most
$2^{-l}r_l$. Hermitian dilation, realification when needed, and
Lemma~\ref{RSH-lem:trace-small-ball} give
\[
 -\log\PP\{\|C_l\|\le2^{-l/2}u_l\}
 \le4r_le^{-u_l^2/10}.
\]
Every event is symmetric and convex in the same finite Gaussian
coefficient space. Gaussian correlation multiplies their
probabilities. Compactness gives $\|R_lD_iR_l\|\to0$:
$R_l$ converges strongly to the kernel projection of $W$, which
annihilates every $D_i$. Telescoping proves
\eqref{VS-eq:allocation}.

For \eqref{VS-eq:moment}, choose $u_l=10s\sqrt{p(l+1)}$.
The radius is at most $Cs\sqrt p$, while
$\tr W^p\ge\sum_l r_l2^{-p(l+1)}$ and
$4e^{-10ps^2(l+1)}\le e^{-ps^2}2^{-p(l+1)}$.
\end{proof}

For a rectangular series use the Hermitian dilation, whose variance
is
\[W_U=\operatorname{diag}(\sum_iU_iU_i^*,\sum_iU_i^*U_i).\]
The coefficient event and its probability are unchanged.

\subsection{Finite coefficient rank replaces a Schatten assumption}

For $h\ge1$, define the following numerical functions of the variance
spectrum and a real coefficient-rank bound $n$:
\begin{align}
 b_h(W)&=\inf\left\{2\sum_l2^{-l/2}u_l:
 u_l\ge10,\quad4\sum_lr_le^{-u_l^2/10}\le h\right\},\notag\\
 c_h(W;n)&=\inf_{L\ge0}\inf\left\{
 2\sum_{l<L}2^{-l/2}u_l+8\sqrt{n2^{-L}}:
 u_l\ge10,\quad4\sum_{l<L}r_le^{-u_l^2/10}\le h/2\right\},
 \label{VS-eq:radius}\\
 \widehat b_h(W;n)&=\min\{b_h(W),c_h(W;n)\}.\notag
\end{align}
The outer infimum in $c_h$ is over integers. Empty sums are zero,
so $L=0$ gives $c_h(W;n)\le8\sqrt n$.

\begin{proposition}[A bounded-operator extension]
\label{VS-prop:bounded}
Let $D_i$ be any finite family of bounded selfadjoint operators
with $\sum_iD_i^2\preceq I$ and real coefficient rank at most $n$.
For every $R>c_h(W;n)$ and $s\ge1$,
\begin{equation}\label{VS-eq:dilation}
 -\log\PP\{\|X\|\le sR\}\le h e^{-10(s^2-1)}.
\end{equation}
In $c_h$, a charged band of infinite rank has infinite cost.
For compact coefficients, $c_h$ may be replaced by $\widehat b_h$.
Hence a finite supported Fisher reference exists for every finite
bounded tuple with independent coefficient directions, with no
Schatten membership assumption.
\end{proposition}
\begin{proof}
Rotate the Gaussian coefficients so that at most $n$ are nonzero.
The remainder satisfies
\[
 \sum_i(R_LD_iR_L)^2\preceq2^{-L}R_L,
 \qquad \|R_LXR_L\|\le2^{-L/2}|g|.
\]
This uses only row--column Cauchy--Schwarz, so compactness is
unnecessary. Intersect the first $L$ band events with
$|g|\le8\sqrt n$. These are symmetric convex coefficient events.
After dilation by $s$, the band cost is at most
$(h/2)e^{-10(s^2-1)}$, since $u_l^2/10\ge10$.
The chi-square moment gives
\[
 \PP\{|g|>8s\sqrt n\}\le2^{n/2}e^{-16ns^2}
 \le e^{-15ns^2}.
\]
Its logarithmic cost is at most the remaining
$(h/2)e^{-10(s^2-1)}$. Gaussian correlation and finite telescoping
prove \eqref{VS-eq:dilation}.
For compact coefficients the infinite-band alternative follows
from Theorem~\ref{VS-thm:allocation} by the same dilation.
Lemma~\ref{MP-lem:bridge} gives the Fisher reference in the
finite-dimensional coefficient domain.
\end{proof}

Two useful comparisons follow directly from the definition:
\begin{align}
 \widehat b_h(W;n)&\le
 \sqrt{1+\tfrac1{10}\log(d/h)}\,\widehat b_d(W;n)
       &&(1\le h\le d),\label{VS-eq:budget-change}\\
 \widehat b_h(W;n)&\le C\sqrt p
       &&\text{if }e^{-p}\tr W^p\le h,\quad p\ge1.
       \label{VS-eq:moment-radius}
\end{align}
In the first comparison, multiply all charged radii by the displayed
factor; the remainder needs no enlargement. The second follows
from the choice in the proof of \eqref{VS-eq:moment}.
For linearly independent $U_1,\ldots,U_d$, these estimates and the
bridge proof give
\begin{equation}\label{VS-eq:Fisher}
 \supp p\subset C\{z:\|\sum_jz_jU_j\|<R\},\qquad
 \tr J(p)\le C(d+h)\quad(R>\widehat b_h(W_U;d)).
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\begin{scope}[xshift=-4.6cm,x=.45cm,y=2.2cm]
 \draw[->,Ink] (0,0)--(9,0) node[right] {$j$};
 \draw[->,Ink] (0,0)--(0,1.25) node[above] {$\lambda_j(W)$};
 \fill[Blue!70] (.5,0) rectangle (1.2,1);
 \foreach \j in {2,3,4,5,6,7,8}
  {\fill[Teal!65] (\j-.5,0) rectangle (\j+.2,.20);}
 \draw[Amber,dashed] (0,.2)--(8.4,.2);
 \node[left,Amber] at (0,.2) {$\delta$};
 \node[below,align=center] at (4,-.15)
 {$\operatorname{spec}(W)=(1,\delta,\ldots,\delta)$};
\end{scope}
\node[draw=Blue,fill=Blue!4,rounded corners,align=center,
 text width=5.4cm] at (2.8,2.1)
 {$\tr W=1+k\delta$\\[3pt]first-moment bound};
\node[draw=Teal,fill=Teal!5,rounded corners,align=center,
 text width=5.4cm] at (2.8,.45)
 {$\tr W^2=1+k\delta^2$\\[3pt]constant radius if $k\delta^2\le1$};
\draw[->,thick,Amber] (2.8,1.55)--(2.8,1.0);
\end{tikzpicture}
\caption{Different variance scales have different costs. For
$\delta=k^{-1/2}$, the trace grows as $\sqrt k$, while the second
moment stays bounded. The spectral allocation therefore gives a
constant Gaussian radius at a fixed probability cost. Its reference
is then transported through the original positive multiplier.}
\label{VS-fig:spectral-cost}
\end{figure}

\subsection{Canonical variance and the original physical norms}

For a finite-dimensional concrete matrix space $E$, let $j:E\to
\bigoplus_\alpha M_{a_\alpha,b_\alpha}$ be the multiplicity-one
realization of its ternary envelope. We use the established
ternary-envelope construction~\cite{HamanaTRO}. In this finite
setting its concrete meaning is especially simple: the TRO
generated by $E$ is a direct sum of rectangular blocks with spatial
multiplicities; its boundary ideal removes the blocks unnecessary
for all matrix norms. Restriction to the remaining blocks with one
copy of each gives $j$.

Every completely isometric compact realization has a reducing
decomposition $\iota=j\oplus\psi$. To verify the assertion, apply
the boundary quotient from the TRO generated by $\iota(E)$ onto
the ternary envelope. A compact TRO is a $c_0$-sum of simple compact
rectangular components; its ideals are sums of components, so the
quotient is a spatial summand. One copy of each quotient component
is $j$, and all remaining copies give $\psi$. Consequently every
singular value of $j^{(m)}(x)$ occurs among those of
$\iota^{(m)}(x)$, at every matrix level. In particular, for any
tuple $(U_i)$ both canonical variance spectra are no larger than
the concrete spectra. Row and column operator norms are unchanged.

For each probability vector $\lambda$, take a covariance-square-root
tuple $B_j$ on $\operatorname{range}M_\lambda$. In each complete
factorization $B_j=H_LU_j+U_jH_R$, replace only the normalized
space $\operatorname{span}_{\mathbb C}\{U_j\}$ by its canonical
realization and set
\[
 W_U^0=\operatorname{diag}\left(\sum_jj(U_j)j(U_j)^*,
                              \sum_jj(U_j)^*j(U_j)\right).
\]
The physical image remains the original $H_LZ+ZH_R$.
Define
\begin{align}
 \mathfrak B_A(h)&=\sup_{\lambda:M_\lambda\ne0}
       \inf_{(H_L,H_R,U)}\widehat b_h(W_U^0;\rank M_\lambda),
       \label{VS-eq:physical-radius}\\
 T_{A,p}&=\sup_{\lambda:M_\lambda\ne0}
       \inf_{(H_L,H_R,U)}\tr(W_U^0)^p,\qquad
 p_A(d)=\inf\{p\ge1:e^{-p}T_{A,p}\le d\}.
       \label{VS-eq:physical-moment}
\end{align}
Every infimum ranges over all multiplier solutions. These are
variational quantities; the construction imposes no preferred
support rank. They obey
\[
 \mathfrak B_A(d)\le C\sqrt{p_A(d)},\qquad
 p_A(d)\le C[1+\log_+(k/d)],\qquad T_{A,p}\le2k.
\]
Coefficient isometries, zero-weight extension and positive physical
scaling preserve the relevant variance data. For real tuples we
use the complex span of the normalized matrices, keeping the
Gaussian coefficients real.

\begin{theorem}[The spectral refinement in every physical norm]
\label{VS-thm:physical}
For every prescribed mean $y$, one law satisfies
\begin{equation}\label{VS-eq:physical-body}
 A(\sigma-y)\in C\sqrt d\,\mathfrak B_A(d)\mathcal J_A.
\end{equation}
If $\max_i\|A_i\|_{S_p}=\alpha$ for a fixed $p\ge2$, the same law
can satisfy, for every $q\ge p$,
\begin{equation}\label{VS-eq:physical-Schatten}
 \|A(\sigma-y)\|_{S_q}
 \le C\alpha\sqrt{d\min\{p,p_A(d),d\}}
                 \min\{1,M/d\}^{1/p-1/q}.
\end{equation}
Up to universal constants, $p_A(d)$ may be replaced by the stronger
$\mathfrak B_A(d)^2$. At mean zero, one symmetric law retains
both hard conclusions, enlarged by $C\varepsilon^{-1/2}$, together
with \eqref{MP-eq:full-Gaussian}, \eqref{MP-eq:full-entropy} and
the independent product references of
Theorem~\ref{MP-thm:full-law}. The arbitrary-mean hard law may
have support at most $N+1$.
\end{theorem}
\begin{proof}
At a positive weight vector choose a factorization approaching
\eqref{VS-eq:physical-radius}. Equation~\eqref{VS-eq:Fisher}, with
$h=d$, gives coefficient Fisher trace at most $Cd$.
Complete isometry identifies its coefficient event with the
original normalized event. Push through
\[
 z\longmapsto H_L\Big(\sum_jz_jU_j\Big)
                 +\Big(\sum_jz_jU_j\Big)H_R=\sum_jz_jB_j.
\]
The support lies in $C\mathfrak B_A(d)\mathcal J_A$, and the
weighted energy is at most $Cd$ in the original matrix directions.
The fixed-domain minimax and compactness argument of
Theorem~\ref{MP-thm:reference} gives a common density supported
in $C\sqrt d\mathfrak B_A(d)\mathcal J_A$ with all energies
bounded. Boundary weights and approaching infima are handled by
the same compactness argument.

Use this reference in the product of
Theorem~\ref{MP-thm:full-law}. The finite-$p$ and rank-cap factors
give the other two entries of the minimum. In the dense range
$d\ge M$, the trace bound already makes the spectral cost
universal, and the dense operator reference gives the factor
$\min\{1,M/d\}^{1/p-1/q}$. This proves the mean-zero statement
with all product comparisons.

For arbitrary means use those symmetric laws for every subtuple.
If its rank is $h\le d$, heredity and
\eqref{VS-eq:budget-change} give
\[
 \sqrt h\mathfrak B_{A|S}(h)
 \le\sqrt{h[1+\tfrac1{10}\log(d/h)]}\mathfrak B_A(d)
 \le C\sqrt d\mathfrak B_A(d).
\]
Likewise $p_{A|S}(h)\le p_A(d)+\log(d/h)$ by monotonicity of
the moments. Thus every subtuple obeys the global budgets.
The dense-range rank comparison is the one in
Theorem~\ref{MP-thm:all-means}. Dyadic rounding then retains
\eqref{VS-eq:physical-body} and
\eqref{VS-eq:physical-Schatten} on the same law.
\end{proof}

\section{Common polynomial comparison for Gaussian quadratic measurements}
\label{GE-sec:polynomials}

The Gaussian references above also admit common comparisons for nonlinear
observables. We first treat all polynomial functions of any finite family
of Gaussian quadratic measurements. A second construction, in
Section~\ref{NT-sec:native}, retains the source's own difference law for
the joint linear and quadratic features of ellipsoidal and product sources.
These are conditional-expectation identities for the reference laws
themselves. Applying an arbitrary polynomial to the Gaussian domination
of a signing law requires its own comparison and does not follow merely
from the linear conditional mean.

For a source law $\mu$ on a real finite-dimensional space, a
\emph{common polynomial comparison} with profile $(a_k)$ and symmetric
reference law $\rho$ is one coupling of $X\sim\mu$ with independent
$V_j\sim\rho$ such that, for every polynomial $P$,
\begin{equation}\label{GE-eq:common-definition}
 P(X)-\E P(X)=\E\left[
  \sum_{k=1}^{\deg P}a_k(\E D^kP(X))[V_1,\ldots,V_k]
  \,\middle|\,X\right].
\end{equation}
The coupling is fixed before the polynomial, its coefficient space,
or a convex loss is chosen. It therefore compares every finite family
of polynomial observables jointly, by conditional Jensen. Banach-valued
coefficients lie in a finite-dimensional coefficient span, so they are
included. Matrix coefficients may be arbitrary.

\begin{theorem}[Gaussian energies and all polynomial observables]
\label{GE-thm:common-polynomial}
Let $Z\in\mathbb C^m$ be centered proper complex Gaussian, meaning
$\E ZZ^T=0$, with covariance $\Sigma=\E ZZ^*\succeq0$. Put
$X_i=|Z_i|^2$ and choose a diagonal
$R=\operatorname{diag}(r_i)\succeq\Sigma$ with $r_i>0$.
Let $L_1,L_2,\ldots$ be independent vectors whose coordinates are
independent standard symmetric Laplace variables, with density
$e^{-|t|}/2$. There is one coupling such that, for every polynomial $P$,
\begin{equation}\label{GE-eq:energy-common}
 P(X)-\E P(X)=\E\left[
   \sum_{k=1}^{\deg P}(2\sqrt e)^k
       (\E D^kP(X))[RL_1,\ldots,RL_k]
       \,\middle|\,X\right].
\end{equation}
An alternative single coupling has coefficients satisfying
\begin{equation}\label{GE-eq:slow-profile}
 a_k\le
 \frac{(k+2)\log(k+1)\log(k+2)}{\log2}\frac{k^k}{k!}.
\end{equation}
Its exponential rate $e$ is optimal uniformly over this class.

For a centered real Gaussian $G$ with covariance $\Sigma$, the same
conclusions hold for $X_i=G_i^2$ whenever $R\succeq2\Sigma$.
If $W$ is any finite family of Hermitian quadratic measurements of a
proper complex Gaussian, or symmetric quadratic measurements of a real
Gaussian, write $W=HX$ by stacking the linear measurements obtained from
their individual spectral decompositions. Then one coupling satisfies
\begin{equation}\label{GE-eq:quadratic-family}
 P(W)-\E P(W)=\E\left[
  \sum_{k=1}^{\deg P}a_k(\E D^kP(W))
       [HRL_1,\ldots,HRL_k]\,\middle|\,W\right].
\end{equation}
The underlying matrices need not commute, and their eigenvalues may
have either sign. The diagonal majorant is taken for the covariance
of the stacked linear measurements.
\end{theorem}

The derivatives in these identities are the original averaged
derivatives under the stated source law. The size of $R$ is an
explicit covariance cost; there is no further derivative penalty
from passing from product exponentials to their convolution factor.
The Laplace reference in \eqref{GE-eq:energy-common} is the difference
law of the completed product exponential source. It need not be
the difference law of the original correlated energies.

\subsection{An independent positive completion}

We give the completion and polynomial construction explicitly. The
completion is the marked determinantal construction of
\cite[Theorem \texttt{eighth:gd:continuous-completion}]
{ErcanGaussianDilation}. The common polynomial step uses the exponential
construction and convolution-factor argument of
\cite[Theorem \texttt{chaos:exponential-gaussian} and
Corollary \texttt{opt:convolution-factors}]{ErcanCommonComparison}.

\begin{lemma}[Product-exponential completion]\label{GE-lem:completion}
Under the complex hypotheses of Theorem~\ref{GE-thm:common-polynomial},
there is a nonnegative vector $Y$, independent of $X$, such that
$F=X+Y$ has independent exponential coordinates of means $r_i$.
In particular,
\begin{equation}\label{GE-eq:centered-completion}
 X-\operatorname{diag}\Sigma=\E[F-r\mid X].
\end{equation}
\end{lemma}
\begin{proof}
Put $K=I-R^{-1/2}\Sigma R^{-1/2}$, so $0\preceq K\preceq I$.
There is a random subset $S\subseteq[m]$ with generating function
\begin{equation}\label{GE-eq:dpp}
 \E\prod_{i\in S}z_i=\det(I-K+KD_z),
 \qquad D_z=\operatorname{diag}(z_i).
\end{equation}
For completeness, if $K\prec I$, set $A=K(I-K)^{-1}\succeq0$
and assign subset $S$ probability $\det A_S/\det(I+A)$.
The principal-minor expansion proves normalization and
\eqref{GE-eq:dpp}. General $K$ follows by approximating it from
within $0\preceq K\prec I$; the finite subset probabilities converge.

Independently of $S$ and $X$, choose independent exponentials $E_i$
of means $r_i$, and put $Y_i=\ind_{\{i\in S\}}E_i$.
The whole vector $Y$ is independent of $X$; its coordinates can
be dependent. For $T=\operatorname{diag}(t_i)\succeq0$, Gaussian
integration gives
\[
 \E e^{-\langle t,X\rangle}=\det(I+\Sigma T)^{-1}.
\]
Substitute $z_i=(1+r_it_i)^{-1}$ into \eqref{GE-eq:dpp}. Multiplying
the matrix inside its determinant on the right by $I+RT$ gives
$I+(I-K)RT$. Similarity and the determinant identity then yield
\[
 \E e^{-\langle t,Y\rangle}
 =\frac{\det(I+\Sigma T)}{\det(I+RT)}.
\]
The product of the two transforms is
$\prod_i(1+r_it_i)^{-1}$, which is the complete product-exponential
law, including singular $\Sigma$. Since $\E Y_i=r_i-\Sigma_{ii}$,
the centered conditional identity follows.
\end{proof}

The completion also has
\begin{equation}\label{GE-eq:completion-covariance}
 \operatorname{Var}Y_i=r_i^2-\Sigma_{ii}^2,\qquad
 \operatorname{Cov}(Y_i,Y_j)=-|\Sigma_{ij}|^2\quad(i\ne j).
\end{equation}
These follow by differentiating the transforms, or by subtracting
the Gaussian-energy covariance from that of $F$. The uncentered
coupling has $X\le F$ coordinatewise. Its convex-order consequence
uses the actual means in \eqref{GE-eq:centered-completion}.

\subsection{One coupling for every exponential polynomial}

We record the common comparison argument, including the degree profile,
to make the proof independent of an unproved polynomial lifting step.
For a law $\mu$ with all moments, define its symmetric Appell tensors
by the formal power-series identity
\begin{equation}\label{GE-eq:appell}
 \frac{e^{\langle t,x\rangle}}{\E e^{\langle t,X\rangle}}
 =\sum_{k\ge0}\frac{A_k^\mu(x):t^{\otimes k}}{k!}.
\end{equation}
The denominator has constant term one, so convergence of the series
is unnecessary. Comparison of coefficients proves, for every polynomial,
\begin{equation}\label{GE-eq:appell-expansion}
 P-\E P=\sum_{k=1}^{\deg P}\frac{(\E D^kP):A_k^\mu}{k!}.
\end{equation}
Write $S_k(v_1,\ldots,v_k)=\Sym(v_1\otimes\cdots\otimes v_k)$,
where symmetrization averages over permutations. It is enough to
construct
\[
 \E[S_k(V_1,\ldots,V_k)\mid X]
       =A_k^\mu(X)/(k!a_k)\quad(k\ge1).
\]

\begin{lemma}[Common exponential reference]\label{GE-lem:exponential}
For independent exponential coordinates $F_i$ of means $r_i$,
\eqref{GE-eq:common-definition} holds with reference law $RL$,
with either profile in Theorem~\ref{GE-thm:common-polynomial}.
\end{lemma}
\begin{proof}
First take one standard exponential coordinate and fix $n\ge1$.
Sample independent standard exponentials $E_j,E'_j$, and set
$F=n\min_{j\le n}E_j$, $V_j=E_j-E'_j$. The $V_j$ are independent
standard symmetric Laplace variables, and $F$ is standard exponential.
Given $F=x$, the minimum index is uniform; memorylessness leaves
independent exponential residuals in the other positions. Hence, for
every $I\subseteq[n]$ of size $k\ge1$,
\begin{align*}
 \E\left[\prod_{j\in I}V_j\,\middle|\,F=x\right]
 &=\left(1-\frac kn\right)\left(\frac xn\right)^k
   +\frac kn\left(\frac xn-1\right)
                       \left(\frac xn\right)^{k-1}\\
 &=n^{-k}(x^k-kx^{k-1})=n^{-k}A_k^\mu(x).
\end{align*}
Take these constructions independently in every coordinate, with
the same $n$, and then multiply coordinate $i$ by $r_i$.
Independence and the product Appell generating function prove the
corresponding full tensor identities for all distinct slot sets.

Choose an integer $N$ with probabilities $p_n>0$, use the finite
coupling for $n=N$, and append independent fresh reference blocks.
Every branch has the same source marginal and the same infinite
product reference marginal. The conditional $k$th prefix tensor is
\[
 b_k A_k^\mu(F),\qquad b_k=\sum_{n\ge k}p_n n^{-k}.
\]
Branches $n<k$ contribute zero because their prefix includes a fresh
centered block. Thus the raw coefficient is $a_k=(k!b_k)^{-1}$.

Each coefficient can be increased independently while preserving
the entire product reference law. Indeed, for arbitrary $t_k\in[0,1]$,
choose independent signs $\eta_k$ of means $t_k$, independent of
the coupling, put $\eta_0=1$ and replace $V_k$ by
$\eta_{k-1}\eta_kV_k$. Every fixed sign sequence preserves the
independent symmetric reference law. Its first $k$ signs multiply
to $\eta_k$, so the $k$th conditional prefix tensor is multiplied
by $t_k$.

Set $A=2\sqrt e$ and $p_n=n^n/(n!A^n)$. To verify normalization,
the power series
\[
 T(z)=\sum_{n\ge1}\frac{n^{n-1}}{n!}z^n
 \quad\hbox{satisfies}\quad T=ze^T
\]
by Lagrange inversion. At $z=A^{-1}$ its branch through zero
has $T=1/2$, so
\[
 \sum_{n\ge1}p_n=\frac{T}{1-T}=1,\qquad
 \E N=\frac{T}{(1-T)^3}=4.
\]
The term $n=k$ gives $b_k\ge1/(k!A^k)$. Prefix sign attenuation
therefore makes the coefficients exactly $A^k$.

Alternatively choose
\[
 p_n=(\log2)\left(\frac1{\log(n+1)}
                         -\frac1{\log(n+2)}\right).
\]
The probabilities telescope to one. The inequality
$\log(1+1/(k+1))\ge1/(k+2)$ and
$a_k\le k^k/(k!p_k)$ prove \eqref{GE-eq:slow-profile}.
The Appell expansion finishes both common constructions.
\end{proof}

\begin{lemma}[Removal of independent convolution noise]
\label{GE-lem:convolution}
Suppose $F=X+Y$, where $X,Y$ are independent and have all moments.
If $F$ has a common polynomial comparison with a fixed independent
reference sequence and profile $(a_k)$, then $X$ has the same
comparison with the same profile and original derivatives $\E D^kP(X)$.
\end{lemma}
\begin{proof}
On each bounded-degree polynomial space, the translation operator
$T_YQ(x)=\E Q(x+Y)$ equals the identity plus a degree-lowering
operator. It is therefore invertible there, by a finite geometric
series. Set $Q=T_Y^{-1}P$. The fixed convolution coupling gives
$P(X)=\E[Q(F)\mid X]$. Translation commutes with derivatives, whence
\[
 \E D^kQ(F)=\E[T_YD^kQ](X)=\E D^kP(X).
\]
Glue the common reference kernel conditional on $F$ to the fixed
$X,F$ coupling. Conditioning its polynomial identity on $X$
proves the claim. The gluing is independent of $P$.
\end{proof}

For the complex completion, this inverse is especially explicit.
With commuting constant-coefficient differential operators
\[
 L_\Sigma=\det\bigl(I-\Sigma\operatorname{diag}(\partial_i)\bigr),
 \qquad L_R=\prod_i(1-r_i\partial_i),
\]
one has
\begin{equation}\label{GE-eq:inverse}
 Q_P=L_RL_\Sigma^{-1}P,\qquad
 P(X)=\E[Q_P(F)\mid X].
\end{equation}
Every inverse series terminates on a polynomial. The formula follows
from $M_Y(z)=\det(I-\Sigma D_z)/\det(I-RD_z)$.
For example, putting $c_i=r_i-\Sigma_{ii}$ gives
\[
 Q_{x_ix_j}(f)=(f_i-c_i)(f_j-c_j)+|\Sigma_{ij}|^2\quad(i\ne j),
 \qquad
 Q_{x_i^2}(f)=(f_i-c_i)^2-(r_i^2-\Sigma_{ii}^2).
\]
This polynomial inverse can take negative values even for a positive
input polynomial. Positivity of the comparison comes from the actual
joint probability law, rather than positivity of the inverse operator
on densities.

\begin{proof}[Proof of Theorem~\ref{GE-thm:common-polynomial}]
Combine Lemmas~\ref{GE-lem:completion}, \ref{GE-lem:exponential}
and \ref{GE-lem:convolution}. All the derivative averages remain
those under $X$, and the reference marginal remains the independent
product Laplace sequence.

For the real assertion, take an independent copy $G'$ of $G$.
Then $Z=G+iG'$ is proper complex with covariance $2\Sigma$,
and $|Z_i|^2=G_i^2+(G'_i)^2$. With $R\succeq2\Sigma$, the
complex completion gives
$F=(G_i^2)_i+(G_i'^2)_i+Y$ product exponential, where the first
summand is independent of the other two. Apply
Lemma~\ref{GE-lem:convolution} once more. The covariance factor
two is necessary for this positive completion even in one dimension:
a variance-$s$ Gaussian square has moment generating function
$(1-2st)^{-1/2}$. If the endpoint exponential had mean $r<2s$,
it would have a finite exponential moment at some $t\ge1/(2s)$
where the source has infinite moment, contradicting $F\ge G^2$.

Diagonalize each quadratic measurement separately and stack its
linear coordinates. This writes their whole vector as $W=HX$,
including indefinite measurements. Apply the energy comparison
to $P\circ H$ and condition on $W$; the chain rule gives
\eqref{GE-eq:quadratic-family}. No common eigenbasis is used.

Finally, the class contains a standard exponential source with its
standard Laplace reference. For $P(x)=x^k$, every nonzero averaged
derivative equals $k!$. Conditional Jensen with the loss $|\,\cdot\,|^p$
and the triangle inequality show that the leading reference term
dominates the lower degrees as $p\to\infty$. Since
$\|L\|_p=\Gamma(p+1)^{1/p}$ and
$\|X^k\|_p=\Gamma(kp+1)^{1/p}$, Stirling's formula gives
\[
 a_k\ge\lim_{p\to\infty}
 \frac{\|X^k-\E X^k\|_p}{k!\|L\|_p^k}=\frac{k^k}{k!}.
\]
The $k$th root tends to $e$, while the right side of
\eqref{GE-eq:slow-profile} has the same limit.
\end{proof}

\begin{corollary}[Polynomial observables of Gaussian Gram matrices]
\label{GE-cor:matrix-gram}
Let $B_1,\ldots,B_s$ be centered Gaussian matrix pencils driven by
one real Gaussian vector, or by one proper complex Gaussian vector.
Regard
\[
 W=(B_1^*B_1,B_1B_1^*,\ldots,B_s^*B_s,B_sB_s^*)
\]
as a vector in the real product space of Hermitian matrices.
There is one independent Laplace reference sequence and one coupling
for which \eqref{GE-eq:quadratic-family} holds for every polynomial
function of $W$, with either common degree profile above.
In particular, all trace powers and characteristic coefficients of
these Gram matrices are compared jointly under that same kernel.
The derivative degree is the degree in the Gram coordinates.
\end{corollary}
\begin{proof}
Each real linear coordinate of $W$ is a symmetric or Hermitian
quadratic form in the driving Gaussian vector. Apply the full
quadratic-family assertion of Theorem~\ref{GE-thm:common-polynomial}
to a real basis of the product Hermitian space. Trace powers and
characteristic coefficients are polynomials on that space.
\end{proof}

Every channel in this construction obeys entropy data processing,
including matrix-valued densities with an untouched auxiliary
register. No universal strict contraction coefficient follows from
the completion: for diagonal $\Sigma=R$, it is the identity.
The theorem controls polynomial functions of a family of Gaussian
quadratic measurements through one positive kernel. It supplies
no discrete hard-support signing law by itself.

\section{Common native comparison through degree two}
\label{NT-sec:native}

Call a common polynomial comparison \emph{native} when its independent
reference blocks have the law of $X-X'$, where $X'$ is an independent
copy of $X$. We prove such a comparison for multivariate ball and
Gaussian factors, their products and their affine images.
The native reference remains bounded for ball sources and retains
the original averaged derivatives.

\begin{theorem}[Native comparison for balls and Gaussian products]
\label{NT-thm:native-quadratic}
Let $X$ be any affine image of a finite product of independent uniform
Euclidean-ball laws and Gaussian laws. Write $m=\E X$,
$Z=X-m$, and $\Sigma=\E ZZ^T$. There is one coupling of $X$
with independent native reference blocks $Y_1,Y_2$ such that, with
$C=4/3$,
\begin{equation}\label{NT-eq:regressions}
 \E[Y_1\mid X]=Z/C,\qquad
 \E[Y_1Y_2^T\mid X]=(ZZ^T-\Sigma)/(2C^2).
\end{equation}
Consequently the same coupling gives
\begin{equation}\label{NT-eq:polynomials}
 P(X)-\E P(X)=\E\left[
 C(\E DP(X))[Y_1]+C^2(\E D^2P(X))[Y_1,Y_2]
 \,\middle|\,X\right]
\end{equation}
for every polynomial of degree at most two. Equivalently, it gives
the full joint convex order
\begin{equation}\label{NT-eq:joint-order}
 (Z,ZZ^T-\Sigma)\preceq_{\rm cx}
       (CY_1,2C^2\Sym(Y_1Y_2^T)).
\end{equation}
Here $\Sym(uv^T)=(uv^T+vu^T)/2$. Every finite family and every
joint convex loss are permitted, including arbitrary matrix coefficients.

For a single uniform ball in $\R^n$, and every affine image of that
law, the smaller constant
\begin{equation}\label{NT-eq:single-ball}
 C=a_{n+2}\le9/8,\qquad
 a_d=\frac1{2\gamma_d^2},\qquad
 \gamma_d=\frac{\Gamma(d/2)\Gamma(d-1)}
                 {\Gamma(d-\tfrac12)\Gamma((d-1)/2)}
\end{equation}
is valid. A single Gaussian source permits $C=1$.
The product constant is independent of the number and dimensions
of the factors, including singular Gaussian covariances and
noninjective affine maps.
\end{theorem}

\subsection{A spherical coupling with two exact tensors}

\begin{lemma}\label{NT-lem:sphere}
Let $V$ be uniform on the radius-$r$ sphere in $\R^d$, with $d\ge3$.
There is a coupling with independent native differences $D_1,D_2$
such that
\begin{equation}\label{NT-eq:spherical-regressions}
 \E[D_1\mid V]=\E[D_2\mid V]=V/a_d,\qquad
 \E[D_1D_2^T\mid V]
       =(VV^T-r^2I_d/d)/(2b_d),
\end{equation}
where $a_d$ is given in \eqref{NT-eq:single-ball} and
\begin{equation}\label{NT-eq:ab-bounds}
 b_d=a_d\frac{d-1}{2d},\qquad
 1\le a_d\le9/8,\qquad a_d/3\le b_d\le a_d/2.
\end{equation}
\end{lemma}
\begin{proof}
First sample the native differences independently. Rotational
invariance writes them as $D_j=R_j\Theta_j$, with independent
uniform unit directions $\Theta_j$ and independent radii $R_j$,
the radii being independent of both directions. Put
\[
 T=\Theta_1\cdot\Theta_2,\qquad
 U=\frac{\Theta_1+\Theta_2}{\|\Theta_1+\Theta_2\|},\qquad
 W=\frac{\Theta_1-\Theta_2}{\|\Theta_1-\Theta_2\|}.
\]
The exceptional events $T=\pm1$ have probability zero. The vector
$U$ is uniform, $T$ is independent of $U$, and, conditional on $U,T$,
$W$ is uniform on the unit sphere in $U^\perp$. These statements
follow from orthogonal invariance and the stabilizer of $U$.
Thus
\[
 \Theta_{1,2}=\sqrt{(1+T)/2}\,U
                  \ \pm\sqrt{(1-T)/2}\,W,\qquad
 \E[W\mid U,T]=0,\quad
 \E[WW^T\mid U,T]=\frac{I_d-UU^T}{d-1}.
\]
Define $V=rU$. If
$\gamma_d=\E\sqrt{(1+T)/2}$ and $\ell=\E R_j$, symmetry
of $T$ gives $\ell=2r\gamma_d$, since the native radius has
law $r\sqrt{2-2T}$. Consequently
\[
 \E[D_j\mid U]=\ell\gamma_dU=V/a_d,
\]
and, using $\E T=0$,
\begin{align*}
 \E[D_1D_2^T\mid U]
 &=\frac{\ell^2}{2}
      \left(UU^T-\frac{I_d-UU^T}{d-1}\right)\\
 &=\frac{\ell^2d}{2(d-1)}(UU^T-I_d/d)
  =\frac{VV^T-r^2I_d/d}{2b_d}.
\end{align*}
In particular the conditional ordered tensor is symmetric.

The density of $T$ is proportional to $(1-t^2)^{(d-3)/2}$
on $[-1,1]$. A beta integral gives the gamma quotient in
\eqref{NT-eq:single-ball}. Jensen gives $\gamma_d\le1/\sqrt2$.
For the lower bound, $|T|$ has a decreasing density on $[0,1]$
when $d\ge3$, so it is stochastically dominated by a uniform
variable on that interval. The function
\[
 q(t)=\tfrac12\{\sqrt{(1+t)/2}+\sqrt{(1-t)/2}\}
\]
decreases there, whence $\gamma_d=\E q(|T|)\ge\int_0^1q(t)\,dt=2/3$.
This proves all the bounds. In dimension three,
$\gamma_3=2/3$, $a_3=9/8$, and $b_3=3/8$.
\end{proof}

For a single spherical factor, keep $D_1$ and multiply $D_2$
by an independent sign of mean $b_d/a_d^2\in[0,1]$.
Symmetry preserves the independent native marginal, and
\eqref{NT-eq:spherical-regressions} becomes
\eqref{NT-eq:regressions} with $C=a_d$.

\subsection{Products and a common choice of signs}

Independent factor couplings must also match the mixed quadratic
terms. The following construction controls their ordered tensors.

\begin{lemma}[Product construction]\label{NT-lem:products}
Suppose independent centered sources $V_i$ have couplings with
independent native pairs $D_{1i},D_{2i}$ satisfying
\begin{equation}\label{NT-eq:factor-regressions}
 \E[D_{1i}\mid V_i]=\E[D_{2i}\mid V_i]=V_i/a_i,\qquad
 \E[D_{1i}D_{2i}^T\mid V_i]
       =(V_iV_i^T-\Sigma_i)/(2b_i),
\end{equation}
where $1\le a_i\le9/8$ and $a_i/3\le b_i\le a_i/2$.
Then their product satisfies \eqref{NT-eq:regressions} with $C=4/3$.
\end{lemma}
\begin{proof}
Use the factor couplings independently. Put $C=4/3$,
$t_i=a_i/C\in[3/4,27/32]$, and $c_i=b_i/C^2$.
Independently of all sources and references, choose a fair sign $B$.
Conditional on $B$, choose sign pairs
$(\varepsilon_{1i},\varepsilon_{2i})$ independently across $i$,
with the following conditional means:
\[
\begin{array}{c|cc}
 &\E[\varepsilon_{1i}\mid B]&\E[\varepsilon_{2i}\mid B]\\ \hline
 B=+1&(32/27)t_i&t_i\\
 B=-1&(22/27)t_i&-(5/22)t_i.
\end{array}
\]
All these numbers belong to $[-1,1]$. We choose their conditional
correlations so that $\E\varepsilon_{1i}\varepsilon_{2i}=c_i$.
For signs with means $\alpha,\beta$, the feasible product means are
\[
 -1+|\alpha+\beta|\le q\le1-|\alpha-\beta|,
\]
as follows from the four probabilities
$(1+s\alpha+u\beta+suq)/4$, $s,u\in\{-1,1\}$.
Let $L_i^\pm,U_i^\pm$ be these endpoints for the two rows.
Their averages are
\[
 L_i=-1+\frac{61}{44}t_i,\qquad
 U_i=1-\frac{27}{44}t_i.
\]
The bounds on $a_i,b_i$ give $t_i/4\le c_i\le3t_i/8$.
Moreover $t_i\le27/32<22/25$ gives $L_i\le t_i/4$, and
$t_i<1<88/87$ gives $3t_i/8\le U_i$. Thus $c_i\in[L_i,U_i]$.
Explicitly, with
\[
 \theta_i=\frac{c_i-L_i}{U_i-L_i},\qquad
 q_i^\pm=L_i^\pm+\theta_i(U_i^\pm-L_i^\pm),
\]
the preceding four probabilities define the required conditional
sign laws. The denominator is $2(1-t_i)>0$.

These masks have
\[
 \E\varepsilon_{1i}=t_i,\qquad
 \E[\varepsilon_{1i}\varepsilon_{2j}]
   =\frac12\left(\frac{32}{27}
                   -\frac{22}{27}\frac5{22}\right)t_it_j
   =\frac{t_it_j}{2}\quad(i\ne j).
\]
Put $Y_{ji}=\varepsilon_{ji}D_{ji}$.
For every fixed full mask, sign multiplication preserves the entire
product reference marginal, because each native factor law is
symmetric. The masks are independent of the original coupling;
averaging them therefore leaves all the $Y_{ji}$ unconditionally
independent with their original laws. In particular the two vectors
$Y_j=(Y_{ji})_i$ are independent native differences of the product
source, despite the dependence among the masks.

Conditioning on $V=(V_i)_i$ and using
\eqref{NT-eq:factor-regressions} gives
\[
 \E[Y_{1i}\mid V]=V_i/C,\qquad
 \E[Y_{1i}Y_{2i}^T\mid V]
       =(V_iV_i^T-\Sigma_i)/(2C^2).
\]
For $i\ne j$, the original factor couplings are independent
conditional on their sources, so
\[
 \E[Y_{1i}Y_{2j}^T\mid V]=V_iV_j^T/(2C^2).
\]
Combining the blocks proves the ordered-tensor identity
\eqref{NT-eq:regressions}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{NT-thm:native-quadratic}]
Uniform probability on the radius-$r$ ball in $\R^n$ is the
projection of uniform probability on the radius-$r$ sphere
in $\R^{n+2}$. Indeed, the squared projected radius is
$r^2\operatorname{Beta}(n/2,1)$, by the independent chi-square
decomposition of a normalized Gaussian; its direction is uniform
and independent. This is the radial law of uniform ball volume.
Project Lemma~\ref{NT-lem:sphere} and then condition on the projected
source. The result is \eqref{NT-eq:factor-regressions} with
$a_i=a_{n+2}$ and $b_i=b_{n+2}$. Each projected reference has
exactly the native ball difference law.

For a Gaussian source with covariance $\Sigma_i$, sample
$D_{1i},D_{2i}$ independently from $N(0,2\Sigma_i)$ and put
$V_i=(D_{1i}+D_{2i})/2$. Given $V_i$, write
$D_{1i}=V_i+W_i$, $D_{2i}=V_i-W_i$, where $W_i$ is an
independent $N(0,\Sigma_i)$ vector. The conditional first means
are $V_i$ and the ordered second tensor is
$V_iV_i^T-\Sigma_i$. Thus \eqref{NT-eq:factor-regressions}
holds with $a_i=1,b_i=1/2$, including singular covariances.

Lemma~\ref{NT-lem:products} now handles all factors.
Under an affine map $x=Mv+b$, apply $M$ to each reference block.
Their laws remain independent native differences, because
$M(V-V')=(MV+b)-(MV'+b)$ in distribution. Apply $M$ and
$M(\,\cdot\,)M^T$ to the conditional tensors and then condition
on the mapped source. This proves \eqref{NT-eq:regressions}
without an injectivity assumption.

For a single ball, use the single spherical factor sign correction
before projection and affine mapping, which gives
\eqref{NT-eq:single-ball}. The analogous correction of mean
$1/2$ in the second Gaussian block gives $C=1$.
Finally, for a polynomial of degree at most two,
\[
 P(X)-\E P(X)
   =(\E DP(X))[Z]+\tfrac12(\E D^2P(X))[ZZ^T-\Sigma].
\]
Substitution proves \eqref{NT-eq:polynomials} under the same coupling
for every $P$. Conditional Jensen proves \eqref{NT-eq:joint-order}
and every joint convex-loss consequence.
\end{proof}

\begin{corollary}[Joint decoupling of quadratic forms and covariance sums]
\label{NT-cor:quadratic-decoupling}
For the source of Theorem~\ref{NT-thm:native-quadratic}, every linear
map $A$ and finite family of symmetric matrices $M_\ell$ satisfy,
under its one common coupling,
\begin{equation}\label{NT-eq:quadratic-decoupling}
 \left(AZ,\,(Z^TM_\ell Z-\tr(M_\ell\Sigma))_\ell\right)
 \preceq_{\rm cx}
 \left(CAY_1,\,(2C^2Y_1^TM_\ell Y_2)_\ell\right),
 \qquad C=4/3.
\end{equation}
This includes the full centered covariance matrix
$ZZ^T-\Sigma$, jointly with all linear features.

There is a smaller common constant for sums having no cross-factor
quadratic terms. Suppose each independent $X_i$ is an affine image
of one uniform ball or one Gaussian law. Put $Z_i=X_i-\E X_i$
and $\Sigma_i=\E Z_iZ_i^T$. There are mutually independent native
references $Y_{1i},Y_{2i}$ and one coupling with the following property.
Write $Z=(Z_i)_i$ and $Y_j=(Y_{ji})_i$. For every linear map on
the product of the factor spaces and every family of
block-diagonal quadratic forms,
\eqref{NT-eq:quadratic-decoupling} holds with $C=9/8$ after
replacing its quadratic coordinates by
\[
 \sum_i\{Z_i^TM_{\ell i}Z_i-\tr(M_{\ell i}\Sigma_i)\},
 \qquad
 2C^2\sum_iY_{1i}^TM_{\ell i}Y_{2i}.
\]
In particular, if all factors take values in the same Euclidean space,
\begin{equation}\label{NT-eq:covariance-sum}
 \sum_i(Z_iZ_i^T-\Sigma_i)\preceq_{\rm cx}
   \frac{81}{32}\sum_i\Sym(Y_{1i}Y_{2i}^T).
\end{equation}
Before uniform enlargement, the $i$th summand can use the exact
coefficient $2a_{n_i+2}^2$ for an affine image of an $n_i$-ball,
and coefficient $2$ for a Gaussian factor.
\end{corollary}
\begin{proof}
Apply the linear maps $Q\mapsto\tr(M_\ell Q)$ to the second tensor
in \eqref{NT-eq:regressions}. The ordered contraction is
$Y_1^TM_\ell Y_2$, because $M_\ell$ is symmetric. This proves
\eqref{NT-eq:quadratic-decoupling} under the same coupling for all
the stated observables.

For the block-diagonal assertion, take the single-factor couplings
independently, with constants $C_i=a_{n_i+2}$ or $C_i=1$.
They give the two conditional tensors with $C_i$ and $C_i^2$.
To put every factor at $C=9/8$, choose independent signs
$\eta_{1i},\eta_{2i}$, independent of all sources and references,
with means $C_i/C$ and $(C_i/C)^2$. Replace its reference pair
$(D_{1i},D_{2i})$ by
$(\eta_{1i}D_{1i},\eta_{1i}\eta_{2i}D_{2i})$.
Every fixed mask preserves the full independent native marginal.
The first conditional tensor is attenuated by $C_i/C$ and
the second by $(C_i/C)^2$, which gives the required identities.
Sum them and apply conditional Jensen. Only diagonal factor
tensors enter this argument; cross-factor quadratic observables
continue to use the product construction with $C=4/3$.
\end{proof}

The same proof applies to products of spherical surface laws in
ambient dimensions at least three. Projection from dimension $d$
to $n$ with $d\ge n+2$ gives the density proportional to
$(1-\|x\|^2/r^2)^{(d-n-2)/2}$ on the ball. Thus all nonnegative
half-integer powers, their independent products and affine images
also satisfy the theorem. This argument asserts only those
projection parameters. Uniform ellipsoids in their affine hulls
are included, as are arbitrary affine images of those laws;
a noninjective affine image need not itself be uniform on its image.

\subsection{Scope and the first higher-degree constraint}

The native all-degree comparison for affine products of
one-dimensional logconcave laws is already proved in
\cite[Theorem \texttt{chaos:scalar-survival}]{ErcanCommonComparison}.
Theorem~\ref{NT-thm:native-quadratic} supplies multivariate ball
factors with their own native references and original derivatives
through degree two. The all-degree radial comparisons in
\cite[Sections \texttt{sections:radial-observation},
\texttt{sections:power-bodies} and \texttt{sections:parameter-shift}]
{ErcanCommonComparison} retain their full scope with their
stated Gaussian or Laplace references and shifted derivative
averages. The new joint convex order controls more than quadratic
variance alone; no improvement of the sharp variance constant
is asserted.

For a spherical source $V=rU$ in dimension $d$, the second Appell
tensor is traceless. Its orthogonal symmetry leaves one harmonic
component, which is why the direct second-tensor calculation has
the required form. The third tensor is
\begin{equation}\label{NT-eq:cubic-appell}
 A_3(V)=r^3\{U^{\otimes3}
              -(3/d)\Sym(U\otimes I_d)\},\qquad
 \operatorname{Tr}_{23}A_3(V)=-2r^2V/d.
\end{equation}
Here the symmetrization averages over the three positions of the
vector, so its trace is $(d+2)U/3$. An exact cubic comparison
must therefore match both the cubic harmonic component and
this nonzero linear trace.

Conditioning a Gaussian Appell tensor on its direction does not
give their required ratio. If $G=RU$ is standard Gaussian,
$R$ has the chi distribution and is independent of $U$.
Since $\E R^3=(d+1)\E R$,
\begin{equation}\label{NT-eq:cubic-ratio}
 \E[G^{\otimes3}-3\Sym(G\otimes I_d)\mid U]
   =\E R^3\{U^{\otimes3}
              -(3/(d+1))\Sym(U\otimes I_d)\}.
\end{equation}
For $d\ge2$, $U^{\otimes3}$ and $\Sym(U\otimes I_d)$ are
linearly independent tensor-valued functions of $U$. The ratios
$-3/d$ and $-3/(d+1)$ differ, so no nonzero scalar correction
turns \eqref{NT-eq:cubic-ratio} into \eqref{NT-eq:cubic-appell}.
This obstructs this particular extension of the construction.
Section~\ref{NC-sec:cubic} supplies an additional trace coupling
that matches both components and proves native degree-three comparison.

Appending an independent centered third native block to the
degree-two coupling has zero conditional cubic prefix.
The construction in Section~\ref{NC-sec:cubic} combines that
lower-degree coupling with a separate exact cubic coupling.
Further degrees must match every harmonic component.
Separate convex orders on the full Appell tensor spaces could
be combined by the positive assembly argument of
\cite[Proposition \texttt{opt:tensor-assembly}]{ErcanCommonComparison};
componentwise variance estimates do not supply that hypothesis.

Finally, affine images of products of balls form a specific source
class. The universal native problem on logconcave laws, equivalently
on uniform affine sections of simplices or cubes with the same
constant as in \cite[Theorem \texttt{sections:uniform-reduction}]
{ErcanCommonComparison}, remains broader. Restricting a source
to an affine section changes its conditional reference law and
is a different operation from the affine-image closure used above.

\section{Common native comparison through degree three}
\label{NC-sec:cubic}

The cubic trace mismatch in \eqref{NT-eq:cubic-ratio} can be
corrected by a second positive coupling. The first coupling
supplies a uniformly positive cubic harmonic component; the
second supplies exactly the trace tensor. Their mixture retains
the same spherical source and the same independent native
reference law. A finite-slot construction then makes the
cubic tensor compatible across independent factors.

For a source $X$ symmetric about its mean $m$, put $Z=X-m$,
$\Sigma=\E ZZ^T$, and
\begin{equation}\label{NC-eq:Appell}
 A_1(X)=Z,\qquad A_2(X)=Z^{\otimes2}-\Sigma,\qquad
 A_3(X)=Z^{\otimes3}-3\Sym(Z\otimes\Sigma).
\end{equation}
These are the first three Appell tensors in
\eqref{GE-eq:appell}. Symmetrization averages over tensor
positions throughout this section.

\begin{theorem}[One native comparison for all cubic observables]
\label{NC-thm:native-cubic}
Let $X$ be an affine image of a finite product of independent
uniform Euclidean-ball laws and Gaussian laws. Spherical surface
factors in ambient dimensions at least three are also permitted.
There is one coupling of $X$ with independent native blocks
$Y_1,Y_2,Y_3$ such that, for every polynomial $P$ of degree at most
three,
\begin{equation}\label{NC-eq:polynomial}
 P(X)-\E P(X)=\E\left[
 \sum_{k=1}^3 C^k(\E D^kP(X))[Y_1,\ldots,Y_k]
 \,\middle|\,X\right],\qquad C=3.
\end{equation}
The coupling is fixed before $P$, its Banach-valued coefficients,
or any joint convex loss is chosen. Equivalently it gives
\begin{equation}\label{NC-eq:joint}
 (A_1(X),A_2(X),A_3(X))\preceq_{\rm cx}
 \left(CY_1,\,
 2C^2\Sym(Y_1\otimes Y_2),\,
 6C^3\Sym(Y_1\otimes Y_2\otimes Y_3)\right).
\end{equation}
The stronger common mixed profile $(a_1,a_2,a_3)=(3,4,24)$
is available in place of $(C,C^2,C^3)$.

For a single uniform ball, a single spherical surface law in
ambient dimension at least three, or any affine image of such
a law, one may take $C=2$. The stronger common mixed profile
$(2,8/9,8)$ is available for these sources.

All constants are independent of dimension and factor count.
Singular Gaussian covariances and noninjective affine maps
are included. The references have exactly the law of $X-X'$,
where $X'$ is an independent source copy, and all derivatives
are averaged under the original source law.
\end{theorem}

The smaller degree-two constants of
Theorem~\ref{NT-thm:native-quadratic} remain available.
The all-degree native comparison for affine images of products
of one-dimensional logconcave laws in
\cite[Theorem \texttt{chaos:scalar-survival}]{ErcanCommonComparison}
also retains its stronger degree scope, including uniform
parallelotopes. The theorem above supplies compatible cubic
observables for multivariate ball and spherical factors.

\subsection{A dimension-free cubic harmonic bound}

For a unit vector $u\in\R^d$, define
\begin{equation}\label{NC-eq:harmonics}
 H_d(u)=u^{\otimes3}-\frac3{d+2}J_d(u),\qquad
 J_d(u)=\Sym(u\otimes I_d).
\end{equation}
Then
\begin{equation}\label{NC-eq:harmonic-trace}
 \operatorname{Tr}_{23}H_d(u)=0,\quad
 \|H_d(u)\|_{\rm HS}^2=\frac{d-1}{d+2},\quad
 \operatorname{Tr}_{23}J_d(u)=\frac{d+2}{3}u,\quad
 \langle H_d(u),J_d(u)\rangle=0.
\end{equation}

\begin{lemma}[Cubic harmonic amplitude]\label{NC-lem:harmonic}
For any unit vectors $\theta_1,\theta_2,\theta_3$ in $\R^d$,
$d\ge3$, put
\[
 T_\theta=\Sym(\theta_1\otimes\theta_2\otimes\theta_3),
 \qquad p_\theta(u)=\langle T_\theta,H_d(u)\rangle.
\]
Then
\begin{equation}\label{NC-eq:harmonic-maximum}
 \max_{\|u\|=1}p_\theta(u)\ge1/\sqrt{105}.
\end{equation}
\end{lemma}
\begin{proof}
Choose a three-dimensional subspace containing the three vectors
and perform the following contractions there. Put
$t=\operatorname{Tr}_{23}T_\theta$ and
$H=T_\theta-\frac35\Sym(t\otimes I_3)$, so $H$ is trace-free.
For $x=\langle\theta_1,\theta_2\rangle$,
$y=\langle\theta_1,\theta_3\rangle$ and
$z=\langle\theta_2,\theta_3\rangle$,
\[
 \|T_\theta\|_{\rm HS}^2
 =\frac{1+x^2+y^2+z^2+2xyz}{6},\qquad
 \|t\|^2=\frac{x^2+y^2+z^2+6xyz}{9}.
\]
Consequently
\[
 \|H\|_{\rm HS}^2
 =\|T_\theta\|_{\rm HS}^2-\frac35\|t\|^2
 =\frac{5+3(x^2+y^2+z^2)-2xyz}{30}\ge\frac16,
\]
where $2xyz\le2|xy|\le x^2+y^2$.

For $u$ uniform on the unit sphere of this subspace,
\[
 p_\theta(u)=H:u^{\otimes3}
       +\left(\frac35-\frac3{d+2}\right)t\cdot u.
\]
The two terms are orthogonal in $L^2$ by the fourth spherical
moment and the trace-free property. The sixth spherical moment gives
\[
 \E(H:u^{\otimes3})^2
 =\frac6{3\cdot5\cdot7}\|H\|_{\rm HS}^2\ge\frac1{105}.
\]
Indeed, write a standard three-dimensional Gaussian as its
independent radius and direction and apply Gaussian pairing.
Only the $3!$ pairings joining the two copies of $H$ survive;
every internal pairing takes a trace. Since $p_\theta$ is odd,
its positive maximum equals its absolute maximum and dominates
its $L^2$ norm. The ambient maximum is at least this one.
\end{proof}

\subsection{Two positive couplings with the same reference law}

Let $\mu$ be uniform on the radius-$r$ sphere in $\R^d$, $d\ge3$.
Write an independent native difference as $D=R\Theta$, with
uniform direction $\Theta$ independent of its radius. From
Lemma~\ref{NT-lem:sphere},
\[
 \ell=\E R=2r\gamma_d\ge4r/3.
\]
Put
\[
 h_d=\E|\Theta_1\cdot\Theta_2|\ge1/d,\qquad
 D_0=\ell^3h_d/d>0.
\]
The bound on $h_d$ uses $|t|\ge t^2$ on $[-1,1]$.

Sample three independent native differences $D_j=R_j\Theta_j$.
Fix a deterministic $1/1024$-net $\mathcal N_d$ on the unit
sphere, with a fixed ordering, and choose an independent Haar
orthogonal matrix $O$. Select the first maximizer of
$p_\Theta(u)$ on $O\mathcal N_d$ and set $V=ru$.
This finite selection is equivariant: replacing
$(\Theta_1,\Theta_2,\Theta_3,O)$ by
$(Q\Theta_1,Q\Theta_2,Q\Theta_3,QO)$ sends the selected direction
to $Qu$ and preserves the joint distribution. Hence $V$ is
exactly uniform on the sphere.

On the unit ball,
\[
 p_\theta(u)=\prod_{j=1}^3\langle\theta_j,u\rangle
 -\frac{
 \langle\theta_1,\theta_2\rangle\langle\theta_3,u\rangle+
 \langle\theta_1,\theta_3\rangle\langle\theta_2,u\rangle+
 \langle\theta_2,\theta_3\rangle\langle\theta_1,u\rangle}{d+2}.
\]
Its Lipschitz constant is at most $3+3/(d+2)\le18/5$.
Lemma~\ref{NC-lem:harmonic} therefore gives
\begin{equation}\label{NC-eq:net-amplitude}
 p_\Theta(u)\ge\frac1{\sqrt{105}}-\frac9{2560}\ge\frac3{32}.
\end{equation}
For the last inequality use $\sqrt{105}\le41/4$ and
$4/41-249/2560=31/104960>0$.

The symmetric cubic tensors fixed by the stabilizer of $u$ form
the span of $u^{\otimes3}$ and $J_d(u)$. Orthogonal invariance
therefore supplies constants $A,B$ with
\begin{equation}\label{NC-eq:net-regression}
 \E[\Sym(D_1\otimes D_2\otimes D_3)\mid u]
       =AH_d(u)+BJ_d(u).
\end{equation}
The radii are independent of the entire directional construction.
Contracting with $H_d(u)$ and using
\eqref{NC-eq:harmonic-trace}--\eqref{NC-eq:net-amplitude} yields
\begin{equation}\label{NC-eq:net-coefficients}
 A\ge3\ell^3/32,\qquad |B|/D_0\le3d/(d+2)\le3.
\end{equation}
For the second bound, trace \eqref{NC-eq:net-regression} and take
its inner product with $u$. This gives
\[
 B=\frac{\ell^3}{d+2}\E\left[
 \langle\Theta_1,\Theta_2\rangle\langle u,\Theta_3\rangle+
 \langle\Theta_1,\Theta_3\rangle\langle u,\Theta_2\rangle+
 \langle\Theta_2,\Theta_3\rangle\langle u,\Theta_1\rangle\right],
\]
whose absolute value is at most $3\ell^3h_d/(d+2)$.
The reference marginal remains the original product native law,
since it was sampled before defining the source.

A second coupling uses the same product reference marginal and sets
\[
 u=\operatorname{sign}\langle\Theta_2,\Theta_3\rangle\,\Theta_1,
 \qquad V=ru.
\]
The direction $u$ is uniform and independent of
$(\Theta_2,\Theta_3)$. Rotational invariance and a trace give
\[
 \E[\operatorname{sign}\langle\Theta_2,\Theta_3\rangle
               \,\Theta_2\otimes\Theta_3]=\frac{h_d}{d}I_d.
\]
It follows that
\begin{equation}\label{NC-eq:trace-regression}
 \E[\Sym(D_1\otimes D_2\otimes D_3)\mid u]=D_0J_d(u).
\end{equation}
Changing the sign of one reference block supplies the negative
of this tensor while preserving its full product marginal.

\begin{proposition}[An isolated cubic tensor]\label{NC-prop:pure-cubic}
The spherical source has a coupling to three independent native
blocks for which
\begin{equation}\label{NC-eq:pure-cubic}
 \E[Y_1\otimes Y_2\otimes Y_3\mid V]=A_3(V)/21,
\end{equation}
and every nonempty proper subset of the blocks has zero
conditional tensor.
\end{proposition}
\begin{proof}
The exact source tensor is
\[
 A_3(ru)=r^3H_d(u)-\frac{6r^3}{d(d+2)}J_d(u).
\]
Put $\alpha=r^3/21$ and choose
\[
 w=\alpha/A,\qquad
 \eta=\frac{-6\alpha/[d(d+2)]-wB}{D_0}.
\]
Use the coupling \eqref{NC-eq:net-regression} with probability $w$,
and \eqref{NC-eq:trace-regression}, with one block sign changed
if $\eta<0$, with probability $|\eta|$. For the remaining
probability take source and references independently. These
probabilities are valid, since
\begin{align}
 w+|\eta|
 &\le\frac{r^3}{21}\left(\frac4A+
                     \frac6{d(d+2)D_0}\right)\notag\\
 &\le\frac{r^3}{21\ell^3}\left(\frac{128}{3}+6\right)
 \le\frac{27}{64\cdot21}\frac{146}{3}
 =\frac{219}{224}<1.
 \label{NC-eq:mixture-budget}
\end{align}
Every branch has the same source and entire independent reference
marginals, so the branch probabilities remain those weights
conditional on the source. The symmetric cubic regression is
therefore exactly $A_3(V)/21$.

Randomly permute the three reference blocks. This preserves their
product distribution and makes the conditional ordered tensor
equal to its symmetrization. Next choose independent fair signs
$\epsilon_1,\epsilon_2$ and multiply the reference blocks by
\begin{equation}\label{NC-eq:subset-mask}
 (\epsilon_1,\epsilon_2,\epsilon_1\epsilon_2).
\end{equation}
Every fixed mask preserves the independent symmetric reference
law. Its full product is one, while every proper nonempty subset
has mean zero. Thus the cubic tensor is unchanged and all
the asserted lower subset tensors vanish.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,
 box/.style={draw,rounded corners,align=center,text width=4.7cm,
             minimum height=1.05cm,inner sep=6pt},
 arr/.style={-{Latex[length=2.5mm]},thick}]
 \node[box,draw=Ink,fill=Pale,text width=10.5cm] (native) at (0,3.1)
 {One spherical source marginal and one independent native reference marginal};
 \node[box,draw=Teal,fill=Teal!7] (harmonic) at (-2.9,1.25)
 {Rotated-net selection\\[3pt]
 $AH_d(u)+BJ_d(u)$,\quad $A\ge3\ell^3/32$};
 \node[box,draw=Amber,fill=Amber!7] (trace) at (2.9,1.25)
 {Signed inner product\\[3pt]
 $D_0J_d(u)$,\quad $D_0=\ell^3h_d/d$};
 \node[box,draw=Blue,fill=Blue!6,text width=7.3cm] (mix) at (0,-1)
 {Positive mixture\\[3pt]
 $A_3(ru)/21$,\qquad $w+|\eta|\le219/224$};
 \draw[arr,Teal] (native.south west) -- (harmonic.north);
 \draw[arr,Amber] (native.south east) -- (trace.north);
 \draw[arr,Teal] (harmonic.south) -- node[left] {$w$} (mix.north west);
 \draw[arr,Amber] (trace.south) -- node[right] {$|\eta|$ and a sign} (mix.north east);
\end{tikzpicture}
\caption{The two cubic components are matched by positive couplings with
identical source and product reference marginals. A sign change selects
the required trace direction, and an independent branch fills the
unused probability. Permutation and the masks
\eqref{NC-eq:subset-mask} preserve the full native reference law,
retain the cubic tensor, and remove every proper subset tensor.}
\label{NC-fig:cubic-couplings}
\end{figure}

\subsection{Compatible lower degrees and independent factors}

We first sharpen one coefficient already present in
Lemma~\ref{NT-lem:sphere}:
\begin{equation}\label{NC-eq:quadratic-coefficient}
 b_d\le\frac12.
\end{equation}
Indeed $\sqrt{1+t}\ge1+t/2-t^2/2$ for $|t|\le1$;
with $x=\sqrt{1+t}$ this is
$(x-1)^2(x+2)\ge0$. Since $\E T=0$, $\E T^2=1/d$,
\[
 \gamma_d\ge\frac{1-1/(2d)}{\sqrt2},\qquad
 b_d\le\frac{1-1/d}{2(1-1/(2d))^2}\le\frac12.
\]

For later use, one may independently enlarge every prefix
coefficient. If the current coefficients are $a_k$ and the desired
ones are $c_k\ge a_k$, choose independent signs $\eta_k$ of means
$a_k/c_k$, put $\eta_0=1$, and multiply block $k$ by
$\eta_{k-1}\eta_k$. The first $k$ masks multiply to $\eta_k$.
Each fixed mask preserves the entire product native marginal.
This proves the desired attenuation at every prefix, as in
\cite[Lemma \texttt{chaos:prefix-signs}]{ErcanCommonComparison}.

For a single sphere, mix its pair from
Lemma~\ref{NT-lem:sphere}, padded by a fresh independent third
block, with probability $9/16$, and
Proposition~\ref{NC-prop:pure-cubic} with probability $7/16$.
The first branch has zero cubic prefix and the second has zero
lower prefixes. The resulting common profile is
\begin{equation}\label{NC-eq:single-profile}
 \left(\frac{16a_d}{9},\frac{16b_d}{9},8\right)
       \le(2,8/9,8).
\end{equation}
Prefix attenuation gives the displayed mixed profile and then
$2^k$. Projection from the sphere in dimension $n+2$ proves
the ball assertion; applying an affine map to source and every
reference and then conditioning on the image proves the full
affine assertion. Appell tensors transform covariantly, and the
projected references have the native difference law.

\begin{lemma}[Every subset of three slots]\label{NC-lem:slots}
Every single spherical, ball, or Gaussian factor considered here
has a coupling to three independent native blocks such that,
for each nonempty subset $I\subseteq\{1,2,3\}$ of size $k$,
\begin{equation}\label{NC-eq:slots}
 \E\left[\bigotimes_{j\in I}Y_j\,\middle|\,X\right]
       =(4/17)^k A_k(X).
\end{equation}
\end{lemma}
\begin{proof}
We first construct an isolated tensor at each degree.

For degree one on the sphere, use a native difference $D=R\Theta$
and source $V=r\Theta$. Its conditional mean is $(\ell/r)V$.
An independent sign of mean $4r/(3\ell)\le1$ makes the mean
$(4/3)V$, preserving the native reference law. Project and
map affinely for ball factors. For a Gaussian factor, sample
$D\sim N(0,2\Sigma)$ and put $X=D/\sqrt2$; a sign of mean
$4/(3\sqrt2)$ gives the same conditional coefficient.

For degree two, the spherical pair has conditional tensor
$A_2/(2b_d)$. Multiply one block by a sign of mean $2b_d\le1$
and both blocks by a common independent fair sign. The
ordered tensor becomes $A_2$ and the individual means vanish.
Project for ball factors. For a Gaussian source, independent
$D_1,D_2\sim N(0,2\Sigma)$ with
$X=(D_1+D_2)/2$ already have conditional tensor $A_2(X)$;
a common fair sign removes their individual means.

For degree three on the sphere and ball use
Proposition~\ref{NC-prop:pure-cubic} and projection.
For a Gaussian source, take independent
$D_j\sim N(0,2\Sigma)$ and $X=(D_1+D_2+D_3)/\sqrt6$.
Write $c=\sqrt{2/3}$. Conditional on $X$, each block has
mean $cX$ and each off-diagonal covariance is $-c^2\Sigma$.
Gaussian conditioning therefore gives ordered tensor
$c^3A_3(X)$. The masks \eqref{NC-eq:subset-mask} remove
every proper subset, and a further sign of mean
$1/(21c^3)\le1$ gives $A_3(X)/21$. These calculations also
hold on the range of a singular covariance.

Now use the degree-one coupling in a uniformly selected slot
with probability $9/17$. Use the degree-two coupling in a
uniformly selected pair with probability $48/289$. Use the
degree-three coupling with probability $1344/4913$. Fill unused
slots independently, and take source and all reference blocks
independently in the remaining probability $152/4913$.
The four probabilities sum to one. Every branch has the same
source and product reference marginals.

For a specified singleton only its one-block branch contributes,
with coefficient $(9/17)(1/3)(4/3)=4/17$. For a specified
pair only its pair branch contributes, with coefficient
$(48/289)/3=(4/17)^2$. For the full triple the coefficient is
$(1344/4913)/21=(4/17)^3$. All other terms contain a fresh
centered block or a proper subset of an isolated coupling.
\end{proof}

This is the finite-degree factor assembly of
\cite[Theorem \texttt{chaos:vector-factors}]{ErcanCommonComparison}
with explicit coefficients. Take the couplings in
Lemma~\ref{NC-lem:slots} independently across factors.
For every ordered coordinate word of degree at most three,
distribute its positions among the factors. Conditional moments
multiply, while the Appell generating functions of independent
sources multiply. Thus the entire product satisfies
\[
 \E[Y_1\otimes\cdots\otimes Y_k\mid X]
       =(4/17)^k A_k(X),\qquad k=1,2,3.
\]
This includes the configurations with three positions in one
factor, two in one factor and one in another, or three distinct
factors. The full reference blocks remain independent native
differences of the product source. Affine maps and another
conditioning preserve all these assertions.

Apply \eqref{NC-eq:subset-mask} to remove the lower subsets,
and multiply one block by an independent sign of mean
$4913/5120$. The resulting isolated product cubic tensor is
\begin{equation}\label{NC-eq:product-cubic}
 \E[Y_1\otimes Y_2\otimes Y_3\mid X]=A_3(X)/80.
\end{equation}

\begin{proof}[Completion of Theorem~\ref{NC-thm:native-cubic}]
The single-factor statement was proved in
\eqref{NC-eq:single-profile}. For the full product class,
take the native degree-two coupling of
Theorem~\ref{NT-thm:native-quadratic}, with coefficients
$4/3$ and $(4/3)^2$, and pad it by an independent third block.
Use it with probability $4/9$, and use the isolated coupling
\eqref{NC-eq:product-cubic} with probability $5/9$.
The resulting coefficients are
\[
 \frac{4/3}{4/9}=3,\qquad
 \frac{(4/3)^2}{4/9}=4,\qquad
 \frac{40/3}{5/9}=24.
\]
The unused degrees in each branch have zero conditional tensors.
Prefix attenuation with factors $1,4/9,8/9$ gives $3^k$.

The Appell expansion \eqref{GE-eq:appell-expansion} now proves
\eqref{NC-eq:polynomial} for every polynomial of degree at most
three under this one coupling. A polynomial uses a finite
coefficient span, so arbitrary Banach-valued coefficients are
included. Conditional Jensen gives \eqref{NC-eq:joint} and
all simultaneous convex-loss statements.
\end{proof}

\begin{proposition}[Adding an identity tensor]
\label{NC-prop:identity-tensor}
Suppose the spherical source $V$ is coupled to $k\ge1$ independent
native blocks and
\[
 \E[\Sym(Y_1\otimes\cdots\otimes Y_k)\mid V]=M(V).
\]
There is a coupling to $k+2$ independent native blocks whose
conditional symmetric tensor is
\begin{equation}\label{NC-eq:identity-tensor}
 \frac{\ell^2h_d}{d}\Sym(M(V)\otimes I_d).
\end{equation}
Every proper nonempty subset tensor can additionally be made zero.
\end{proposition}
\begin{proof}
Choose fresh native differences $D=R\Theta$ and $D'=R'\Theta'$,
independently of the old coupling, and put
$\eta=\operatorname{sign}\langle\Theta,\Theta'\rangle$.
Multiply the old first block by $\eta$ and append $D,D'$.
For each fixed new pair, the sign change preserves the entire
old product reference marginal. All $k+2$ references therefore
remain independent with the native law. The source is independent
of the new pair, and
\[
 \E[\eta D\otimes D']=\ell^2h_d I_d/d.
\]
Taking conditional tensors and symmetrizing proves
\eqref{NC-eq:identity-tensor}. A uniform sign vector with full
product one has zero mean on every proper nonempty subset;
applying it to the reference blocks proves the last assertion.
\end{proof}

The projected densities proportional to
$(1-\|x\|^2/r^2)^{(d-n-2)/2}$ for integers $d\ge n+2$
inherit the single-factor result and its product extension.
This retains the precise nonnegative half-integer parameter
range of the spherical projection.

The construction uses a finite net, Haar rotation, independent
copies and signs, and the retained degree-two kernels. The net
can have exponential size in the factor dimension; no efficient
sampling claim follows. The exact mixture weights involve only
fixed expectations under these explicitly specified couplings.

General's all-degree scalar-product and Gaussian results,
its radial comparisons with their actual terminal references
and shifted derivative averages, and the earlier sharper
quadratic-variance bounds retain their existing scopes.
The remaining native target includes compatible degree four
for multivariate balls and joint degree two on arbitrary uniform
simplex sections. The latter source class remains broader than
the affine images treated here.

\section{Native comparison on simplices}
\label{SX-sec:simplex}

Normalizing coordinatewise exponential minima gives a native
comparison directly on a simplex. The residual exponential variables
remain independent of the normalized source, which makes the
conditional second tensor an exact centered quadratic tensor.
This avoids conditioning an ambient comparison and then changing
its reference marginal.

\begin{theorem}[Simplex laws and products]\label{SX-thm:simplex}
Let $\mu$ be uniform relative volume on an $m$-vertex simplex,
$m\ge2$, and put
\[
 C_m=\frac{1+\sqrt{(5m+3)/(m+1)}}2
 <\varphi:=\frac{1+\sqrt5}{2}.
\]
There is a coupling of $X\sim\mu$ with mutually independent native
differences $Y_1,Y_2\overset d=X-X'$ such that
\begin{equation}\label{SX-eq:comparison}
 P(X)-\mu P
 =\E\!\left[
 C_m(\mu DP)[Y_1]
 +C_m^2(\mu D^2P)[Y_1,Y_2]\mid X\right]
\end{equation}
for every polynomial of degree at most two. The coupling works
simultaneously for all Banach or matrix coefficients and all joint
convex losses. The dimension-independent constant $\varphi$ is
therefore also valid. These are sufficient constants; for a
segment ($m=2$), the earlier ball bound $C\le9/8$ is smaller and
remains available.

Every affine image of a finite product of uniform simplex laws has
the same assertion with $C=3$. Ball, Gaussian and spherical factors
from Theorem~\ref{NT-thm:native-quadratic} may be included, with
spherical ambient dimensions at least three. The sharper constants
of that theorem remain available for its original source class.
In particular the conclusion covers affine images of products of
Dirichlet laws with positive integer parameters.
\end{theorem}

\begin{lemma}[Normalized exponential minima]\label{SX-lem:minima}
For the uniform law on
$\Delta_{m-1}=\{x\in\R_+^m:\one^Tx=1\}$, there is a native pair
$D_1,D_2$ with
\begin{equation}\label{SX-eq:raw}
 \E[D_1\mid X]=\E[D_2\mid X]=bV,\qquad
 \E[D_1D_2^T\mid X]=a(VV^T-\Sigma),
\end{equation}
where $V=X-\one/m$, $\Sigma=\operatorname{Cov}X$, and
\begin{equation}\label{SX-eq:constants}
 b\ge\frac12,\qquad
 a\ge a_m:=\frac{m+1}{2(2m+1)}>\frac14.
\end{equation}
\end{lemma}
\begin{proof}
Draw two independent arrays of standard exponentials
$(E_{1i})_{i\le m}$ and $(E_{2i})_{i\le m}$. Set
\[
 M_i=\min(E_{1i},E_{2i}),\quad S=\sum_iM_i,\quad
 X_i=M_i/S,\quad Z_{ri}=E_{ri}-M_i,\quad T_r=\sum_iZ_{ri}.
\]
The $M_i$ are independent exponentials of rate two, so $X$ is
uniform on the simplex and is independent of
$S\sim\operatorname{Gamma}(m,\text{rate }2)$.
Memorylessness says that $(Z_{1i},Z_{2i})$ is equally likely to be
$(0,L_i)$ or $(L_i,0)$, where $L_i$ is standard exponential.
These pairs are independent over $i$ and independent of the whole
vector $M$.

The normalized rows
\[
 U_r=\frac{E_r}{\sum_iE_{ri}}
 =\alpha_r X+B_r,\qquad
 \alpha_r=\frac{S}{S+T_r},\qquad
 B_r=\frac{Z_r}{S+T_r}
\]
are independent uniform simplex points. Put $u=\one/m$ and
$W_r=B_r-(1-\alpha_r)u$. Then
\begin{equation}\label{SX-eq:residual}
 U_r-u=\alpha_rV+W_r,\qquad \one^TW_r=0.
\end{equation}
The variables $(\alpha_1,\alpha_2,W_1,W_2)$ are independent of $X$,
exchangeable in the row labels, and invariant under common
coordinate permutations. Therefore
\[
 \E W_r=0,\qquad
 \E[\alpha_1W_2]=\E[\alpha_2W_1]=0.
\]
For $b=\E\alpha_1=\E\alpha_2$ and $a=\E\alpha_1\alpha_2$,
\[
 \E[U_r-u\mid X]=bV,\qquad
 \E[(U_1-u)(U_2-u)^T\mid X]
 =aVV^T+\E W_1W_2^T.
\]
Independence of $U_1,U_2$ forces
$\E W_1W_2^T=-a\Sigma$. Draw independent uniform simplex points
$U'_1,U'_2$, independent of everything above, and put
$D_r=U_r-U'_r$. The two differences are independent with their
native law, and the preceding identities give~\eqref{SX-eq:raw}.
The second identity is an ordered tensor identity.

For the constants, $R=T_1+T_2=\sum_iL_i$ and $G=2S$ are independent
$\operatorname{Gamma}(m,\text{rate }1)$ variables. Pointwise,
\[
 \frac{\alpha_1+\alpha_2}{2}
 \ge\frac{S}{S+R/2}=\frac{G}{G+R},\qquad
 \alpha_1\alpha_2\ge\left(\frac{G}{G+R}\right)^2.
\]
The first inequality is convexity of $t\mapsto S/(S+t)$; the second
uses $(S+T_1)(S+T_2)\le(S+R/2)^2$. Since $G/(G+R)$ has the
$\operatorname{Beta}(m,m)$ law, its first two moments prove
\eqref{SX-eq:constants}.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \fill[Teal!25] (0,0) rectangle (1,1.3);
 \fill[Amber!25] (0,1.3) rectangle (1,2.3);
 \fill[Teal!25] (1.6,0) rectangle (2.6,1.3);
 \draw[Ink] (0,0) rectangle (1,2.3);
 \draw[Ink] (1.6,0) rectangle (2.6,1.3);
 \node at (.5,.65) {$M_i$};
 \node at (.5,1.8) {$L_i$};
 \node at (2.1,.65) {$M_i$};
 \node[below] at (.5,0) {$E_{1i}$};
 \node[below] at (2.1,0) {$E_{2i}$};
 \node[anchor=north,align=center,text width=3.2cm] at (1.3,-.55)
 {Fair winning row;\\independent gap.};
 \draw[->,thick,Teal] (3.1,1.1) -- (4,1.1);
 \node[draw=Ink,rounded corners,fill=Pale,align=left,text width=6.1cm,
       inner sep=9pt] at (7.4,1)
 {$X=M/S$ is uniform on the simplex.\\[5pt]
  $U_r-u=\alpha_r(X-u)+W_r$.\\[5pt]
  $(\alpha_1,\alpha_2,W_1,W_2)$ is independent of $X$.\\[5pt]
  Independent normalized rows force
  $\E W_1W_2^T=-a\Sigma$.};
\end{tikzpicture}
\caption{The normalized minimum construction. The two residual
arrays have at most one positive entry at each coordinate. Their
independence from the minimum vector survives normalization into
the source and its total mass. This gives the exact covariance
correction in the same coupling.}
\label{SX-fig:minima}
\end{figure}

\begin{proof}[Proof of the one-simplex assertion of
Theorem~\ref{SX-thm:simplex}]
Prefix signs can reduce the first and second coefficients in
\eqref{SX-eq:raw} to $1/2$ and $a_m$ independently.
Indeed, take independent signs $\epsilon_1,\epsilon_2$ with means
$1/(2b)$ and $a_m/a$, and replace
$D_1,D_2$ by $\epsilon_1D_1,\epsilon_1\epsilon_2D_2$.
Every fixed mask preserves the product native law; its first and
second prefix means are attenuated by the desired factors.

A second coupling has first regression $V$ and second regression
zero: use $D_1=X-X'$ and a fresh independent native $D_2$.
Mix the normalized-minimum coupling with this linear coupling,
using weight $w$ for the former. Both branches have the same source
and independent native reference marginals. The regressions become
$(1-w/2)V$ and $wa_m(VV^T-\Sigma)$.
For $C=C_m$ and
\[
 w=\frac1{2a_mC^2}=2-\frac2C,
\]
the relation $C^2-C=(4a_m)^{-1}$ gives
$1-w/2=1/C$ and $wa_m=1/(2C^2)$.
Here $1<C<2$, so $0<w<1$. Finally,
\[
 P(X)-\mu P
 =(\mu DP)[V]+\tfrac12(\mu D^2P)[VV^T-\Sigma]
\]
for every quadratic polynomial. This proves
\eqref{SX-eq:comparison}. Prefix attenuation permits the larger
constant $\varphi$.
\end{proof}

\begin{lemma}[Product assembly at constant three]\label{SX-lem:products}
Suppose each independent centered factor $V_j$ admits an ordered
native coupling as in~\eqref{SX-eq:raw}, with $b_j\ge1/2$ and
$a_j\ge1/4$. Then their product admits the common quadratic
comparison with $C=3$.
\end{lemma}
\begin{proof}
Put $\gamma=1/4$. Independently of each factor coupling choose
a sign pair with singleton means
$r_j=\gamma/b_j\le1/2$ and product mean
$s_j=\gamma^2/a_j\le1/4$. Its four probabilities are
\[
 \PP(\delta_{1j}=s,\delta_{2j}=t)
 =\frac{1+(s+t)r_j+st\,s_j}{4},
 \qquad s,t\in\{-1,1\}.
\]
They are nonnegative because $1-2r_j+s_j\ge0$ and $1-s_j\ge0$.
The masked pair has singleton regressions $\gamma V_j$
and second regression $\gamma^2(V_jV_j^T-\Sigma_j)$.
Every fixed sign mask preserves the independent native references.

Use these constructions independently across factors. The
cross-factor ordered blocks have conditional means
$\gamma^2V_iV_j^T$. Thus the assembled reference pair has first
regression $\gamma V$ and second regression
$\gamma^2(VV^T-\Sigma)$ for the whole product.
Mix it with the trivial first-slot linear coupling above, using
weight $8/9$ for the assembled coupling. The resulting regressions
are
\[
 \left(\frac89\frac14+\frac19\right)V=\frac13V,\qquad
 \frac89\frac1{16}(VV^T-\Sigma)
 =\frac1{18}(VV^T-\Sigma).
\]
These are exactly the common constant $C=3$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{SX-thm:simplex}]
Lemma~\ref{SX-lem:minima} supplies the factor hypotheses in
Lemma~\ref{SX-lem:products}. The ball, sphere and Gaussian
couplings in the proof of Theorem~\ref{NT-thm:native-quadratic}
also satisfy those hypotheses. Affine pullback of polynomials and
a final conditioning on the image preserve the identities and
send each reference to the native difference of that image.
Grouping coordinates of a uniform point on
$\Delta_{n_1+\cdots+n_r-1}$ into blocks of positive integer sizes
$n_1,\ldots,n_r$ gives
$\operatorname{Dirichlet}(n_1,\ldots,n_r)$, proving the final assertion.
\end{proof}

\begin{remark}[The remaining affine-section problem]\label{SX-rem:sections}
The theorem treats a whole simplex and its affine images.
An arbitrary affine section of a simplex can represent any bounded
polytope by the retained slack-coordinate reduction
\cite[Theorem \texttt{sections:uniform-reduction}]{ErcanCommonComparison}.
On a conditioned exponential fibre, the coordinatewise residuals
need not be independent of the normalized source. The proof above
therefore does not extend automatically to those sections.
It also makes no assertion about noninteger Dirichlet parameters.
\end{remark}

\subsection{A cubic comparison from the same normalized source}

Three normalized exponential rows give an exact cubic tensor with
a different trace coefficient from the Appell tensor. A separate
native coupling corrects that coefficient with positive mixture
weights.

\begin{theorem}[Cubic comparison on simplex products]
\label{SX-thm:cubic}
A uniform simplex law has one common native comparison through
degree three with $C=5/2$:
\begin{equation}\label{SX-eq:cubic-comparison}
 P(X)-\mu P
 =\E\!\left[\sum_{k=1}^3 C^k(\mu D^kP)
       [Y_1,\ldots,Y_k]\mid X\right]
\end{equation}
for every polynomial of degree at most three, where the three
$Y_j$ are mutually independent native differences.
For every affine image of a finite independent product of
uniform simplex, ball, Gaussian and the retained spherical
factors, $C=5$ suffices. This includes products of
positive-integer-parameter Dirichlet laws.
The smaller quadratic constants in Theorem~\ref{SX-thm:simplex}
and the earlier ball and Gaussian constants retain their scopes.
\end{theorem}

\begin{lemma}[The exact third tensor of normalized minima]
\label{SX-lem:cubic-minima}
For a uniform point $X$ on $\Delta_{m-1}$, $m\ge2$, put
$u=\one/m$, $Z=X-u$, $\Sigma=\operatorname{Cov}X$, and
\[
 A_3(X)=Z^{\otimes3}-3\Sym(Z\otimes\Sigma)-\mu_3,\qquad
 \mu_3=\E Z^{\otimes3}.
\]
There is a coupling to three independent native references with
\begin{equation}\label{SX-eq:cubic-minima}
 \E[D_1\otimes D_2\otimes D_3\mid X]
 =a\left[A_3(X)+\frac6{m+2}\Sym(Z\otimes\Sigma)\right],
 \qquad a\ge\frac1{27}.
\end{equation}
\end{lemma}
\begin{proof}
Use three independent standard exponential arrays and set
$M_i=\min_{r\le3}E_{ri}$, $S=\sum_iM_i$ and $X=M/S$.
The residuals $R_{ri}=E_{ri}-M_i$ are independent of $M$.
At each coordinate one fair row is zero and the other two
residuals are independent standard exponentials.
Let
\[
 T_r=\sum_iR_{ri},\quad
 \alpha_r=\frac{S}{S+T_r},\quad
 W_r=\frac{P_mR_r}{S+T_r},\quad P_m=I-J/m.
\]
Then the normalized rows satisfy $U_r-u=\alpha_rZ+W_r$.
They are independent uniform simplex points. Subtract independent
uniform simplex points $U'_r$ to obtain native references
$D_r=U_r-U'_r$. The coefficients and residuals are independent
of $X$.

For $t_r\ge0$ and $T=t_1+t_2+t_3$, one coordinate of the residual
array has Laplace transform
\begin{equation}\label{SX-eq:residual-Laplace}
 L(t)=\frac13\sum_{\ell=1}^3\prod_{r\ne\ell}(1+t_r)^{-1}
 =\frac{3+T}{3\prod_r(1+t_r)}.
\end{equation}
Under this tilt, its mixed covariance and third cumulant are
\[
 \partial_{t_2}\partial_{t_3}\log L
 =-\frac1{(3+T)^2},\qquad
 -\partial_{t_1}\partial_{t_2}\partial_{t_3}\log L
 =-\frac2{(3+T)^3}.
\]
Coordinates remain independent under the tilt. The projection
$P_m$ removes their common means. If
$\mathcal T_3=\sum_i(P_me_i)^{\otimes3}$, this gives
\[
 \E[P_mR_2\otimes P_mR_3\,e^{-\sum_rt_rT_r}]
 =-\frac{L(t)^m}{(3+T)^2}P_m,
\]
\[
 \E[P_mR_1\otimes P_mR_2\otimes P_mR_3\,
                e^{-\sum_rt_rT_r}]
 =-\frac{2L(t)^m}{(3+T)^3}\mathcal T_3.
\]
Write $(m)_k=m(m+1)\cdots(m+k-1)$ and
\[
 \mathcal I=\int_{\R_+^3}
       \frac{\prod_r(1+t_r)^{-m}}{(3+T)^3}\,dt.
\]
The identity
$\E[S^ke^{-TS}]=(m)_k3^m/(3+T)^{m+k}$,
together with the Laplace representation of the three reciprocal
denominators, yields
\begin{align}
 a:=\E\alpha_1\alpha_2\alpha_3&=(m)_3\mathcal I,
       \label{SX-eq:cubic-integral}\\
 \E[\alpha_1W_2\otimes W_3]&=-m\mathcal I P_m
       =-a\frac m{m+2}\Sigma,\nonumber\\
 \E[W_1\otimes W_2\otimes W_3]&=-2\mathcal I\mathcal T_3
       =-a\mu_3.\nonumber
\end{align}
Here
$\Sigma=P_m/[m(m+1)]$ and
$\mu_3=2\mathcal T_3/(m)_3$, obtained by expanding the
Dirichlet moment formula
$\E\prod_iX_i^{k_i}=\prod_i k_i!/(m)_{\sum_i k_i}$.
The integrated residual products are bounded in absolute value
by products of normalized row masses, which justifies Fubini
also for their signed entries.
All terms with one residual vanish by coordinate symmetry and
zero coordinate sum. Expanding the product of
$\alpha_rZ+W_r$ and averaging the primed rows proves
\eqref{SX-eq:cubic-minima}.

Finally, $R=T_1+T_2+T_3$ has law
$\operatorname{Gamma}(2m,\text{rate }1)$ and is independent of
$G=3S\sim\operatorname{Gamma}(m,\text{rate }1)$.
Arithmetic-geometric mean gives
\[
 a\ge\E\left(\frac G{G+R}\right)^3
 =\frac{(m)_3}{(3m)_3}\ge\frac1{27}.
\]
\end{proof}

\begin{lemma}[A native simplex trace tensor]\label{SX-lem:trace}
There is a coupling to three independent native references
whose ordered cubic tensor is
$\tau\Sym(Z\otimes\Sigma)$, whose every nonempty proper subset
tensor is zero, and for which
\begin{equation}\label{SX-eq:trace-lower}
 \tau\ge\frac1{\sqrt{m-1}}.
\end{equation}
The negative of the same tensor is also attainable.
\end{lemma}
\begin{proof}
Take $D_1=X-X'$ and fresh independent native references $D_2,D_3$.
Put $\eta=\operatorname{sign}\langle D_2,D_3\rangle$ and replace
$D_1$ by $\eta D_1$. Conditional on the last two references,
the symmetric law of the first is unchanged, so the independent
native reference marginal is preserved.
The third tensor is $Z\otimes B$, where
$B=\E[\eta D_2D_3^T]$.
Exchange of the last two references makes $B$ symmetric.
Coordinate permutations and zero coordinate sum therefore give
\[
 B=\frac{\E|\langle D_2,D_3\rangle|}{m-1}P_m
   =\tau\Sigma,\qquad
 \tau=\frac{m(m+1)}{m-1}\E|\langle D_2,D_3\rangle|.
\]
A uniform permutation of the three slots symmetrizes the
ordered tensor. Every proper nonempty subset has zero conditional
tensor: $\E\eta=0$ and $\E[\eta D_2]=\E[\eta D_3]=0$ by sign
symmetry. Flipping one slot gives the negative tensor.

We prove the lower bound locally. A symmetric one-dimensional
logconcave variable $W$ satisfies
\begin{equation}\label{SX-eq:logconcave-moment}
 \E W^2\le2(\E|W|)^2.
\end{equation}
Indeed, for its density $f$ on the positive half-line, concavity
of $\log f$ makes
$\int_0^\infty f(t+u)/f(t)\,du$ decreasing in $t$.
Thus the survival function $s(t)=\PP(|W|>t)$ has increasing
hazard and is logconcave. Since $s(0)=1$,
$s(t+u)\le s(t)s(u)$, and integration gives
$\E|W|^2/2\le(\E|W|)^2$.
Approximation handles a finite endpoint or a nonsmooth density.

A native simplex difference is symmetric and logconcave on
$H=\one^\perp$, with covariance $\lambda I_H$,
$\lambda=2/[m(m+1)]$. Let $d=m-1$ and let $G$ be standard
Gaussian on $H$. Applying~\eqref{SX-eq:logconcave-moment}
to the one-dimensional projections and then averaging gives
\[
 \sqrt{2/\pi}\,\E\|D\|
 =\E_G\E_D|\langle G,D\rangle|
 \ge\sqrt{\lambda/2}\,\E\|G\|
 \ge\sqrt{\lambda d/\pi}.
\]
The last inequality follows from
$\|G\|\ge d^{-1/2}\sum_i|G_i|$.
Consequently $\E\|D\|\ge\sqrt{\lambda d/2}$.
One more conditional application of
\eqref{SX-eq:logconcave-moment} yields
\[
 \E|\langle D_2,D_3\rangle|
 \ge\sqrt{\lambda/2}\,\E\|D_2\|
 \ge\lambda\sqrt d/2,
\]
which proves~\eqref{SX-eq:trace-lower}.
\end{proof}

\begin{proposition}[An isolated simplex cubic tensor]
\label{SX-prop:isolated-cubic}
The uniform simplex law admits three independent native references
with ordered conditional tensor $A_3(X)/29$ and every nonempty
proper subset tensor zero.
\end{proposition}
\begin{proof}
Apply a product-one sign mask to
Lemma~\ref{SX-lem:cubic-minima}; the full cubic tensor stays
unchanged and every proper subset vanishes.
Put $\delta=6/(m+2)$. Mix that coupling with the negative trace
coupling of Lemma~\ref{SX-lem:trace}, using respective weights
\[
 w=(1+a\delta/\tau)^{-1},\qquad
 1-w=(a\delta/\tau)(1+a\delta/\tau)^{-1}.
\]
Both branches have the same source and product reference
marginals. The trace terms cancel, leaving $d_mA_3$, with
\[
 d_m^{-1}=a^{-1}+\delta/\tau
 \le27+\frac{6\sqrt{m-1}}{m+2}
 \le27+\sqrt3<29.
\]
The middle expression is maximized at $m=4$.
An independent final sign attenuates the coefficient to $1/29$
and preserves all the vanishing proper subsets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{SX-thm:cubic}]
First consider one simplex. Extend its quadratic coupling with
constant $\varphi$ by an independent third native block.
Mix it with Proposition~\ref{SX-prop:isolated-cubic},
using respective weights $2/3$ and $1/3$.
The first three prefix tensors have coefficients
\[
 \frac2{3\varphi},\qquad \frac1{3\varphi^2},\qquad \frac1{87}.
\]
These dominate $2/5$, $2/25$ and $4/375$, respectively.
The first two follow from $\varphi<5/3$ and the last from
$375>348$. Prefix signs attenuate them to exactly
$1/(C^kk!)$, $k=1,2,3$, for $C=5/2$.
The Appell expansion proves~\eqref{SX-eq:cubic-comparison}.

For products, each factor has isolated native ordered tensors
$A_1$, $A_2/4$ and $A_3/29$, with all proper subsets zero.
For simplex factors use Lemma~\ref{SX-lem:minima} and
Proposition~\ref{SX-prop:isolated-cubic}.
For ball, sphere and Gaussian factors, the proof of
Lemma~\ref{NC-lem:slots} already constructs the stronger isolated
ordered tensors $(4/3)A_1$, $A_2$ and $A_3/21$, with the stated
vanishing proper subsets. Further independent signs attenuate
them to the required common coefficients.

Put $c=1/6$. Activate each singleton with weight $c$, each pair
with weight $4c^2$, and all three slots with weight $29c^3$.
Fill inactive slots with independent native references. Since
\[
 3c+12c^2+29c^3=\frac{209}{216}<1,
\]
the remaining weight can use source and references independently.
Every nonempty subset $I$ of slots now has conditional ordered
tensor $c^{|I|}A_{|I|}$. Independent factor couplings assemble
because Appell tensors multiply for independent sources.
In particular the third tensor for the whole product is
$A_3/216$. A product-one mask kills its proper subsets.

Mix this isolated global cubic coupling with the product quadratic
coupling of Theorem~\ref{SX-thm:simplex}, using respective weights
$2/5$ and $3/5$. The prefix coefficients become
\[
 \frac15,\qquad \frac1{30},\qquad \frac1{540},
\]
which dominate $1/5$, $1/50$, $1/750$.
Prefix attenuation therefore gives common constant $C=5$.
Affine images follow by the same conditioning argument as before.
\end{proof}

The third-row computation identifies the contraction term that
normalization changes, and the trace coupling corrects it with
positive weights. Higher degrees require the analogous identities
for their additional contractions and quantitative control of the
coefficient growth. Arbitrary affine simplex sections still
require a different conditional residual construction.

\section{Exact costs for categorical native references}
\label{CAT:section}

The prescribed reference distribution is a substantive constraint.
Uniform rank-one matroid bases have dimension-independent complete
entropy and common Gaussian polynomial comparisons. Their native
ordinary-derivative comparison has the following exact quadratic cost.

Let $m\ge3$, let $X=e_I$ for $I$ uniform on $[m]$, and set
\[
 u=\mathbf1/m,\qquad P_m=I_m-\mathbf1\mathbf1^T/m,\qquad
 Z=X-u,\qquad \Sigma=P_m/m.
\]
The centered second Appell tensor is
\begin{equation}
 A_2(X)=ZZ^T-\Sigma=P_m\operatorname{diag}(Z)P_m.
 \label{CAT:appell}
\end{equation}
A native difference is $Y=e_A-e_B$ with $A,B$ independent uniform
labels. Throughout, $Y_1,Y_2$ have this law independently and
$T=\Sym(Y_1Y_2^T)$.

\begin{theorem}[Exact categorical tensor comparison]
\label{CAT:quadratic}
The least $a_2$ for which
\[
 A_2(X)\preceq_{\mathrm{cx}}2a_2T
\]
holds on the full symmetric matrix space is
\begin{equation}
 c_m=\frac{m(m-2)}{2(2m-3)}.
 \label{CAT:exact-constant}
\end{equation}
There is one coupling with coefficient profile
\begin{equation}
 a_{1,m}=\frac{m^2}{m^2-3m+5},\qquad a_{2,m}=c_m
 \label{CAT:mixed-profile}
\end{equation}
for every polynomial of degree at most two. Consequently
$C_m=\max\{a_{1,m},\sqrt{c_m}\}$ is a valid common exponential
profile $C_m^k$. For $m\ge9$, the exact least common constant is
\begin{equation}
 C_m=\sqrt{\frac{m(m-2)}{2(2m-3)}}\sim\frac{\sqrt m}{2}.
 \label{CAT:common-optimum}
\end{equation}
All comparisons permit arbitrary finite families of polynomials,
Banach-valued coefficients and joint convex losses.
\end{theorem}
\begin{proof}
For necessity use the convex function
$\Phi(M)=\max_iM_{ii}$.
Its value on every source tensor is $(m-1)(m-2)/m^2$.
The reference has $T_{ii}=Y_{1i}Y_{2i}$.
Its diagonal maximum is one precisely when the two nonzero
unoriented edges meet and their orientation product is positive
at a common endpoint; otherwise it is zero. For opposite
orientations on an identical edge, $m\ge3$ leaves a zero
coordinate. The probabilities of exactly one common endpoint
and of identical nonzero edges are, respectively,
\[
 \frac{4(m-1)(m-2)}{m^3},
 \qquad
 \frac{2(m-1)}{m^3}.
\]
Half of each type has positive product, so
\begin{equation}
 \E\max_iT_{ii}=\frac{(m-1)(2m-3)}{m^3}.
 \label{CAT:diagonal-witness}
\end{equation}
Conditional Jensen therefore forces $a_2\ge c_m$.

For sufficiency draw the independent references first.
Select $I$ among maximizers of $T_{ii}$, using an equivariant
tie rule. Permutation invariance makes $I$ uniform.
The matrix $\E[T\mid I=i]$ has zero row sums and is invariant
under all permutations fixing $i$. Its trace is independent of
$i$, and hence zero because $\E\tr T=0$.
On $\mathbf1^\perp$, the stabilizer splits into the line
spanned by $e_i-u$ and the standard representation on the other
coordinates. The invariant symmetric matrices form a
two-dimensional space, whose trace-zero part is the line
spanned by $A_2(e_i)$. This remains valid at $m=3$, where the
two one-dimensional representations are distinct.
Thus $\E[T\mid I=i]=bA_2(e_i)$.
Since $T_{II}=\max_jT_{jj}$, \eqref{CAT:diagonal-witness} gives
\[
 b=\frac{2m-3}{m(m-2)}=\frac1{2c_m}.
\]
This proves the full tensor comparison.

For compatibility with degree one, refine the selector by first
maximizing $T_{ii}$, then maximizing $Y_{1i}$ among those indices,
then choosing uniformly among the remaining ties.
The quadratic regression is unchanged.
Equivariance makes $\E[Y_1\mid I=i]$ a multiple of $e_i-u$.
Fix $Y_1=e_a-e_b$, $a\ne b$. The selected value $Y_{1I}$ is
one except for the following ordered pairs defining $Y_2$:
\[
\begin{array}{c|c|c}
Y_2&\text{number}&Y_{1I}\\ \hline
e_c-e_a,\ c\notin\{a,b\}&m-2&0\\
e_c-e_b,\ c\notin\{a,b\}&m-2&-1\\
e_b-e_a&1&0 .
\end{array}
\]
Consequently its conditional expectation is
$1-(3m-5)/m^2$.
The probability $Y_1\ne0$ and the distinguished coordinate
$(e_i-u)_i$ are both $(m-1)/m$, so
\[
 \E[Y_1\mid X]
 =\frac{m^2-3m+5}{m^2}(X-u).
\]
Together with the quadratic regression and the Appell expansion,
this proves \eqref{CAT:mixed-profile}.
The references retain their independent native law because
only the source label was selected after drawing them.

For completeness, larger prefix coefficients are obtained on
the same coupling as follows. Choose independent signs
$\varepsilon_1,\varepsilon_2$, independent of the coupling, with
means $a_{1,m}/C$ and $c_m/C^2$. Replace $Y_1$ by
$\varepsilon_1Y_1$ and $Y_2$ by
$\varepsilon_1\varepsilon_2Y_2$.
Each fixed sign mask preserves the product of the symmetric
reference laws, while the first and second prefix tensors are
attenuated by the desired factors.
This gives the common exponential profile whenever
$C\ge\max\{a_{1,m},\sqrt{c_m}\}$.

Finally, $c_m\ge a_{1,m}^2$ is equivalent to nonnegativity of
\[
 m^5-12m^4+37m^3-68m^2+85m-50.
\]
At $m=9+x$ this is
\[
 x^5+33x^4+415x^3+2389x^2+5665x+2497>0
 \qquad(x\ge0).
\]
The tensor lower bound then proves exactness in
\eqref{CAT:common-optimum}.
\end{proof}

The mixed profile is valid also for $3\le m\le8$; sharpness
of its resulting common exponential constant is not asserted
in those dimensions. The matrix tensor statement contains more
information than separate scalar quadratic inequalities.

\begin{theorem}[A marginal obstruction in all degrees]
\label{CAT:all-degrees}
Suppose a finite Boolean source has a coordinate of mean
$p\in(0,1)$ and admits one native ordinary-derivative comparison
in all degrees with exponential profile $C^k$. Then
\begin{equation}
 C\ge
 \frac1{2p(1-p)
 \sqrt{\log^2((1-p)/p)+\pi^2}}.
 \label{CAT:bernoulli-bound}
\end{equation}
In particular, for the uniform categorical source,
\begin{equation}
 C\ge
 \frac{m^2}{2(m-1)\sqrt{\log^2(m-1)+\pi^2}}
 \sim\frac{m}{2\log m}.
 \label{CAT:all-degree-growth}
\end{equation}
The first conclusion holds irrespective of the dependence
among the Boolean coordinates.
\end{theorem}
\begin{proof}
The coordinate Appell polynomials have generating function
\[
 \sum_{k\ge0}\frac{A_k^p(x)}{k!}t^k
 =\frac{e^{tx}}{1-p+pe^t}.
\]
For $k\ge1$, centering gives
$pA_k^p(1)+(1-p)A_k^p(0)=0$ and therefore
\[
 \frac{\E|A_k^p(X)|}{k!}
 =2(1-p)\left|\frac{A_k^p(0)}{k!}\right|.
\]
The coordinate of a native difference has absolute mean
$q=2p(1-p)$. The required conditional prefix regression
and independence of the native blocks give
\[
 2(1-p)\left|\frac{A_k^p(0)}{k!}\right|
 \le (Cq)^k.
\]
The function $(1-p+pe^t)^{-1}$ has simple poles at
$\log((1-p)/p)+(2j+1)i\pi$, $j\in\mathbb Z$.
Its Taylor radius at zero is exactly
$\sqrt{\log^2((1-p)/p)+\pi^2}$.
Cauchy--Hadamard applied to the preceding inequalities proves
\eqref{CAT:bernoulli-bound}. Substitute $p=1/m$ and take the
asymptotic limit to obtain \eqref{CAT:all-degree-growth}.
\end{proof}

These sources are uniform bases of rank-one uniform matroids,
and can also be realized as uniformly chosen one-edge forests.
They retain the dimension-independent complete half-marginal
entropy inequality and the common Gaussian polynomial profile
$(\pi/\sqrt2)^k$ from the matrix-inequality manuscript.
Theorems~\ref{CAT:quadratic} and~\ref{CAT:all-degrees} quantify
the additional cost of requiring the reference marginal to be
the source's own independent difference.

The continuous log-concave question remains distinct:
uniform measure on simplex vertices is not uniform Lebesgue
measure on a simplex or an affine section.
The independent occupancy reference for categorical laws in
General's Theorem~\textup{finite:categorical}, and its Hoeffding
coefficient expansion, retain their separate stronger scope.
The native reference and the ordinary derivative tensors
are both fixed in the present results.

\section{A unitary-equivariant obstruction on the simplex}
\label{UL-sec:unitary}

A uniform simplex point is the vector of squared moduli of a
uniform complex unit vector. This identifies its native differences
as diagonals of differences of independent rank-one projections.
Requiring a comparison to respect full unitary covariance at that
lifted level imposes additional noncommutative moment identities.
The next theorem quantifies their cost, even though
Theorem~\ref{SX-thm:simplex} supplies a dimension-free comparison
for the coordinate source itself.

\begin{theorem}[The cost of full unitary covariance]
\label{UL-thm:obstruction}
Let $m\ge3$, let $U$ be uniform on the complex unit sphere,
and put
\[
 P=UU^*,\qquad X_i=|U_i|^2,\qquad
 Z=X-\one/m,\qquad
 \Sigma=\frac{mI-J}{m^2(m+1)}.
\]
Let $H_1,H_2$ be independent, each distributed as
$VV^*-WW^*$ for independent uniform complex unit vectors $V,W$.
Suppose a coupling of $U,H_1,H_2$ is jointly invariant under
\[
 (U,H_1,H_2)\longmapsto(QU,QH_1Q^*,QH_2Q^*),
 \qquad Q\in U(m),
\]
and satisfies, for some $a_2>0$,
\begin{equation}\label{UL-eq:diagonal}
 2a_2\,\E[(H_1)_{ii}(H_2)_{ii}\mid X]
 =Z_i^2-\Sigma_{ii},\qquad 1\le i\le m.
\end{equation}
Then
\begin{equation}\label{UL-eq:lower}
 a_2^2\ge\frac{(m-2)^2(m+1)}{8(m^2-2)}.
\end{equation}
Consequently a common exponential profile $C^k$ for such a lift
requires
\[
 C\ge
 \left[\frac{(m-2)^2(m+1)}{8(m^2-2)}\right]^{1/4}
 \sim(m/8)^{1/4}.
\]
Only the coordinate-square identities are assumed; no first-degree
regression is needed for this obstruction.
\end{theorem}

\begin{proof}
Let $g_i(U)=\E[(H_1)_{ii}(H_2)_{ii}\mid U]$.
Equivariance under diagonal phase matrices makes $g_i$ invariant
under the separate coordinate phases. It is therefore measurable
with respect to $X$, so~\eqref{UL-eq:diagonal} also holds
conditional on $U$.

Full unitary equivariance extends that identity to every unit
vector $v$. By homogeneity, for every $z\in\mathbb C^m$,
\begin{equation}\label{UL-eq:quartic}
\begin{split}
 2a_2\,\E[(z^*H_1z)(z^*H_2z)\mid U]
 ={}&(z^*Pz)^2-\frac2m\|z\|^2(z^*Pz)\\
 &+\frac{2}{m^2(m+1)}\|z\|^4.
\end{split}
\end{equation}
To choose versions simultaneously, first use a countable dense
collection of unit vectors and then polynomial continuity of the
conditional fourth tensor.

Apply the complex Laplacian
$\Delta_{\mathbb C}=\sum_i\partial_{z_i}\partial_{\bar z_i}$.
For traceless Hermitian $A,B$,
\[
 \Delta_{\mathbb C}[(z^*Az)(z^*Bz)]
 =z^*(AB+BA)z.
\]
Since $P^2=P$ and $\tr P=1$,
\[
 \Delta_{\mathbb C}(z^*Pz)^2=4z^*Pz,\qquad
 \Delta_{\mathbb C}\|z\|^4=2(m+1)\|z\|^2,
\]
\[
 \Delta_{\mathbb C}[\|z\|^2(z^*Pz)]
 =(m+2)z^*Pz+\|z\|^2.
\]
The matrices $H_j$ are traceless, so~\eqref{UL-eq:quartic}
forces the anticommutator regression
\begin{equation}\label{UL-eq:anticommutator}
 \E[H_1H_2+H_2H_1\mid U]
 =\frac{1-2/m}{a_2}\left(P-\frac Im\right).
\end{equation}

The fourth moment of a uniform complex unit vector gives
\[
 \E[VV^* A VV^*]
 =\frac{A+\tr(A)I}{m(m+1)}.
\]
Thus for $H=VV^*-WW^*$,
\begin{equation}\label{UL-eq:reference-moments}
 \E H^2=\frac{2(m-1)}{m^2}I,\qquad
 \E[HAH]=\frac{2\tr(A)}{m(m+1)}I
          -\frac{2A}{m^2(m+1)}.
\end{equation}
Independence of the two references yields
\[
 \E\tr(H_1^2H_2^2)=\frac{4(m-1)^2}{m^3},\qquad
 \E\tr(H_1H_2H_1H_2)
 =-\frac{4(m-1)}{m^3(m+1)}.
\]
Consequently
\begin{equation}\label{UL-eq:reference-energy}
 \E\|H_1H_2+H_2H_1\|_F^2
 =\frac{8(m-1)(m^2-2)}{m^3(m+1)}.
\end{equation}
Conditional Jensen in~\eqref{UL-eq:anticommutator}, together with
$\|P-I/m\|_F^2=(m-1)/m$, gives
\[
 \frac{(1-2/m)^2}{a_2^2}\frac{m-1}{m}
 \le\frac{8(m-1)(m^2-2)}{m^3(m+1)}.
\]
Rearrangement proves~\eqref{UL-eq:lower}.
\end{proof}

The measured source in this theorem is the continuous uniform
simplex law, and each measured reference has its exact native
law. The restriction is the extra unitary covariance of the
lifted realization. It forces~\eqref{UL-eq:anticommutator},
which is absent from the coordinate-simplex target.
The normalized-minimum construction uses coordinate permutations
and therefore avoids this additional requirement. Full unitary
averaging of a classical comparison is not a free operation.

\section{Gaussian rounding on polytopes with bounded edge supports}\label{GB-sec:localization}
For $z\in[0,1]^n$, write
\[
 J(z)=\{i:0<z_i<1\},\qquad f(z)=|J(z)|.
\]
If $P\subset[0,1]^n$ is a polytope, let $F_P(z)$ be its minimal face
containing $z$. The geometric hypothesis is
\begin{equation}\label{GB-eq:face-condition}
 \dim F_P(z)\ge\beta f(z)\qquad(z\in P),
 \qquad 0<\beta\le1.
\end{equation}
In particular every vertex of $P$ is integral. The hypothesis is inherited
by faces and by deleting coordinates fixed on a face. It permits new
inequalities to become tight as a point moves.

\begin{theorem}[Gaussian partial rounding]\label{GB-thm:partial}
Let $P\subset[0,1]^n$ satisfy \eqref{GB-eq:face-condition}, let $x\in P$,
and put $J=J(x)$ and $m=|J|$. Suppose that $m\ge4/\beta$. For every
$w\in\R^n$ and every closed symmetric convex $K\subset\R^J$ with
\[
 \gamma_J(K)\ge e^{-\alpha m},\qquad \alpha\ge0,
\]
there is $x'\in F_P(x)$ such that
\begin{equation}\label{GB-eq:partial-conclusion}
 f(x')\le m/2,\qquad
 \langle w,x'-x\rangle=0,\qquad
 (x'-x)_J\in C_{\alpha,\beta}K,
\end{equation}
where one may take
\[
 C_{\alpha,\beta}=16\beta^{-1/2}\exp(64\alpha/\beta).
\]
Coordinates outside $J$ remain fixed. The stochastic construction in the
proof succeeds by time one with probability at least $53/64$.
\end{theorem}

The Gaussian partial-coloring theorems of Eldan--Singh and
Reis--Rothvoss treat a cube and prescribed linear subspaces
\cite{GB-ES,R19-RR}. Bansal--Nagarajan retain matroid inequalities for
scalar discrepancy rows under their entropy condition
\cite[Theorem~5]{SBRO-BN}. Here the input is an arbitrary symmetric convex
Gaussian body, and the feasible tangent space is updated whenever an
inequality of $P$ becomes tight. The measure-valued process is the
standard Gaussian stochastic-localization posterior of
\cite{GB-Eldan,GB-CE}; the choice of observation projection keeps its
barycenter in the changing polytope face.

\subsection{A Gaussian dilation with a large covariance trace}
\begin{lemma}\label{GB-lem:dilation}
If a closed symmetric convex set $K\subset\R^m$ satisfies
$\gamma_m(K)\ge e^{-\alpha m}$, then for each $\eta>0$ there is
$1\le r\le e^{\alpha/\eta}$ such that the conditional Gaussian law
$\nu_0=\mathcal L(G\mid G\in rK)$ has mean zero and covariance
\begin{equation}\label{GB-eq:initial-covariance}
 0\prec\Sigma_0\preceq I_m,
 \qquad \tr\Sigma_0\ge(1-\eta)m.
\end{equation}
\end{lemma}
\begin{proof}
Positive Gaussian measure gives nonempty interior. Symmetry gives mean
zero, and the Gaussian covariance bound for convex conditioning gives
$\Sigma_r\preceq I_m$. This is the linear-function case of the
Brascamp--Lieb variance inequality \cite{GB-BL}; it also follows by
applying Pr\'ekopa's theorem to the Gaussian convolution of $\one_{rK}$.
Changing variables in the Gaussian integral and differentiating gives
\begin{equation}\label{GB-eq:dilation-derivative}
 \frac{d}{d\log r}\log\gamma_m(rK)
 =m-\E(|G|^2\mid G\in rK)=m-\tr\Sigma_r.
\end{equation}
Differentiation is valid for unbounded $K$ as well: on a compact interval
of positive scales, the derivative after the change of variables is
dominated by a Gaussian times a quadratic polynomial.
The right side is nonnegative. Its integral over $\log r\ge0$ is at
most $-\log\gamma_m(K)\le\alpha m$. Consequently some
$\log r\in[0,\alpha/\eta]$ has $m-\tr\Sigma_r\le\eta m$.
If $\alpha=0$, then $K=\R^m$ and $r=1$ works. Positivity of the density
on a full-dimensional convex set makes every covariance strictly
positive definite.
\end{proof}

\subsection{The posterior process and its existence}
We give the construction explicitly because the tangent space can
change and no uniform lower bound on the covariance is assumed.
Identify the active coordinates with $\R^m$, replace $P$ by its initial
minimal face, and delete its fixed coordinates. Thus $x$ has $m$
fractional coordinates. Put
\begin{equation}\label{GB-eq:parameters}
 \eta=\beta/64,\qquad \varepsilon=\sqrt\beta/16,
 \qquad Q=\varepsilon(P-x).
\end{equation}
Choose $\nu_0$ by Lemma~\ref{GB-lem:dilation}. For a symmetric
$B\succeq0$ and $c\in\R^m$, set
\begin{equation}\label{GB-eq:posterior}
 \nu_{B,c}(dy)=Z(B,c)^{-1}
     \exp\{\langle c,y\rangle-\tfrac12\langle By,y\rangle\}
     \nu_0(dy).
\end{equation}
Write $a(B,c)$ and $\Sigma(B,c)$ for its mean and covariance. The
Gaussian tail makes all moments finite and locally smooth in $(B,c)$
on an open neighborhood of every parameter with $B\succeq0$.
Convexity of the support and the lower quadratic curvature give
\begin{equation}\label{GB-eq:covariance-cap}
 0\prec\Sigma(B,c)\preceq(I+B)^{-1}\preceq I_m.
\end{equation}
One way to verify the first upper bound, including nonsmooth supports,
is to complete the square. Pr\'ekopa's theorem makes
\[
 c\longmapsto\log Z(B,c)-\tfrac12c^{\mathsf T}(I+B)^{-1}c
\]
concave. Its Hessian is $\Sigma(B,c)-(I+B)^{-1}$.

Suppose the current barycenter $a$ lies in $Q$. Let $z=x+a/\varepsilon$
and define
\begin{equation}\label{GB-eq:tangent-projection}
 H=\spanlin(F_P(z)-F_P(z))\cap w^\perp,
 \qquad
 \Pi=\operatorname{Proj}_{\Sigma^{-1}H}.
\end{equation}
Here $\Sigma^{-1}H=\{v:\Sigma v\in H\}$ denotes a preimage, and
$\Pi$ is the Euclidean orthogonal projector onto that space. Until
the current face changes, solve
\begin{equation}\label{GB-eq:parameter-SDE}
 dc_t=\Pi_t\,dW_t+\Pi_ta_t\,dt,
 \qquad dB_t=\Pi_t\,dt,
 \qquad (B_0,c_0)=(0,0),
\end{equation}
where $W$ is standard Brownian motion in $\R^m$ and
$a_t=a(B_t,c_t)$, $\Sigma_t=\Sigma(B_t,c_t)$.

For a fixed $H$, this SDE has locally smooth coefficients. Indeed, if
the rows of $L$ form a basis of $H^\perp$, then
\begin{equation}\label{GB-eq:projector-formula}
 \Pi=I-\Sigma L^{\mathsf T}
             (L\Sigma^2L^{\mathsf T})^{-1}L\Sigma;
\end{equation}
the matrix being inverted is positive definite. If $H=\R^m$, the
subtracted term is absent. Local strong existence and uniqueness
therefore apply. Direct It\^o differentiation of
\eqref{GB-eq:posterior}, using $\Pi_t^2=\Pi_t$, gives
\begin{align}
 d\nu_t(y)&=\nu_t(y)
       \langle\Pi_t(y-a_t),dW_t\rangle,
                            \label{GB-eq:measure-SDE}\\
 da_t&=\Sigma_t\Pi_t\,dW_t.
                            \label{GB-eq:mean-SDE}
\end{align}
The density equation is with respect to $\nu_0$. The same formula
after integration holds for every polynomial test function, initially
after localization in parameter space. Since
$\Sigma_t\Pi_t\R^m\subset H$, the mean stays in the current affine
face of $Q$ and preserves $\langle w,a_t\rangle$ until it reaches the
relative boundary. At that time restart with the smaller minimal face
and the same finite $(B_t,c_t)$. A simultaneous encounter with several
facets is one strict face drop. There are at most $m$ strict face
drops.

This construction cannot explode before any fixed time while the mean
remains in $Q$. Indeed,
\[
 \|\Pi_t\|_{\op}\le1,\qquad
 0\preceq B_t\preceq tI_m,\qquad
 |a_t|\le\varepsilon\sqrt m.
\]
The drift and diffusion of $c_t$ are bounded, so stopped parameter
processes stay in finite compact sets almost surely on finite time
intervals. On each such compact set $\Sigma(B,c)$ has a positive
smallest eigenvalue; thus covariance degeneracy cannot obstruct the
local SDE construction. At a face change the process is continuous and
starts in the relative interior of its new face. Stop when the number
of fractional coordinates first becomes at most $m/2$, or at time
one, and set $\Pi=0$ thereafter. Before that stopping event the tangent
dimension bound below prevents a zero-dimensional $H$.

\subsection{A trace identity forces partial integrality}
Let $\tau$ be the first time $f(x+a_t/\varepsilon)\le m/2$, with
$\tau=\infty$ if this does not happen by time one. Before $\tau$,
\begin{equation}\label{GB-eq:tangent-rank}
 \rank\Pi_t=\dim H_t
 \ge\beta m/2-1\ge\beta m/4,
\end{equation}
because $m\ge4/\beta$. Let
$D_t=m-\tr\Sigma_t\ge0$. The second moment of the posterior is a
bounded local martingale:
\[
 \int|y|^2\nu_t(dy)=\tr\Sigma_t+|a_t|^2
       \le(1+\varepsilon^2)m.
\]
It is therefore a true martingale, including after every face change
and the final stopping. Since $a_0=0$, it follows that
\begin{equation}\label{GB-eq:deficit-expectation}
 \E D_t=m-\tr\Sigma_0+\E|a_t|^2
       \le(\eta+\varepsilon^2)m.
\end{equation}
The bounded mean martingale also gives
\begin{equation}\label{GB-eq:mean-energy}
 \E|a_1|^2
  =\E\int_0^1\tr(\Sigma_t\Pi_t\Sigma_t)\,dt
  \le\varepsilon^2m.
\end{equation}
For any covariance satisfying $0\preceq\Sigma\preceq I$ and any
orthogonal projector $\Pi$,
\begin{align}
 \tr(\Sigma\Pi\Sigma)
 &=\tr(\Pi\Sigma^2)\nonumber\\
 &\ge\rank\Pi-\tr(I-\Sigma^2)
 \ge\rank\Pi-2(m-\tr\Sigma).
                         \label{GB-eq:trace-lower}
\end{align}
Combining \eqref{GB-eq:tangent-rank}--\eqref{GB-eq:trace-lower}, with
$\Pi=0$ after success, yields
\[
 \varepsilon^2m
 \ge \frac{\beta m}{4}\int_0^1\PP(\tau>t)\,dt
      -2(\eta+\varepsilon^2)m
 \ge\frac{\beta m}{4}\PP(\tau>1)
      -2(\eta+\varepsilon^2)m.
\]
Consequently
\[
 \PP(\tau>1)
 \le \frac{4\varepsilon^2}{\beta}
       +\frac{8(\eta+\varepsilon^2)}{\beta}
 =\frac{11}{64}.
\]
At every stopping time the posterior is supported in $rK$, so its
barycenter belongs to $rK$. On any successful path, take
$x'=x+a_\tau/\varepsilon$. Then
\[
 x'-x\in(r/\varepsilon)K
 \subset16\beta^{-1/2}e^{64\alpha/\beta}K.
\]
The face and cost assertions were preserved by construction. This
proves Theorem~\ref{GB-thm:partial}.

\subsection{Hereditary Gaussian bodies and prescribed-mean vertex laws}
The partial theorem gives a full rounding law under a hereditary
Gaussian bound. This formulation allows any finite-dimensional norm,
or an intersection of several convex objectives, to be used.

\begin{theorem}[Prescribed-mean rounding from hereditary Gaussian bounds]
\label{GB-thm:full}
Let $P\subset[0,1]^n$ satisfy \eqref{GB-eq:face-condition}, let $x\in P$,
and put $m=f(x)>0$. Let $T:\R^n\to V$ be linear, where $V$ is a
finite-dimensional normed space with closed unit ball $D$. Suppose
that a nondecreasing function $\rho:\{1,\ldots,m\}\to(0,\infty)$
satisfies, for every nonempty $S\subseteq J(x)$,
\begin{equation}\label{GB-eq:hereditary-input}
 \gamma_S\{g:T(g_S)\in\rho(|S|)D\}\ge e^{-\alpha|S|}.
\end{equation}
Here $g_S$ is extended by zero outside $S$. There is a law on vertices
$X\in F_P(x)$ with $\E X=x$, supported on at most
$\dim F_P(x)+1$ points, and satisfying at every outcome
\begin{equation}\label{GB-eq:full-law}
 \|T(X-x)\|_D
 \le C(\alpha,\beta)
     \sum_{j=0}^{\lfloor\log_2m\rfloor}
           \rho(\lfloor2^{-j}m\rfloor).
\end{equation}
Every initially tight polytope inequality is retained. The law is an
existence assertion; no sampling-complexity bound is assumed.
\end{theorem}
\begin{proof}
Fix a linear functional $w$ on $\R^n$. Apply
Theorem~\ref{GB-thm:partial} to the current minimal face and active
set $S$, using the inverse image of $\rho(|S|)D$ under $T|_{\R^S}$.
Every step preserves $w$, stays in the current face, and at least
halves its active coordinates. The $j$th such increment has norm at
most $C_{\alpha,\beta}\rho(\lfloor2^{-j}m\rfloor)$.

When the remaining active size $h$ is smaller than $4/\beta$, choose
a vertex of the remaining face maximizing $w$. This vertex is integral
by \eqref{GB-eq:face-condition}. Its increment has Euclidean norm
at most $\sqrt h$. Let $M=\lceil4/\beta\rceil$ and
\[
 b=\Phi^{-1}\bigl((1+e^{-\alpha M-1})/2\bigr)>0,
\]
where $\Phi$ is the standard normal distribution function.
Every symmetric closed convex $K\subset\R^h$ with
$\gamma_h(K)\ge e^{-\alpha h}$ contains $bB_2^h$. Indeed, a supporting
slab $|\langle u,y\rangle|\le t$ containing $K$ must have
$2\Phi(t)-1\ge e^{-\alpha h}\ge e^{-\alpha M}$; the supporting-halfspace
description of a convex set then proves the inclusion. Applying this
to the final inverse-image body bounds the last error by
$\sqrt M\rho(h)/b$. The preceding halving and monotonicity of $\rho$
charge this term to the corresponding halving term of the displayed
sum (whose argument is at least $h$), with a constant
depending only on $(\alpha,\beta)$. If $h=0$, no final error is needed.

Thus every $w$ has a vertex $v\in F_P(x)$ satisfying
\eqref{GB-eq:full-law} and $\langle w,v-x\rangle\ge0$. There are
finitely many such vertices. Separation puts $x$ in their convex hull,
and Carath\'eodory's theorem in $\aff F_P(x)$ gives the stated law and
support bound.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}[xshift=-3.7cm]
\draw[gray!55,->] (-2,0)--(2,0);
\draw[gray!55,->] (0,-1.1)--(0,1.15);
\draw[Blue,rotate=45] (0,0) ellipse[x radius=1.2,y radius=.8485];
\draw[Amber,dashed] (-1.8,.6)--(1.8,-.6);
\draw[Amber,very thick,->] (0,0)--(1.5,-.5)
 node[below right] {$v=(3/2,-1/2)$};
\node[above,text=Blue] at (0,1.35)
 {$\Sigma=\begin{pmatrix}3/4&1/4\\1/4&3/4\end{pmatrix}$};
\node[above left,text=Amber] at (-.6,.2) {$\Sigma^{-1}H$};
\fill (0,0) circle (1.8pt);
\end{scope}
\begin{scope}[xshift=3.4cm]
\fill[Teal!7] (-1.7,0)--(1.7,0)--(.2,1.6)--cycle;
\draw[Teal] (-1.7,0)--(.2,1.6)--(1.7,0);
\draw[Blue,very thick] (-1.7,0)--(1.7,0);
\draw[Blue,very thick,->] (0,0)--(1,0);
\fill[Blue] (0,0) circle (2pt);
\node[below] at (0,0) {$a$};
\node[below] at (1,0) {$a+\Sigma v$};
\node[above,text=Blue] at (.85,.12) {$H=\R e_1$};
\node at (.2,.85) {$Q$};
\node[above] at (.2,1.8) {$\Sigma v=e_1$};
\end{scope}
\end{tikzpicture}
\caption{The linear algebra of the observation projection.
For the displayed covariance, the direction $v=(3/2,-1/2)$ lies in
$\Sigma^{-1}H$ and maps to $e_1$ under $\Sigma$. Thus the barycenter
increment $\Sigma\Pi\,dW$ stays tangent to the current face of $Q$.
The ellipse on the left is a level set of this covariance; the right
panel depicts the local feasible face.}
\label{GB-fig:projection}
\end{figure}

\begin{remark}\label{GB-rem:cost}
The prescribed-mean conclusion is obtained after applying the partial
construction with every separating cost. Conditioning the localization
process on its successful trajectories would not by itself preserve
the prescribed mean. The separation step is the reason no such
conditioning assertion is needed.
\end{remark}

\begin{proposition}[The face condition and edge supports]
\label{GB-prop:edges}
Let $P$ be a nonempty $0$--$1$ polytope and let $L\ge1$ be an integer.
The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the endpoints of every edge of $P$ differ in at most $L$ coordinates;
\item every $z\in P$ satisfies $\dim F_P(z)\ge f(z)/L$.
\end{enumerate}
Thus Theorems~\ref{GB-thm:partial} and~\ref{GB-thm:full} apply with
$\beta=1/L$ to every such polytope.
\end{proposition}
\begin{proof}
Let $F$ be a face. Its edge directions span $\spanlin(F-F)$: the
edge graph of a polytope is connected, so every difference of vertices
is a sum of edge directions. Choose a basis consisting of edge
directions. A coordinate that vanishes on every basis vector is fixed
throughout $F$. Consequently the number of varying coordinates is at
most the total support size of these $\dim F$ directions, hence at most
$L\dim F$. At a relative-interior point $z$ of a $0$--$1$ face, the
varying coordinates are $J(z)$, proving (ii). Conversely, at
a relative-interior point of an edge, $f(z)$ is the Hamming distance
between its endpoints and its minimal face has dimension one. Condition
(ii) gives (i).
\end{proof}

\subsection{Simultaneous matrix objectives}
For $h,D\ge1$ and $1\le p\le\infty$, put
\[
 \LL_h(D)=1+\log\frac{2\max\{h,D\}}h,
 \qquad a(p)=\max\{1/2,1/p\},
\]
where $1/\infty=0$. We isolate the existing analytic inputs so that
the extension of the feasible class is explicit.

\begin{lemma}[Gaussian input for simultaneous matrix objectives]
\label{GB-lem:matrix-bodies}
There are universal constants $c,\alpha_0>0$ with the following
property. Let $A_1,\ldots,A_h$ and $Z_1,\ldots,Z_h$ be two families
of symmetric $D\times D$ matrices. The set of $g\in\R^h$ satisfying
simultaneously
\begin{align}
 \Big\|\sum_i g_iA_i\Big\|_{S_p}
   &\le c h^{a(p)}\LL_h(D)\max_i\|A_i\|_{S_p}
                          &&(1\le p\le\infty),\label{GB-eq:matrix-Gauss-Sp}\\
 \Big\|\sum_i g_iA_i\Big\|_{\op}
   &\le c\sqrt{h\LL_h(D)}\max_i\|A_i\|_{\op},
                          \label{GB-eq:matrix-Gauss-op}\\
 \Big\|\sum_i g_iZ_i\Big\|_{\op}
   &\le c\sqrt{h\LL_h(D)}\max_i\|Z_i\|_{\op}
                          \label{GB-eq:matrix-Gauss-extra}
\end{align}
is closed, symmetric and convex, and has Gaussian measure at least
$e^{-\alpha_0h}$.
\end{lemma}
\begin{proof}
The September factorization \cite[Section~8]{Ercan}
admits the Loewner form proved in
Lemmas~\ref{RRS-lem:factor} and~\ref{RRS-lem:transfer}:
\[
 A_i=H U_i+U_iH,\qquad
 \sum_iU_i^2\preceq I_D,\qquad
 0\preceq H\preceq V=(\sum_iA_i^2)^{1/2}.
\]
The Ky Fan ideal inequalities imply
\[
 s(\sum_i g_iA_i)\prec_w
       2\|\sum_i g_iU_i\|_{\op}s(V).
\]
Song--Zhang's aggregate-variance Gaussian small-ball bound
\cite[Proposition~5.1]{SongZhang} gives Gaussian measure at least $e^{-h}$
to $\{g:\|\sum_i g_iU_i\|_{\op}\le c\LL_h(D)\}$.
The square-function estimates
\[
 \|V\|_{S_p}\le
 \begin{cases}
 (\sum_i\|A_i\|_{S_p}^p)^{1/p},&1\le p\le2,\\
 (\sum_i\|A_i\|_{S_p}^2)^{1/2},&2\le p\le\infty
 \end{cases}
\]
therefore give every inequality in \eqref{GB-eq:matrix-Gauss-Sp}
on one symmetric convex event. The first estimate uses
$\tr(X+Y)^t\le\tr X^t+\tr Y^t$ for $0<t\le1$ and $X,Y\succeq0$;
the second is the triangle inequality in $S_{p/2}$.

Kathuria's operator discrepancy theorem
\cite[Theorem~1.1]{Kathuria}, together with the hereditary
discrepancy-to-Gaussian-measure implication
\cite[Remark~3]{R19-RR}, gives a Gaussian lower bound $e^{-c_0h}$
for each of \eqref{GB-eq:matrix-Gauss-op} and
\eqref{GB-eq:matrix-Gauss-extra}. This implication and its application
to Kathuria's theorem are stated with proof in
Lemma~\ref{lem:Kathuria-Gaussian}. It applies to a singular pencil by
first intersecting its inverse-image body with a large cube.
Royen's Gaussian correlation inequality \cite{Royen} multiplies
these three lower bounds. All statements hold trivially for zero
families, and the same universal constants work in that case.
\end{proof}

\begin{theorem}[Matrix rounding under a bound on edge supports]
\label{GB-thm:matrix-polytope}
Let $P\subset[0,1]^n$ be a $0$--$1$ polytope whose edge endpoints
differ in at most $L$ coordinates. Fix $x\in P$, put $m=f(x)>0$,
and let $A_i,Z_i\in\Sym_D(\R)$. There is a law on vertices
$X\in F_P(x)$, with $\E X=x$ and support at most
$\dim F_P(x)+1$, such that every outcome satisfies
\begin{align}
 \Big\|\sum_i(X_i-x_i)A_i\Big\|_{S_p}
 &\le C_L m^{a(p)}\LL_m(D)
                   \max_{i\in J(x)}\|A_i\|_{S_p}
                       &&(1\le p\le\infty),\label{GB-eq:polytope-Sp}\\
 \Big\|\sum_i(X_i-x_i)A_i\Big\|_{\op}
 &\le C_L\sqrt{m\LL_m(D)}
                   \max_{i\in J(x)}\|A_i\|_{\op},
                       \label{GB-eq:polytope-op}\\
 \Big\|\sum_i(X_i-x_i)Z_i\Big\|_{\op}
 &\le C_L\sqrt{m\LL_m(D)}
                   \max_{i\in J(x)}\|Z_i\|_{\op}.
                       \label{GB-eq:polytope-extra}
\end{align}
Here $C_L$ depends only on $L$. The conclusion retains every initially
tight inequality of $P$. When $m=0$, take $X=x$.
\end{theorem}
\begin{proof}
Proposition~\ref{GB-prop:edges} gives \eqref{GB-eq:face-condition}
with $\beta=1/L$. Fix a separating cost $w$. At each active set $S$
of size $h\ge4L$, use the Gaussian body of
Lemma~\ref{GB-lem:matrix-bodies} in Theorem~\ref{GB-thm:partial}.
It preserves $w$ and the current minimal face, and halves the active
set. The Schatten increment is at most
$C_Lh^{a(p)}\LL_h(D)M_p$, where
$M_p=\max_{i\in J(x)}\|A_i\|_{S_p}$. Each operator increment is
bounded by the corresponding $C_L\sqrt{h\LL_h(D)}$ maximum.

There is at most one active size in each interval
$(2^{-b-1}m,2^{-b}m]$. In that interval,
\[
 h^{a(p)}\le2^{-b/2}m^{a(p)},\qquad
 \LL_h(D)\le\LL_m(D)+(b+1)\log2.
\]
The sum of all Schatten increments is consequently bounded by the
right side of \eqref{GB-eq:polytope-Sp}, uniformly in $p$; use
$\sum_{b\ge0}2^{-b/2}(b+2)<\infty$. For both operator objectives
use $\sum_{b\ge0}2^{-b/2}\sqrt{b+2}<\infty$ instead. This argument
does not assume that $h^{a(p)}\LL_h(D)$ is monotone.

At fewer than $4L$ active coordinates, a vertex maximizing $w$ in
the current face adds at most $4LM_p$ to each Schatten norm and the
analogous amount to each operator objective. It increases the cost.
Separation over all $w$ and Carath\'eodory now give a single law
satisfying every displayed inequality.
\end{proof}

\begin{corollary}[All delta-matroids]\label{GB-cor:delta}
Let $\mathcal F$ be the feasible-set family of a delta-matroid on
$\{1,\ldots,n\}$, and let
$P=\conv\{\one_F:F\in\mathcal F\}$. Then
Theorem~\ref{GB-thm:matrix-polytope} holds with a universal constant,
independent of the delta-matroid. The same assertion holds for every
matroid base polytope and every matroid independent-set polytope.
\end{corollary}
\begin{proof}
The polyhedral characterization of delta-matroids says that each edge
is parallel to $e_i$ or $e_i\pm e_j$ for distinct $i,j$
\cite[Theorem~10 and Section~6]{GB-BGW}. Their $\{-1,1\}$
representation is converted to ours by $v\mapsto(v+\one)/2$.
Thus $L=2$. The even delta-matroid case,
where only $e_i\pm e_j$ occur, is also stated in
\cite[Theorem~3.5]{GB-Rincon}. Matroid base and independent-set
polytopes are special cases, with edge directions $e_i-e_j$ and,
in the independent-set case, $e_i$ as well.
\end{proof}

For definiteness, the delta-matroid axiom here is: for every
$F_1,F_2\in\mathcal F$ and $e\in F_1\triangle F_2$, there exists
$f\in F_1\triangle F_2$, possibly $f=e$, with
$F_1\triangle\{e,f\}\in\mathcal F$. Equal cardinalities are not
required. The conclusion concerns one law on feasible sets with the
specified individual inclusion probabilities.

\providecommand{\one}{\mathbf 1}
\providecommand{\LL}{\mathcal L}
\providecommand{\spanlin}{\operatorname{span}}
\providecommand{\supp}{\operatorname{supp}}
\section{Every matroid and integral base polyhedron}\label{SBRO-sec:main}
Let $M$ be an arbitrary matroid on $E=\{1,\ldots,n\}$, with base polytope
\[
 B(M)=\conv\{\one_B:B\in\mathcal B(M)\}.
\]
All matroids satisfy the geometric hypothesis of
Theorem~\ref{GB-thm:matrix-polytope}. The results below retain the
intrinsic diameter and a common spectral reference through the scaled
adjacent-cell construction.

Fix $x\in B(M)$ and symmetric matrices $A_i\in\Sym_d(\R)$.
Let $F$ be the minimal face of $B(M)$ containing $x$, and write
\begin{equation}\label{SBRO-eq:tangent}
 \mathcal H=\spanlin(F-F),\qquad T(v)=\sum_{i=1}^n v_iA_i.
\end{equation}
Put $J=\{i:0<x_i<1\}$, $m=|J|$ and $r=x(J)$.
The coordinates outside $J$ are fixed on $F$, and $r$ is an integer.
Let $\mathcal B_F$ be the bases that are vertices of $F$. When $m>0$, set
\begin{equation}\label{SBRO-eq:rank}
 \kappa=\max_{B,D\in\mathcal B_F}|B\setminus D|,\qquad
 h_k=\min\{\lfloor m/2\rfloor,2^{k-1}\kappa\},\quad k\ge1.
\end{equation}
Thus $\kappa$ is the diameter of the basis-exchange graph of the face
matroid, or half the $\ell_1$ diameter of $F$.
It satisfies $1\le\kappa\le\min\{r,m-r\}$. The coordinates fixed on
$F$ do not affect this diameter.

The matrix dimension that is relevant to the constraints is
\begin{equation}\label{SBRO-eq:intrinsic}
 V_{\mathcal H}^2=\sum_{j=1}^{\dim \mathcal H}T(u_j)^2,
 \qquad S_{\mathcal H}=\supp V_{\mathcal H}^2,\qquad d_{\mathcal H}=\dim S_{\mathcal H},
\end{equation}
where $(u_j)$ is any orthonormal basis of $\mathcal H$. The expression $V_{\mathcal H}^2$
does not depend on that basis. Every $T(v)$ with $v\in \mathcal H$ vanishes on
$S_{\mathcal H}^\perp$ and maps $S_{\mathcal H}$ into itself.
For $1\le s\le\infty$, define the exchange variation
\begin{equation}\label{SBRO-eq:variation}
 \Delta_s=\max\{\|A_i-A_j\|_{S_s}:i,j\in J,\ e_i-e_j\in \mathcal H\}.
\end{equation}
Empty maxima are zero, and $S_\infty$ denotes the operator norm.
In a matroid face, the condition $e_i-e_j\in \mathcal H$ means that $i,j$ belong
to the same connected component of its associated matroid.

For positive integers $h,D$ and $1/2\le a\le1$, put
\begin{align}
 \LL_h(D)&=1+\log\frac{2\max\{h,D\}}h,
       \label{SBRO-eq:L}\\
 R_a(m,\kappa,D)&=\sum_{k\ge1}2^{-k}h_k^a\LL_{h_k}(D),
       \label{SBRO-eq:series}\\
 Q(m,\kappa,D)&=\sum_{k\ge1}2^{-k}
                   \sqrt{h_k\LL_{h_k}(D)}.
       \label{SBRO-eq:operator-series}
\end{align}
All logarithms are natural. The integer $h_k$ is eventually constant,
so each series has a finite initial part and an explicit geometric tail.

\begin{theorem}[One law on matroid bases]\label{SBRO-thm:main}
For every matroid $M$, there is a random base
indicator $X\in F$ with $\E X=x$, supported on at most $\dim F+1$ bases,
such that every outcome satisfies
\begin{equation}\label{SBRO-eq:main}
 \|T(X-x)\|_{S_s}
 \le \Delta_s\min\{\kappa,
      C R_{\max\{1/2,1/s\}}(m,\kappa,d_{\mathcal H})\},
 \qquad 1\le s\le\infty,
\end{equation}
and, on the same law,
\begin{equation}\label{SBRO-eq:main-op}
 \|T(X-x)\|_{\op}
 \le \Delta_\infty\min\{\kappa,CQ(m,\kappa,d_{\mathcal H})\}.
\end{equation}
Here $C$ is universal and the Gaussian matrix inputs are stated in
Lemma~\ref{GB-lem:matrix-bodies}. If $m=0$ or $d_{\mathcal H}=0$, the matrix error
is identically zero and the series are unnecessary.
Every tight base inequality is retained at every outcome.
\end{theorem}

The support bound is at most $m$ when $m>0$. The theorem preserves all
individual inclusion probabilities, so it also gives a base with any
prescribed linear objective no larger than its value at $x$.

\begin{corollary}[Ground-set and basis-exchange diameter bounds]\label{SBRO-cor:orders}
The law in Theorem~\ref{SBRO-thm:main} satisfies
\begin{align}
 \|T(X-x)\|_{S_s}
   &\le C m^{\max\{1/2,1/s\}}\LL_m(d_{\mathcal H})\Delta_s,
                  &&1\le s\le\infty,\label{SBRO-eq:ground}\\
 \|T(X-x)\|_{S_s}
   &\le C\sqrt\kappa\,\LL_\kappa(d_{\mathcal H})\Delta_s,
                  &&2\le s\le\infty,\label{SBRO-eq:rank-Sp}\\
 \|T(X-x)\|_{\op}
   &\le C\sqrt{\kappa\LL_\kappa(d_{\mathcal H})}\Delta_\infty,
                  \label{SBRO-eq:rank-op}\\
 \|T(X-x)\|_{S_1}&\le\kappa\Delta_1.\label{SBRO-eq:trace}
\end{align}
For $1<s<2$, the series additionally gives
\begin{equation}\label{SBRO-eq:near-trace}
 \|T(X-x)\|_{S_s}
 \le\Delta_s\min\left\{\kappa,
       \frac{C\kappa^{1/s}\LL_\kappa(d_{\mathcal H})}{2-2^{1/s}},
       Cm^{1/s}\LL_m(d_{\mathcal H})\right\}.
\end{equation}
All these conclusions hold simultaneously. The near-$1$ denominator in
\eqref{SBRO-eq:near-trace} is retained; no uniform rank-only estimate
for $1<s<2$ is being inferred from the dyadic sum.
The simpler rank and corank bounds follow by using
$\min\{r,m-r\}$ in place of $\kappa$, with a universal change of
constant in the Schatten bounds.
\end{corollary}

The powers of $m$ in \eqref{SBRO-eq:ground}, the power $\sqrt\kappa$ in
\eqref{SBRO-eq:rank-Sp}--\eqref{SBRO-eq:rank-op}, and the trace endpoint
are already necessary on partition matroids, when $d_{\mathcal H}$ is proportional
to $m$. The examples are given in Section~\ref{SBRO-sec:limits}.

The diameter can be much smaller than both rank and corank even in a
connected matroid. Start with $U_{r,r+1}$ and replace one element by
$r$ parallel copies. The resulting connected SBRO matroid has $2r$
elements, rank $r$, corank $r$ and $\kappa=2$ for $r\ge2$.
Its bases either contain all the $r$ other elements or contain one
parallel copy and all but one of those elements.

\subsubsection{Relation to existing rounding theorems}
The simultaneous-exchange theorem of the September manuscript
\cite[Theorem~5.1 and Corollary~5.2]{Ercan} treats strongly base-orderable bases through
independent matched exchanges. Its hard feature bound uses Euclidean
norms of the feature columns. The Gaussian base-polyhedron theorem
\cite[Theorem~5.4]{Ercan} covers every integral base polyhedron and gives
\[
 N-x\preceq_{\rm cx}\sqrt{\pi/3}\,P_{\mathcal H}G.
\]
That comparison governs convex expectations; its statement does not add
an almost-sure bound for an arbitrary matrix map.

The Gaussian-body theorem in Section~\ref{GB-sec:localization}
retains the hard matrix bounds on every matroid base polytope. The
September adjacent-cell rank construction then treats every integral
submodular base polyhedron. Its Gaussian convex-order theorem and the
hard matrix theorem here are separate existence statements; their
simultaneous validity on one law is not asserted.

The complementary-exchange proof below remains useful in its own
scope: Theorem~\ref{SBRO-thm:body-transfer} transfers an arbitrary
matched-sign body on an SBRO matroid, without a Gaussian-measure
assumption. Dyadic elimination with paired differences for integer
partition counts and a preserved linear objective is also proved by
Cherniavskii, Kupavskii, Moiseev and Shekhovtsov
\cite[Theorem~2]{SBRO-CKMS}. Bansal and Nagarajan
\cite[Theorem~5]{SBRO-BN} retain general matroid constraints for
scalar rows under their entropy condition. B\'erczi, Liu, Reis and
Tarnawski \cite{SBRO-BLRT} obtain weighted equitability and
matroid-constrained discrepancy under different row hypotheses.
The analytic Gaussian inputs used here are credited in
Lemma~\ref{GB-lem:matrix-bodies}.

\subsection{The matrix input and the feasible tangent space}

\begin{lemma}[Simultaneous matrix-balancing input]\label{SBRO-lem:matrix-input}
For symmetric $D\times D$ matrices $C_1,\ldots,C_h$, there is one
$\epsilon\in\{-1,1\}^h$ for which
\begin{align}
 \left\|\sum_j\epsilon_jC_j\right\|_{S_s}
 &\le C h^{\max\{1/2,1/s\}}\LL_h(D)
                       \max_j\|C_j\|_{S_s},\quad 1\le s\le\infty,
                    \label{SBRO-eq:matrix-input}\\
 \left\|\sum_j\epsilon_jC_j\right\|_{\op}
 &\le C\sqrt{h\LL_h(D)}\max_j\|C_j\|_{\op}.
                    \label{SBRO-eq:matrix-input-op}
\end{align}
Zero matrices may be appended before applying the conclusion.
\end{lemma}

This is the unconstrained case of the simultaneous Schatten law and
its retained operator endpoint in Theorems~\ref{thm:tangent} and~\ref{thm:operator-endpoint}.
The anticommutator factorization and the prescribed-mean Schatten
construction originate in \cite[Section~8]{Ercan}. The
logarithmic matrix small-ball input is credited to Song--Zhang
\cite[Proposition~5.1]{SongZhang}, and the operator endpoint is Kathuria's
theorem \cite[Theorem~1.1]{Kathuria}. They are imposed on one
signing by intersecting the hereditary symmetric Gaussian bodies
before partial coloring. The complementary-exchange proof below uses
precisely \eqref{SBRO-eq:matrix-input} and
\eqref{SBRO-eq:matrix-input-op}; they require no further assertion about
the distribution of that signing or about an algorithm.

\begin{lemma}[Faces, components and matrix support]\label{SBRO-lem:face}
Let $F$ be a face of $B(M)$. Its vertices are the bases of a direct sum
of minors of $M$. If $M$ is SBRO, this face matroid is SBRO.
After fixed coordinates are removed, let $E_1,\ldots,E_c$ be its
connected components and $r_j$ their ranks. Then
\begin{equation}\label{SBRO-eq:face-H}
 \mathcal H=\{v\in\R^J:v(E_j)=0\text{ for every }j\},\qquad
 \dim F=m-c.
\end{equation}
The matrix space in \eqref{SBRO-eq:intrinsic} is intrinsic to $T|_{\mathcal H}$.
Replacing each $A_i$ on $E_j$ by $A_i+B_j$, for arbitrary symmetric
$B_j$, leaves $T|_{\mathcal H}$, $d_{\mathcal H}$ and every $\Delta_s$ unchanged.
\end{lemma}
\begin{proof}
Expose $F$ by a weight vector, and let $Q_1\subset\cdots\subset Q_t=E$
be the prefixes of its distinct weight levels, listed in decreasing
order. Greedy maximization says that a base is optimal when
$|B\cap Q_j|=r_M(Q_j)$ for every $j$. Its choices in
$Q_j\setminus Q_{j-1}$ are precisely the bases of
$(M|Q_j)/Q_{j-1}$. This proves the direct-sum statement and its SBRO
consequence by closure under minors and direct sums.

Every base has $r_j$ elements in $E_j$, so its differences satisfy the
equations in \eqref{SBRO-eq:face-H}. If $i,j$ belong to one connected
component, a circuit contains them both. Extend that circuit with $j$
deleted to a base. Replacing $i$ by $j$ gives another base, so
$e_i-e_j\in \mathcal H$. These differences span the displayed zero-sum spaces.
This proves both the equality and its dimension formula.

An orthogonal change of the basis $(u_j)$ leaves the sum of squares in
\eqref{SBRO-eq:intrinsic} unchanged. For any $z\in\R^d$,
\[
 \langle z,V_{\mathcal H}^2z\rangle=\sum_j\|T(u_j)z\|_2^2.
\]
Consequently its kernel is the common kernel of all $T(v)$, $v\in \mathcal H$.
Symmetry gives the asserted common invariant support. Finally,
$\sum_{i\in E_j}v_iB_j=0$ on $\mathcal H$, and differences within a component
are unaffected by a common shift.
\end{proof}

\begin{lemma}[Diameter and total fractionality]\label{SBRO-lem:diameter}
For a matroid $N$ of rank $r$ on $m$ elements, put
$\kappa(N)=\max_{B,D\in\mathcal B(N)}|B\setminus D|$.
Then
\begin{equation}\label{SBRO-eq:fractionality}
 \max_{z\in B(N)}\sum_i\min\{z_i,1-z_i\}=\kappa(N)
 =\min_{S\subseteq E}\{m-|S|+2r_N(S)-r\}.
\end{equation}
Moreover, for any base $B$ and $z\in B(N)$,
\begin{equation}\label{SBRO-eq:transport-diameter}
 \sum_{i\in B}(1-z_i)=\sum_{i\notin B}z_i\le\kappa(N).
\end{equation}
\end{lemma}
\begin{proof}
The rank formula for the two-fold matroid union \cite{SBRO-EdmondsUnion} is
$\min_S\{m-|S|+2r_N(S)\}$. It is also
$\max_{B,D}|B\cup D|=r+\kappa(N)$: extend each of two independent
sets in a maximum union to a base, and use maximality of the union.
For every $S$ and $z\in B(N)$,
\[
 \sum_i\min\{z_i,1-z_i\}
 \le z(S)+m-|S|-z(E\setminus S)
 \le m-|S|+2r_N(S)-r.
\]
Minimizing in $S$ proves the upper bound. The midpoint of two bases
at distance $\kappa(N)$ attains it. Finally write $z$ as a convex
combination of base indicators. The left side of
\eqref{SBRO-eq:transport-diameter} is the average of $|B\setminus D|$
under that combination, hence is at most $\kappa(N)$.
\end{proof}

In particular, the bounds depend on matrix coefficients only modulo
maps annihilating $\mathcal H$. One may estimate
\begin{equation}\label{SBRO-eq:centering}
 \Delta_s\le
 2\inf_{(B_j)}\max_j\max_{i\in E_j}\|A_i-B_j\|_{S_s}
\end{equation}
separately at each exponent. This inequality is used to evaluate a
bound; it changes neither the law nor the difference matrices.

\subsection{Adjacent cells for arbitrary submodular functions}
The next rank construction is the adjacent-cell lemma of
\cite[Lemma~5.6]{Ercan}. It has no matroid-class restriction.

\begin{lemma}[Every adjacent cell is a matroid base polytope]
\label{GB-lem:cell}
Let $f:2^E\to\mathbb Z$ be submodular with $f(\varnothing)=0$, and
suppose
\[
 B(f)=\{z:z(S)\le f(S)\ (S\subseteq E),\quad z(E)=f(E)\}
\]
is nonempty. Let $y\in B(f)$, set $a=\lfloor y\rfloor$, and put
$J=\{i:y_i>a_i\}$. Then
\begin{equation}\label{GB-eq:cell-polytope}
 P=\{z\in[0,1]^J:a+z\in B(f)\}
\end{equation}
is a matroid base polytope; coordinates of $z$ outside $J$ are zero.
The same assertion holds for a cell of $qB(f)=B(qf)$ with any positive
integer $q$.
\end{lemma}
\begin{proof}
Put $h(S)=f(S)-a(S)$. It is integer-valued and submodular, with
$h(\varnothing)=0$ and $h(S)\ge0$ because
$a(S)\le y(S)\le f(S)$. Define
\begin{equation}\label{GB-eq:cell-rank}
 \rho(U)=\min_{T\subseteq E}\{h(T)+|U\setminus T|\}.
\end{equation}
This is a matroid rank function. It is normalized, nonnegative,
integer-valued and increasing, and $\rho(U)\le|U|$. Adding one
element to $U$ increases each candidate value by at most one. To check
submodularity, let $T_1,T_2$ minimize for $U_1,U_2$. Submodularity of
$h$ and the elementary cardinality inequality give
\begin{align*}
 \rho(U_1)+\rho(U_2)
 &\ge h(T_1\cup T_2)+|(U_1\cup U_2)\setminus(T_1\cup T_2)|\\
 &\quad+h(T_1\cap T_2)+|(U_1\cap U_2)\setminus(T_1\cap T_2)|\\
 &\ge\rho(U_1\cup U_2)+\rho(U_1\cap U_2).
\end{align*}
These are precisely the rank axioms.

For $0\le z\le1$, the constraints $z(S)\le h(S)$ are equivalent
to $z(U)\le\rho(U)$. One direction follows from
\[
 z(U)\le z(T)+|U\setminus T|\le h(T)+|U\setminus T|,
\]
and the other uses the candidate $T=U$ in
\eqref{GB-eq:cell-rank}. The vector $u=y-a$ satisfies these
inequalities and $u(E)=h(E)$; hence $\rho(E)\ge h(E)$, whereas
the candidate $T=E$ gives the reverse inequality. Thus the unrestricted
unit cell is $B(\rho)$. Since $u$ is supported on $J$ and has total
mass $\rho(E)$, the restriction of this matroid to $J$ has the same
rank. Deleting the other coordinates gives \eqref{GB-eq:cell-polytope}. Applying the argument to $qf$ proves the
last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{SBRO-thm:main}]
The deterministic cases are immediate. Work in the face matroid on
$J$, and center the coefficients separately on its connected components:
\[
 R_i=A_i-|E_j|^{-1}\sum_{\ell\in E_j}A_\ell\quad(i\in E_j).
\]
This leaves every feasible error unchanged, gives
$\|R_i\|_{S_s}\le\Delta_s$ for all $s$, and places the coefficients
on the common support of dimension $d_{\mathcal H}$.

First let $x$ be dyadic. At level $k$, the current $y\in F$ has
denominator $2^k$. Set $q=2^{k-1}$, $a=\lfloor qy\rfloor$, and
$O=\{i:2^ky_i\text{ is odd}\}$. Lemma~\ref{GB-lem:cell} gives a
residual matroid on $O$ with $\tfrac12\one_O$ in its base polytope.
Thus $|O|$ is even. Each odd coordinate contributes at least $2^{-k}$
to the total fractionality, so Lemma~\ref{SBRO-lem:diameter} gives
\begin{equation}\label{GB-eq:odd-bound}
 |O|\le2^k\kappa,\qquad |O|\le2\lfloor m/2\rfloor,
 \qquad |O|\le2h_k.
\end{equation}
Apply Theorem~\ref{GB-thm:matrix-polytope} to that residual matroid
and the coefficients $(R_i)_{i\in O}$. Its prescribed-mean residual base
$Z$ gives $y'=(a+Z)/q\in F$, with denominator $2^{k-1}$ and
conditional mean $y$. The increment is
\[
 y'-y=2^{1-k}(Z-\tfrac12\one_O).
\]
It satisfies, on the same outcome,
\begin{align*}
 \|T(y'-y)\|_{S_s}
 &\le C2^{-k}h_k^{\max\{1/2,1/s\}}
              \LL_{h_k}(d_{\mathcal H})\Delta_s,\\
 \|T(y'-y)\|_{\op}
 &\le C2^{-k}\sqrt{h_k\LL_{h_k}(d_{\mathcal H})}\Delta_\infty.
\end{align*}
Here, uniformly in $1/2\le a\le1$,
\[
 \sup_{1\le h\le2h_k}h^a\LL_h(D)\le C h_k^a\LL_{h_k}(D),
 \qquad
 \sup_{1\le h\le2h_k}\sqrt{h\LL_h(D)}
                          \le C\sqrt{h_k\LL_{h_k}(D)}.
\]
For the first inequality use $u^a\log(1/u)\le1/(ae)$ below
$h_k$ and $h\le2h_k$ above it. The second uses monotonicity of
$h\LL_h(D)$. Summing the pathwise errors over the dyadic levels
proves both series bounds and retains every conditional mean.

For the deterministic cap, put $v=X-x$. In each component $E_j$,
the positive and negative coordinate masses of $v$ agree. Transport
them within that component, expressing $v$ as a nonnegative sum of
directions $e_i-e_\ell\in\mathcal H$. Their total weight is
\[
 \sum_{i\in X}(1-x_i)\le\kappa
\]
by Lemma~\ref{SBRO-lem:diameter}. The triangle inequality yields
$\|T(v)\|_{S_s}\le\kappa\Delta_s$ for every $s$.

For arbitrary $x$, approximate it by dyadic convex combinations of
vertices of the same original face $F$. Use its fixed component
centering, diameter and support throughout. Compactness of the finite
simplex of base probabilities gives an prescribed-mean limiting law, and
all outcome bounds are closed. Carath\'eodory compression leaves at
most $\dim F+1$ outputs. Every tight inequality is retained because
the outputs lie in $F$.
\end{proof}

\subsection{The sharp Frobenius-to-Schatten profile on every matroid}
\label{FM-sec:profile}

The Gaussian reference can be chosen jointly for the matrix image
and the coefficient error. Keeping these blocks together removes
the logarithm at the Frobenius endpoint, including under every
matroid constraint.

\begin{lemma}[A joint Gaussian reference on a binary face]
\label{SCTF-lem:joint-face}
Let \(P\subset[0,1]^n\) have binary vertices, let \(F\) be a face,
and let \(J:\operatorname{lin}(F-F)\to E\) map to a real Hilbert
space. Suppose
\[
 \|J(v-w)\|_2\le 2
 \qquad([v,w]\text{ an edge of }F).
\]
For every \(x\in F\), one vertex law has
\[
 \mathbb EV=x,\qquad
 \mathbb E e^{\langle\theta,J(V-x)\rangle}
       \le e^{\|\theta\|_2^2/2}\quad(\theta\in E).
\]
Consequently \(J(V-x)\preceq_{\rm cx}C_{\rm sg}G_E\), where
\(C_{\rm sg}\) is the universal subgaussian convex-order constant.
The same statement permits a stacked map
\(Jh=(T_1h/a_1,\ldots,T_sh/a_s,h/b)\). Its Gaussian reference has
independent physical and coefficient blocks. All tight constraints
of \(F\) are retained.
\end{lemma}
\begin{proof}
Use sign coordinates \(z=2x-\mathbf1\), so the physical map is
\(B=J/2\). At a current minimal face with tangent \(H\), select a
nonconstant coordinate \(p\), retain it until it becomes constant,
and minimize
\[
 \|Bh\|_2,\qquad h\in H,\quad h_p=1.
\]
The minimizing image \(r=Bh\) is unique; choose any preimage.
Some edge of the current face changes \(p\), so a normalized edge
is feasible and \(\|r\|\le1\). Move to the two endpoints of the
feasible line in direction \(h\), with probabilities preserving
the current point. Every step lowers the face dimension. Thus
the walk is a finite martingale, ends at a vertex, and retains
the full original mean.

During a pivot phase put
\[
 W_t=B(H_t\cap\{h_p=0\}),\qquad
 q_1=r_1,\quad q_t=r_t-r_{t-1}\ (t>1).
\]
Minimum norm gives \(r_t\perp W_t\), while
\(q_t\in W_{t-1}\cap W_t^\perp\) for \(t>1\).
Hence the \(q_t\)'s are orthogonal and
\(\sum_{j\le t}\|q_j\|^2=\|r_t\|^2\le1\).
At the end of a phase the next tangent image is contained in
the last \(W_t\). All nonzero \(q_t\)'s from the entire walk are
therefore mutually orthogonal.

Here is the exponential estimate, including its adaptive term.
For \(s\in[-1,1]\), let \(\zeta_s\in\{-1,1\}\) have mean \(s\),
and write \(\psi_s(c)=\log\mathbb E e^{c(\zeta_s-s)}\).
Its tilted variance gives \(0\le\psi_s''\le1\), so
\(|\psi_s'(c)|\le|c|\). It follows that
\[
 \mathcal F_s\begin{pmatrix}a&c\\c&b\end{pmatrix}
       =e^{-ab/2+\psi_s(c)}
\]
decreases on the cone of positive semidefinite \(2\)-by-\(2\)
matrices: the negative trace-metric gradient of its logarithm is
\(\tfrac12\bigl(\begin{smallmatrix}b&-\psi_s'(c)\\
-\psi_s'(c)&a\end{smallmatrix}\bigr)\succeq0\).

Fix \(\theta\). Within a phase, set
\[
 a_t=\|q_t\|^2,\quad c_t=\langle\theta,q_t\rangle,\quad
 b_t=c_t^2/a_t,\qquad
 M_j=\sum_{t\le j}
       \begin{pmatrix}a_t&c_t\\c_t&b_t\end{pmatrix},
\]
omitting zero \(q_t\). Each matrix increment is positive and
known before its step. Pad the phase to a fixed finite length.
Let \(\delta_t\) be the signed step and \(C_j=\sum_{t\le j}c_t\).
For
\[
 D_j=\sum_t\delta_t C_{\min(j,t)},\qquad
 A_j=\sum_{t\le j}a_t,\quad B_j=\sum_{t\le j}b_t,
\]
condition just before step \(j\). The past part of \(D_j\) is
known; the remaining pivot displacement has the law
\(\zeta_s-s\), where \(s\) is its current coordinate, by the
bounded martingale property. Monotonicity of \(\mathcal F_s\)
therefore implies
\[
 \mathbb E e^{D_j-A_jB_j/2}
       \le\mathbb E e^{D_{j-1}-A_{j-1}B_{j-1}/2}.
\]
These expectations are conditional on the phase start.
At its end this gives
\[
 \mathbb E\left[
  \exp\left\{\sum_t\delta_t\langle\theta,r_t\rangle
   -\frac12\|r_{\rm last}\|^2
       \sum_t\frac{\langle\theta,q_t\rangle^2}{\|q_t\|^2}
       \right\}\,\middle|\,\text{phase start}\right]\le1.
\]
Compose phases. Their orthogonal directions and
\(\|r_{\rm last}\|\le1\) bound the total compensator by
\(\|\theta\|^2/2\), proving the stated exponential inequality.

The public subgaussian convex-order theorem states that every
centered vector \(Y\) satisfying
\(\mathbb E e^{\langle u,Y\rangle}\le e^{\|u\|^2/2}\) for all
\(u\) obeys \(Y\preceq_{\rm cx}C_{\rm sg}G\); see
Song--Talagrand~\cite[Theorem~0.1]{SongTalagrand}.
Apply it on the range of \(J\), and add an independent Gaussian
on its orthogonal complement. This gives the full stacked
product reference.
\end{proof}

\begin{lemma}[One hard event and prescribed-mean repair]
\label{SCTF-lem:repair}
Let \(P\) be a compact polytope and \(L,A\) fixed linear maps.
Suppose that, for every \(z\in P\), a mean-\(z\) vertex law
\(\mu_z\) satisfies
\[
 L(V-z)\preceq_{\rm cx}G,\qquad
 \mu_z\{A(V-z)\in K\}\ge\alpha>0,
\]
where \(G\) is one fixed integrable symmetric reference and
\(K\) is closed, convex and symmetric.
Every \(x\in P\) then has a mean-\(x\) vertex law, supported in
its minimal face, for which
\[
 A(V-x)\in2K,\qquad
 L(V-x)\preceq_{\rm cx}(2/\alpha)G.
\]
All independence among the blocks of \(G\) is retained in the
reference. No continuity of \(z\mapsto\mu_z\) is assumed.
\end{lemma}
\begin{proof}
Work in the minimal face of \(x\). A vertex law of mean \(z\)
is supported in the minimal face of \(z\), by the supporting
equalities. Triangulate the initial face with mesh tending to zero,
respecting all faces. At each triangulation vertex \(z_j\),
condition \(\mu_{z_j}\) on its good event, and denote its mean by
\(t_j\). Affine interpolation of \(z_j\mapsto t_j\) sends every
face into itself and is onto. Indeed its boundary restriction
is homotopic to the identity through their straight-line
homotopy, so its boundary degree is one; apply the same
argument within a boundary face when needed.

Choose a simplex point mapped to \(x\), and mix its conditioned
laws with its barycentric weights. Their mean is \(x\).
Along one subsequence the shrinking source simplex converges to
\(z^*\); the selected and unselected mixtures converge to laws
\(\nu,\mu^*\) on the finite vertex set. They satisfy
\[
 \nu\le\alpha^{-1}\mu^*,\qquad
 \mathbb E_\nu V=x,\quad\mathbb E_{\mu^*}V=z^*,\qquad
 A(V-z^*)\in K\quad(\nu\text{-a.s.}).
\]
Thus \(A(x-z^*)\in K\), proving the hard support \(2K\).
Under \(\nu\), put \(W=L(V-z^*)\), \(m=\mathbb EW\), and let
\(W'\) be an independent copy. For every nonnegative convex
\(\phi\) with \(\phi(0)=0\), domination, symmetry and convexity give
\[
 \mathbb E\phi(W-m)
 \le\mathbb E\phi(W-W')
 \le\alpha^{-1}\mathbb E\phi(2G)
 \le\mathbb E\phi(2G/\alpha).
\]
Subtracting a supporting affine function at zero proves the
comparison for every finite convex test. Here \(W-m=L(V-x)\).
Strassen's theorem gives a coupling with the full stated
reference, preserving its product law.
\end{proof}

\begin{lemma}[An integral count window]
\label{FM-lem:window}
If $J$ is a matroid base polytope and $\ell,u$ are integers, then
$J\cap\{\ell\le z(T)\le u\}$ has binary vertices and edge Hamming
length at most four. Every new edge direction is a sum or difference
of two root directions in one square face of $J$.
\end{lemma}
\begin{proof}
The function $z(T)$ changes by $0$ or $\pm1$ along every edge of
$J$, so an integer cutting hyperplane creates no new vertex.
A new edge lies in an original face of dimension at most two.
Such a face is a triangle from a three-element matroid component
or a square from two two-element components: the face dimension
is $\sum_C(|C|-1)$. A triangle cut joins adjacent vertices; a
square cut may also join opposite vertices, whose difference is
the sum or difference of its two root directions.
\end{proof}

\begin{theorem}[All-matroid Frobenius rounding with a joint Gaussian law]
\label{FM-thm:main}
Let $x\in B(M_0)$ for any rank-$k_0$ matroid, let $F$ be its
minimal face, and let $A_i\in\mathbb F^{a\times b}$.
Put
\[
 H=\operatorname{span}(F-F),\quad V=A(H),\quad d=\dim_\R V,
 \quad \kappa=\tfrac12\operatorname{diam}_{\ell_1}F,
 \quad M=\max(a,b),
\]
and $\Delta=\max_{e_i-e_j\in H}\|A_i-A_j\|_F$.
For any chosen $T\subseteq E$, set
\[
 R_T=k_0+|T|-2\lfloor x(T)\rfloor,\qquad
 t=\min\{d,\kappa,R_T\}.
\]
There is one law on base indicators $X\in F$ with $\E X=x$ and
$X(T)\in\{\lfloor x(T)\rfloor,\lceil x(T)\rceil\}$, such that
\begin{equation}\label{FM-eq:profile}
 \|A(X-x)\|_{S_q}
 \le C\Delta\sqrt t\min\{1,M/t\}^{1/2-1/q}\qquad(q\ge2)
\end{equation}
at every outcome. The output is zero when $t=0$.
The same law has the joint comparison
\begin{equation}\label{FM-eq:joint}
 (A(X-x),X-x)\preceq_{\mathrm{cx}}
 C'(\Delta G_V,G_H),
\end{equation}
where the Gaussian blocks are independent. All initially tight
constraints are retained. Taking $T=\varnothing$ recovers
$t=\min\{d,\kappa\}$; taking $T=\{i:x_i\ge1/2\}$ gives
\begin{equation}\label{FM-eq:marginal}
 R_T=\sum_i\min\{x_i,1-x_i\}+2\{x(T)\}
 <\sum_i\min\{x_i,1-x_i\}+2.
\end{equation}
The profile has matching worst-case order throughout the real and
complex rectangular ranges, already on partition matroids.
\end{theorem}
\begin{proof}
Work in the binary polytope
$P=F\cap\{\lfloor x(T)\rfloor\le z(T)\le\lceil x(T)\rceil\}$.
Its edges have Hamming length at most four by
Lemma~\ref{FM-lem:window}, and their matrix images have Frobenius
norm at most $2\Delta$.
If $d=0$ or $\Delta=0$, the matrix image is constant on $F$;
apply the coefficient form of Lemma~\ref{SCTF-lem:joint-face}
on $P$. Hence assume $d>0$ and $\Delta>0$.

First consider a residual count-window polytope $J$, whose physical
span has rank at most a fixed budget $r$. Apply
Lemma~\ref{SCTF-lem:joint-face} to the stacked map
$h\mapsto(Ah/(2\Delta),h/2)$ on its tangent. The edge images have
norm at most two. Thus every starting point $z\in J$ admits
\[
 (A(Z-z),Z-z)\preceq_{\mathrm{cx}}
 C_0(\Delta G_{V_J},G_{H_J}).
\]
Pad both Gaussian blocks independently to the initial residual
spaces, so the reference is fixed for all starting points.
For a standard Gaussian on a $d_J$-dimensional matrix subspace,
\[
 \E\|G_{V_J}\|_F\le\sqrt r,\qquad
 \E\|G_{V_J}\|_{\op}\le C\sqrt{\min\{r,M\}}.
\]
The second inequality follows from the Frobenius bound and from
adding an independent orthogonal-complement Gaussian, whose sum
is a full matrix Gaussian of expected operator norm at most
$C(\sqrt a+\sqrt b)$.
Markov's inequality gives probability at least $1/2$ to the
intersection of the two corresponding balls with radii multiplied
by a fixed constant. Lemma~\ref{SCTF-lem:repair} gives a mean-$z$
law with both hard bounds and the same joint Gaussian comparison,
up to universal constants.

For dyadic $x$, suppose the current $y\in P$ has denominator
$2^j$. Put $q=2^{j-1}$, $a=\lfloor qy\rfloor$, and
$O=\{i:2^jy_i\hbox{ is odd}\}$.
Lemma~\ref{GB-lem:cell} gives the residual matroid
$\{z\in[0,1]^O:a+z\in qF\}$ with half point
$\tfrac12\mathbf1_O$. The constraints $y\in P$ add an integer
window on $z(T)$, so Lemma~\ref{FM-lem:window} applies at every
scale. All residual tangents embed in $H$.
Since $\|y-\mathbf1_T\|_1\le R_T$ and
$\sum_i\min\{y_i,1-y_i\}\le\kappa$,
\[
 |O|\le2^j\min\{\kappa,R_T\},\qquad
 r_j:=\min\{d,2^j\min(\kappa,R_T)\}\le2^jt.
\]
Round the residual half point by the joint law just constructed,
with budget $r_j$, and put $y'=(a+Z)/q$. Then
\[
 \E[y'\mid y]=y,\qquad y'-y=2^{1-j}(Z-\tfrac12\mathbf1_O).
\]
Its hard errors satisfy
\[
 \|A(y'-y)\|_F\le C\Delta2^{1-j}\sqrt{r_j},\qquad
 \|A(y'-y)\|_{\op}\le C\Delta2^{1-j}\sqrt{\min\{r_j,M\}}.
\]
The geometric series $\sum_{j\ge1}2^{1-j/2}$ gives terminal
bounds $C\Delta\sqrt t$ and $C\Delta\sqrt{\min(t,M)}$.
Schatten interpolation gives \eqref{FM-eq:profile} for every $q$.

At level $j$, pad the residual Gaussian independently to the fixed
spaces $V,H$. Its scale is $C2^{1-j}(\Delta G_V,G_H)$.
Conditional Jensen composes fixed convex-order references by
independent convolution. Since $\sum_{j\ge1}4^{1-j}=4/3$, their
sum gives \eqref{FM-eq:joint}, with independent blocks.
For arbitrary $x$, approximate it by dyadic convex combinations of
the vertices of $P$. The finite probability simplex gives a limit
with the same mean, closed hard bounds, initial face and joint
Gaussian comparison. Equation~\eqref{FM-eq:marginal} follows by
expanding the distance to $\mathbf1_T$.

For sharpness, a partition matroid choosing one element from each
pair embeds every signing problem. The rectangular lower families
in Section~\ref{RSH-sec:full} have rank $t$ and force
$c\sqrt t(M/t)^{1/2-1/q}$ in the dense range and $c\sqrt t$ in
the sparse range, simultaneously for all $q\ge2$.
For complex real ranks above $ab$, adjoin imaginary multiples of
the real family. Real and imaginary parts are Frobenius-orthogonal,
and the same rank bound on each output gives the same order.
\end{proof}

For a fixed $T$, the parameter has a further optimality property:
\[
 R_T=\min_{\mu:\,\E_\mu X=x}\max_{v\in\supp\mu}
                                      \|v-\mathbf1_T\|_1.
\]
Indeed, the distance has mean $k_0+|T|-2x(T)$ and takes integers
of one parity, so its largest value is at least $R_T$. The
integral window in Lemma~\ref{FM-lem:window} attains it.
For a fixed cardinality of $T$, the best choice maximizes $x(T)$;
the minimum over all $T$ is therefore found among prefixes of the
coordinates sorted by their marginals.

\subsection{Complementary-exchange transfer in the SBRO subclass}
\label{SBRO-sec:cells}
The following separate transfer theorem keeps a more general
matched-sign body assumption. Its paired-cube proof uses the specified
matroid class; the preceding matrix theorem already applies to every
matroid through Gaussian localization.

The following property, introduced by B\'erczi and Schwarcz
\cite[Section~2]{SBRO-BS}, allows the two initial bases to be repartitioned.

\begin{definition}[Strong base reorderability]\label{SBRO-def:class}
A matroid is \emph{strongly base reorderable} if, for every two bases
$B,D$, there are bases $B',D'$ with
\[
 B'\cap D'=B\cap D,\qquad B'\cup D'=B\cup D,
\]
and a bijection $\pi:B'\setminus D'\longrightarrow D'\setminus B'$
such that $(B'\setminus U)\cup\pi(U)$ is a base for every
$U\subseteq B'\setminus D'$. The complementary choice is then a base
as well. We abbreviate the established name by SBRO.
\end{definition}

Strongly base-orderable matroids, including transversal matroids and
gammoids, satisfy this condition with $B'=B$ and $D'=D$.
The class SBRO is closed under minors, direct sums, parallel extensions,
matroid union and truncation \cite[Theorem~3]{SBRO-BS}.
These closure properties will be used on the residual matroid at
each rounding scale.

\begin{lemma}[Residual matroids remain SBRO]\label{SBRO-lem:residual}
Let $M$ be an SBRO matroid, $y\in B(M)$ and $q\ge1$ an integer. Put
$a=\lfloor qy\rfloor$ and $J_0=\{i:qy_i-a_i>0\}$. The polytope
\begin{equation}\label{SBRO-eq:residual-cell}
 \{z\in[0,1]^{J_0}:a+z\in qB(M)\}
\end{equation}
is the base polytope of an SBRO matroid on $J_0$; coordinates outside
$J_0$ are fixed at zero in this formula.
\end{lemma}
\begin{proof}
Replace every element of $M$ by $q$ parallel copies, and call the
result $M^{\parallel}$. Let $U$ be the union of $q$ copies of
$M^{\parallel}$ on this clone set. Parallel extension and matroid
union preserve SBRO \cite[Theorem~3]{SBRO-BS}; closure under union
also follows from induction from a direct sum by a bipartite graph
\cite[Section~6.2]{SBRO-BoninSavitsky}.

For a clone vector $u\in[0,1]$, write $\bar u_i$ for the sum of its
coordinates over the copies of $i$. The matroid union rank formula
\cite{SBRO-EdmondsUnion} gives
\begin{equation}\label{SBRO-eq:union-rank}
 r_U(W)=\min_{Z\subseteq W}\{|W\setminus Z|+q\,r_M(\pi Z)\},
\end{equation}
where $\pi Z$ is the set of original elements represented by $Z$.
It follows that
\begin{equation}\label{SBRO-eq:clone-polytope}
 u\in P(U)\quad\Longleftrightarrow\quad
 \bar u(S)\le q\,r_M(S)\quad(S\subseteq E),
\end{equation}
where $P(U)$ is the independent-set polytope. Indeed, the forward
implication follows by applying the rank inequality to all clones of
$S$. Conversely, for $Z\subseteq W$,
\[
 u(W)\le |W\setminus Z|+u(Z)
       \le |W\setminus Z|+q\,r_M(\pi Z),
\]
and minimization gives every rank inequality of $U$.

Choose a set $L$ containing $a_i$ clones of each $i$.
It is independent by \eqref{SBRO-eq:clone-polytope}, since
$a\le qy$ coordinatewise. For each $i\in J_0$, choose one further
clone $o_i$. Such a clone exists because $qy_i$ is nonintegral and
$qy_i\le q$, so $a_i\le q-1$. Write $O=\{o_i:i\in J_0\}$ and
\[
 N=(U|(L\cup O))/L.
\]
The clone vector taking value $1$ on $L$ and $qy_i-a_i$ on $o_i$
belongs to $P(U)$ and has total $qr_M(E)$. Thus $U|(L\cup O)$ has
that rank. For a general $z\in[0,1]^{J_0}$, the vector $(\one_L,z)$
is a base vector of this restriction when $a+z\in qB(M)$,
by \eqref{SBRO-eq:clone-polytope} and the total equality.
Contracting the independent set $L$ proves
\eqref{SBRO-eq:residual-cell}. The minor $N$ is SBRO.
\end{proof}

\begin{lemma}[A feasible cube at a half-integral residual]
\label{SBRO-lem:cube}
Suppose that $2^ky$ is integral, $y\in B(M)$, and $k\ge1$.
Let $O=\{i:2^ky_i\text{ is odd}\}$ and $q=2^{k-1}$.
There is a partition of $O$ into pairs $(i_j,j_j)$, $1\le j\le h$,
such that every point
\begin{equation}\label{SBRO-eq:cube}
 y+2^{-k}\sum_{j=1}^h\epsilon_j(e_{i_j}-e_{j_j}),
 \qquad\epsilon\in\{-1,1\}^h,
\end{equation}
belongs to $B(M)$ and to the $2^{-(k-1)}$ grid.
If $y$ belongs to a face $F$, all these points belong to $F$ and every
pair direction lies in $\spanlin(F-F)$.
For a ground set of size $m$ and rank $r$, writing
$\kappa=\kappa(M)$,
\begin{equation}\label{SBRO-eq:pair-count}
 h\le\min\{\lfloor m/2\rfloor,2^{k-1}\kappa\}
 \le2^{k-1}\min\{r,m-r\}.
\end{equation}
\end{lemma}
\begin{proof}
The residual $qy-\lfloor qy\rfloor$ is $\one_O/2$.
Lemma~\ref{SBRO-lem:residual} identifies its feasible polytope with
$B(N)$ for an SBRO matroid $N$ on $O$. Feasibility implies
$|W|\le2r_N(W)$ for every $W\subseteq O$.
By the matroid partition theorem \cite{SBRO-Edmonds}, $O$ is the
disjoint union of two independent sets. Since $r_N(O)=|O|/2$,
both are bases. Apply Definition~\ref{SBRO-def:class} to these bases,
repartitioning them if necessary. The resulting bijection pairs every
element of $O$ with one element on the other side, and every choice
of one endpoint from each pair is a base of $N$.
If $b(\epsilon)$ is its indicator, then
\[
 b(\epsilon)=\tfrac12\one_O+
              \tfrac12\sum_j\epsilon_j(e_{i_j}-e_{j_j}).
\]
The point $(\lfloor qy\rfloor+b(\epsilon))/q$ is \eqref{SBRO-eq:cube}. Its complementary choice has midpoint $y$.
If a linear functional exposes $F$, feasibility and this midpoint
identity force both complementary choices into $F$. Varying just one
sign shows that every pair direction lies in its tangent space.

For $i\in O$, $\min\{y_i,1-y_i\}\ge2^{-k}$.
Lemma~\ref{SBRO-lem:diameter} therefore gives $|O|2^{-k}\le\kappa$.
Since $2h=|O|$, \eqref{SBRO-eq:pair-count} follows. When working in
a prescribed face, apply this statement to its face matroid.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}[xshift=-3.2cm]
 \coordinate (v12) at (1.35,.48);
 \coordinate (v14) at (.55,-.48);
 \coordinate (v23) at (-.55,.48);
 \coordinate (v34) at (-1.35,-.48);
 \coordinate (v13) at (0,1.65);
 \coordinate (v24) at (0,-1.65);
 \fill[Pale] (v12)--(v14)--(v34)--(v23)--cycle;
 \foreach \v in {v12,v14,v23,v34}{
   \draw[gray!65] (v13)--(\v);
   \draw[gray!65] (v24)--(\v);
 }
 \draw[Teal,line width=1.2pt] (v12)--(v14)--(v34)--(v23)--cycle;
 \draw[Coral,dashed] (v13)--(v24);
 \foreach \v in {v12,v14,v23,v34}{\fill[Teal] (\v) circle (2pt);}
 \foreach \v in {v13,v24}{\fill[Coral] (\v) circle (2.5pt);}
 \node[anchor=west] at (v12) {$12$};
 \node[anchor=north west] at (v14) {$14$};
 \node[anchor=south east] at (v23) {$23$};
 \node[anchor=east] at (v34) {$34$};
 \node[anchor=south,text=Coral] at (v13) {$13$};
 \node[anchor=north,text=Coral] at (v24) {$24$};
 \fill[Ink] (0,0) circle (2pt);
 \node[anchor=south east,fill=white,inner sep=1pt] at (0,0)
    {$\tfrac12\one$};
 \node[align=center] at (0,2.45)
    {$2x-\ell=\tfrac12\one\in B(U_{2,4})$\\
     $\ell=(1,1,0,0)$};
\end{scope}
\begin{scope}[xshift=3.0cm]
 \coordinate (w12) at (1.35,1.0);
 \coordinate (w14) at (1.35,-1.0);
 \coordinate (w23) at (-1.35,1.0);
 \coordinate (w34) at (-1.35,-1.0);
 \fill[Pale] (w12)--(w14)--(w34)--(w23)--cycle;
 \draw[Teal,line width=1.2pt] (w12)--(w14)--(w34)--(w23)--cycle;
 \foreach \v in {w12,w14,w23,w34}{\fill[Teal] (\v) circle (2pt);}
 \node[anchor=south,align=center] at (w12)
    {$12$\\$\textstyle(1,1,0,0)$};
 \node[anchor=north,align=center] at (w14)
    {$14$\\$\textstyle(1,\frac12,0,\frac12)$};
 \node[anchor=south,align=center] at (w23)
    {$23$\\$\textstyle(\frac12,1,\frac12,0)$};
 \node[anchor=north,align=center] at (w34)
    {$34$\\$\textstyle(\frac12,\frac12,\frac12,\frac12)$};
 \fill[Ink] (0,0) circle (2pt);
 \node[align=center,fill=white,inner sep=2pt] at (0,.2)
    {$x=(\frac34,\frac34,\frac14,\frac14)$};
 \node[align=center] at (0,2.45)
    {$b\longmapsto (\ell+b)/2$\\
     $1\leftrightarrow3,\quad2\leftrightarrow4$};
\end{scope}
\end{tikzpicture}
\caption{The residual-cell construction for $M=U_{2,4}$ and
$k=2$. The six labels on the left denote residual base indicators.
The initial complementary bases $13,24$ may be repartitioned as
$12,34$; matching $1$ with $3$ and $2$ with $4$ produces the four
vertices of the shaded square. The right square lists their coarser
grid images. Its center is the original $x$, and every displacement is
$\frac14[\epsilon_1(e_1-e_3)+\epsilon_2(e_2-e_4)]$.
Thus the full exchange cube is feasible, including both signs of any
matrix-balanced displacement.}\label{SBRO-fig:residual}
\end{figure}

\subsection{From exchange discrepancy to prescribed means}

\begin{theorem}[Transfer of a symmetric convex error set]
\label{SBRO-thm:body-transfer}
Let $M$ be SBRO, let $x\in B(M)$ have minimal face $F$, and let
$T:\R^E\to W$ be linear, where $W$ is finite-dimensional.
Let $K\subseteq W$ be closed, convex and symmetric about zero.
Assume that every matching of an even subset of the fractional
coordinates, with each pair direction in $\mathcal H=\spanlin(F-F)$, admits
signs satisfying
\begin{equation}\label{SBRO-eq:body-witness}
 T\left(\sum_j\epsilon_j(e_{i_j}-e_{j_j})\right)\in K.
\end{equation}
Then $x$ is the mean of a law on base indicators in $F$ such that
$T(X-x)\in K$ at every outcome. The law has a representative with at
most $\dim F+1$ support points.
\end{theorem}
\begin{proof}
Use the face matroid of Lemma~\ref{SBRO-lem:face} and remove its fixed
coordinates. Suppose first that $2^Kx$ is integral.
At level $k=K,K-1,\ldots,1$, apply Lemma~\ref{SBRO-lem:cube} to the
current point $y$. Select signs satisfying \eqref{SBRO-eq:body-witness}.
Move to the point \eqref{SBRO-eq:cube} for these signs or for their
negatives, with probability $1/2$ each. Both outcomes are feasible,
their midpoint is $y$, and the denominator drops by one binary level.
Thus the process is a finite martingale whose last point is a base
indicator with expectation $x$.

Each matrix increment belongs to $2^{-k}K$, including the negative
choice by symmetry. Convexity and $0\in K$ give
\[
 T(X-x)\in\sum_{k=1}^K2^{-k}K\subseteq K.
\]
Every transition remains in $F$ by the face assertion of
Lemma~\ref{SBRO-lem:cube}.

For general $x$, express it as a convex combination of vertices of $F$
and approximate the weights by dyadic weights. The resulting points
$x_a$ converge to $x$ within $F$. Their output laws live on the fixed
finite vertex set of $F$, hence have a convergent subsequence.
Its mean is $x$. If a vertex has positive limiting mass, it appears
with positive mass along a subsequence; closedness of $K$ then gives
$T(v-x)\in K$. Finally, apply Carath\'eodory's theorem to the set of
good vertices. This preserves every support condition and the mean,
with at most $\dim F+1$ atoms.
\end{proof}

The theorem is stated for one convex set so that intersections of
matrix norm balls, including an arbitrary number of simultaneous
norm tests, are retained without a union bound. Level-dependent sets
are equally usable when their weighted radii form a convergent
series; the matrix theorem uses precisely this finite-stage argument.

\begin{proof}[Proof of Corollary~\ref{SBRO-cor:orders}]
Write $a=\max\{1/2,1/s\}$ and $D=d_{\mathcal H}$.
The inequalities $\kappa\le h_k\le2^{k-1}\kappa$ and
$\LL_{h_k}(D)\le\LL_\kappa(D)$ yield, for $a<1$,
\begin{equation}\label{SBRO-eq:rank-series}
 R_a(m,\kappa,D)\le
 \kappa^a\LL_\kappa(D)\sum_{k\ge1}2^{-k}2^{(k-1)a}
 =\frac{\kappa^a\LL_\kappa(D)}{2-2^a}.
\end{equation}
The same calculation with $a=1/2$ gives
\[
 Q(m,\kappa,D)\le
 \frac{\sqrt{\kappa\LL_\kappa(D)}}{2-\sqrt2}.
\]
For the ground-set estimate, if $1\le h\le m$, then
\[
 \LL_h(D)\le\LL_m(D)+\log(m/h),
 \qquad
 (h/m)^a\log(m/h)\le\frac1{ea}\le\frac2e.
\]
Consequently $h^a\LL_h(D)\le C m^a\LL_m(D)$ with a universal
constant for $1/2\le a\le1$. Sum with the weights $2^{-k}$.
The trace endpoint and the cap in \eqref{SBRO-eq:near-trace} are the
deterministic part of Theorem~\ref{SBRO-thm:main}.
\end{proof}

\begin{remark}[The sign convention]
For prescribed signing means $y\in[-1,1]^n$, write $x=(y+\one)/2$
and $\sigma=2X-\one$. The hard base constraint is
$\{i:\sigma_i=1\}\in\mathcal B(M)$, and
\[
 \sum_i(\sigma_i-y_i)A_i=2T(X-x).
\]
Thus all preceding bounds apply to signing discrepancy with the
displayed factor two. The law still preserves every individual mean.
\end{remark}

\subsection{Integer capacities and several matrix objectives}
\label{SBRO-sec:capacities}

For an arbitrary integral submodular function $f$ with
$f(\varnothing)=0$, use
\[
 B(f)=\{z\in\R^E:z(S)\le f(S)\ (S\subseteq E),\ z(E)=f(E)\}.
\]
The nearest-cell construction removes the capacities before matrix
rounding, without requiring a representation of $f$ by matroid ranks.

\begin{theorem}[Every integral submodular base polyhedron]
\label{SBRO-thm:capacities}
Let $f:2^E\to\mathbb Z$ be submodular, $f(\varnothing)=0$, and
let $x\in B(f)$. There is an integer random vector $N$ with
\[
 \E N=x,\qquad N\in B(f),\qquad
 N_i\in\{\lfloor x_i\rfloor,\lceil x_i\rceil\}
 \quad\text{at every outcome}.
\]
Let $P$ be the nearest-cell polytope and $F$ its minimal face at $x$.
The same law satisfies Theorem~\ref{SBRO-thm:main},
Corollary~\ref{SBRO-cor:orders} and the fixed-reference conclusions
of Theorems~\ref{RRS-thm:matroid-majorization}
and~\ref{GB-thm:stable-rounding}, with
$\mathcal H=\spanlin(F-F)$, $J=\{i:x_i\notin\mathbb Z\}$,
\[
 m=|J|,\qquad
 r=\sum_{i\in J}(x_i-\lfloor x_i\rfloor),\qquad
 \kappa=\tfrac12\max_{u,v\in F}\|u-v\|_1,
\]
and the variation and intrinsic matrix support computed on this face.
It has a representative with at most $\dim F+1$ outputs and retains
every initially tight base inequality. The bounds have no dependence
on the integer capacities beyond these nearest-cell parameters.
\end{theorem}
\begin{proof}
Put $a=\lfloor x\rfloor$. Lemma~\ref{GB-lem:cell} identifies
$\{z\in[0,1]^J:a+z\in B(f)\}$ as a matroid base polytope.
Apply Theorem~\ref{SBRO-thm:main} at $x-a$ and restore the integral
translation. A tight inequality at $x$ defines a face of the nearest
cell, so its minimal face retains that equality. Translation changes
neither the feasible matrix map nor any intrinsic parameter. The
fixed-reference and stable-rank refinements are proved below for this
same residual matroid.
\end{proof}

The theorem includes every sum of integral matroid ranks,
\begin{equation}\label{SBRO-eq:rank-sum}
 f(S)=b(S)+\sum_{\ell=1}^t c_\ell r_{M_\ell}(S),
 \qquad b\in\mathbb Z^E,\quad c_\ell\in\mathbb Z_{\ge0},
\end{equation}
without any restriction on the constituent matroids.

\begin{example}[Coverage functions and directed-cut base polyhedra]
For a nonempty $R\subseteq E$, the function
$S\mapsto\one_{\{S\cap R\ne\varnothing\}}$ is the rank function of
a rank-one matroid on $R$, with loops outside it. Hence all integral
coverage functions
\[
 g(S)=\sum_R c_R\one_{\{S\cap R\ne\varnothing\}}
\]
satisfy Theorem~\ref{SBRO-thm:capacities}. Their bases describe totals
obtained by assigning the $c_R$ units of each resource to eligible
coordinates in $R$.
For a directed edge $i\to j$,
\[
 \one_{\{i\in S,\ j\notin S\}}
  =r_{U_{1,\{i,j\}}}(S)-\one_{\{j\in S\}}.
\]
Every directed-cut function with nonnegative integral capacities is
therefore a modular function plus a sum of these rank-one functions.
Its base polyhedron admits the same nearest-cell matrix rounding.
The conclusion concerns the base-polyhedron vector; no assertion about
preserving the individual means of an additional flow representation
is required.
\end{example}

\begin{corollary}[Independent sets and rounded cardinality]
\label{SBRO-cor:independent}
Let $M$ be any matroid and let $x$ be in its independent-set polytope.
There is an independent-set indicator $X$ with $\E X=x$ and
\[
 |X|\in\{\lfloor x(E)\rfloor,\lceil x(E)\rceil\}
 \quad\text{at every outcome}.
\]
The simultaneous matrix conclusions hold for the minimal face of the
augmented base polytope described in the proof, with at most one
additional fractional coordinate and a zero matrix on that coordinate.
\end{corollary}
\begin{proof}
If $x(E)$ is the integer $k$, use the rank-$k$ truncation of $M$.
Otherwise let $k=\lceil x(E)\rceil$, add one free element $*$, and
truncate $M\oplus U_{1,\{*\}}$ to rank $k$.
The vector $(x,k-x(E))$ is in the resulting base polytope: it is
independent in the direct sum and has total $k$.
Give $*$ the zero matrix,
apply Theorem~\ref{SBRO-thm:main}, and delete that coordinate.
The two possible cardinalities follow from the augmented rank equation.
\end{proof}

\begin{corollary}[All faithful traces on a finite matrix algebra]
\label{SBRO-cor:traces}
Let the coefficients be self-adjoint elements of
$\mathcal A=\bigoplus_{j=1}^tM_{d_j}(\mathbb C)$.
Define the support of $T(\mathcal H)$ block by block and let $D_{\mathcal H}$ be the sum
of their complex dimensions. One law as above satisfies
\eqref{SBRO-eq:main} simultaneously for all exponents and all faithful
traces
\[
 \tau(Z)=\sum_j w_j\tr Z_j,\qquad w_j>0,
\]
with $\Delta_{s,\tau}=\max_{e_i-e_l\in \mathcal H}
\|A_i-A_l\|_{L^s(\tau)}$ and with $2D_{\mathcal H}$ in the logarithmic factor.
It also satisfies the operator bound \eqref{SBRO-eq:main-op} on the
whole algebra, with $\Delta_\infty$ the algebra operator variation.
In particular, by allowing the trace weights of the other blocks to
tend to zero, the same law satisfies each block's Schatten bounds
with that block's own exchange variation.
\end{corollary}
\begin{proof}
The simultaneous matrix input has the all-faithful-traces version
proved by blockwise anticommutator factorization and realification
in Corollary~\ref{cor:all-traces}.
The common operator body may be intersected with its spectral body
before partial coloring, just as in Lemma~\ref{SBRO-lem:matrix-input}.
Use this version on each residual active array in the Gaussian-body construction. Its choices are
independent of $s$ and the positive weights, so the dyadic and
compactness proofs retain all these inequalities on one law.
Realification doubles $D_{\mathcal H}$ and multiplies both sides of each finite
Schatten inequality by the same $2^{1/s}$, which cancels.
Finally, the inequality for a single block follows by continuity as
the other weights decrease to zero.
\end{proof}

\subsection{Sharp powers and the structural boundary}
\label{SBRO-sec:limits}

\begin{proposition}[The dimension powers are necessary]
\label{SBRO-prop:sharpness}
Already for the direct sum of $r$ rank-one two-element matroids and
the mean $x_i=1/2$, every feasible output can have Schatten error of
order $r^{1/s}\Delta_s$ for $1\le s\le2$.
For arbitrarily large $r$, a second example has error at least
$\frac12\sqrt r\,\Delta_s$ for every $2\le s\le\infty$ and every
feasible output. Both examples have $m=2r$ and $d_{\mathcal H}=r$.
\end{proposition}
\begin{proof}
Label each pair by $(i,+),(i,-)$ and set
$A_{i,+}=C_i/2$, $A_{i,-}=-C_i/2$.
Every feasible output has
\[
 T(X-x)=\tfrac12\sum_{i=1}^r\epsilon_i C_i,
 \qquad\epsilon_i\in\{-1,1\}.
\]
If $C_i=e_ie_i^{\mathsf T}$, then $\Delta_s=1$ and the error is
$r^{1/s}/2$ for finite $s$.
For the second example take $r$ to be a power of two and let
$C_i$ be the diagonal matrix whose diagonal is column $i$ of a
Hadamard matrix of order $r$. Then $\Delta_s=r^{1/s}$ and, for every
signing, $\|\sum_i\epsilon_iC_i\|_{S_2}=r$.
The relation $\|Z\|_{S_s}\ge r^{1/s-1/2}\|Z\|_{S_2}$ for
$s\ge2$ gives the claimed lower bound, including the operator
endpoint. The diagonal coefficients span an $r$-dimensional common
matrix support in both cases.
\end{proof}

The two-partition obstruction in Proposition~\ref{prop:two-partitions}
continues to apply. Its feasible polytope has one edge whose support
grows with the cycle length, so it has no uniform bound of the kind
in Proposition~\ref{GB-prop:edges}.

\begin{remark}[The paired-cube obstruction at $K_4$]
The cycle matroid of $K_4$ has two disjoint spanning trees, but no
pairing of its six edges makes every transversal a tree.
There are four triangles. Each matched pair can be contained in at
most one triangle, so some triangle contains no full matched pair.
That triangle is a transversal of the three pairs and is dependent.
Theorem~\ref{SBRO-thm:main} nevertheless applies to this graphic
matroid through Gaussian localization. The example identifies the
limit of the complementary-exchange construction retained above.
\end{remark}

The prescribed mean follows from convexity once the hard-discrepancy
vertices meet every separating halfspace through the input.
Theorem~\ref{GB-thm:partial} gives those vertices while retaining
the changing feasible faces. The Gaussian convex-order law of the
September paper remains a separate existence theorem.


\section{A common spectral reference on the feasible tangent space}
\label{RRS-sec:tangent-spectral}

The matrix map restricted to feasible differences determines both a
canonical variance and one factorization that can be used through all
the exchange maps. This yields a weak-majorization bound on the same
law as the Schatten and operator estimates. In particular, the reference
matrix does not change with the norm, the dyadic level or the pairing.

\begin{proposition}[Variance after linear constraints]
\label{RRS-prop:quotient-variance}
Let $A_1,\ldots,A_n\in\Sym_d(\R)$, let
$\mathcal H\subseteq\R^n$ be a linear subspace, and let $P=P_{\mathcal H}$ be its
orthogonal projector. Define
\begin{equation}\label{RRS-eq:coefficient-CP}
 \Phi_A(Q)=\sum_{i,j=1}^n Q_{ij}A_iA_j,
 \qquad R_i=\sum_jP_{ij}A_j,
 \qquad V_{\mathcal H}^2=\Phi_A(P)=\sum_iR_i^2.
\end{equation}
The map $\Phi_A$ is completely positive. If symmetric matrices $D_i$
satisfy $PD=0$, where the projector acts on the coefficient index, then
\begin{equation}\label{RRS-eq:variance-minimum}
 \sum_i(A_i-D_i)^2
 =V_{\mathcal H}^2+
   \sum_i\left(\sum_j(I-P)_{ij}A_j-D_i\right)^2
 \succeq V_{\mathcal H}^2.
\end{equation}
Equality holds when $D=(I-P)A$. Thus $PA$ is the unique
representative of the restricted matrix map with least variance in the
Loewner order. Every such change of representative leaves
$\sum_i v_iA_i$, $v\in\mathcal H$, and $V_{\mathcal H}$ unchanged.
Moreover, every allowed matrix $\sum_i v_iA_i$ is supported on
$\operatorname{ran}V_{\mathcal H}$.
\end{proposition}
\begin{proof}
Let $\mathsf A:\R^d\to\R^n\otimes\R^d$ be the column operator
$\mathsf A z=(A_1z,\ldots,A_nz)$. Then
$\Phi_A(Q)=\mathsf A^*(Q\otimes I_d)\mathsf A$, which proves complete
positivity and \eqref{RRS-eq:coefficient-CP}. Write
$A-D=R+E$, where $PE=0$ and $PR=R$. Coefficient orthogonality gives
$\sum_iR_iE_i=\sum_iE_iR_i=0$, even though the individual matrices need
not commute. Expanding the squares proves
\eqref{RRS-eq:variance-minimum}. A sum of squares of symmetric matrices
vanishes when each matrix vanishes, proving uniqueness.
For $v\in\mathcal H$, $v^\mathsf TD=0$ and $v^\mathsf TA=v^\mathsf TR$.
Finally,
\[
 \ker V_{\mathcal H}=\bigcap_i\ker R_i,
\]
because $\langle z,V_{\mathcal H}^2z\rangle=\sum_i\|R_iz\|_2^2$.
Symmetry makes the orthogonal complement of this kernel invariant.
\end{proof}

For the face matroid in Lemma~\ref{SBRO-lem:face}, $R_i$ is obtained by
subtracting the arithmetic mean of the matrices in the connected
component containing $i$. More generally, if
$\mathcal H=\ker B$ and $B$ has independent rows, the minimizing change
is $D=B^\mathsf T(BB^\mathsf T)^{-1}BA$. This identifies which
common matrix contributions disappear under the prescribed constraints.

\begin{proposition}[One factorization for every feasible linear map]
\label{RRS-prop:tangent-factor}
In Proposition~\ref{RRS-prop:quotient-variance}, there exist symmetric
matrices $H\succeq0,U_1,\ldots,U_n$, all supported on
$\operatorname{ran}V_{\mathcal H}$, such that
\begin{align}
 R_i&=HU_i+U_iH,\qquad PU=U,
                        \label{RRS-eq:tangent-factor}\\
 \sum_iU_i^2&\preceq I,\qquad
 \left(\sum_iU_i^2\right)H=H,
 \qquad 0\preceq H\preceq V_{\mathcal H}.
                        \label{RRS-eq:tangent-complementarity}
\end{align}
Fix these matrices. For every real $n\times h$ matrix $E$ whose columns
belong to $\mathcal H$, set
\[
 C_j=\sum_iE_{ij}A_i,
 \qquad Z_j=\sum_iE_{ij}U_i.
\]
Then
\begin{align}
 C_j&=HZ_j+Z_jH,
                          \label{RRS-eq:exchange-factor}\\
 \sum_jZ_j^2&=\Phi_U(EE^\mathsf T)
       \preceq\|E\|_{\op}^2\Phi_U(P)
       \preceq\|E\|_{\op}^2 I,
                          \label{RRS-eq:exchange-variance}\\
 s\left(\sum_jz_jC_j\right)
   &\prec_w 2\left\|\sum_jz_jZ_j\right\|_{\op}s(H)
    \prec_w 2\left\|\sum_jz_jZ_j\right\|_{\op}s(V_{\mathcal H})
       \quad(z\in\R^h).
                          \label{RRS-eq:exchange-majorization}
\end{align}
Here $s(C)$ denotes the decreasing singular-value vector, and
$a\prec_w b$ means that every initial partial sum of $a$ is at most
the corresponding partial sum of $b$.
\end{proposition}
\begin{proof}
Choose an isometry $L:\R^q\to\mathcal H$, where $q=\dim\mathcal H$,
so that $LL^\mathsf T=P$. Put $B_j=\sum_iL_{ij}A_i$. These matrices
act on $\operatorname{ran}V_{\mathcal H}$, and
$\sum_jB_j^2=V_{\mathcal H}^2$. Apply Lemma~\ref{RRS-lem:factor} on
that common support to obtain $B_j=HW_j+W_jH$ with its stated
complementarity and order bounds. Extend all matrices by zero off the
support and set $U_i=\sum_jL_{ij}W_j$. Then $PU=U$,
$\sum_iU_i^2=\sum_jW_j^2$, and
$\sum_jL_{ij}B_j=R_i$, proving
\eqref{RRS-eq:tangent-factor}--\eqref{RRS-eq:tangent-complementarity}.

Since $PE=E$, coefficient contraction gives
\eqref{RRS-eq:exchange-factor}. Also
$EE^\mathsf T\preceq\|E\|_{\op}^2P$ and $PU=U$, so complete
positivity gives \eqref{RRS-eq:exchange-variance}. For every Ky Fan
norm, the triangle and ideal properties give
\[
 \left\|H\sum_jz_jZ_j+\left(\sum_jz_jZ_j\right)H\right\|_{(k)}
 \le2\left\|\sum_jz_jZ_j\right\|_{\op}\|H\|_{(k)}.
\]
The Loewner inequality $H\preceq V_{\mathcal H}$ bounds each ordered
eigenvalue and proves \eqref{RRS-eq:exchange-majorization}.
\end{proof}

For a matching of disjoint pairs with directions in $\mathcal H$,
the columns of $E$ are $e_i-e_j$ and are orthogonal, with squared norm
two. Thus $EE^\mathsf T\preceq2P$ and
\begin{equation}\label{RRS-eq:paired-normalized-variance}
 \sum_{(i,j)}(U_i-U_j)^2\preceq2I.
\end{equation}
In particular, each normalized exchange has operator norm at most
$\sqrt2$. The identity for the original matrices is more precise:
for any symmetric matrix $C$ and any such matching,
\begin{equation}\label{RRS-eq:paired-correction}
 \sum_{(i,j)}(A_i-A_j)^2
 =2\sum_{i\ \text{paired}}(A_i-C)^2
     -\sum_{(i,j)}(A_i+A_j-2C)^2.
\end{equation}
One may use a separate $C$ on each component. Both identities hold
before any probabilistic estimate is applied.

\begin{lemma}[An additional operator objective on the same signing]
\label{RRS-lem:extra-operator}
Let $C_1,\ldots,C_h\in\Sym_d(\R)$ and
$D_1,\ldots,D_h\in\Sym_e(\R)$. There is one
$\epsilon\in\{-1,1\}^h$ satisfying every Schatten bound and the
operator bound of Lemma~\ref{SBRO-lem:matrix-input} for the $C_j$,
and also
\begin{equation}\label{RRS-eq:extra-operator}
 \left\|\sum_j\epsilon_jD_j\right\|_{\op}
 \le C\sqrt{h\mathcal L_h(e)}\max_j\|D_j\|_{\op}.
\end{equation}
The constant is universal. The conclusion also retains the
all-faithful-trace version of the Schatten bounds.
\end{lemma}
\begin{proof}
We specify the simultaneous choice in the matrix input. At a partial
coloring stage with $q$ active variables, factor the active $C_j$ as in
Lemma~\ref{RRS-lem:factor}. The normalized spectral body has Gaussian
measure at least $e^{-q}$ by Theorem~\ref{RRS-thm:hereditary}, with
operator radius $C\mathcal L_q(d)$ for its normalized pencil.
Lemma~\ref{lem:Kathuria-Gaussian} gives an additional symmetric convex
body of measure at least $e^{-c_0q}$ for the original $C$ pencil,
at radius
$C\sqrt{q\mathcal L_q(d)}\max_j\|C_j\|_{\op}$.
Apply the same lemma to the active $D$ pencil. Its operator body has
measure at least $e^{-c_0q}$ and radius
$C\sqrt{q\mathcal L_q(e)}\max_j\|D_j\|_{\op}$.
The Gaussian correlation inequality \cite{Royen}, applied twice,
gives measure at least $e^{-(1+2c_0)q}$ for their intersection.

Use Lemma~\ref{RRS-lem:partial} with this fixed exponent and fixed
dimension fractions. The selected increment simultaneously satisfies
all the spectral bounds and the two operator bounds and freezes a
fixed positive fraction of the active coordinates. The square-function
estimates in the matrix input give the $C$ increment bound
$Cq^{\max\{1/2,1/s\}}\mathcal L_q(d)\max_j\|C_j\|_{S_s}$ for
every $s$. There are a bounded number of stages in each dyadic range
of $q$. Uniformly for $1/2\le a\le1$,
\[
 \sum_{b\ge0}(2^{-b}h)^a
       [\mathcal L_h(d)+(b+2)\log2]
 \le C h^a\mathcal L_h(d).
\]
The corresponding sum of square roots is at most
$C\sqrt{h\mathcal L_h(e)}$. The bounded final set of coordinates is
rounded directly and absorbed in the same constants. This proves the
full signing and \eqref{RRS-eq:extra-operator}.
For a finite matrix algebra, use the blockwise spectral body from
Corollary~\ref{cor:all-traces} in place of the first body. Its chosen
increments satisfy all the trace inequalities independently of the
positive weights. The extra intersection does not change that fact.
\end{proof}

\begin{theorem}[One prescribed-mean law for every unitarily invariant norm]
\label{RRS-thm:matroid-majorization}
Use the hypotheses and notation of Theorem~\ref{SBRO-thm:main}, and
apply Proposition~\ref{RRS-prop:tangent-factor} to
$\mathcal H=\operatorname{span}(F-F)$. Fix one resulting $H,U_i$ and
put
\begin{equation}\label{RRS-eq:normalized-exchange-size}
 \delta_U=\max\{\|U_i-U_j\|_{\op}:
       i,j\in J,\ e_i-e_j\in\mathcal H\}\le\sqrt2.
\end{equation}
The law in Theorem~\ref{SBRO-thm:main} can be chosen so that, in
addition to every bound there, every outcome satisfies
\begin{align}
 s\bigl(T(X-x)\bigr)
 &\prec_w 2\delta_U
       \min\{\kappa,CQ(m,\kappa,d_{\mathcal H})\}\,s(H)
                       \label{RRS-eq:fixed-majorization}\\
 &\prec_w C\delta_U\sqrt{\kappa\mathcal L_\kappa(d_{\mathcal H})}
                       \,s(V_{\mathcal H}).
                       \label{RRS-eq:variance-majorization}
\end{align}
In particular, for every unitarily invariant norm $\|\cdot\|_{\mathcal N}$
on the common matrix support, the same law satisfies
\begin{equation}\label{RRS-eq:all-UI}
 \|T(X-x)\|_{\mathcal N}
 \le C\delta_U\sqrt{\kappa\mathcal L_\kappa(d_{\mathcal H})}
                     \|H\|_{\mathcal N}.
\end{equation}
The theorem retains the prescribed mean and the support bound
$\dim F+1$. It also applies to the nearest-cell laws of
Theorem~\ref{SBRO-thm:capacities}. If $d_{\mathcal H}=0$, its matrix error is zero.
\end{theorem}
\begin{proof}
Fix $H,U_i$ at the initial face and work on their common support of
dimension $d_{\mathcal H}$. From $P_{\mathcal H}U=U$, the sum of the
$U_i$ in each face component is zero. Thus
\[
 \|U_i\|_{\op}
 =\left\||E_j|^{-1}\sum_{\ell\in E_j}(U_i-U_\ell)\right\|_{\op}
 \le\delta_U\qquad(i\in E_j).
\]
At each dyadic level in the proof of Theorem~\ref{SBRO-thm:main},
apply Theorem~\ref{GB-thm:matrix-polytope} to the residual matroid
with the centered matrices $R_i=(P_{\mathcal H}A)_i$ and the fixed
additional family $U_i$. In addition to all direct Schatten and
physical operator bounds, its prescribed-mean law satisfies
\[
 \left\|\sum_i(y'_i-y_i)U_i\right\|_{\op}
 \le C2^{-k}\delta_U\sqrt{h_k\mathcal L_{h_k}(d_{\mathcal H})}.
\]
The estimate uses the active dimension $|O|$ in the Gaussian
body and only afterwards the bound $|O|\le2h_k$ from
\eqref{GB-eq:odd-bound}. Summing pathwise gives
$\|\sum_i(X_i-x_i)U_i\|_{\op}\le C\delta_UQ$.
The fixed identity
\[
 T(v)=H\sum_i v_iU_i+\Big(\sum_i v_iU_i\Big)H
       \qquad(v\in\mathcal H)
\]
then gives every Ky Fan inequality in
\eqref{RRS-eq:fixed-majorization} on the same law.

For its deterministic term, transport the positive and negative
coordinate masses of $X-x$ inside each face component as in
Theorem~\ref{SBRO-thm:main}. The total mass is at most $\kappa$,
so $\|\sum_i(X_i-x_i)U_i\|_{\op}\le\kappa\delta_U$.
Finally
\[
 Q(m,\kappa,d_{\mathcal H})
 \le\frac{\sqrt{\kappa\mathcal L_\kappa(d_{\mathcal H})}}{2-\sqrt2}.
\]
This proves the stated orders. Dyadic approximation uses the same
initial $H,U_i$ and the original face parameters; finite-vertex
compactness and Carath\'eodory compression retain all the bounds.
The nearest-cell assertion follows from Lemma~\ref{GB-lem:cell}.
\end{proof}

\subsection{Operator estimates from the largest stable rank of the pencil}
For a nonzero real matrix space $\mathcal E$, define
\[
 \rho(\mathcal E)=\sup_{B\in\mathcal E\setminus\{0\}}
                         \frac{\|B\|_F^2}{\|B\|_{\op}^2},
 \qquad \Lambda_h(\rho)=1+\log(1+\rho/h).
\]
This uses the largest stable rank in the whole pencil, rather than the
largest stable rank of its displayed generators. Put $\rho(\{0\})=0$.

\begin{lemma}[Uniform compression of the whole matrix space]
\label{SYN-lem:compression}
Let $E\subset\mathbb R^{a\times b}$ have dimension $r\ge1$ and
$\|B\|_F^2\le\rho\|B\|_{\mathrm{op}}^2$ for every $B\in E$.
There are matrices $P\in\mathbb R^{s\times a}$ and
$Q\in\mathbb R^{b\times t}$, with $s,t\le C(r+\rho)$, such that
\[
 \tfrac14\|B\|_{\mathrm{op}}\le\|PBQ\|_{\mathrm{op}}
       \le4\|B\|_{\mathrm{op}},\qquad
 \tfrac14\|B\|_F^2\le\|PBQ\|_F^2\le\tfrac94\|B\|_F^2
 \quad(B\in E).
\]
\end{lemma}
\begin{proof}
We first construct one left multiplier $P=G/\sqrt s$, where $G$
has independent standard Gaussian entries. A $1/16$-net
$\mathcal N$ of the operator-norm unit sphere of $E$ has
$|\mathcal N|\le33^r$. For fixed $B\in\mathcal N$, the Gaussian
matrix expectation and concentration estimates
\cite[Propositions~10.1 and~10.3]{SYN-HMT} give
\[
 \mathbb E\|PB\|_{\mathrm{op}}\le1+\sqrt{\rho/s},\qquad
 \mathbb P\{\|PB\|_{\mathrm{op}}>3/2\}\le e^{-s/32}
 \quad(s\ge16\rho).
\]
Choose a unit right singular vector $v_B$ with $\|Bv_B\|_2=1$.
Then $\sqrt s\,PBv_B$ is standard Gaussian in $\mathbb R^s$, so
the chi-square Chernoff bound gives
$\mathbb P\{\|PBv_B\|_2<3/4\}\le e^{-cs}$.
A union bound gives both assertions on $\mathcal N$ with failure
probability at most $33^r(e^{-s/32}+e^{-cs})$.

On that event set
$R=\sup_{\|B\|_{\mathrm{op}}=1,B\in E}\|PB\|_{\mathrm{op}}$.
Approximation by $\mathcal N$ gives $R\le3/2+R/16$, hence
$R\le8/5$. The corresponding lower witness gives
$\|PB\|_{\mathrm{op}}\ge3/4-R/16>1/2$ on the entire unit
sphere. Thus
$\frac12\|B\|_{\mathrm{op}}\le\|PB\|_{\mathrm{op}}\le2\|B\|_{\mathrm{op}}$
for every $B\in E$.

Independently of this net, take a $1/4$-net $\mathcal M$ of the
Frobenius unit sphere, with $|\mathcal M|\le9^r$. If $B\in\mathcal M$
and $\lambda_i$ are the eigenvalues of $BB^{\mathsf T}$, then
$\lambda_i\ge0$, $\sum_i\lambda_i=1$, and
\[
 Z_B:=\|PB\|_F^2-1
   =s^{-1}\sum_{j=1}^s\sum_i\lambda_i(g_{ji}^2-1).
\]
The Gaussian moment-generating function gives
$\log\mathbb E e^{tsZ_B}\le2st^2$ for $|t|\le1/4$.
Chernoff's inequality therefore yields
$\mathbb P\{|Z_B|>\delta\}\le2e^{-s\delta^2/8}$ for
$0<\delta\le1$. At $\delta=1/4$, the union bound over
$\mathcal M$ has failure probability at most $2\,9^r e^{-s/128}$.

The quadratic form
$q(B)=\|PB\|_F^2-\|B\|_F^2$ has a selfadjoint representing operator
on the Frobenius Hilbert space $E$. If
$Q_0=\sup_{\|B\|_F=1}|q(B)|$, approximation by $\mathcal M$ gives
$Q_0\le1/4+Q_0/2$, so $Q_0\le1/2$. Taking
$s=\lceil C_1(r+\rho)\rceil$ makes the sum of the failure
probabilities less than one. One $P$ consequently satisfies both
norm comparisons and has $\rho(PE)\le6\rho$.
Apply the same construction to $(PE)^{\mathsf T}$ to obtain
$Q^{\mathsf T}$ with $t\le C_1(r+6\rho)$. Multiplying the two
operator comparisons and the two squared Frobenius comparisons
proves the result.
\end{proof}

This proves within the present paper the whole-space compression
used in the next lemma. The volume companion gives its additional
Gram-product, subquotient and representation consequences.

\begin{lemma}[Hereditary operator Gaussian body after compression]
\label{GB-lem:stable-Gaussian}
Let $B_1,\ldots,B_h$ belong to a real matrix space $\mathcal E$ with
$\rho(\mathcal E)\le\rho$. There are universal $c,c_0>0$ such that
\[
 \gamma_h\left\{g:\Big\|\sum_i g_iB_i\Big\|_{\op}
       \le c\sqrt{h\Lambda_h(\rho)}\max_i\|B_i\|_{\op}\right\}
       \ge e^{-c_0h}.
\]
Rectangular matrices are permitted.
\end{lemma}
\begin{proof}
Lemma~\ref{SYN-lem:compression} embeds
$\spanlin\{B_i\}$, of dimension at most $h$, into rectangular
matrices with both side lengths at most $C(h+\rho)$, with
\[
 \tfrac14\|B\|_{\op}\le\|PBQ\|_{\op}\le4\|B\|_{\op}
\]
for every matrix $B$ in that pencil. Hermitian dilation gives symmetric
matrices of size at most $C'(h+\rho)$. Apply the hereditary Gaussian
consequence of Kathuria's theorem used in
Lemma~\ref{GB-lem:matrix-bodies}, and pull the operator norm back
through the lower inequality. Since
\[
 \LL_h(C'(h+\rho))\le C''[1+\log(1+\rho/h)],
\]
the claimed body has the stated Gaussian measure. The zero-pencil
case is immediate. No Schatten comparison through this compression
is used.
\end{proof}

\begin{theorem}[Stable-rank refinement on the same law]
\label{GB-thm:stable-rounding}
The laws in Theorems~\ref{GB-thm:matrix-polytope} and
\ref{SBRO-thm:main} may retain the following stronger operator
conclusions in addition to every direct Schatten conclusion.

In Theorem~\ref{GB-thm:matrix-polytope}, put
$\rho_A=\rho(\spanlin\{A_i:i\in J(x)\})$ and define $\rho_Z$
similarly. One may replace $\LL_m(D)$ in
\eqref{GB-eq:polytope-op} and \eqref{GB-eq:polytope-extra} by
$\Lambda_m(\rho_A)$ and $\Lambda_m(\rho_Z)$, respectively.

For the matroid theorem, use the fixed tangent representatives and set
\begin{equation}\label{GB-eq:pencil-rhos}
 \rho_R=\rho(\spanlin\{R_i\}),\qquad
 \rho_U=\rho(\spanlin\{U_i\}),\qquad
 Q_\rho(m,\kappa)=\sum_{k\ge1}2^{-k}
                       \sqrt{h_k\Lambda_{h_k}(\rho)}.
\end{equation}
The same law satisfies
\begin{align}
 \|T(X-x)\|_{\op}
 &\le\Delta_\infty\min\{\kappa,CQ_{\rho_R}(m,\kappa)\},
                              \label{GB-eq:stable-op}\\
 s(T(X-x))&\prec_w
     2\delta_U\min\{\kappa,CQ_{\rho_U}(m,\kappa)\}\,s(H).
                              \label{GB-eq:stable-majorization}
\end{align}
In particular, the two series are bounded by
\[
 Q_\rho(m,\kappa)\le
           C\sqrt{\kappa[1+\log(1+\rho/\kappa)]}.
\]
The initial reference $H$ and all direct Schatten bounds are retained.
If $\rho_R=O(\kappa)$, the operator bound is $O(\sqrt\kappa)\Delta_\infty$
independently of the ambient matrix dimension. The analogous conclusion
with $\rho_U$ holds for the common weak-majorization multiplier.
\end{theorem}
\begin{proof}
In Lemma~\ref{GB-lem:matrix-bodies}, retain the normalized spectral
body used for all Schatten norms and use the two bodies from
Lemma~\ref{GB-lem:stable-Gaussian} for the physical and additional
operator objectives. Royen's inequality gives the same universal-order
Gaussian exponent. Every active subpencil has dimension at most its
number of coefficients and largest stable rank at most that of its
fixed original pencil. Thus a separate compression at each active set
leaves the same uniform parameters $\rho_A,\rho_Z$, or $\rho_R,\rho_U$.

The dyadic-band argument for full rounding is unchanged, using
\[
 \Lambda_h(\rho)\le\Lambda_m(\rho)+\log(m/h)
                    \quad(1\le h\le m).
\]
The residual-cell proof then gives the series in
\eqref{GB-eq:pencil-rhos}. Since $\kappa\le\lfloor m/2\rfloor$,
one has $\kappa\le h_k\le2^{k-1}\kappa$. Consequently
$\Lambda_{h_k}(\rho)\le\Lambda_\kappa(\rho)$, and summing
$2^{-k}\sqrt{2^{k-1}\kappa}$ proves the displayed bound. The
deterministic caps and the fixed-factor Ky Fan estimate are unchanged.
Finally $\rho_R,\rho_U\le d_{\mathcal H}$; hence
$\Lambda_h(\rho_R),\Lambda_h(\rho_U)\le\LL_h(d_{\mathcal H})$.
The former operator and majorization bounds are therefore retained.
\end{proof}

\begin{corollary}[A fixed spectral reference on every bounded-edge polytope]
\label{GB-cor:general-reference}
Let $P\subset[0,1]^n$ be a $0$--$1$ polytope with edge supports at
most $L$, and fix $x\in P$ with $m=f(x)>0$. Put
$\mathcal H=\spanlin(F_P(x)-F_P(x))$, $R=P_{\mathcal H}A$, and take
the tangent factorization \eqref{RRS-eq:tangent-factor}. Define
\[
 M_{p,\mathcal H}=\max_i\|R_i\|_{S_p},\qquad
 M_U=\max_i\|U_i\|_{\op}\le1,
\]
and use $d_{\mathcal H},\rho_R,\rho_U$ as above. There is one
prescribed-mean vertex law on $F_P(x)$, with support at most
$\dim F_P(x)+1$, satisfying simultaneously
\begin{align*}
 \|T(X-x)\|_{S_p}
 &\le C_Lm^{a(p)}\LL_m(d_{\mathcal H})M_{p,\mathcal H},
                                     &&1\le p\le\infty,\\
 \|T(X-x)\|_{\op}
 &\le C_L\sqrt{m\Lambda_m(\rho_R)}M_{\infty,\mathcal H},\\
 s(T(X-x))
 &\prec_w C_LM_U\sqrt{m\Lambda_m(\rho_U)}\,s(H).
\end{align*}
If $d_{\mathcal H}=0$, every matrix error is zero. In particular this
gives all unitarily invariant norms on one law for every delta-matroid,
with a universal constant.
\end{corollary}
\begin{proof}
The matrices $R_i,U_i$ act on the common support
$\operatorname{ran}V_{\mathcal H}$. Apply
Theorems~\ref{GB-thm:matrix-polytope} and
\ref{GB-thm:stable-rounding} to these two arrays. Their feasible
differences have matrix image $T(X-x)$, and
\eqref{RRS-eq:tangent-factor} gives the Ky Fan bound with the fixed $H$.
Corollary~\ref{GB-cor:delta} gives $L=2$ for delta-matroids.
\end{proof}

\begin{remark}[Scope of the common reference]
The factorization identities hold simultaneously for every linear
map with range in the feasible tangent space. The probability law in
Theorem~\ref{RRS-thm:matroid-majorization} is chosen for the prescribed
coefficient family and feasible face. Its weak-majorization inequality
then controls all unitarily invariant norms, including every Ky Fan
norm, without selecting a new law for each test.
\end{remark}

\begin{example}[A full-rank common part can disappear]
Suppose every feasible vector has a fixed coordinate sum and
$A_i=cI_D+a_i ee^\mathsf T$, where $\|e\|_2=1$.
Then $R_i=(P_{\mathcal H}a)_i ee^\mathsf T$ and
$d_{\mathcal H}\le1$, irrespective of $D$ or $c$. If the total sum is
the only affine constraint, then $\mathcal H=\mathbf1^\perp$ and
$R_i=(a_i-\bar a)ee^\mathsf T$. For a matroid face, the arithmetic
mean is taken separately in each connected component. The entire
constrained discrepancy and its common spectral reference live on
the line $\R e$, with no assumption on the ranks of the original $A_i$.
\end{example}

\section{Optimal exponents and nonsymmetric matrices}\label{RRS-sec:sharpness}
\begin{proposition}[Optimal orders in the square case]\label{RRS-prop:sharp}
The powers $n^{1/p}$ for $1\le p\le2$ and $\sqrt n$ for $2\le p\le\infty$ in Theorem~\ref{RRS-thm:square-law} cannot be improved uniformly in $n$, even for diagonal matrices and $y=0$.
\end{proposition}
\begin{proof}
For $1\le p\le2$, use $A_i=e_ie_i^{\mathsf T}$. Then $\spnorm{A_i}{p}=1$, while every signed sum has Schatten-$p$ norm $n^{1/p}$.

For $2\le p\le\infty$, take a Sylvester Hadamard matrix $Q\in\{-1,1\}^{n\times n}$, for $n$ a power of two, and let $A_i$ be diagonal with diagonal equal to its $i$th column. For every signing $\sigma$, $\lVert Q\sigma\rVert_2=n$. Hence
\[
 \spnorm{\sum_i\sigma_iA_i}{p}
 =\lVert Q\sigma\rVert_p
 \ge n^{1/p-1/2}\lVert Q\sigma\rVert_2
 =\sqrt n\,n^{1/p}
 =\sqrt n\,\max_i\spnorm{A_i}{p}.
\]
The same calculation applies at $p=\infty$ with $n^{1/p}=1$.
\end{proof}

\begin{corollary}[Rectangular real and complex matrices]\label{RRS-cor:rectangular}
Let $A_1,\ldots,A_n$ be real or complex $a\times b$ matrices and $y\in[-1,1]^n$. The conclusions of Theorem~\ref{thm:tangent} and Corollary~\ref{RRS-thm:general-law} hold with
\[
 L=1+\log\frac{2\max\{n,2(a+b)\}}n
\]
in place of $L_{n,d}$. In particular, for $n$ arbitrary $n\times n$ real or complex matrices, one prescribed-mean law satisfies \eqref{RRS-eq:square-law} for the whole Schatten scale with a universal constant. Constraints from Theorem~\ref{thm:tangent} are retained.
\end{corollary}
\begin{proof}
Use the Hermitian dilations
\[
 \mathcal A_i=\begin{pmatrix}0&A_i\\A_i^*&0\end{pmatrix}.
\]
For finite $p$, their Schatten norms are $2^{1/p}\spnorm{A_i}{p}$, and their operator norms equal those of $A_i$. For complex matrices, realification doubles every singular-value multiplicity once more and produces real symmetric matrices of dimension $2(a+b)$. These multiplicity factors appear identically on both sides of \eqref{RRS-eq:general-law} and cancel. A common law on the coefficient signs therefore gives the claimed result for every $p$.
\end{proof}

The same dilation and realification apply to Theorems~\ref{SBRO-thm:main}
and~\ref{SBRO-thm:capacities}. Apply them to the centered active
coefficient arrays; the exchange variations are dilated by the same map. The factor $2^{1/p}$ occurs on both sides of every finite
Schatten inequality and cancels, while the operator norm is unchanged.
Thus the prescribed-mean matroid and nearest-cell laws also hold for
real rectangular and complex matrices, with the intrinsic support
computed in the corresponding real symmetric dilation.

\section{The retained vector precision-energy bounds}\label{sec:vector}
The full Reis--Rothvoss vector conjecture, including the sharp rank
profile and one prescribed-mean law for all target norms, is proved in
\cite{ErcanVector}. This section retains the September precision-energy
formula and its earlier consequences with their original ownership.
Reis--Rothvoss Conjecture~1 concerns vectors in $\ell_p^m$: for $2\le p\le q\le\infty$, columns in its unit ball should admit discrepancy of order
\[
 \sqrt{\min\{p,\log(2m/n)\}}\,n^{1/2-1/p+1/q},\qquad n\le m.
\]
The square case and the rectangular $p=2$ case follow from the joint precision law in \cite[Theorem~1.1 and Corollary~3.17]{Ercan}. We retain the energy formula because it strengthens the dimension-only bound for individual inputs. The full rectangular theorem is proved in Section~\ref{RSH-sec:full}.

\begin{lemma}[The precision-law input]\label{lem:precision}
Set $c=6.84$, $a^2=6.5$, $b^2=3.23$. For a real matrix $A$ with Euclidean column norms at most one, there is a law on signs with $\|A\sigma\|_\infty<c$ at every outcome and
\[
 \E\sigma\sigma^{\mathsf T}\preceq
 Q_A=(b^{-2}I+a^{-2}A^{\mathsf T}A)^{-1}.
\]
\end{lemma}
This is the quadratic consequence of the convex-order precision bound in \cite[Theorem~1.1]{Ercan}; its proof and construction are contained there.

\begin{theorem}[One signing for every larger Lebesgue norm]\label{thm:vector-energy}
Under the hypotheses of Lemma~\ref{lem:precision}, put $\mathcal E(A)=\tr(AQ_AA^{\mathsf T})$. There is one signing $\sigma$ such that
\begin{equation}\label{eq:vector-energy}
 \|A\sigma\|_\infty<c,\qquad
 \|A\sigma\|_q\le c^{1-2/q}\mathcal E(A)^{1/q}\qquad(2\le q<\infty).
\end{equation}
If $r=\rank A>0$ and $F=\|A\|_F^2$, then
\[
 \mathcal E(A)=\sum_{j=1}^r\frac{a^2b^2s_j(A)^2}{a^2+b^2s_j(A)^2}
 \le\frac{a^2b^2Fr}{a^2r+b^2F}
 \le\frac{a^2b^2}{a^2+b^2}n<2.158n.
\]
If instead the columns have $\ell_p$ norm at most one for $1\le p\le2$, one signing has $\|A\sigma\|_\infty<c$ and
\[
 \|A\sigma\|_q\le c^{1-p/q}b^{p/q}n^{1/q}\qquad(p\le q<\infty).
\]
\end{theorem}
\begin{proof}
The precision law gives $\E\|A\sigma\|_2^2\le\mathcal E(A)$. Choose an outcome at most this mean and use
$\sum_j|(A\sigma)_j|^q\le\|A\sigma\|_\infty^{q-2}\|A\sigma\|_2^2$
for every $q\ge2$. Diagonalizing $A^{\mathsf T}A$ gives the energy formula; concavity of $t\mapsto a^2b^2t/(a^2+b^2t)$ and $F,r\le n$ give its bounds. The zero matrix is immediate. For $p\le2$, the Euclidean column hypothesis holds and $Q_A\preceq b^2I$. For a row $u_j$ of $A$, Lyapunov's inequality gives
$\E|u_j\sigma|^p\le b^p\|u_j\|_2^p\le b^p\sum_i|a_{ji}|^p$.
Summing and selecting an outcome yields $\|A\sigma\|_p^p\le b^pn$. Interpolation with its hard infinity bound proves the last assertion for every $q\ge p$.
\end{proof}

\begin{corollary}[Reis--Rothvoss Conjecture~1: square matrices and rectangular $p=2$]\label{cor:RR-vector}
Let $2\le p\le\infty$, and let $A\in\R^{n\times n}$ have columns of $\ell_p$ norm at most one. With $\xi=6.5\cdot3.23/(6.5+3.23)$, one signing satisfies
\[
 \|A\sigma\|_q\le6.84^{1-2/q}\xi^{1/q}
 n^{1/2-1/p+1/q}\qquad(2\le q\le\infty),
\]
with the limiting convention at infinity. In particular, Conjecture~1 holds for every square matrix. It also holds for every rectangular matrix when $p=2$ and $n\le m$.
\end{corollary}
\begin{proof}
In the square case the Euclidean column norms are at most $n^{1/2-1/p}$. Normalize by this factor and apply Theorem~\ref{thm:vector-energy}. For $q\ge p$, the conjectured additional factor at $m=n$ is $\sqrt{\log2}$, so a universal conjecture constant less than $8.3$ suffices. For rectangular $p=2$, apply \eqref{eq:vector-energy} directly and use $\min\{2,\log(2m/n)\}\ge\log2$.
\end{proof}

\section{Sharp discrepancy for every pair of Schatten exponents}
\label{NEW-sec:sharp}

Write $k=\min(a,b)$, $M=\max(a,b)$, $\alpha=1/p-1/q$ and
$L_h=1+\log_+(k/h)$. For $2\le p\le q\le\infty$ put
\begin{equation}\label{NEW-eq:profile}
 R_{p,q}(h)=\sqrt h\begin{cases}
 \max\{1,h^{-\alpha}\sqrt{\min\{p,L_h,h\}}\},&1\le h\le M,\\
 (M/h)^\alpha,&h\ge M.
 \end{cases}
 \qquad R_{p,q}(0)=0 .
\end{equation}
Both expressions agree at $M$. Throughout this section $m_p=\max_i\|A_i\|_{S_p}$.
The two terms of the maximum have different extremizers. A single column
forces $\sqrt h$ for every $q$. A family of diagonal measurements creates
a larger deviation in at least $h$ rows at once. Changing the exponent
charges the factor $h^{-\alpha}$ only on this second contribution.

\begin{theorem}[Sharp rectangular discrepancy]\label{NEW-thm:sharp}
Let the real span of $N$ real or complex $a\times b$ matrices have
dimension $d>0$. For fixed $p\ge2$ and $y\in[-1,1]^N$, one signing
law with mean $y$ satisfies
\begin{equation}\label{NEW-eq:hard}
 \|A(\sigma-y)\|_{S_q}\le C m_p R_{p,q}(d)\qquad(p\le q\le\infty)
\end{equation}
at every outcome, together with \eqref{MP-eq:mean-body}.
It can have at most $N+1$ atoms. At zero mean one can instead retain
the Gaussian and entropy bounds of Theorem~\ref{MP-thm:full-law},
enlarging the hard bounds by $C\varepsilon^{-1/2}$.

For real matrices, $1\le n\le ab$, the worst signing discrepancy
among $n$ inputs in the $S_p$ unit ball is comparable to $R_{p,q}(n)$
with universal constants. One family of $n$ inputs gives the lower
bounds for every $q\ge p$. For arbitrary $N$ replace $n$ by
$\min(N,ab)$. The same orders hold over $\mathbb C$.
\end{theorem}

The split that proves this theorem acts on the multipliers, after forming
the Gaussian series. The leading eigenspaces then cost only $O(d)$
in negative log probability. The remaining multipliers have small
operator norm and still carry their full $S_p$ budget. Keeping the two
terms separate until after interpolation is essential.

\begin{lemma}[Two parts of the multiplier]\label{NEW-lem:tails}
For positive weights $\lambda_i$ summing to one, let $B_j$ be the
$d$ columns of a covariance square root of
$\sum_i\lambda_i A_i\otimes A_i$ in the real span. Write
$B_j=H_LU_j+U_jH_R$ as in Theorem~\ref{MP-thm:factor}.
For $G$ standard Gaussian in $\R^d$ set $U=\sum G_jU_j$,
$X=\sum G_jB_j$. Split each $H$ at its largest $d$ eigenvalues,
using all available eigenvalues if there are fewer. Write $H=P H+H'$
and
\[
 Y=H_LP_LU+UP_RH_R,\qquad T=H'_LU+UH'_R,\qquad X=Y+T.
\]
For each fixed $p\ge2$ there is an open symmetric convex event
$\Omega$ in coefficient space such that
$-\log\gamma_d(s\Omega)\le Cd e^{-2(s^2-1)}$ for $s\ge1$,
and on $\Omega$, with $D=\min\{d,L_d,p\}$,
\begin{align}
 \|P_LU\|_{\op}+\|UP_R\|_{\op}&\le C,\qquad
 \|U\|_{\op}\le C\sqrt{\min\{d,L_d\}},\label{NEW-eq:head}\\
 \|Y\|_{S_p}&\le C m_p,\qquad
 \|T\|_{S_p}\le C m_p\sqrt D,\qquad
 \|T\|_{\op}\le C m_p d^{-1/p}\sqrt D.\label{NEW-eq:tail}
\end{align}
\end{lemma}
\begin{proof}
By \eqref{MP-eq:order} and the triangle inequality in $S_{p/2}$,
\[
 \|H_L\|_{S_p}^2\le
 \Big\|\sum_i\lambda_i A_iA_i^*\Big\|_{S_{p/2}}\le m_p^2.
\]
The right multiplier obeys the same estimate, so both tails have
operator norm at most $a_p=m_p d^{-1/p}$.
For either projected pencil in \eqref{NEW-eq:head}, both variance
sums are contractions and both traces are at most $d$.
Lemma~\ref{RSH-lem:trace-small-ball} applied to the dilations gives
the required cost at constant radius. The full pencil has variance
trace at most $2k$ before realification, so radius $C\sqrt{L_d}$
suffices. Intersect with $|G|<C\sqrt d$ and use
$\|U\|_{\op}\le|G|$. These conditions prove \eqref{NEW-eq:head}
and \eqref{NEW-eq:tail} with $\min\{d,L_d\}$ in place of $D$.

Suppose $p<\infty$. By the weighted representation used in
Lemma~\ref{MP-lem:other-references}, $\E\|X\|_{S_p}\le m_p\sqrt p$
and the norm is $m_p$-Lipschitz in $G$. Gaussian concentration
allows the constraint $\|X\|_{S_p}<C m_p\sqrt p$ at the stated cost.
Subtracting $Y$ gives the corresponding bound on $T$.

To see the operator gain consider $D_0=H'_L/a_p$.
Then $\|D_0\|_{\op}\le1$ and $\tr D_0^p\le d$. The two variances
of $D_0U$ satisfy
\[
 W_1\preceq D_0^2,\qquad W_2=\sum_jU_j^*D_0^2U_j\preceq I,
 \qquad \tr W_1^{p/2}+\tr W_2^{p/2}\le2d.
\]
Indeed in eigenbases of $D_0$ and $W_2$ the second spectrum is
obtained from that of $D_0^2$ by a nonnegative rectangular matrix
with entries $\sum_j|(U_j)_{uv}|^2$. Its row and column sums
are at most one. Jensen's inequality, with the missing mass placed
at zero, proves the trace bound. Apply \eqref{VS-eq:moment} to the
Hermitian dilation at moment $p/2$ and radius $Cs\sqrt p$.
The logarithmic cost is at most $Cd e^{-2(s^2-1)}$.
The same argument applies to $UH'_R/a_p$. Gaussian correlation
multiplies all these probabilities after any common dilation.
We can enlarge each radius by a fixed factor to use strict
inequalities, which finishes the construction of $\Omega$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{NEW-thm:sharp}]
For $d\ge M$ use Theorems~\ref{MP-thm:full-law}
and~\ref{MP-thm:all-means}. Suppose $d<M$.
Interpolate the two tail estimates in \eqref{NEW-eq:tail} and add
$\|Y\|_{S_q}\le C m_p$. Thus on $\Omega$,
\[
 \|X\|_{S_q}\le C m_p(1+d^{-\alpha}\sqrt D)
 \quad(q\ge p),\qquad X\in C\sqrt{L_d}\mathcal J_A .
\]
The intersection of these target bodies is fixed for all weights.
The proof of Lemma~\ref{MP-lem:bridge} uses only boundedness,
symmetry, convexity and the dilation estimate of the coefficient
domain. Here boundedness follows from the Euclidean constraint.
Push the resulting density through $G\mapsto X$ and apply
\eqref{MP-eq:weighted-energy}. The minimax argument in
Theorem~\ref{MP-thm:reference} and dilation by $\sqrt d$ give a
common reference with uniformly bounded directional energies and
all the asserted support bounds. The height argument of
Theorem~\ref{MP-thm:full-law} proves the symmetric assertion.

For later use, $R_{p,q}(h)\le C R_{p,q}(d)$ for $1\le h\le d$,
and $R_{p,q}(v)\le\sqrt{v/d}\,R_{p,q}(d)$ for $v\ge d$ if the
rank cap in the minimum is omitted. With the cap included, the
latter inequality holds with $v/d$ in place of $\sqrt{v/d}$.
For the first claim when $d\le M$, use $L_h=L_d+O(\log(d/h))$
and $1/2-\alpha\ge1/4$ if $p\ge4$. When $p<4$ the maximum
is at most two. The dense expression is nondecreasing and the
formulas coincide at $M$. The other comparisons follow termwise.
Apply the hereditary dyadic argument of
Theorem~\ref{MP-thm:all-means} to obtain arbitrary means.

For the lower bound, Section~\ref{RSH-sec:full} treats $n\ge M$.
When $n\le M$, orient the matrices with $M$ columns. The row
$e_1 e_i^*$, $1\le i\le n$, forces $\sqrt n$ in every norm $S_q$.
Put $D_n=\min\{p,L_n,n\}$. If $D_n$ exceeds a sufficiently large
absolute constant, choose
\[
 l=\lfloor D_n/16\rfloor,\qquad m=\lceil 64n\,24^l\rceil .
\]
We have $m+n\le k$ since $\log(k/n)\ge D_n-1$,
and $m^{1/p}\le C n^{1/p}$. Take $m$ independent uniform sign
rows of length $n$. For a fixed signing, split its scalar product
with a row into $l$ blocks of nearly equal size. On a block of
size $b$ the sum $Z$ has second moment $b$ and fourth moment
at most $3b^2$. By Paley--Zygmund and symmetry,
$\PP(Z\ge\sqrt{b/2})\ge1/24$. Hence the whole scalar product
is at least $\sqrt{l\,n}/2$ with probability at least $24^{-l}$.
The expected number of such rows is at least $64n$. The probability
that fewer than $n$ work is at most $e^{-8n}$ by the binomial
lower tail. A union bound over $2^n$ signings fixes an array
working for every signing.

For input $i$ use column $i$ of this array as diagonal entries,
scaled by $m^{-1/p}$, in a block disjoint from the first row
and its $n$ columns. Divide the direct sum by two. Its $S_p$ norm
is at most one. Every signing has, besides the row contribution,
at least $n$ diagonal magnitudes above
$c n^{-1/p}\sqrt{nD_n}$. This gives all lower bounds at once.
Padding proves the assertion for arbitrary counts. Real examples
work over $\mathbb C$, where the real rank is at most $2ab$,
and this factor of two changes the radius by at most a universal
factor.
\end{proof}

\subsection{Choosing both Schatten exponents after the law}
\label{NEW-sec:both}

We now allow the input exponent to vary as well. Write
$d=\dim_{\R}\spanlin\{A_i\}>0$, $k=\min(a,b)$, $M=\max(a,b)$,
$m_p=\max_i\|A_i\|_{S_p}$ and $L=1+\log_+(k/d)$.
For $\alpha=1/p-1/q$ put
\begin{equation}\label{NEW-eq:gap}
 H=1+\log k,\qquad
 S_\alpha(d,k)=1+\log_+\!\left(\frac{\min\{H,1/\alpha\}}{d^2}\right),
 \qquad 1/0=\infty.
\end{equation}
The logarithm in this expression measures the additional cost of
choosing the input exponent. It stays bounded when $\log k=O(d^2)$
or $\alpha\ge d^{-2}$. We prove its necessity even with $p\in[2,4]$.

\begin{theorem}[Simultaneous input and target exponents]
\label{NEW-thm:both}
For real or complex rectangular coefficients and $y\in[-1,1]^N$,
there is a single signing law of mean $y$ with
$A(\sigma-y)\in C\sqrt{dL}\,\mathcal J_A$ and
\begin{equation}\label{NEW-eq:both}
 \|A(\sigma-y)\|_{S_q}\le C m_p\sqrt d
 \begin{cases}
  (M/d)^\alpha,&d\ge M,\\[2pt]
  \max\{1,d^{-\alpha}
     \sqrt{\min\{d,L,p+S_\alpha(d,k)\}}\},&d<M
 \end{cases}
\end{equation}
at every outcome, simultaneously for $2\le p\le q\le\infty$.
The support can have at most $N+1$ points.
At mean zero a symmetric law retains the Gaussian comparison
and entropy bound of Theorem~\ref{MP-thm:full-law} with the
extra factor $\varepsilon^{-1/2}$ in both hard bounds.
\end{theorem}
\begin{proof}
For $0\le u\le1/2$ define $g(u)=\log m_{1/u}$.
Schatten interpolation makes $g$ convex. Its slopes lie in
$[0,\log k]$ by the comparison of $k$-dimensional power norms.

\smallskip
\noindent\emph{The dense range.}
When $d\ge M$, choose a minimizer $u_*$ of
$g(u)-u\log(d/M)$ and apply Theorem~\ref{MP-thm:all-means},
or Theorem~\ref{MP-thm:full-law}, at $p_*=1/u_*$ after scaling
by $m_{p_*}$. For $q\ge p_*$ this gives the minimum of the right
side of \eqref{NEW-eq:both} over all $p\le q$. For $q<p_*$ the
minimum over $u\ge1/q$ occurs at $1/q$ by convexity. Since $L=1$
and $\sup_{X\in\mathcal J_A}\|X\|_{S_q}\le2m_q$, the body bound
gives this minimum too.

\smallskip
\noindent\emph{Gaussian constraints when $d<M$.}
Fix the positive weights $\lambda$ of
Theorem~\ref{MP-thm:reference} and write
$X=\sum_{l=1}^d G_l B_l$ with $B_l=M_\lambda^{1/2}e_l$.
Use the multiplier factorization of these columns and the split
after $d$ eigenvalues of each multiplier in
Lemma~\ref{NEW-lem:tails}. Denote the sum of the two head terms by
$Y$ and the sum of the two tail terms by $T=X-Y$. These maps
are independent of $p$.

We describe a symmetric convex event in $G$. For every $s\ge1$
the negative logarithm of the Gaussian probability of its
$s$-dilate will be at most $Cd\exp[-2(s^2-1)]$.
In the following displays the radii include this dilation.
Retain the normalized head bounds, the bound on the full normalized
pencil $U(G)$ at radius $Cs\sqrt L$, and $|G|\le Cs\sqrt d$.
These constraints have the stated cost by
Lemma~\ref{RSH-lem:trace-small-ball} and Gaussian concentration.
The ideal property and $\|U(G)\|_{\op}\le|G|$ give, for all $p\ge2$,
\begin{align}
 \|Y\|_{S_p}&\le Cs m_p,\qquad
 \|T\|_{S_p}\le Cs m_p\sqrt{\min\{d,L\}},\label{NEW-eq:both-head}\\
 \|T\|_{\op}&\le Cs m_p d^{-1/p}\sqrt{\min\{d,L\}}.
 \label{NEW-eq:both-cap}
\end{align}
Indeed each multiplier has $S_p$ norm at most $m_p$ and its tail
has operator norm at most $m_p d^{-1/p}$.
For the improved operator bound it suffices to impose
\begin{equation}\label{NEW-eq:one-op}
 \|T\|_{\op}\le Cs\inf_{2\le r<\infty} m_r d^{-1/r}\sqrt r .
\end{equation}
The infimum is attained since $m_\infty>0$.
Apply the tail estimate of Lemma~\ref{NEW-lem:tails} at this
single minimizer. Gaussian correlation allows all of these
constraints to be imposed together.

\smallskip
\noindent\emph{A finite set of input exponents.}
Set $H_j=2^j d^2$ and let $J$ be the least nonnegative integer
with $H_J\ge H$. For $0\le j\le J$ let $b_j$ be the last
$u\in[0,1/2]$ with $g'_-(u)\le H_j$, including zero by convention.
The left derivative is nondecreasing and left continuous on
$(0,1/2]$, so $b_j$ exists and $b_J=1/2$.

On each nonempty interval $[1/(2H),b_j]$ take a mesh containing
both endpoints, the points of a uniform grid of spacing
$H_j^{-1/2}$ and the dyadic points $2^{-l}$ in the interval.
Also include the last point of $[0,1/2]$ where $g'_-$ is at most
$r\sqrt{H_j}$, for each integer $0\le r\le\sqrt{H_j}$,
whenever this point belongs to the interval. Thus the open
interval between consecutive mesh points has slope variation at
most $\sqrt{H_j}$. Indeed, if two interior slopes straddled
a grid value strictly, the corresponding last point would
lie between them. The secant of $g$ exceeds $g$ by at most one
on each piece, since its length is at most $H_j^{-1/2}$.
Adjacent positive mesh points have ratio at most two.

For each mesh point $u=1/p$ require
\[
             \|X\|_{S_p}\le Cs m_p\sqrt{p+j}.
\]
The mean is at most $m_p\sqrt p$ by
Lemma~\ref{MP-lem:other-references} and its proof.
As a function of $G$ the norm is $m_p$-Lipschitz by
Cauchy--Schwarz in the weighted coefficient representation.
Consequently each constraint costs at most $C'e^{-4s^2(p+j)}$
in negative log probability, by taking the absolute constant
in its radius large enough. There are $O(1+\sqrt{H_j})$
points apart from the dyadic points, whose costs sum to at most
$C'e^{-4s^2(j+2)}$. By Gaussian correlation the total added cost is
at most
\[
 C'\sum_{j=0}^J (1+2^{j/2}d)e^{-4s^2(j+2)}
      \le C''d e^{-2(s^2-1)}.
\]
Interpolation and the secant bound extend the estimate for $X$
to the entire mesh interval. For $1/p<1/(2H)$,
\eqref{NEW-eq:both-head} suffices since $p>2H\ge L$.
Subtracting $Y$ therefore gives
\[
 \|T\|_{S_p}\le Cs m_p\sqrt{p+j}\qquad (1/p\le b_j).
\]
Combining this with \eqref{NEW-eq:one-op} by interpolation gives
\begin{equation}\label{NEW-eq:mesh-q}
 \|T\|_{S_q}\le Cs m_p d^{-(1/p-1/q)}\sqrt{p+j}
 \qquad (1/p\le b_j,\ q\ge p,\ p<\infty).
\end{equation}

\smallskip
\noindent\emph{Dependence on the gap.}
Take $u=1/p>0$, $t=1/q$ and $v=(u+t)/2$. Choose the smallest
$j$ with $v\le b_j$. For $j=0$ apply \eqref{NEW-eq:mesh-q} at
$u'=\min\{u,b_0\}$. Then $u'\ge v$, $1/u'\le2p$ and
\[
 g(u)-g(u')\ge d^2(u-u')\ge (u-u')\log d.
\]
It follows that $m_{1/u'}d^{-(u'-t)}\le m_p d^{-\alpha}$.
For $j\ge1$ apply \eqref{NEW-eq:mesh-q} at $v$.
Since $v>b_{j-1}$ we have
\[
 g(u)-g(v)\ge H_{j-1}(u-v),\qquad
 m_{1/v}d^{-(v-t)}
    \le m_p d^{-\alpha}\exp(-2^j d^2\alpha/8),
\]
where $\log d\le d^2/2$. Also
\[
 (2p+j)\exp(-2^j d^2\alpha/4)
       \le C\{p+S_\alpha(d,k)\}.
\]
In fact $j\le J\le1+\log_+(H/d^2)/\log 2$, while for
$\alpha>0$ the excess of $j$ above
$\log_+(1/(d^2\alpha))/\log 2$ is absorbed by the exponential.
Together with interpolation in
\eqref{NEW-eq:both-head}--\eqref{NEW-eq:both-cap} this proves
\[
 \|T\|_{S_q}\le Cs m_p d^{-\alpha}
     \sqrt{\min\{d,L,p+S_\alpha(d,k)\}} .
\]
The case $p=\infty$ follows from \eqref{NEW-eq:both-cap} alone.

\smallskip
\noindent\emph{The reference and the law.}
Adding the head gives the bounds in \eqref{NEW-eq:both} for $X$
with $s$ in place of $\sqrt d$. Also
$X\in Cs\sqrt L\,\mathcal J_A$ by the constraint on $U(G)$.
All resulting physical constraints lie in a single fixed symmetric
convex body, independent of $\lambda$. The proof of
Lemma~\ref{MP-lem:bridge} applies to the interior of the coefficient
event just constructed. Its boundary is Gaussian null and the
Euclidean constraint makes it bounded. Pushforward and minimax as
in Theorem~\ref{MP-thm:reference} give one even density with bounded
directional energies after dilation by $\sqrt d$. Applying the
height argument of Theorem~\ref{MP-thm:full-law} gives the
mean-zero assertion, including its coefficient Gaussian and entropy.

For prescribed means use the dyadic argument of
Theorem~\ref{MP-thm:all-means}. To check its bounds, let $h\le d$
be the rank of any nonzero subtuple. Its $m_p$ can only decrease.
Writing $D_d=\min\{d,L,p+S_\alpha(d,k)\}$, we have
$D_h\le D_d+2\log(d/h)$. For $\alpha\le1/4$ this gives
$h^{1/2-\alpha}\sqrt{D_h}\le C d^{1/2-\alpha}\sqrt{D_d}$
by geometric decay. For $\alpha>1/4$ we have $p<4$ and
$S_\alpha(h,k)\le1+\log 4$, so the head term $C\sqrt d$
suffices. The body bound is hereditary as before. Compactness
and Carath\'eodory finish the proof.
\end{proof}

\begin{theorem}[Sharp cost of simultaneous choice]
\label{NEW-thm:both-sharp}
Let $1\le d\le M$ and $0\le\beta\le1/2$.
For real $k\times M$ tuples of coefficient rank $d$ define
\[
 \mathcal D_\beta(d,k,M)=
 \sup_A\min_{\sigma\in\{-1,1\}^N}
 \sup_{\substack{2\le p\le4,\ p\le q\le\infty\\
                  1/p-1/q=\beta}}
       \frac{\|A\sigma\|_{S_q}}{m_p\sqrt d}.
\]
Then
\begin{equation}\label{NEW-eq:both-sharp}
 \mathcal D_\beta(d,k,M)\asymp
         \sqrt{\min\{d,S_\beta(d,k)\}} .
\end{equation}
The same order holds for the worst ratio to the fixed-input
bound of Theorem~\ref{NEW-thm:sharp}, allowing every $p\ge2$
and every gap $1/p-1/q\ge\beta$. The lower bound in the growing
range already holds for diagonal matrices.
\end{theorem}
\begin{proof}
The upper bound follows from Theorem~\ref{NEW-thm:both}.
For the ratio statement use $S_\alpha\le S_\beta$ when
$\alpha\ge\beta$ and
\[
 \min\{d,L,p+S_\alpha\}\le
  2\min\{d,S_\beta\}\min\{d,L,p\}.
\]
For $p\in[2,4]$ the fixed-input radius is comparable to $m_p\sqrt d$.
The matrices $A_i=e_1e_i^*$ for $1\le i\le d$ give the lower
bound one for every gap.

Write $B=\min\{1+\log k,1/\beta\}$. It remains to consider
$B/d^2$ larger than an absolute constant.
Set $m=\lfloor\sqrt B/8\rfloor$, so $m\ge C_0 d$ for a
sufficiently large absolute $C_0$.
Choose sign rows $b_1,\ldots,b_m\in\{-1,1\}^d$ such that
\begin{equation}\label{NEW-eq:row-witness}
 \max_{1\le j\le m}|\langle b_j,\sigma\rangle|
 \ge c\sqrt{d\min\{d,1+\log(m/d)\}}
 \qquad(\sigma\in\{-1,1\}^d).
\end{equation}
For completeness, use independent uniform rows. Partition $[d]$
as evenly as possible into
$r=\max\{1,\lfloor c_0\min\{d,1+\log(m/d)\}\rfloor\}$
blocks with $c_0>0$ small. For fixed $\sigma$, the signed row
sum $Z$ on a block of size $l$ has second moment $l$ and fourth
moment at most $3l^2$. Paley--Zygmund and symmetry give
$\PP\{Z\ge\sqrt{l/2}\}\ge1/24$.
Since $l\ge d/(2r)$, the whole row exceeds $\sqrt{rd}/2$ with
probability at least $24^{-r}$. The probability of missing any
signing is at most $2^d\exp(-m24^{-r})<1$ for small $c_0$
and large $C_0$. This proves \eqref{NEW-eq:row-witness}.

In $A_i$ take a diagonal block of $2^{8mj}$ copies of
$2^{-j^2-2mj}b_{ji}$ for each $1\le j\le m$.
Append $d$ diagonal entries given by $e_i$ to enforce rank $d$,
and pad by zeros. The total length is at most
$m2^{8m^2}+d\le k$ by the choice of $m$.
For each $j$ put
\[
       1/p_j=1/4+j/(4m),\qquad 1/q_j=1/p_j-\beta.
\]
Here $\beta\le1/B<1/4$. The $S_{p_j}$ norm of block $l$
of any input is
\[
       2^{-l^2-2ml+8ml/p_j}=2^{j^2-(l-j)^2}.
\]
Consequently $m_{p_j}\le C2^{j^2}$, since the ratios to the
$j$th block are summable uniformly in $j$. On that block the
output satisfies
\[
 \|A\sigma\|_{S_{q_j}}\ge
  2^{j^2-8mj\beta}|\langle b_j,\sigma\rangle|
  \ge c m_{p_j}|\langle b_j,\sigma\rangle|,
\]
because $m^2\beta\le1/64$.
Choose $j$ by \eqref{NEW-eq:row-witness} and use
$1+\log(m/d)\asymp S_\beta(d,k)$ to conclude.
\end{proof}

\subsection{Gaussian bodies with complete information inequalities}
\label{NEW-sec:discrete}

There is a discrete version of the localization argument that retains
the full law. At each step an affine change of density moves the
barycenter while preserving the second moment. This leaves enough
directions for a covariance bound throughout the walk. We use
$J(z),f(z)$ and the face condition
\eqref{GB-eq:face-condition} of Section~\ref{GB-sec:localization}.

\begin{theorem}[Gaussian rounding and complete relative entropy]
\label{NEW-thm:discrete}
Let $x\in P\subset[0,1]^n$, where $P$ is a binary polytope whose
face $F=F_P(x)$ satisfies \eqref{GB-eq:face-condition} with
parameter $\beta$. Write $H=\spanlin(F-F)$ and fix
$0<c<\beta$, $\delta=\beta-c$, and $a\ge0$.
For any rule as in (ii) there is a law $\mu$ on vertices $X\in F$ of mean $x$ whose
outcomes admit the following sequence of moves. Each move stays
in the current minimal face.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Optionally, for a prescribed linear map $T$ of rank $d$ on
$H$, move in $\ker T$ until at most $2d/\delta$ fractional
coordinates remain.
\item Whenever the current point $z$ has $m=f(z)\ge8/\delta$,
specify a closed symmetric convex set $K\subset\R^{J(z)}$
with $\gamma_{J(z)}(K)\ge e^{-am}$.
Move to $z'$ satisfying
\[
 f(z')\le(1-\delta/4)m,\qquad
 (z'-z)_{J(z)}\in C_{a,\delta} K,
 \qquad C_{a,\delta}=4\delta^{-1/2}e^{16(a+1)/\delta}.
\]
The rule prescribing $K$ is fixed before the construction and may depend on the earlier moves.
\item Finish at a vertex of the remaining face.
\end{enumerate}
The same law satisfies, for every Hermitian $J$ and all positive
definite matrices $F_i(0),F_i(1)$ of the same size,
\begin{equation}\label{NEW-eq:complete}
 \E\tr\exp\left(J+c\sum_i\log F_i(X_i)\right)
 \le\tr\exp\left(J+c\sum_i\log[(1-x_i)F_i(0)+x_i F_i(1)]\right).
\end{equation}
For every finite-dimensional quantum register $Q$ and every
classical--quantum state $\rho_{XQ}$ with classical support in
$\supp\mu$,
\begin{equation}\label{NEW-eq:cq}
 D(\rho_{XQ}\Vert\mu\otimes\rho_Q)
 \ge c\sum_i D(\rho_{X_i Q}\Vert
                   \operatorname{Bern}(x_i)\otimes\rho_Q).
\end{equation}
Here $D(\rho\Vert\sigma)=\tr\rho(\log\rho-\log\sigma)$.
In particular, with $h$ the binary entropy and $P_H$ the orthogonal
projection onto $H$,
\begin{align}
 H(\mu)&\ge c\sum_i h(x_i),\qquad
 \E e^{\langle\theta,X-x\rangle}
      \le \exp\big(\|P_H\theta\|_2^2/(8c)\big),
       \label{NEW-eq:mgf}\\
 X-x&\preceq_{\rm cx}\frac{C_{\rm sg}}{2\sqrt c}\,G_H .
       \label{NEW-eq:sg}
\end{align}
For an encoding whose classical marginal is $\mu$, the left and
right divergences in \eqref{NEW-eq:cq} are the corresponding
mutual informations.
\end{theorem}

\begin{proof}
We use martingales with step length at most $h_0>0$ and conditional
covariances $U$ satisfying
\begin{equation}\label{NEW-eq:cone}
                U\preceq c^{-1}\operatorname{diag} U.
\end{equation}
Here $\operatorname{diag} U$ keeps the diagonal and sets all
other entries to zero.

\smallskip
\noindent\emph{Choice of covariance.}
Any subspace $E\subset\R^m$ of dimension at least $cm$ supports
a positive semidefinite matrix $U$ of trace one satisfying
\eqref{NEW-eq:cone}. This is the trace-normalized form of the
sub-isotropic covariance construction, cf.\
\cite[Theorem~2.5]{NEW-Bansal}. We give a short argument including
equality of the dimensions. Otherwise, strict separation of the
compact convex set
\[
 \{U-c^{-1}\operatorname{diag}U:
   U\succeq0,\ \tr U=1,\ \operatorname{ran}U\subseteq E\}
\]
from the negative semidefinite cone gives $Y\succeq0$ with
$Y-c^{-1}D$ positive definite on $E$, where
$D=\operatorname{diag}Y$. Thus $D^{1/2}$ is injective on $E$.
On the support of $D$ the positive matrix $D^{-1/2}YD^{-1/2}$
has trace at most $m$, yet its compression to $D^{1/2}E$ has
trace strictly larger than $c^{-1}\dim E\ge m$, a contradiction.

Write $U=\sum_{j=1}^r v_jv_j^*$ using its nonzero orthogonal
eigendirections scaled by the square roots of the eigenvalues.
Choose the displacement uniformly among $\pm t v_j$, so the
covariance is $t^2U/r$. Choose the largest common $t$ up to a
positive cap at most $h_0$ such that all choices remain in the
current face. This is positive whenever $E$ is contained in its
tangent, and $\|v_j\|_2\le1$. We use zero extensions off the
current coordinate set. In (i), so long as $m>2d/\delta$, take
$E$ to be the current tangent intersected with $\ker T$.
Its dimension is at least $\beta m-d>cm$. In (iii) take the
whole current tangent until reaching a vertex.

\smallskip
\noindent\emph{A posterior with fixed second moment.}
At the start $z$ of a move in (ii), work on the $m$ active
coordinates. Intersect $K$ with a sufficiently large Euclidean
ball so its Gaussian probability remains at least $e^{-(a+1)m}$.
Lemma~\ref{GB-lem:dilation} with $\eta=\delta/16$ gives an
initial conditioned Gaussian $\nu_0$ supported in $R K$ with
$R\le e^{(a+1)/\eta}$, bounded support, mean zero, and
$\tr\operatorname{Cov}(\nu_0)\ge(1-\eta)m$.
Set $\varepsilon=\sqrt\delta/4$. We maintain a posterior $\nu$
with mean $b=\varepsilon(w-z)$ at the current point $w$,
covariance $\Sigma$ and
\[
             \int |y|^2\,d\nu(y)=\int |y|^2\,d\nu_0(y).
\]
Each posterior has a log-concave density relative to standard
Gaussian measure on the same full-dimensional support.
Consequently $0\prec\Sigma\preceq I$ by Brascamp--Lieb,
as in \eqref{GB-eq:covariance-cap}. Hence deterministically
\[
 m-\tr\Sigma\le \eta m+|b|^2\le(\eta+\varepsilon^2)m.
\]

Before $f(w)\le(1-\delta/4)m$, take $E$ to be the intersection
of the current tangent, the spectral subspace of $\Sigma$ for
$[1/2,1]$, and the single equation
\[
 \Big\langle\Sigma^{-1}v,\int(y-b)|y|^2\,d\nu(y)\Big\rangle=0.
\]
The dimension retained is at least
\[
  \beta(1-\delta/4)m-2(\eta+\varepsilon^2)m-1
            \ge cm,
\]
since $m\ge8/\delta$. For a step $w\mapsto w\pm tv_j$ replace
$\nu$ by the measure
\begin{equation}\label{NEW-eq:affine-posterior}
 d\nu_\pm(y)=
   \big(1\pm\varepsilon t\langle\Sigma^{-1}v_j,y-b\rangle\big)
      \,d\nu(y).
\end{equation}
If the support lies in a ball about zero of radius $R_0>0$,
take the cap $\min\{h_0,1/(8\varepsilon R_0)\}$ throughout
this move. Since $\|\Sigma^{-1}v_j\|_2\le2$, the affine factors
are at least $1/2$, so log-concavity relative to Gaussian measure
persists. Integration gives mass one and mean
$b\pm\varepsilon t v_j$. The extra equation preserves the second
moment exactly. At the end, $b\in RK$ gives the required bound
for the entire move. The next move starts with a fresh posterior.

\smallskip
\noindent\emph{Termination and support.}
For each fixed cap, a step with $t$ equal to the cap spends at
least the cap squared divided by $n$ in conditional expected
squared displacement. Each shorter step has conditional probability
at least $1/(2n)$ of entering a proper face. The total expected
sum of squared displacements is at most $n/4$, by the bounded
martingale identity applied first to finite prefixes, and there are
at most $n$ strict face drops. This proves almost sure termination
of each move, conditionally on its starting state. There are
finitely many moves because (ii) reduces $m$ geometrically.
The choices need only be made on a countable, finitely branching
tree. For $h_0\downarrow0$ take a convergent subsequence of the
terminal laws on the finite vertex set. Its limit has mean $x$,
and every vertex of positive limiting mass occurs for some
finite mesh. Its path therefore witnesses (i)--(iii) with the
prescribed rule.

\smallskip
\noindent\emph{Matrix comparison.}
For the tests in \eqref{NEW-eq:complete} put
\[
 A_i(t)=(1-t)F_i(0)+tF_i(1),\quad
 B(w)=J+c\sum_i\log A_i(w_i),\quad \Psi(w)=\tr e^{B(w)}.
\]
Let $L_i,M_i$ be the first and second derivatives of
$\log A_i(t)$ at $w_i$.
By convexity of the trace exponential the matrix $G$ with entries
$G_{ij}=D^2\tr\exp(B(w))[L_i,L_j]$ is positive semidefinite.
Lieb's concavity theorem \cite[Theorem~6]{NEW-Lieb}, with
$B(w)-\log A_i(w_i)$ held fixed, gives
$G_{ii}+\tr(e^{B(w)} M_i)\le0$. By \eqref{NEW-eq:cone},
\[
 \tr(U\nabla^2\Psi(w))
   =c^2\tr(UG)+c\sum_i U_{ii}\tr(e^{B(w)}M_i)
   \le c\sum_iU_{ii}\{G_{ii}+\tr(e^{B(w)}M_i)\}\le0.
\]
Third derivatives are bounded on the cube. Taylor expansion for
a centered step $\Delta$ bounds the conditional expected increase
by $C_\Psi h_0\E[|\Delta|^2\mid\text{past}]$.
Sum to termination and pass to the fixed subsequence.
The error is at most $C_\Psi h_0 n/4$, proving
\eqref{NEW-eq:complete} for all tests on this one law.

\smallskip
\noindent\emph{Entropy and Gaussian consequences.}
Write $\rho_v$ for the subnormalized quantum blocks, let
$\rho_Q=\sum_v\rho_v$ and set
$\rho_{i,b}=\sum_{v:v_i=b}\rho_v$, $\mu_i(b)=\PP_\mu(X_i=b)$.
First assume all blocks on $\supp\mu$ are positive definite.
Take $F_i(b)=\rho_{i,b}/\mu_i(b)$ for positive marginal masses
and use arbitrary positive definite values elsewhere. With
$J=(1-nc)\log\rho_Q$ the right side of
\eqref{NEW-eq:complete} is one. The Gibbs variational inequality
for reference $\mu\otimes\rho_Q$ and test blocks
$B(v)-\log\rho_Q$ gives
\[
 D(\rho_{XQ}\Vert\mu\otimes\rho_Q)
 \ge\sum_v\tr\rho_v(B(v)-\log\rho_Q)
 =c\sum_i D(\rho_{X_i Q}\Vert\mu_i\otimes\rho_Q).
\]
Mixing with $\mu\otimes I/\dim Q$ and taking a limit gives
\eqref{NEW-eq:cq} in general. Encoding the full vertex as an
orthogonal label gives the entropy bound.

For scalar tests $F_i(b)=\exp(\theta_i b/c)$,
\eqref{NEW-eq:complete} and Hoeffding's lemma give the exponential
bound in \eqref{NEW-eq:mgf} after replacing $\theta$ by $P_H\theta$.
Song--Talagrand \cite[Theorem~0.1]{SongTalagrand} then gives
\eqref{NEW-eq:sg}.
\end{proof}

\subsection{The sharp profile on a binary face}
\label{NEW-sec:binaryprofile}

Write $\widetilde R_{p,q}(h)$ for \eqref{NEW-eq:profile} with $p$
inside the minimum replaced by $p+S_\alpha(h,k)$. Use
$\mathscr R=R$ when $p$ is fixed and
$\mathscr R=\widetilde R$ when both exponents may be chosen later.
In each case we obtain all stated estimates on a single law.
The two choices of law can differ.

\begin{theorem}[Bounded edge supports]\label{NEW-thm:binary}
Let $P$ have binary vertices, with at most $b_0$ coordinates changing
along each edge. Let $x\in P$, let $F$ be its minimal face,
$H=\spanlin(F-F)$ and $d=\dim_\R A(H)$. Set $h=\min\{d,f(x)\}$.
There is a vertex law on $F$ of mean $x$ such that
\[
 \|A(X-x)\|_{S_q}\le C_{b_0} m_p\mathscr R_{p,q}(h)
 \quad\text{at every outcome},\qquad
 X-x\preceq_{\rm cx} C_{b_0}G_H.
\]
Here $G_H$ is standard Gaussian on $H$. One may change $A$ on
a complement of $H$ before computing all the $m_p$.
\end{theorem}

\begin{proof}
Use the initial step in the proof of Theorem~\ref{NEW-thm:discrete}
with $\beta=1/b_0$, $c=\beta/2$ and map $A$. The matrix image
stays fixed. At each terminal node of this step the number $n$ of
varying coordinates is at most $C_{b_0}h$. If $n=0$ the residual
error vanishes. Otherwise we prove the bounds with $n$ in place
of $h$, using the original $m_p$. The comparisons at the end of
the proofs of Theorems~\ref{NEW-thm:sharp} and~\ref{NEW-thm:both}
allow this change by a constant depending on $b_0$.

To justify the composition, first keep the mesh of the initial step
fixed. There are countably many end nodes. The scalar Taylor argument
of Theorem~\ref{NEW-thm:discrete}, stopped there, bounds the initial
centered moment generating function in each direction $\theta$
by $\exp(\|P_H\theta\|^2/(8c))+o(1)$ as the mesh tends to zero.
Indeed the exponential at a fractional point is bounded by the
product of the affine interpolations to power $c$, by Jensen.
Choose the subsequent law separately at every node, padding any
smaller tangent Gaussian to $H$. Its conditional moment generating
function is bounded by $\exp(C_{b_0}\|P_H\theta\|^2)$. Multiply
the bounds by conditioning and take a subsequential limit of the
terminal vertex laws. The hard estimates hold on the limiting
support, and Song--Talagrand~\cite{SongTalagrand} gives the
coefficient comparison.

\smallskip
\noindent\emph{At most $M$ variables.}
For any active subset of size $s\le M$ consider its Gaussian
sum $X_s=\sum_{i\text{ active}}G_i A_i$. We claim that the event
\[
 \|X_s\|_{S_q}\le C m_p\mathscr R_{p,q}(s)
\]
for all required exponents has probability at least $e^{-Cs}$.
Use uniform weights $1/s$ in Lemma~\ref{NEW-lem:tails} or the
Gaussian part of Theorem~\ref{NEW-thm:both} and multiply the
output by $\sqrt s$. In those arguments the cutoff can be any
upper bound on the covariance rank. Indeed, append zero columns
to the covariance square root and to its normalized tuple to
obtain $s$ columns. The two variance bounds, the concentration
estimate and all trace estimates remain valid with $s$ replacing
$d$. The Gaussian argument uses no invertibility.
At $s=M$ the bound with $L_s=1$ suffices.

Apply Theorem~\ref{NEW-thm:discrete} to these symmetric convex
events. The active counts decrease geometrically. To see that
the radii sum to at most $C_{b_0}m_p\mathscr R_{p,q}(n)$, denote the
minimum in the sparse formula by $D_s$. For $\alpha\le1/4$ use
$D_s\le D_n+2\log(n/s)$ and $1/2-\alpha\ge1/4$.
For $\alpha>1/4$ the minimum is bounded by an absolute constant.
The last bounded number of coordinates contributes at most
$C_{b_0}m_p$. This proves the sparse case, including coefficient
comparison.

\smallskip
\noindent\emph{Reduction of the dense range to two estimates.}
Suppose $n>M$. For the simultaneous claim choose $p_*$ minimizing
$m_p(M/n)^{1/p}$ on $[2,\infty]$. For the fixed-input claim take
$p_*=p$. Zero columns throughout are trivial. We will obtain
\begin{align}
 \|A(X-x)\|_{\op}&\le C_{b_0}\sqrt n\,m_{p_*}(M/n)^{1/p_*},
       \label{NEW-eq:denseop}\\
 \|A(X-x)\|_{S_r}&\le C_{b_0}\sqrt n\,m_r
        \qquad(2\le r\le p_*).
       \label{NEW-eq:densenorm}
\end{align}
In these formulas $x$ denotes the current starting point.
Interpolate at $p_*$ for $q\ge p_*$. For $q<p_*$ apply
\eqref{NEW-eq:densenorm} directly. The convex minimization argument
in Theorem~\ref{NEW-thm:both} gives all the required dense bounds.

\smallskip
\noindent\emph{The range $p_*\ge4$.}
At active size $s\ge M$ use the Gaussian event from the normalized
pencil with uniform weights, at constant operator radius. Its cost
is at most $Cs$ in negative log probability by the variance trace
bound. It gives the $S_r$ estimates with size $C\sqrt s\,m_r$
for all $r\ge2$. For the operator bound split the active inputs
as $A_i=B_i+C_i$ after $\lfloor s/M\rfloor$ singular terms and put
\[
 a=m_{p_*}(M/s)^{1/p_*},\qquad F_0=a\sqrt{s/M}.
\]
Then $\|B_i\|_F\le F_0$ and $\|C_i\|_{\op}\le a$.
The Gaussian tail sum has operator norm at most $C\sqrt s\,a$
with probability $\ge e^{-Cs}$ by
Lemma~\ref{RSH-lem:trace-small-ball}, since both variances are
at most $sa^2I$ and the dilation has size at most $2M$ before realification.

For the head let $Q$ be its Gaussian covariance in real Frobenius
coordinates. Its trace is at most $sF_0^2$. Replace each positive
eigenvalue $\lambda$ by $\lambda'=\min(\lambda,F_0^2)$.
The original density on its range dominates the new density times
\[
 \prod_\lambda\sqrt{\lambda'/\lambda}\ \ge\
          \exp(-\tr Q/(2F_0^2))\ \ge\ e^{-s/2}.
\]
The new Gaussian is dominated in convex order by a full matrix
Gaussian of scale $F_0$, so with probability at least $1/2$ its
operator norm is at most $C\sqrt M F_0=C\sqrt s\,a$.
Gaussian correlation joins the events in the original coefficient
space. Apply Theorem~\ref{NEW-thm:discrete} until fewer than $M$
variables remain, then use the sparse bounds. The dense operator
radii sum geometrically because $1/2-1/p_*\ge1/4$. For the last
part the sparse $S_r$ and operator estimates are at most
$C_{b_0}\sqrt M\,m_r$ and $C_{b_0}\sqrt M\,m_{p_*}$ respectively,
by $sL_s\le C M$ for $s\le M$. This proves
\eqref{NEW-eq:denseop}--\eqref{NEW-eq:densenorm}.

\smallskip
\noindent\emph{The range $2\le p_*\le4$.}
Geometric summation of the operator errors degenerates at $2$.
Here we use a single Gaussian comparison on the entire current face.
Split at $\lfloor n/M\rfloor$ as above, now with $s=n$. Write
$B,C$ for the linear maps with columns $B_i,C_i$ and put
$K=m_{p_*}k^{1/2-1/p_*}$. If all current columns vanish the
claim follows directly from Lemma~\ref{SCTF-lem:joint-face}
on coefficients. Otherwise apply that lemma to a constant multiple,
depending only on $b_0$, of
\[
 Jv=(v,\ Bv/F_0,\ Cv/K,\ Av/m_2)
\]
with real Frobenius coordinates in the matrix blocks. Each column
has norm at most two and every edge changes at most $b_0$ coordinates.
For every start $z$ in this face we thus have
$J(X-z)\preceq_{\rm cx}C_{b_0}G$. Apply the left inverse
$(J^*J)^{-1}J^*$ to compare the coefficient error with
$C_{b_0}Z$ where
\[
 Z\sim N(0,Q),\qquad Q=(I+B^*B/F_0^2+C^*C/K^2+A^*A/m_2^2)^{-1}.
\]
In particular $Q\preceq I$, and
$BQB^*\preceq F_0^2 I$, $CQC^*\preceq K^2I$,
$AQA^*\preceq m_2^2 I$. These inequalities follow from
$JQJ^*$ being an orthogonal projection. Hence
$\E\|BZ\|_{\op}\le C\sqrt M F_0$.

For $W=CZ$, the inequality $Q\preceq I$ bounds both matrix
variance sums by $na^2 I$. The covariance of the vectorized
matrix has operator norm at most $K^2$. The Gaussian matrix
estimate of Bandeira, Boedihardjo and van Handel
\cite[Corollary~2.2 and Remark~2.6]{NEW-BBvH}, with the
free Gaussian norm bounded by twice the standard deviation, gives
\begin{equation}\label{NEW-eq:covcap}
 \E\|W\|_{\op}\le
 C\{\sqrt n\,a+(\sqrt n\,a K)^{1/2}\log^{3/4}(2M)\}
 \le C'\sqrt n\,a .
\end{equation}
For complex matrices apply realification and symmetric dilation,
whose Frobenius and covariance changes are bounded by absolute
factors. The last inequality follows from
$K\le m_{p_*}M^{1/4}$ and $\sqrt n\,a\ge m_{p_*}\sqrt M$.

Finally $\E\|AZ\|_{S_r}\le2\sqrt n\,m_r$ for $2\le r\le p_*$
by $Q\preceq I$ and the smoothness estimate in
Lemma~\ref{RSH-lem:Schatten-small-ball}. Its Lipschitz constant
in the standard Gaussian coordinates is at most
$m_2\le k^{1/4}m_r$. On a grid of mesh at most $1/(1+\log k)$
in $1/r$ with $O(1+\log k)$ points, a union bound for Gaussian
concentration gives
\[
 \E\sup_{2\le r\le p_*}
      \frac{\|AZ\|_{S_r}}{\sqrt n\,m_r}\le C .
\]
Indeed the expected maximum on the grid is at most
$2+C k^{1/4}\sqrt{\log(2+\log k)/n}$, and moving to a neighbouring
grid point costs at most $e$ in each norm ratio.

The maximum of the normalized left sides of
\eqref{NEW-eq:denseop}--\eqref{NEW-eq:densenorm} is a convex
function. Its expectation for the original vertex law is therefore
bounded by $C_{b_0}$ uniformly in $z$. Markov's inequality gives
one event of probability at least $1/2$. Apply
Lemma~\ref{SCTF-lem:repair} with the coefficient comparison by a
fixed standard Gaussian times $C_{b_0}$. This gives both hard
bounds at the desired mean and the coefficient assertion.
\end{proof}

\subsection{All matroids, one count window and integral base cells}

\begin{theorem}[Sharp cross-Schatten bounds on every matroid]
\label{NEW-thm:matroid}
Use the notation of Theorem~\ref{FM-thm:main}, including its chosen
subset $T$ and $t=\min\{d,\kappa,R_T\}$. Let
$\Delta_p=\max_{e_i-e_j\in H}\|A_i-A_j\|_{S_p}$, with empty
maximum zero. A random base indicator $X\in F$ with mean $x$ and
$X(T)\in\{\lfloor x(T)\rfloor,\lceil x(T)\rceil\}$ satisfies
\begin{equation}\label{NEW-eq:matroid}
 \|A(X-x)\|_{S_q}\le C\Delta_p\mathscr R_{p,q}(t)
 \quad\text{at every outcome},\qquad
 X-x\preceq_{\rm cx} C G_H .
\end{equation}
The law with $R$ works for a fixed $p$ and all $q\ge p$.
The law with $\widetilde R$ works for all $2\le p\le q\le\infty$.
All tight constraints persist. The same conclusions apply in every
adjacent integral submodular base cell, with the parameters of that
cell and the count translated by the integral part. Both the
fixed-input order and the worst simultaneous loss are sharp already
for partition matroids.
\end{theorem}
\begin{proof}
Subtract one representative matrix in each component of the face
matroid from every matrix in that component. Its component sum is
fixed on $F$, so the error is unchanged. Now $m_p\le\Delta_p$
simultaneously. If $t=d$, apply Theorem~\ref{NEW-thm:binary}
on the count window of Lemma~\ref{FM-lem:window}, with $b_0=4$.
The zero case is immediate, including the coefficient comparison.

Suppose $0<t=\min(\kappa,R_T)<d$. Apply the dyadic construction
of Theorem~\ref{FM-thm:main}. At scale $j\ge1$ the residual binary
window has edge length at most four and at most $2^jt$ active
coordinates. Use Theorem~\ref{NEW-thm:binary} there. Coefficient
errors have fixed Gaussian comparators $C2^{1-j}G_H$ after padding,
so their convolution has bounded scale. To sum hard errors first
omit the rank cap $h$ in the minimum defining either profile,
and denote the result by $\mathscr R^\circ(h)$. The comparisons
for smaller arguments still hold, and
$\mathscr R^\circ(v)/\sqrt v$ is nonincreasing. The sum is at most
\[
 C\Delta_p\sum_{j\ge1}2^{1-j}\mathscr R^\circ(2^jt)
 \le C'\Delta_p\mathscr R^\circ(t).
\]
The diameter and the count window give $\|X-x\|_1\le2t$
deterministically. Whenever the omitted cap is active we have
$t\le M$ and either $p\ge t/2$ or $S_\alpha(t,k)\ge t/2$.
In the first case $\alpha\log t\le2(\log t)/t$. In the second
case the same product is bounded, since for $t>2$ the definition
of $S_\alpha$ gives $\alpha\le e^{1-t/2}/t^2$.
Thus $t^{-\alpha}\ge c$ in either case and the diameter gives the
capped bound. Pass to limits within the original integral window
as in Theorem~\ref{FM-thm:main}. Translation of the adjacent cell
is the matroid reduction of Section~\ref{SBRO-sec:capacities}.

For sharpness replace each signing column $A_i$ by a pair
$A_i,-A_i$ in its own rank-one part, with both marginals $1/2$,
and take $T=\varnothing$. Then $\Delta_p=2m_p$ and the centered
image is the signing sum. The examples of
Theorems~\ref{NEW-thm:sharp} and~\ref{NEW-thm:both-sharp} apply.
The dense examples with zero padding have rank comparable to the
count, which gives the same bounds up to universal constants.
\end{proof}

\begin{corollary}[Complete information at the sharp discrepancy scale]
\label{NEW-cor:complete-matroid}
Both laws of Theorem~\ref{NEW-thm:matroid} can be chosen to satisfy
\eqref{NEW-eq:complete} and \eqref{NEW-eq:cq} with a universal
$c>0$. In particular their entropy is at least $c\sum_i h(x_i)$.
\end{corollary}
\begin{proof}
Use the dyadic construction for \emph{every} value of $t$.
When $t=d$ the residual rank is at most $d$ at every scale,
so summing $2^{1-j}\mathscr R_{p,q}(d)$ costs only a constant
factor. The advantage is that all active marginal means at each
individual step are $1/2$, even for highly biased initial data.

Here is the centered comparison from the companion paper
\cite[Section~15]{NEW-Info}, with a direct Brownian proof of
the needed Gaussian estimate. Suppose $S$ has unbiased sign
coordinates and $S\preceq_{\rm cx}sG$ for a standard Gaussian $G$.
For a positive definite matrix test $F(S)$ write $M=\E F$,
$Z_i=\E[S_i F]$ and
\[
 \mathcal H(F)=\E\tr(F\log F)-\tr(M\log M),\qquad
 Q_A(Z)=\tr(Z\,D\log(A)[Z]).
\]
Couple with $\E[sG\mid S]=S$ and put $f(G)=\E[F\mid G]$.
Then $\mathcal H(f)\le\mathcal H(F)$. The function $Q$ is
jointly convex. Indeed, with $L_A,R_A$ left and right
multiplication by $A$, diagonalization gives
\[
 Q_A(Z)=\int_0^1
 \langle Z,((1-u)L_A+uR_A)^{-1}Z\rangle_{\rm HS}\,du ,
\]
and each integrand is a supremum of affine functions by completing
a square. For standard Brownian motion $W$ on $[0,1]$ put
$M_v=\E[f(W_1)\mid W_v]$, $dM_v=\sum_i D_{i,v}\,dW_{i,v}$.
The heat kernel gives $\E D_{i,v}=\E[W_{1,i}f(W_1)]=Z_i/s$
by differentiating the convolution at time one. It\^o's formula
for $\tr(M_v\log M_v)$, followed by Jensen, gives
\[
 \mathcal H(F)\ge
 \tfrac12\int_0^1\sum_i\E Q_{M_v}(D_{i,v})\,dv
 \ge (2s^2)^{-1}\sum_i Q_M(Z_i).
\]
Apply the formula first up to $1-\delta$ and then let
$\delta\downarrow0$. The finite test has uniform positive
lower and upper bounds.

As $-M\preceq Z_i\preceq M$, the average of
$Q_{M\pm vZ_i}(Z_i)$ is at most $(1-v^2)^{-1}Q_M(Z_i)$.
In the displayed integral representation, conjugate each inverse
by the square root of its unperturbed positive operator and use
$\tfrac12[(I+vD)^{-1}+(I-vD)^{-1}]\preceq I/(1-v^2)$
for a selfadjoint contraction $D$. Integrating twice from zero gives
\[
 \mathcal H(\E[F\mid S_i])\le(\log 2) Q_M(Z_i).
\]
Thus $\mathcal H(F)\ge c\sum_i\mathcal H(\E[F\mid S_i])$
with $c=1/(2s^2\log2)$. This gives \eqref{NEW-eq:cq} by taking
$F(v)=\rho_v/\mu(v)$ and passing to the limit for singular blocks.

For clarity, to recover \eqref{NEW-eq:complete} normalize arbitrary
blocks $\rho_v$ to total trace one. For each positive pair $F_i$
put $\overline F_i=\E_\mu F_i(S_i)$. Joint convexity and homogeneity
of quantum relative entropy, applied to the two blocks and then
their sum, give
\[
 \sum_b\tr\rho_{i,b}\log F_i(b)
 -D(\rho_{S_iQ}\Vert\mu_i\otimes\rho_Q)
 \le\tr\rho_Q\log\overline F_i.
\]
Apply the Gibbs variational formula to the logarithm of the left
side of \eqref{NEW-eq:complete}. The entropy inequality and the
last display bound it by
$\tr\rho_Q(J+c\sum_i\log\overline F_i)-\tr\rho_Q\log\rho_Q$
at each candidate. Its supremum is the log of the desired right
side.

At each half-integral residual use
$S=2X-\mathbf1$ on the active coordinates. Theorem~\ref{NEW-thm:binary}
gives a common universal $s$ after padding. For a transition
$y'=(a+X)/q$ use the pair
$b\mapsto (1-(a_i+b)/q)F_i(0)+((a_i+b)/q)F_i(1)$
on each active coordinate and absorb deterministic terms in $J$.
Its average is the same affine interpolation at $y_i$.
Thus the trace-exponential inequalities telescope, with the
same $c$ at every scale. Weak limits preserve them. The argument
after \eqref{NEW-eq:affine-posterior} recovers the quantum
inequality and entropy for the terminal law.
\end{proof}
\begin{corollary}[Information weights approaching the edge bound]
\label{NEW-cor:edge}
For fixed $p>2$ in Corollary~\ref{NEW-cor:complete-matroid},
one may prescribe any $0<c<1/4$, allowing the hard constant
to depend on $c$ and $p$. It is uniform in $p\ge4$. Without a count window, with $t=\min(d,\kappa)$,
every $0<c<1/2$ is possible.
\end{corollary}
\begin{proof}
Take $p_*=p$ in the dense proof and use the discrete construction.
For $2<p<4$ its operator errors still sum geometrically because
$1/2-1/p>0$.
At each dyadic step use Theorem~\ref{NEW-thm:discrete} throughout,
including the initial kernel move, with $\beta=1/4$. The reduction
in active count and the geometric sums hold with constants depending
on $\beta-c$. Its matrix comparison telescopes directly. Without a
count window the residual faces have $\beta=1/2$. For the latter
problem the entropy of one fair pair is $\log2$ and its marginal
entropies sum to $2\log2$, so no uniform weight above $1/2$ is
possible. For the count window use two such pairs on
$\{1,2\},\{3,4\}$, with all marginals $1/2$, and require one
element in $\{1,3\}$. Only two complementary bases remain. Their
joint entropy is $\log2$ and the marginal entropies sum to
$4\log2$, forcing $c\le1/4$.
\end{proof}

\subsection{All remaining pairs of Schatten exponents}
\label{NEW-sec:remaining}

For a real $k\times M$ matrix tuple, $k\le M$, let
$\Delta_{p,q}(n;k,M)$ be the supremum, over $n$ inputs of
$S_p$ norm at most one, of the least $S_q$ norm of their
signed sum. Put $d=\min\{n,kM\}$, $L_d=1+\log_+(k/d)$.

\begin{theorem}[The remaining Schatten exponents]
\label{NEW-thm:remaining}
The following estimates, together with Theorem~\ref{NEW-thm:sharp},
give the worst discrepancy for every $1\le p,q\le\infty$:
\begin{align*}
 1\le p\le2\le q:\quad
 \Delta_{p,q}&\asymp \sqrt d\min\{1,M/d\}^{1/2-1/q},\\
 1\le p,q\le2:\quad
 \Delta_{p,q}&\asymp
 \min\left\{\sqrt d\, k^{1/q-1/2},
        d^{1/\max\{p,q\}} k^{(1/q-1/p)_+}\right\},\\
 2\le p,\quad 1\le q\le p:\quad
 \Delta_{p,q}&\asymp
 k^{1/q-1/p}\sqrt{d\min\{\max\{2,q\},L_d,d\}} .
\end{align*}
The constants are universal. The orders are the same over the
complex field. Each upper bound holds for a prescribed-mean law
at each fixed pair, with the real span dimension replacing $d$ for nonzero tuples.
\end{theorem}
\begin{proof}
For the first line apply the Frobenius-input theorem.
For the third, when $q\ge2$, apply the $q$-to-$q$ theorem using
$\|A_i\|_{S_q}\le k^{1/q-1/p}$. When $q\le2$, use the
Frobenius bound and the power-norm comparisons on both sides.
These arguments also give the first term of the second line.

For the other term, first float in the kernel of the coefficient
map as in Corollary~\ref{RSC-cor:intrinsic}, leaving at most
the real span dimension many fractional coordinates.
Write $r=\max\{p,q\}$. For $1\le r\le2$ and any matrix $B$,
concavity of
$Z\mapsto\tr Z^{r/2}$ on positive matrices gives
\[
 \E\Big\|B+\sum_i\epsilon_i A_i\Big\|_{S_r}^r
 \le\tr\Big(B^*B+\sum_i A_i^*A_i\Big)^{r/2}
 \le\|B\|_{S_r}^r+\sum_i\|A_i\|_{S_r}^r
\]
for independent fair signs, by trace subadditivity.
For the latter inequality, at $0<u<1$ differentiate
$\tr(P+tQ)^u$ for $P,Q\succ0$, use
$(P+tQ)^{u-1}\preceq(tQ)^{u-1}$, and integrate.
Continuity covers singular inputs.
Take $B=0$, use $\|A_i\|_{S_r}\le1$ and
$\|X\|_{S_q}\le k^{1/q-1/r}\|X\|_{S_r}$ to find a signing
achieving the second term on any
subtuple of the remaining coordinates, and pair it with its
negative. The dyadic construction of
Theorem~\ref{MP-thm:all-means} gives the claimed law.
The displayed profiles for the real rank have the asserted
count bounds by monotonicity up to universal constants, including
when the complex real rank is as large as $2kM$.

For the first lower bound choose $d$ distinct matrix units in at
most $\lceil d/M\rceil$ rows. Every signing has Frobenius norm
$\sqrt d$ and rank at most $\lceil d/M\rceil$.
For $1\le p,q\le2$ and $d\le k$, use disjoint diagonal blocks
of length $l=1$ if $p\le q$ and $l=\lfloor k/d\rfloor$
otherwise, with each nonzero entry $l^{-1/p}$. The output has
norm $d^{1/q}l^{1/q-1/p}$. This gives the minimum in the second
line. For $d\ge k$ that minimum is the Frobenius term, since
the ratio of the second term to the first is
$(d/k)^{1/\max\{p,q\}-1/2}\ge1$.

We record an elementary Gaussian construction for the remaining
lower bounds. Let $Z$ have independent $N(0,1/M)$ entries of
size $k\times M$. There is a numerical $c_1>0$ such that
\begin{equation}\label{NEW-eq:nuclear}
 \PP\{\|Z\|_{S_1}<c_1 k\}\le e^{-c_1 kM}.
\end{equation}
Indeed $1/4$-nets of the two unit spheres of sizes at most
$9^k,9^M$ give
$\PP\{\|Z\|_{\op}>u\}\le2\cdot9^{k+M}e^{-Mu^2/8}$
by the scalar Gaussian bound.
Paley--Zygmund gives $\PP\{\|Z\|_F^2\ge k/2\}\ge1/12$.
Thus $\E\|Z\|_{S_1}\ge c k$ by
$\|Z\|_F^2\le\|Z\|_{\op}\|Z\|_{S_1}$.
Gaussian concentration with Lipschitz constant $\sqrt{k/M}$
in standard Gaussian coordinates proves \eqref{NEW-eq:nuclear}.
Fix a small absolute $\theta>0$ with $\theta\log2<c_1/2$.
For $kM$ above an absolute threshold we can take a union bound
in \eqref{NEW-eq:nuclear} over $2^{\theta kM}$ signings with
failure probability below $1/4$. The net bound ensures that
at most $kM$ input Gaussian matrices or rows each have operator
norm at most one fixed absolute $C$ with joint probability
at least $3/4$. For bounded $kM$ a single matrix unit suffices
up to an absolute constant.

For $p,q\le2$ and $d\ge k$ take
$l=\lfloor\theta d/k\rfloor$ Gaussian rows in each of the $k$
row positions, each as a separate rank-one input, scaled by $1/C$.
If $\theta d/k<1$, use $k$ diagonal units instead.
Otherwise each fixed signed sum has the law $\sqrt l Z/C$,
so some realization has valid inputs and all signings have
$S_q$ norm at least $c k^{1/q}\sqrt l$ by
$\|X\|_{S_q}\ge k^{1/q-1}\|X\|_{S_1}$.
This proves the second line.

For $p\ge2$, take $\lfloor\theta d\rfloor$ independent copies
of $Z$ scaled by $k^{-1/p}/C$. The same argument gives
$c\sqrt d\, k^{1/q-1/p}$ for every $q$, with a single scaled
identity block when $\theta d<1$. This gives the third line
unless $D=\min\{q,L_d,d\}$ is larger than an absolute constant.
In that case use $k$ independent sign rows of length $d$,
embedded diagonally and scaled by $k^{-1/p}$. As in the proof
of Theorem~\ref{NEW-thm:sharp} set $l=\lfloor D/16\rfloor$.
For each signing at least $k24^{-l}/2$ rows have unscaled
sum at least $\sqrt{ld}/2$ simultaneously for some realization:
the expected number for each signing is at least $k24^{-l}\ge64d$,
so the binomial lower tail permits a union bound over all $2^d$
signings. This yields
$c k^{1/q-1/p}\sqrt{dD}$ since $l\le q$.
In all constructions append zero inputs as needed.
\end{proof}

\subsection{One law for all target exponents}

\begin{theorem}[Every target exponent on one law]\label{NEW-thm:allq}
For each fixed $1\le p\le\infty$, a single prescribed-mean law
attains the upper orders of Theorems~\ref{NEW-thm:sharp}
and~\ref{NEW-thm:remaining} for \emph{all} $1\le q\le\infty$.
For the cube the rank parameter is the real span dimension. On the binary faces of Theorem~\ref{NEW-thm:binary} use $h$ for
the rank parameter and the input factor $m_p$, with constants
depending only on $b_0$. On the matroid windows and integral base
cells of Theorem~\ref{NEW-thm:matroid} use $t$ and $\Delta_p$,
with universal constants. The coefficient Gaussian comparison
holds on these laws. For $p\ge2$ on matroids the same law can
satisfy Corollary~\ref{NEW-cor:complete-matroid} with a universal
positive weight.
\end{theorem}
\begin{proof}
First use the binary face argument, stopping after its kernel step.
There are $s\le C_{b_0}h$ active coordinates. On the remaining face
apply Theorem~\ref{NEW-thm:binary} at $p_0=\max\{2,p\}$, from
each possible start $z$, using $s$ as an upper bound on the rank.
We impose further bounds simultaneously with these by
Lemma~\ref{SCTF-lem:repair}. Its uniform reference is the coefficient
Gaussian padded to the initial space. Its hard event will include
the existing bounds, enlarged to the common budget $s$, and one
event of probability at least $1/2$. Composition with the kernel
step is justified as in Theorem~\ref{NEW-thm:binary}.

If $p\le2$, the coefficient comparison and the trace argument of
Theorem~\ref{NEW-thm:remaining} for independent standard Gaussians give
\[
 \E\|A(X-z)\|_{S_p}^p\le C_{b_0}^p s\,m_p^p.
\]
Markov's inequality gives the event. With the repaired bound
$C_{b_0}s^{1/p}m_p$ and the Frobenius bound $C_{b_0}\sqrt s\,m_p$,
interpolate for $p\le q\le2$. For $q<p$ compare power norms
with $S_p$. In both cases also compare with $S_2$ and take the
smaller estimate. For $q\ge2$ the original Frobenius-input profile
suffices.

If $m_p=0$ there is no error. Suppose $p>2$. Use the finite exponents $r=2,4,8,\ldots$ up to
$p$, appending $p$ when finite. For $p=\infty$ use the countable
grid. For a standard Gaussian $G_s$, the mean and Lipschitz
constant of $\|A G_s\|_{S_r}$ are bounded respectively by
$\sqrt{rs}\,k^{1/r-1/p}m_p$ and $\sqrt{s}\,k^{1/r-1/p}m_p$.
This follows from the smoothness bound and Cauchy--Schwarz.
Gaussian concentration and summation of $e^{-c u^2 r}$ for $u\ge2$
bound the expectation of the supremum of the corresponding
mean-normalized norms by a universal constant, using the displayed
upper bounds as denominators. The supremum is convex. Transfer it
to $X-z$ by coefficient comparison and apply Markov and repair.
Since $k^{-1/q}\|D\|_{S_q}$ increases in $q$ for every matrix $D$,
rounding $q$ up to the next grid point gives the $\sqrt q$ term
for $2\le q\le p$. Comparison with the retained $S_p$ bound gives
the terms $\sqrt{L_s}$ and $\sqrt s$ inside the minimum, with
the outside factor $\sqrt{s}k^{1/q-1/p}m_p$.
For $q<2$ compare with the bound at $2$. All these profiles
change by at most constant factors in passing from $s$ to its
upper budget $C_{b_0}h$. The cube in indicator coordinates gives
the signing assertion by rescaling.

For matroids use the same component representatives as in
Theorem~\ref{NEW-thm:matroid}. For $p\ge2$ the dyadic construction
works with the new binary laws. Indeed for $q\le p$ omit the rank
cap in the last line of Theorem~\ref{NEW-thm:remaining}, sum
geometrically, then use $\|X-x\|_1\le 2t$ if the diameter or count
budget is active, since
$\|A(X-x)\|_{S_q}\le2t k^{1/q-1/p}\Delta_p$. When $t=d$ the residual rank never exceeds $d$.
The half-integral entropy argument applies without change.

For $p<2$ and $t=d$ the binary statement suffices. For
$t=\min(\kappa,R_T)<d$ use the complete Frobenius-input law at
every start $z$ in the window, repairing once on the entire window.
Each start's own count window lies inside it. The rank budget in
the hard estimate may be replaced by $t$, since the face diameter
does not increase and every allowed point has distance at most
$R_T$ from $\mathbf1_T$. Put $v_i=z_i(1-z_i)$. Then
$\sum_i v_i\le t$ by the diameter identity and the count constraint.
The scalar second derivative at zero of \eqref{NEW-eq:complete}
with $F_i(b)=e^{u\theta_i b/c}$ gives
$\operatorname{Cov}(X)\preceq c^{-1}\operatorname{diag}(v)$.
The linear map $(D_i)\mapsto\sum_i(X_i-z_i)D_i$ has norm at
most $c^{-1/2}$ from $L_2(v;S_2)$ into $L_2(\mu;S_2)$ by this
covariance bound, and at most two from $L_1(v;S_1)$ into
$L_1(\mu;S_1)$ by $\E|X_i-z_i|=2v_i$. Delete zero weights.
Interpolation gives
\[
 \E\|A(X-z)\|_{S_p}^p\le C^p\sum_i v_i\|A_i\|_{S_p}^p
                           \le C^p t\Delta_p^p .
\]
For the interpolation, normalize input and dual test to norm one.
In their polar decompositions keep the partial isometries fixed and
raise the absolute values to powers $p(1-w/2)$ and $p'w/2$ for
$0\le\Re w\le1$, using the dual matrices in the bilinear trace
pairing and keeping null spaces zero. The boundary norms are one
or less for the two endpoint estimates. The three-lines theorem at
$w=2/p'$ gives the claim for $1<p<2$, where $p'=p/(p-1)$.
Markov and repair now give the same interpolation between the
hard $S_p$ and $S_2$ bounds as before, with $t$ in place of $s$.
\end{proof}

\section{A question on Gaussian comparison at the optimal scale}
\label{SYN-sec:question}

On a two-element rank-one matroid with both marginals $1/2$, the
centered base indicator projects onto a unit exchange direction
as $\pm1/\sqrt2$. Testing the absolute value forces the standard
deviation of a dominating Gaussian to be at least $\sqrt{\pi}/2$.

\begin{question}\label{SYN-question:high-dimensional}
For every matroid base face, prescribed mean $x$, fixed $p\ge2$
and $0<\varepsilon\le1$, is there one base law of mean $x$ with
\[
 X-x\preceq_{\rm cx}(1+\varepsilon)\frac{\sqrt\pi}{2}G_H,
 \qquad
 \|A(X-x)\|_{S_q}\le
 C\varepsilon^{-1/2}\Delta_p R_{p,q}(\min\{d,\kappa\})
 \quad(q\ge p)
\]
at every outcome for the norm bounds?
\end{question}
Theorem~\ref{NEW-thm:matroid} gives a universal Gaussian scale
on the hard support. The small loss in Gaussian scale in
Theorem~\ref{NEW-thm:sharp} uses a symmetric signing law. On a
general base face, passing to the required mean must also respect
the feasible exchanges. Even with $A=0$, a positive answer would
give the endpoint Gaussian comparison for arbitrary marginals by
compactness.

\end{document}